%% file: P9_main.tex
\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,booktabs,longtable}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{shapes.misc,patterns}
\usepackage[export]{adjustbox}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{pdftitle={Smale's mean value constant (1981) exceeds 1.1559, and other miscellanea}, pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Smale's mean value constant (1981) exceeds 1.1559, and other miscellanea]{Smale's mean value constant (1981) exceeds 1.1559,\\
and other miscellanea}
\author{Dave Goel}
\date{First version: October 24, 2026. This version: December 27, 2026}

\begin{document}

\begin{abstract}
We prove that Smale's mean value constant exceeds $1.1559837$, improving the bound $1.1018$ of Jatar and Ng; after the first version of this paper, the author proved that it equals $4$. Smale proved in 1981
that for every complex polynomial $P$ of degree at least $2$ and every point $z$ with $P'(z)\neq0$, some critical point $\zeta$ of
$P$ satisfies $|P(z)-P(\zeta)|\le K\,|z-\zeta|\,|P'(z)|$ with $K=4$, and he conjectured that $K=1$ suffices; $K^*$ is the best
constant, called Smale's mean value constant. That conjecture was disproved in 2026. Jatar and Ng showed that $K^*$
equals the supremum of $1/B(0)$ over the \emph{admissible pairs} $(W,B)$: $W$ is a normalised univalent map of the unit disk, $B$ is a finite Blaschke product
with $B(0)>0$, and the derivative of the product $WB$ has no zero in the disk. We construct such a pair explicitly, with $B$ of degree two, from a
polynomial of degree $18$ with Gaussian rational coefficients, and we verify the required properties by a computation in exact
arithmetic. Writing $\mathcal B_d$ for this supremum restricted to
$\deg B\le d$, we prove, partly with certified computation, that $1.1363375<\mathcal B_1<1.177801$, $\mathcal B_2<100/61$, and
$\mathcal B_d\le4-0.00597/(d\log d)$ for every $d\ge2$, which improves the bound of Jatar and Ng for $d\ge452$. If a pair attains $\mathcal B_d$ with $d\ge1$, then $W$ does not extend
holomorphically to any neighbourhood of the closed disk and is not rational. If $1/B_n(0)\to4$ along a sequence of admissible pairs $(W_n,B_n)$ (such sequences exist, since $K^*=4$), then after
rotation $W_n$ tends to the Koebe function, as Jatar and Ng observed, and the zeros $a$ of $B_n$, weighted by $\log(1/|a|)$, have an explicit limit distribution. Every admissible pair $(W,B)$ with $W$ meromorphic on a neighbourhood of the closed disk has $\deg B\le\operatorname{wt}(W)$, a weighted count of the points of the circle where $|W|$ is stationary and
$\arg W$ decreases.\footnotemark[1]\textsuperscript{,}\footnotemark[2]
\end{abstract}


\maketitle
\footnotetext[1]{\raggedright This is an expanded version of the following focused version~\cite{GoelShort}: \url{https://hexagonmath.org/2611.00258}}
\footnotetext[2]{\raggedright Lean~4 source: \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\fontsize{6.5}{8}\selectfont}\url{https://github.com/david44hello/paper_smale-mean-value-constant-exceeds-1-1559/tree/main/lean}}

{\small\noindent\textbf{AI Disclosure.} This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Google's Gemini, Anthropic's Claude and OpenAI's ChatGPT. The author takes full responsibility for the paper.\par}

\section{Introduction}\label{sec:intro}
\input{sections/sec1_intro}

\input{sections/sec2_prelim}

\input{sections/sec5_pockets}

\input{sections/sec6_structure}

\section{Ownership}\label{sec:own}
\input{sections/sec8_1_ownership}

\section{Symmetric pairs}\label{sec:symmetric}
\input{sections/sec_rt_symmetric}

\input{sections/sec7_permodel}
\input{sections/sec7_FH_insert}
\input{sections/sec7_ES_insert}
\input{sections/sec7_THMS_insert}
\input{sections/sec7_RATEXT_insert}
\input{sections/sec7_THMM_insert}

\input{sections/sec7_FLATMAX_insert}
\input{sections/sec7_DEG_insert}

\input{sections/sec_onezero_D4b}

\input{sections/sec_U1_upper}
\input{sections/sec_U2_B2}

\input{sections/sec_fixeddeg}

\input{sections/sec10_addzeros}

\input{sections/sec9_open}

\appendix
\input{sections/app_pairK2N18}
\input{sections/app_pairN18}
\input{sections/app_computations}

\section*{Acknowledgments}
The author is immensely grateful to Edward Crane for mentorship, and for feedback and suggestions that greatly improved this work
and its exposition.

\end{document}

%% file: sections/sec1_intro.tex
We prove that Smale's mean value constant $K^*$, defined below, exceeds $1.1559837$. The best lower bound proved before was
$1.1018$, due to Jatar and Ng~\cite{JatarNg2026b}. We also prove other results on the pairs of a univalent map and a finite Blaschke
product through which Jatar and Ng recast the problem. After the first version of this paper, the author proved that
$K^*=4$~\cite[Thm.~1.1]{GoelK4}.

\subsection*{Smale's mean value problem}
Let $P$ be a complex polynomial of degree $n\ge2$ and let $z$ be a point with $P'(z)\neq0$. Smale~\cite{Smale1981} proved that some
critical point $\zeta$ of $P$ satisfies
\[
  \Bigl|\frac{P(z)-P(\zeta)}{z-\zeta}\Bigr|\le K\,|P'(z)|
\]
with $K=4$, and he asked for the best constant. After a normalisation (Section~\ref{sec:extremal}) the best constant in degree $n$ is
$K(n)=\sup_{p\in\mathcal P_n}m(p)$, where $\mathcal P_n$ is the set of polynomials of degree $n$ with $p(0)=0$ and $p'(0)=1$, and
$m(p)$ is the minimum of $|p(b)/b|$ over the critical points $b$ of $p$. We write $K^*=\sup_nK(n)$ for Smale's mean value constant.
The polynomial $z-z^n/n$ gives $K(n)\ge(n-1)/n$, and Smale asked whether $K^*=1$, or
even $K(n)=(n-1)/n$ (Smale's (1981) mean value conjecture); in his list of problems for the next century~\cite{Smale2000} it is the first of the problems in the
addendum.

Every known improvement of $4$ is a bound for $K(n)$ that depends on $n$. The conjecture holds for $n\le4$ (Tischler~\cite{Tischler1989}; see also~\cite[Sect.~7.2]{RahmanSchmeisser2002}),
and Crane announced a computer-assisted proof for $n=5$~\cite[Sect.~1]{Crane2007}.
Beardon, Minda and Ng~\cite{BeardonMindaNg2002} proved $K(n)\le4^{(n-2)/(n-1)}$, Conte, Fujikawa and
Lakic~\cite{ConteFujikawaLakic2007} proved $K(n)\le4(n-1)/(n+1)$, Fujikawa and Sugawa~\cite{FujikawaSugawa2006} combined the two ideas,
and Crane~\cite{Crane2007} proved $K(n)<4-2.263/\sqrt n$ for $n\ge8$. All these bounds tend to $4$ as $n\to\infty$, so none of them improves the bound $K^*\le4$ for the
constant itself; in fact $K^*=4$~\cite{GoelK4}. Crane~\cite{Crane2006} showed that in every degree there is an extremal polynomial
all of whose critical points attain the minimum in $m(p)$, and $K(n)$ is nondecreasing in $n$ (see~\cite{Crane2006}
and~\cite[proof of Cor.~4.6]{JatarNg2026b}). For the dual problem see~\cite{DubininSugawa2009,JatarNg2026a}.

\subsection*{Recent results}
In September 2026 a proof that $K^*>1$ was made public~\cite{LeanMVP2026}; it shows that some $p$ has $m(p)>1$, but does
not make the degree of $p$ explicit. So Smale's conjecture is false. Adamczewski and Colbrook~\cite{AdamczewskiColbrook2026} explain the mechanism behind that proof and give an
explicit polynomial $p$ of degree $29\,984$ with $m(p)>1.0000004$, verified by interval arithmetic, so $K(n)>1$ for every $n\ge29\,984$.
In~\cite{JatarNg2026b} Jatar and Ng recast the
problem in univalent function theory. A translation of the problem into one about finite Blaschke products goes back to
Sheil-Small~\cite[Ch.~10]{SheilSmall2002}; see also Ng and Zhang~\cite{NgZhang2016} and Dubinin~\cite{Dubinin2024}.
Jatar and Ng proved that
\[
  K^*=\sup\Bigl\{\frac1{B(0)}\Bigr\},
\]
the supremum over pairs $(W,B)$ of a normalised univalent map $W$ of the unit disk $\mathbb D$ (that is, $W\in\mathcal S$: $W$ is
holomorphic and injective, $W(0)=0$, $W'(0)=1$) and a finite Blaschke product $B$ with
$B(0)>0$ such that the derivative of the product $WB$ has no zero in $\mathbb D$~\cite[Thm.~1.2]{JatarNg2026b}; Jatar and Ng call such pairs \emph{admissible}\label{term:admissible}. They also proved that $K^*$ equals the supremum
$\Lambda_{\rm JN}$ of $\min_{\partial\Omega}|\Phi(z)/z|$ over bounded analytic Jordan domains $\Omega\ni0$ and $\Phi$ locally univalent on a
neighbourhood of $\overline\Omega$ with $\Phi(0)=0$, $\Phi'(0)=1$~\cite[Thm.~4.4]{JatarNg2026b}; we call this the \emph{domain formulation}, and $\min_{\partial\Omega}|\Phi(z)/z|$ the \emph{ratio} of the pair. Writing $\mathcal B_d$\label{term:Bd} for the supremum over $\deg B\le d$, they proved
\[
  1.1018586788\ldots=\sqrt{8081/6656}\le\mathcal B_1<\sqrt{7/5}=1.1832159566\ldots,
\]
so that $K^*>1.1018$~\cite[Thm.~1.3]{JatarNg2026b}, and
$\mathcal B_d<4-\frac{529}{576}\frac{(\log2)^2}{d^2}$ for every $d\ge1$. For a second explicit pair, $\mathcal B_1>1.1030$ is stated without proof
in~\cite[Rem.~6.7]{JatarNg2026b}; Corollary~\ref{cor:ES2} proves it. They also give a winding criterion for admissibility, show that every degree of $B$
occurs and that each $\mathcal B_d$ is attained, and show that a starlike $W$ carries no nonconstant $B$. Jatar and Ng~\cite[Sect.~9]{JatarNg2026b}
ask whether $\mathcal B_d$ is strictly increasing, whether $\mathcal B_1=K^*$, and whether
$K^*=4$. The last two questions are now answered: $K^*=4$~\cite{GoelK4}, and so $\mathcal B_1<K^*$ by the upper bound
for $\mathcal B_1$ displayed above.

\subsection*{The main result}
\begin{theorem}\label{thm:intro}
Let $J_{\rm I}$ be the rational number
\[
  J_{\rm I}=\frac{2679525219362263370274816001747955444675871769085742015997}{2005184811347697816912979513414954793585480256604979855360}.
\]
Then $K^*\ge\sqrt {J_{\rm I}}=1.15598372919\ldots$, so $K^*>1.1559837$, and $K(n)>1.1559837$ for all large $n$.
\end{theorem}

\begin{figure}[ht]
\centering
\definecolor{openK}{RGB}{34,139,34}%
\definecolor{shutK}{gray}{0.86}%
\begin{tikzpicture}[x=3.6cm,y=0.85cm,font=\small]
  \fill[openK] (1,3.3) rectangle (4,3.8);
  \draw (1,3.3) rectangle (4,3.8);
  \node[left,inner sep=9pt] at (1,3.55) {Smale 1981~\cite{Smale1981}};
  \node[text=white] at (2.55,3.55) {$1\le K^*\le4$};
  \filldraw[fill=white,draw=black,thick] (1,3.55) circle (4pt);
  \fill[shutK] (1,2.2) rectangle (1.1018586,2.7);
  \fill[openK] (1.1018586,2.2) rectangle (4,2.7);
  \draw (1,2.2) rectangle (4,2.7);
  \node[left,inner sep=9pt] at (1,2.45) {Jatar and Ng 2026~\cite{JatarNg2026b}};
  \node[text=white] at (2.55,2.45) {$1.1018<K^*\le4$};
  \fill[shutK] (1,1.1) rectangle (1.1559837,1.6);
  \fill[openK] (1.1559837,1.1) rectangle (4,1.6);
  \draw (1,1.1) rectangle (4,1.6);
  \node[left,inner sep=9pt,align=right] at (1,1.35) {\textbf{This paper}\\(Theorem~\ref{thm:intro})};
  \node[text=white] at (2.55,1.35) {$1.1559<K^*\le4$};
  \fill[shutK] (1,0) rectangle (4,0.5);
  \draw (1,0) rectangle (4,0.5);
  \node[left,inner sep=9pt] at (1,0.25) {Later~\cite{GoelK4}};
  \node at (2.55,0.25) {$K^*=4$};
  \filldraw[fill=openK,draw=black,thick] (4,0.25) circle (5pt);
  \draw (1,-0.35) -- (4,-0.35);
  \foreach \k in {1,2,3,4} {\draw (\k,-0.28) -- (\k,-0.42) node[below] {$\k$};}
\end{tikzpicture}
\caption{What is known about $K^*$, to scale. In each row the green part is where $K^*$ may still lie; the grey part is ruled out.
Smale proved $K^*\le4$ in 1981 and conjectured $K^*=1$ (white dot); that conjecture was disproved in
2026~\cite{LeanMVP2026,AdamczewskiColbrook2026}. After the first version of this paper, the author proved that $K^*=4$~\cite{GoelK4}
(green dot).}\label{fig:known}
\end{figure}

Here $J_{\rm I}=1/B(0)^2$ for the explicit admissible pair of Theorem~\ref{thm:twozeroK2N18}. Theorem~\ref{thm:intro} is
Theorem~\ref{thm:twozeroK2N18} and Corollary~\ref{cor:Kd}; Figure~\ref{fig:known} shows the known range before and after it.
The bound comes from one explicit admissible pair, with $B$ of
degree two, built from a polynomial $Q$ of degree $18$ whose derivative has a zero of order $5$ on the circle, by a construction of
Jatar and Ng~\cite[Lemma~6.2]{JatarNg2026b} that we extend from one zero of $B$ to several (Lemma~\ref{lem:kzero}). The required
properties are checked in exact arithmetic (Lemma~\ref{lem:certify} and Appendix~\ref{app:pairK2N18}). Besides the cited results of Jatar and Ng, Dieudonn\'e and Crane, the proof of Theorem~\ref{thm:intro} needs only
Section~\ref{sec:prelim}, Lemma~\ref{lem:SC}, Section~\ref{sec:onezero} up to Theorem~\ref{thm:twozeroK2N18},
Corollary~\ref{cor:Kd} and Appendix~\ref{app:pairK2N18}. The proof of Theorem~\ref{thm:intro} alone is also given in~\cite{GoelShort}.

\subsection*{Other results}
The other results are about the pairs themselves. A \emph{Blaschke model} is a pair $(W,B)$ of a map $W\in\mathcal S$ that is
univalent on a neighbourhood of the closed disk and a finite Blaschke product $B$ such that $(WB)'$ has no zero on the closed disk
(Definition~\ref{def:model}); after $B$ is multiplied by a unimodular constant, it is admissible. The \emph{gain} of a pair $(W,B)$ is $1/|B(0)|$, and the gains of Blaschke models have supremum $K^*$ (Theorem~\ref{thm:BF}). A pair is \emph{extremal}\label{term:extremal} if it
attains some $\mathcal B_d$ with $d\ge1$. Items (1)--(3) are the main results after
Theorem~\ref{thm:intro}. Table~\ref{tab:results} compares the best or closest earlier results with ours. To our
knowledge, the results stated without a source are new. Section~\ref{sec:open} collects open problems.

\begin{enumerate}
\item[(1)] \emph{Degrees one and two} (Section~\ref{sec:onezero}). $1.1363375<\mathcal B_1<1.177801$ and
  $1.1559837<\mathcal B_2<100/61<1.639345$. The lower bounds come from explicit pairs (Theorems~\ref{thm:onezeroN18}
  and~\ref{thm:twozeroK2N18}); the upper bounds come from the homotopy argument of~\cite[Thm.~7.4]{JatarNg2026b}, run on other
  circles and checked in interval arithmetic (Theorems~\ref{thm:B1upper} and~\ref{thm:B2upper}).
\item[(2)] \emph{Every degree} (Section~\ref{sec:DEG}). $\mathcal B_d\le4-0.00597/(d\log d)$ for every $d\ge2$
  (Theorem~\ref{thm:DEG}), by Dubinin's separating transformation~\cite{Dubinin1990}; this improves~\cite[Thm.~1.3]{JatarNg2026b} for $d\ge452$.
\item[(3)] \emph{Extremal pairs do not extend holomorphically past the circle} (Sections~\ref{sec:ES}--\ref{sec:ratext}). The map $W$ of an extremal pair does not
  extend holomorphically to any neighbourhood of the closed disk (Corollary~\ref{cor:S}), and it is not rational
  (Corollary~\ref{cor:ratext}). In particular no extremal pair is a Blaschke model (Corollary~\ref{cor:ES}).
\item[(4)] \emph{Counting from the circle} (Section~\ref{sec:count}). If $W$ is meromorphic on a neighbourhood of the closed disk,
  the zeros of $(WB)'$ in the disk can be counted from the circle, and every admissible pair has $\deg B\le\operatorname{wt}(W)$, a
  number read off $W$ on the circle (Theorem~\ref{thm:count}).
\item[(5)] \emph{Pockets} (Section~\ref{sec:pockets}). For a Blaschke model, a \emph{pocket} is a point $e^{i\theta}$ of the circle
  where $\frac{d}{d\theta}|W(e^{i\theta})|=0$ and $\frac{d}{d\theta}\arg W(e^{i\theta})<0$ (Definition~\ref{def:pocket}). At a pocket the \emph{depth} is $x=-\bigl(\frac{d}{d\theta}\arg W(e^{i\theta})\bigr)^{-1}>0$; let
  $\sigma=\sum_jP_{a_j}$ be the sum of the Poisson kernels $P_{a_j}(w)=(1-|a_j|^2)/|w-a_j|^2$ of the zeros $a_j$ of $B$. The
  winding number in the criterion of~\cite[Sect.~8]{JatarNg2026b} is a signed count of the pockets with $\sigma x>1$, when no
  pocket has $\sigma x=1$ (Theorem~\ref{thm:pocket}).
\item[(6)] \emph{Ownership} (Section~\ref{sec:own}). Each zero $a$ of $B$ in a Blaschke model \emph{owns} a pocket at a local minimum of $|W|$: there $\sigma x>1$,
  but $(\sigma-P_a)x\le1$. Distinct zeros own distinct pockets (Theorem~\ref{thm:own}).
\item[(7)] \emph{Gains tending to $4$} (Section~\ref{sec:structure}). Let $(W_n,B_n)$ be admissible pairs with gains tending to $4$.
  After rotations, $W_n$ tends to the Koebe function
  and $B_n$ tends to $(1-w)^2/4$ (Theorem~\ref{thm:C}); the zeros $a$ of $B_n$, weighted by $\log(1/|a|)$, have an explicit limit
  distribution (Proposition~\ref{prop:green}).
\item[(8)] \emph{Symmetric pairs} (Section~\ref{sec:symmetric}). Every $n$-fold symmetric Blaschke model comes from the $n$-th root
  transform of~\cite[Rem.~8.6]{JatarNg2026b} (Theorem~\ref{thm:rtconverse}). The transform keeps the gain, but it gives a Blaschke
  model only under an explicit condition (Lemma~\ref{lem:rt}).
\item[(9)] \emph{Zeros of $B$ are not small} (Section~\ref{sec:FH}). Every zero of $B$ in a Blaschke model has modulus greater than
  $0.36967$ (Corollary~\ref{cor:FH}).
\item[(10)] \emph{Fixed degree} (Section~\ref{sec:fixeddeg}). Take a pair of the construction of~\cite[Lemma~6.2]{JatarNg2026b} built
  from a polynomial of degree at most $n$. If it has fewer than $n$ boundary defects (zeros of $(WB)'$, critical points of $W$, and
  pairs of points where the curve $W(e^{i\theta})$ meets itself, all on the circle and counted with weights), then a nearby pair of
  the same kind has a larger gain (Theorem~\ref{thm:fixeddeg}).
\item[(11)] \emph{Adding zeros near the circle} (Section~\ref{sec:addzeros}). If $W(w)\not\equiv w$ is meromorphic on a neighbourhood of the closed disk, we
  count exactly the zeros of $(WB)'$ in the disk after zeros of $B$ are added on fixed radii near the circle, with $W$ kept; and we show that one zero of $B$ added near the circle on the radius through a zero of
  $(WB)'$ on the circle makes the pair inadmissible (Proposition~\ref{prop:BC}).
\item[(12)] \emph{Other exact pairs, and Dubinin's conjecture} (Section~\ref{sec:onezero}). Table~\ref{tab:onezero} lists eighteen
  pairs with exact rational data (Theorem~\ref{thm:tablepairs}). Remark~\ref{rem:Dubinin} notes that, by~\cite{LeanMVP2026} and~\cite{Crane2006}, Dubinin's
  conjecture~\cite[(1.5)]{Dubinin2024}, which would give $K(n)=(n-1)/n$, fails in every large degree, and it
  shows how a polynomial $p$ of degree $n$ with $m(p)>(n-1)/n$ gives Blaschke products that violate it.
\end{enumerate}

{\small
\begin{longtable}{@{}p{0.48\textwidth}@{\hspace{0.03\textwidth}}p{0.49\textwidth}@{}}
\caption{The best or closest result known before this paper, next to each new result.}\label{tab:results}\\
\toprule
\textbf{Best result before this paper} & \textbf{New result}\\
\midrule
\endfirsthead
\toprule
\textbf{Best result before this paper} (continued) & \textbf{New result}\\
\midrule
\endhead
$K^*>1.1018$~\cite[Thm.~1.3]{JatarNg2026b}; $K^*>1.1030$, stated without
  proof in~\cite[Rem.~6.7]{JatarNg2026b} & $K^*>1.1559837$, and $K(n)>1.1559837$ for all large $n$\\[2pt]
$1.1018<\mathcal B_1<\sqrt{7/5}=1.1832159\ldots$~\cite[Thm.~1.3]{JatarNg2026b}; $\mathcal B_1>1.1030$~\cite[Rem.~6.7]{JatarNg2026b} & $1.1363375<\mathcal B_1<1.177801$\\[2pt]
$\mathcal B_2<3.8897$~\cite[Thm.~1.3]{JatarNg2026b} & $1.1559837<\mathcal B_2<100/61<1.639345$\\[2pt]
$\mathcal B_d<4-529(\log2)^2/(576d^2)$~\cite[Thm.~1.3]{JatarNg2026b};
  the new bound is better for $d\ge452$ & $\mathcal B_d\le4-0.00597/(d\log d)$ for every $d\ge2$\\[2pt]
\cite[Rem.~8.11]{JatarNg2026b} left open whether a pair that attains $\mathcal B_d$ can be regular
  (a Blaschke model) & If $(W,B)$ attains $\mathcal B_d$ with $d\ge1$, then $W$ does not extend holomorphically to any neighbourhood of the closed disk
  and is not rational\\[2pt]
--- & Every admissible pair whose $W$ is meromorphic on a neighbourhood of the closed disk has $\deg B\le\operatorname{wt}(W)$, a
  number read off $W$ on the circle\\[2pt]
after rotations $W_n$ tends to the Koebe function, all zeros of $B_n$ tend to the circle and $\deg B_n\to\infty$~\cite[Rem.~7.3]{JatarNg2026b}; such pairs exist if $K^*=4$, a question of~\cite[Sect.~9]{JatarNg2026b} that is now answered:
  $K^*=4$~\cite{GoelK4} & If admissible pairs $(W_n,B_n)$ have $1/B_n(0)\to4$, then after rotations the zeros $a$ of $B_n$, weighted by $\log(1/|a|)$, have an explicit limit
  distribution\\[2pt]
--- & A local maximiser of the gain among the pairs built from a polynomial of degree at most $n$ has at least $n$ weighted boundary
  defects\\[2pt]
the winding criterion of~\cite[Sect.~8]{JatarNg2026b} & A pocket formula for the winding number of $(WB)'/(W'B)$ along the circle, and the ownership of
  pockets by the zeros of $B$\\[2pt]
every zero has $|a|\ge1/3$~\cite[Thm.~7.1]{JatarNg2026b} & Every zero of $B$ in a Blaschke model has modulus greater than $0.36967$\\[2pt]
the transform, and this correspondence for polynomials $w\,p(w^n)$, in~\cite[Rem.~8.6]{JatarNg2026b} & Every $n$-fold symmetric pair with $B(0)\neq0$ whose map is univalent past the circle comes from the $n$-th root transform\\
\bottomrule
\end{longtable}}

\subsection*{Supporting files} The supporting archive holds the exact data of the eighteen pairs of Table~\ref{tab:onezero} and
the programs, with their outputs, for the computer steps of
Corollaries~\ref{cor:FH} and~\ref{cor:ES2}, Section~\ref{sec:flatmax},
Theorems~\ref{thm:onezeroN18}, \ref{thm:twozeroK2N18}, \ref{thm:tablepairs}, \ref{thm:B1upper} and~\ref{thm:B2upper},
and Corollary~\ref{cor:K2N18BM}. It is deposited at
\begin{center}\url{https://doi.org/10.5281/zenodo.23597020}\end{center}

\subsection*{Terms}
The terms below are introduced in this paper or used in a special sense; the last column gives the page of the definition.

{\small
\begin{longtable}{@{}p{0.27\textwidth}@{\hspace{0.02\textwidth}}p{0.61\textwidth}@{\hspace{0.02\textwidth}}r@{}}
\toprule
\textbf{Term} & \textbf{Meaning} & \textbf{p.}\\
\midrule
\endhead
admissible pair $(W,B)$ & $W\in\mathcal S$, $B$ a finite Blaschke product with $B(0)>0$, and $(WB)'\neq0$ in $\mathbb D$ & \pageref{term:admissible}\\
$\mathcal B_d$ & the supremum of $1/B(0)$ over admissible pairs with $\deg B\le d$ & \pageref{term:Bd}\\
gain & $1/|B(0)|$ & \pageref{def:model}\\
extremal pair & an admissible pair that attains some $\mathcal B_d$ with $d\ge1$ & \pageref{term:extremal}\\
$m(p)$, $K(n)$, $K^*$ & the constants of Smale's problem & \pageref{def:K}\\
domain pair, ratio, $\Lambda$, $\Lambda_{\rm JN}$ & $(\Omega,\Phi)$ of the domain formulation; $\min_{\partial\Omega}|\Phi(z)/z|$; its supremum over all domain pairs, resp.\ over those of~\cite[Thm.~4.4]{JatarNg2026b} & \pageref{def:admissible}\\
Blaschke model & a pair with (M1)--(M3): $W$ univalent past the circle, $(W B)'\neq0$ on the closed disk & \pageref{def:model}\\
regular pair & Jatar and Ng's name for a Blaschke model with $B(0)>0$ & \pageref{term:regular}\\
triple; $\sigma$, $v$, $\gamma$ & $(W,B,w_0)$ with a base point $w_0$; on the circle $\sigma=wB'/B$, $v=(W-W(w_0))/(wW')$,
  $\gamma=1+\sigma v$ & \pageref{term:triple}\\
feasible & $((W-W(w_0))B)'$ has no zero on the closed disk &
  \pageref{term:feasible}\\
back-facing point & a boundary point $\zeta$ of $W(\mathbb D)$ at which $\operatorname{Re}v<0$ & \pageref{term:backfacing}\\
pocket; depth, sign & a point of the circle where $v<0$; $x=-v$, and the sign change $\varepsilon$ of $\operatorname{Im}v$ there &
  \pageref{def:pocket}\\
on, off (pocket) & $\sigma x>1$, resp.\ $\sigma x<1$ & \pageref{def:pocket}\\
frame; base-$0$ depth & the choice of the base point; the depth $x_0$ seen from base point $0$ & \pageref{term:frame}\\
$K_0$ (Sections~\ref{sec:structure} and~\ref{sec:permodel}) & the gain $1/|B(0)|$ of a pair normalised by $B(0)>0$ & \pageref{term:model}\\
$\Omega$, $A$, $\Phi$ (Sections~\ref{sec:structure}--\ref{sec:FH}) & $W(\mathbb D)$; the zero set of $B$; $\Phi(z)=zB(W^{-1}(z))$ on $\Omega$, so that $\Phi\circ W=WB$ & \pageref{term:F4}\\
$E_b$ (Sections~\ref{sec:structure}--\ref{sec:FH}) & the component of $\{|\Phi|<r_{\rm in}\}$ that contains the zero $b$ of $\Phi$ & \pageref{lem:branch}\\
exit point & a boundary point of $W(\mathbb D)$ where an inverse branch of $\Phi=zB(W^{-1}(z))$ reaches the boundary &
  \pageref{lem:exit}\\
owned point & a point of the circle that $W$ maps to an exit point of the branch at $W(a_j)$ & \pageref{term:owned}\\
$n$-fold symmetric pair & $W(e^{2\pi i/n}w)=e^{2\pi i/n}W(w)$ and the zeros of $B$ are invariant under $w\mapsto e^{2\pi i/n}w$ & \pageref{term:symmetric}\\
$F$ (from Section~\ref{sec:ES} on) & $F=WB$, so that $F=\Phi\circ W$ & \pageref{sec:ES}\\
$w$, $z$ & $W$, $B$ and $F$ have variable $w$ throughout; for the pairs built from a polynomial, $Q$ and $H$ have variable $z=\varphi(w)$ (Sections~\ref{sec:onezero}, \ref{sec:fixeddeg}, and where Sections~\ref{sec:permodel} and~\ref{sec:addzeros} use these pairs); $z$ also denotes points of $\Omega=W(\mathbb D)$ & \pageref{sec:onezero}\\
$\mathrm{Crit}$, $\mathrm{Cont}$; contact pair & critical points of $W$ on $\mathbb T$; points $\zeta\neq\zeta'$ of $\mathbb T$
  with $W(\zeta)=W(\zeta')$ & \pageref{term:crit}\\
slit plane & $\mathbb C$ minus a non-empty finite union of analytic arcs, closed in $\mathbb C$ & \pageref{term:slit}\\
$Z_-$ & the points of $\mathbb T$ where $wW'/W<0$: $|W|$ is stationary and $\arg W$ decreases & \pageref{term:Zminus}\\
index $\iota_\zeta$; $Z_\chi$ & the contribution of a point $\zeta$ of $\mathbb T$ with $wF'/F\le0$ to the count of zeros of $F'$ &
  \pageref{term:index}\\
$\operatorname{wt}(W)$ & a sum over $Z_-$, read off $W$; it bounds $\deg B$ & \pageref{term:wt}\\
flat maximum & a point of $Z_-$ where $\log|W|$ has a strict local maximum and its derivative vanishes to order at least $3$ &
  \pageref{term:flatmax}\\
$\mathcal L_n$, $\mathcal G_n$ & pairs of the construction of~\cite[Lemma~6.2]{JatarNg2026b} with polynomials of degree at most $n$
  & \pageref{term:Ln}\\
boundary defects; $n_H$ & zeros of $(WB)'$, critical points and contact pairs of $W$ on $\mathbb T$; $n_H-2$ counts them with weights &
  \pageref{term:defects}\\
margin & the distance from the unit circle to the nearest zero of a polynomial & \pageref{term:margin}\\
$\mathcal D_c$ & the Dieudonn\'e polynomials of a polynomial $H$, $-1\le c\le1$ & \pageref{lem:dieudonne}\\
\mbox{$\chi$-negative}, \mbox{$\chi$-positive};\newline \mbox{$\chi$-depth} & a zero $x$ of $\frac d{d\theta}\log|W|$ on $\mathbb T$ with $\chi(x)<0$, resp.\
  $\chi(x)>0$, where $\chi=wF'/F$; $\eta(x)=-\chi(x)$ & \pageref{term:chineg}\\
hook & a slit that turns back toward $0$ & \pageref{term:hook}\\
other letters & a letter used only inside one proof, remark or computation is defined there; $[z^j]P$ is the coefficient of $z^j$
  in a polynomial $P$ & \\
\bottomrule
\end{longtable}}
\addtocounter{table}{-1}%

%% file: sections/sec2_prelim.tex
\section{Preliminaries}\label{sec:prelim}

\subsection{The constant}\label{sec:extremal}

\begin{definition}\label{def:K}
For $n\ge 2$ let $\mathcal P_n$ be the set of complex polynomials $p$ of degree $n$ with $p(0)=0$ and $p'(0)=1$. Every critical
point $b$ of $p\in\mathcal P_n$ is non-zero, and we put
\[
  m(p):=\min_{p'(b)=0}\frac{|p(b)|}{|b|},\qquad K(n):=\sup_{p\in\mathcal P_n} m(p),\qquad K^*:=\sup_{n\ge 2}K(n).
\]
\end{definition}

For a polynomial $P$ and a point $z$ with $P'(z)\neq 0$, the polynomial $p(u)=(P(z+u)-P(z))/P'(z)$ is normalised, its critical
points are the points $b$ with $z+b$ critical for $P$, and $|P(z)-P(z+b)|/(|b|\,|P'(z)|)=|p(b)|/|b|$. Hence $K(n)$ is the best
constant in Smale's inequality in degree $n$, and $K^*$ is Smale's mean value constant (denoted $\mathcal M$ in~\cite{JatarNg2026b}).
Smale proved $K^*\le4$~\cite{Smale1981}; the polynomial $z-z^n/n$ has $m=(n-1)/n$, so $K^*\ge1$.

\subsection{Domain pairs}

Besides the admissible pairs $(W,B)$ of Section~\ref{sec:intro}, we use a second kind of pair, which belongs to the domain
formulation.

\begin{definition}\label{def:admissible}
A \emph{domain pair} $(\Omega,\Phi)$ consists of a bounded domain $\Omega$ with $0\in\Omega$ and $\mathbb C\setminus\overline\Omega$
connected, and a function $\Phi$ holomorphic on an open set containing $\overline\Omega$, with $\Phi(0)=0$, $\Phi'(0)=1$ and $\Phi'(z)\neq0$
for every $z\in\overline\Omega$. Its \emph{ratio} is
\[
  \mu(\Omega,\Phi):=\min_{z\in\partial\Omega}\frac{|\Phi(z)|}{|z|},
\]
and $\Lambda$ is the supremum of $\mu(\Omega,\Phi)$ over all domain pairs.
\end{definition}

Jatar and Ng~\cite[Thm.~4.4]{JatarNg2026b} proved that $K^*$ equals the supremum $\Lambda_{\rm JN}$ of the ratio over the pairs in which $\Omega$
is a bounded \emph{analytic Jordan} domain containing $0$ and $\Phi$ is locally univalent near $\overline\Omega$. Such pairs are
domain pairs, so $\Lambda_{\rm JN}\le\Lambda$. The next lemma gives the reverse inequality, so the wider class has the same supremum; Theorem~\ref{thm:A} is not used below.

\begin{theorem}\label{thm:A}
$K^*=\Lambda$.
\end{theorem}

\begin{lemma}\label{lem:analytic}
For every domain pair $(\Omega,\Phi)$ and every $\varepsilon>0$ there is a bounded analytic Jordan domain $\Omega'$ with
$\overline\Omega\subset\Omega'$, such that $\Phi$ is holomorphic near $\overline{\Omega'}$, $\Phi'\neq0$ on $\overline{\Omega'}$, and
$\min_{\partial\Omega'}|\Phi(z)/z|\ge\mu(\Omega,\Phi)-\varepsilon$.
\end{lemma}

\begin{proof}
Write $\mu=\mu(\Omega,\Phi)$ and $E:=\overline\Omega$, a non-degenerate continuum with $\mathbb C\setminus E$ connected; let
$r_0:=\operatorname{dist}(0,\partial\Omega)>0$. Fix $\delta_0\in(0,r_0/2)$ such that $\{z:\operatorname{dist}(z,E)\le\delta_0\}$
lies in the domain of $\Phi$. On the compact set $\{\operatorname{dist}(z,\partial\Omega)\le\delta_0\}$, where $|z|\ge r_0/2$, the
function $|\Phi(z)/z|$ is uniformly continuous, and it is $\ge\mu$ on $\partial\Omega$. Choose $\delta\in(0,\delta_0]$ such that, with
$V:=\{z:\operatorname{dist}(z,E)<\delta\}$, $\Phi'\neq0$ on $\overline V$ and $|\Phi(z)/z|\ge\mu-\varepsilon$ for every
$z\in\overline V\setminus\Omega$. (Such a $z$ lies within $\delta$ of $\partial\Omega$: if its nearest point of $E$ lies in
$\Omega$, the segment to it crosses $\partial\Omega$.)

Let $g_E$ be the Green function of $\mathbb C\setminus E$ with pole at infinity; it is continuous on $\mathbb C$ (every boundary point of $\mathbb C\setminus E$ is regular, as $E$ is a non-degenerate
continuum~\cite[Sect.~4.2]{Ransford1995}), zero on $E$ and positive off $E$, and $\operatorname{cap}(E)>0$. Let $\mathcal F_n$ be Fekete
polynomials of $E$; their zeros, the Fekete points, lie in $E$. Then
$\|\mathcal F_n\|_E^{1/n}\to\operatorname{cap}(E)$, and $\tfrac1n\log|\mathcal F_n(z)|\to\log\operatorname{cap}(E)+g_E(z)$ locally uniformly on
$\mathbb C\setminus E$ \cite{Ransford1995,SaffTotik1997}. Let $g_1>0$ be the minimum of $g_E$ on $\{\operatorname{dist}(z,E)=\delta\}$,
fix $\tau>0$ with $3\tau<g_1$, then $n$ so large that $\|\mathcal F_n\|_E^{1/n}<\operatorname{cap}(E)e^{\tau}$ and
$|\mathcal F_n|^{1/n}>\operatorname{cap}(E)e^{g_1-\tau}$ on $\{\operatorname{dist}(z,E)=\delta\}$, and put $q:=\mathcal F_n/(\operatorname{cap}(E)e^{2\tau})^n$.
Then $|q|<1$ on $E$, and $|q|>1$ on $\{\operatorname{dist}(z,E)\ge\delta\}$ ($\log|q|$ is harmonic there, positive on its boundary
and tends to $+\infty$). Moving $\tau$ slightly, we may assume that no critical value of $q$ has modulus $1$.

Put $\Omega':=\{|q|<1\}$. Every component of $\Omega'$ contains a zero of $q$ (minimum modulus principle), and all zeros of $q$ lie
in the connected set $E\subset\Omega'$; so $\Omega'$ is a domain, and $E\subset\Omega'\subset V$. As $q'\neq0$ on $\{|q|=1\}$, this set
is a finite union of disjoint analytic Jordan curves, each point of which is a limit of points with $|q|>1$. The set $\{|q|>1\}$ is
connected (a bounded component $H$ would have $|q|=1$ on $\partial H$, hence $|q|\le1$ on $H$ by the maximum principle), so its
closure $\mathbb C\setminus\Omega'$ is connected and $\Omega'$ is simply connected. A bounded simply connected plane domain has
connected boundary~\cite{Newman1951}; so $\partial\Omega'$ is one analytic Jordan curve and $\Omega'$ is its interior. Finally
$\overline{\Omega'}\subset\overline V$ lies in the domain of $\Phi$ with $\Phi'\neq0$ there, and $\partial\Omega'\subset\overline V\setminus\Omega$
(as $|q|<1$ on $E$), where $|\Phi(z)/z|\ge\mu-\varepsilon$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
$K^*=\Lambda_{\rm JN}\le\Lambda$ by~\cite[Thm.~4.4]{JatarNg2026b}, and $\Lambda\le\Lambda_{\rm JN}$ by Lemma~\ref{lem:analytic}.
\end{proof}

\begin{remark}[Domain pairs]\label{rem:domainonly}
Jatar and Ng~\cite[Sect.~9]{JatarNg2026b} mention the estimate $\Lambda_{\rm JN}>1.00114$ and ask for larger bounds through
$\Lambda_{\rm JN}$. By Corollary~\ref{cor:K2N18BM} and the paragraph after Theorem~\ref{thm:twozeroK2N18}, the Blaschke models behind
Theorem~\ref{thm:intro} give pairs of the kind defining $\Lambda_{\rm JN}$ with ratio $\sqrt{J_{\rm I}}>1.1559837$.
\end{remark}

We also use the inverse-branch argument behind Smale's bound, written for pairs.

\begin{proposition}\label{prop:smale}
$\mu(\Omega,\Phi)\le4$ for every domain pair.
\end{proposition}

\begin{proof}
Let $G$ be the inverse germ of $\Phi$ at $0$, so $G(0)=0$ and $G'(0)=1$. Call $r>0$ \emph{good} if $G$ extends holomorphically to
$D_r=\{|w|<r\}$ with $G(D_r)\subset\Omega$; then $\Phi(G(w))=w$ on $D_r$ by the identity theorem, so $G$ is injective there.
Extensions to two disks agree on the smaller one, so $G$ is defined on $D_\rho$, $\rho:=\sup\{r\text{ good}\}>0$. Koebe's
one-quarter theorem for $G(rw)/r$ gives $G(D_r)\supset D_{r/4}$, and $G(D_r)$ lies in the bounded set $\Omega$; so $\rho<\infty$.

\emph{Step 1: $\overline{G(D_\rho)}$ meets $\partial\Omega$.} If not, $Q_0:=\overline{G(D_\rho)}$ is a compact subset of
$\Omega$. Fix $\zeta$ with $|\zeta|=\rho$ and take $w_n\to\zeta$ in $D_\rho$ with $G(w_n)\to z_0\in Q_0$ (a subsequence). Then
$\Phi(z_0)=\zeta$ and $\Phi'(z_0)\neq0$, so $\Phi$ maps an open set $V_0$ with $z_0\in V_0\subset\Omega$ biholomorphically onto a disk
$D(\zeta,s)$; let $G_\zeta=(\Phi|_{V_0})^{-1}$. On the convex set $D(\zeta,s)\cap D_\rho$ the set $\{w:G(w)\in V_0\}$ is open and
non-empty, and there $G=G_\zeta$, because both take values in $V_0$, where $\Phi$ is injective, and $\Phi(G(w))=w=\Phi(G_\zeta(w))$. By the
identity theorem $G=G_\zeta$ on $D(\zeta,s)\cap D_\rho$. Cover the circle $|w|=\rho$ by finitely many such disks; two overlapping
disks centred on the circle meet inside $D_\rho$, so the extensions agree on overlaps. This extends $G$ to $D_{\rho+\varepsilon}$
with image in $\Omega$, contrary to the choice of $\rho$.

\emph{Step 2.} Take $z^*\in\overline{G(D_\rho)}\cap\partial\Omega$, $z^*=\lim G(w_n)$ with $w_n\in D_\rho$, $w_n\to w^*$ (a
subsequence). As $\Phi$ is continuous on $\overline\Omega$, $\Phi(z^*)=w^*$, and $|w^*|=\rho$ (if $|w^*|<\rho$, then $z^*=G(w^*)$ would
lie in $\Omega$). Since $z^*\notin\Omega$ and $G(D_\rho)\supset D_{\rho/4}$, we have $|z^*|\ge\rho/4$. Therefore
$\mu(\Omega,\Phi)\le|\Phi(z^*)|/|z^*|\le\rho/(\rho/4)=4$.
\end{proof}

\begin{remark}\label{rem:zeros}
If $\mu(\Omega,\Phi)>1$, then $\Phi(z)/z$ has zeros in $\Omega$: otherwise $\Phi(z)/z$ is zero-free on $\Omega$ with value $1$ at $0$,
and the minimum principle gives $\min_{\partial\Omega}|\Phi(z)/z|\le1$.
\end{remark}

\subsection{Blaschke models}\label{sec:blaschke}

Let $\mathbb D$ be the open unit disk, $\mathcal S$ the class of univalent $W$ on $\mathbb D$ with $W(0)=0$, $W'(0)=1$, and
$B_a(w)=(w-a)/(1-\bar a w)$ for $a\in\mathbb D$.

\begin{definition}\label{def:model}
A \emph{Blaschke model} is a pair $(W,B)$ such that
\begin{enumerate}
\item[(M1)] $W\in\mathcal S$, and $W$ extends to a holomorphic univalent map on a disk $\{|w|<R\}$ for some $R>1$;
\item[(M2)] $B=cB_{a_1}\cdots B_{a_k}$ with $|c|=1$, $k\ge0$ and $a_j\in\mathbb D$ (a finite Blaschke product);
\item[(M3)] $(W B)'$ has no zero on the closed disk $\{|w|\le1\}$.
\end{enumerate}
Its \emph{gain} is $1/|B(0)|$.
\end{definition}

In the language of~\cite{JatarNg2026b}, the Blaschke models with $B(0)>0$ are exactly the \emph{regular}\label{term:regular} pairs
(admissible pairs whose $W$ extends to a univalent function on a neighbourhood of the closed disk, with $(WB)'\neq0$ there);
a Blaschke model differs from a regular pair only in that $B(0)$ need not be positive. Jatar and Ng~\cite[Thm.~1.2]{JatarNg2026b} proved that $K^*$ is the supremum of $1/B(0)$ over the pairs with $(WB)'\neq0$
in the open disk, and~\cite[Lemma~2.1]{JatarNg2026b} that regular pairs give the same supremum. Hence:

\begin{theorem}[{\cite[Thm.~1.2, Lemma~2.1]{JatarNg2026b}}]\label{thm:BF}
$K^*$ is the supremum of the gains $1/|B(0)|$ over all Blaschke models.
\end{theorem}

Sections~\ref{sec:pockets}--\ref{sec:own} use this closed-disk form, with an arbitrary base point $w_0$:

\begin{corollary}\label{cor:BF}
$K^*$ is the supremum of $1/|B(w_0)|$ over triples $(W,B,w_0)$ with $W$ holomorphic and univalent on a disk $\{|w|<R\}$,
$R>1$, $w_0\in\mathbb D$, $B$ as in \textup{(M2)}, and $\bigl((W-W(w_0))B\bigr)'$ zero-free on $\{|w|\le1\}$.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:BF}]
Given $(W,B,w_0)$, let $\varphi_{w_0}(u)=(u+w_0)/(1+\bar w_0u)$ and $G=(W-W(w_0))B$. Since $G'(w_0)=W'(w_0)B(w_0)\neq0$,
$B(w_0)\neq0$. Put $\widetilde W=(W\circ\varphi_{w_0}-W(w_0))/c_1$ with $c_1=W'(w_0)\varphi_{w_0}'(0)$, and $\widetilde B=B\circ\varphi_{w_0}$, a
finite Blaschke product of the same degree. Then $\widetilde W$ satisfies (M1), because $\varphi_{w_0}$ maps a disk $\{|u|<R''\}$, $R''>1$,
into $\{|w|<R\}$, and $(\widetilde W\widetilde B)'=G'(\varphi_{w_0})\varphi_{w_0}'/c_1$ has no zero on $\{|u|\le1\}$. So
$1/|B(w_0)|=1/|\widetilde B(0)|\le K^*$ by Theorem~\ref{thm:BF}; the case $w_0=0$ gives the converse.
\end{proof}

\subsection{The winding criterion}\label{sec:criterion}
Let $W$ be holomorphic and univalent on a disk $\{|w|<R\}$, $R>1$, let $w_0\in\mathbb D$, and let $B$ be as in \textup{(M2)}
with $\deg B=k$; we call $(W,B,w_0)$ a \emph{triple}\label{term:triple} (the condition of Corollary~\ref{cor:BF} on $((W-W(w_0))B)'$ is not
assumed). Put $G=(W-W(w_0))B$, so that $G'=W'N$ with
\[
  N=B+\frac{W-W(w_0)}{W'}\,B'.
\]
On the circle $N=B\gamma$, where
\[
  \gamma=1+\sigma v,\qquad \sigma=\frac{wB'}{B}=\sum_{j=1}^k\frac{1-|a_j|^2}{|w-a_j|^2}\ \ (\ge0,\ >0\text{ if }k\ge1),\qquad
  v=\frac{W-W(w_0)}{wW'}.
\]
The following is the argument principle, as used in~\cite[Sect.~8]{JatarNg2026b} (see the display before their Lemma~8.1; for $w_0=0$ their $g$ is our
$1/v$); we record it in the form used below.

\begin{proposition}\label{prop:criterion}
$G'$ has no zero on $\{|w|\le1\}$ if and only if $\gamma\neq0$ on the circle and $\operatorname{wind}(\gamma)=-k$.
\end{proposition}

\begin{proof}
$W'\neq0$ near the closed disk, so the zeros of $G'$ there are those of $N$, which is holomorphic near the closed disk. On the
circle $|B|=1$, so $N\neq0$ there iff $\gamma\neq0$, and then the number of zeros of $N$ in $\mathbb D$ is
$\operatorname{wind}(N)=\operatorname{wind}(B)+\operatorname{wind}(\gamma)=k+\operatorname{wind}(\gamma)$.
\end{proof}

%% file: sections/sec5_pockets.tex
\section{Pocket calculus}\label{sec:pockets}

Throughout this section $(W,B,w_0)$ is a triple as in Section~\ref{sec:criterion}, with $k=\deg B\ge1$, zeros $a_1,\dots,a_k$ and
$z_0=W(w_0)$; $v$, $\sigma$, $\gamma$ and $N$ are as in Section~\ref{sec:criterion}. For $a\in\mathbb D$ and $|w|=1$ we write
$P_a(w)=(1-|a|^2)/|w-a|^2$, so that $\sigma=\sum_jP_{a_j}$ on the circle, and $\omega$ for the measure
$P_{w_0}(e^{i\theta})\,d\theta/2\pi$, the harmonic measure of $z_0$ in $\Omega=W(\mathbb D)$ pulled back to the circle. The
triple is \emph{feasible}\label{term:feasible} if $((W-z_0)B)'$ has no zero on $\{|w|\le1\}$; by Proposition~\ref{prop:criterion} this holds if and
only if $\gamma\neq0$ on the circle and $\operatorname{wind}(\gamma)=-k$. For a feasible triple, $B(w_0)\neq0$, since
$G'(w_0)=W'(w_0)B(w_0)\neq0$.

\subsection{Pockets}\label{sec:pocketdef}
On the circle, $w=e^{i\theta}$, the point $\zeta=W(w)$ runs along $\partial\Omega$ in the positive sense with tangent
$iwW'(w)$, so the outward unit normal is $n=wW'/|W'|$ and
\[
  v=\frac{\zeta-z_0}{|W'|\,n},\qquad \frac{d}{d\theta}|\zeta-z_0|^2=2|W'|^2\operatorname{Im}v .
\]
Thus $\alpha:=|\arg v|\in[0,\pi]$ is the angle between $\zeta-z_0$ and the outward normal at $\zeta$, and $\operatorname{Re}v<0$
if and only if $\alpha>\pi/2$; we then call $\zeta$ \emph{back-facing}\label{term:backfacing}.

\begin{definition}\label{def:pocket}
A \emph{pocket} is a point $w$ of the circle at which $v(w)$ is a negative real number; its \emph{depth} is $x(w):=-v(w)>0$, and
$Z$ denotes the set of pockets. The \emph{sign} $\varepsilon(w)\in\{+1,0,-1\}$ of a pocket is the sign change of
$\operatorname{Im}v$ at $w$ as $\theta$ increases: $+1$ if $\operatorname{Im}v$ passes from positive to negative (then
$|\zeta-z_0|$ has a local maximum along $\partial\Omega$ at $\zeta=W(w)$), $-1$ if it passes from negative to positive (a local
minimum), and $0$ if it does not change sign. A pocket is \emph{on} for $\sigma$ if $\sigma x>1$ and \emph{off} if $\sigma x<1$.
\end{definition}

\begin{lemma}[frames]\label{lem:frames}
Let $\varphi_{w_0}(u)=(u+w_0)/(1+\bar w_0u)$, and let $\widetilde W$, $\widetilde B$ be as in the proof of Corollary~\ref{cor:BF}, with
quantities $\widetilde v$, $\widetilde\sigma$ for the triple $(\widetilde W,\widetilde B,0)$. On the circle,
\[
  \widetilde v(u)=P_{w_0}(\varphi_{w_0}(u))\,v(\varphi_{w_0}(u)),\qquad \widetilde\sigma(u)=\sigma(\varphi_{w_0}(u))/P_{w_0}(\varphi_{w_0}(u)),
\]
and the same holds for each $P_{a_j}$. Hence the products $\sigma x$ and $P_{a_j}x$, the set of pockets and their signs do not
depend on the \emph{frame}\label{term:frame}, that is, on whether we work with $(W,B,w_0)$ or with $(\widetilde W,\widetilde B,0)$. The \emph{base-$0$ depth} $x_0:=P_{w_0}\,x=2\pi|\zeta-z_0|\,d\omega/ds$ ($s$ = arc length on $\partial\Omega$) is the
depth in the frame $(\widetilde W,\widetilde B,0)$.
\end{lemma}

\begin{proof}
Write $\varphi=\varphi_{w_0}$. On the circle $u\varphi'(u)/\varphi(u)=|\varphi'(u)|=1/P_{w_0}(\varphi(u))$, since $\varphi$ is an orientation-preserving automorphism of the
disk. Then $\widetilde v(u)=(W(\varphi(u))-z_0)/(uW'(\varphi(u))\varphi'(u))=v(\varphi(u))\,\varphi(u)/(u\varphi'(u))$, and
$\widetilde\sigma(u)=u\varphi'(u)B'(\varphi(u))/B(\varphi(u))=\sigma(\varphi(u))\,u\varphi'(u)/\varphi(u)$; the factor is positive, so the pockets and
the signs are preserved (the parametrisation keeps its orientation). The same computation applies to each factor $B_{a_j}$,
since $B_{a_j}\circ\varphi$ is a unimodular multiple of $B_{\varphi^{-1}(a_j)}$. Finally $d\omega/ds=P_{w_0}/(2\pi|W'|)$ and
$x=|\zeta-z_0|/|W'|$ at a pocket.
\end{proof}

\begin{lemma}\label{lem:Zfinite}
If $\Omega$ is a disk centred at $z_0$, there are no pockets. Otherwise $\operatorname{Im}v$ has finitely many zeros on the circle;
in particular $Z$ is finite and every sign is defined.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:frames} we may take $w_0=0$, $W\in\mathcal S$. Then $v=W/(wW')$ is holomorphic and zero-free near the
closed disk, with $v(0)=1$. If $\operatorname{Im}v=0$ on the whole circle, the harmonic function $\operatorname{Im}v$ vanishes in
$\mathbb D$, so $v\equiv1$, $wW'=W$ and $W(w)=w$: $\Omega$ is the unit disk and $v=1$ has no pocket. Otherwise the
real-analytic function $\operatorname{Im}v$ on the circle is not identically zero and has finitely many zeros.
\end{proof}

\subsection{The pocket formula}\label{sec:pocketformula}

\begin{theorem}[pocket formula]\label{thm:pocket}
Let $\hat\sigma>0$ be any continuous function on the circle with $\hat\sigma x\neq1$ on $Z$. Then $1+\hat\sigma v$ has
no zero on the circle and
\[
  \operatorname{wind}(1+\hat\sigma v)=\sum_{w\in Z,\ \hat\sigma(w)x(w)>1}\varepsilon(w).
\]
\end{theorem}

\begin{proof}
Put $\hat\gamma=1+\hat\sigma v$. Then $\hat\gamma=0$ means $v=-1/\hat\sigma$, a pocket with $\hat\sigma x=1$, which is excluded. Since $\hat\sigma>0$, $\hat\gamma$ is real exactly where $v$ is
real: where $v>0$ we have $\hat\gamma>1$, and at a pocket $\hat\gamma=1-\hat\sigma x$, which is negative if and only if $\hat\sigma x>1$. So
$\hat\gamma$ meets the negative real axis only at the finitely many pockets with $\hat\sigma x>1$, and its winding number about $0$ is the sum, over these
points, of the local crossing numbers: $+1$ if $\operatorname{Im}\hat\gamma$ passes from positive to negative, $-1$ for the opposite
passage, and $0$ if it does not change sign. As $\operatorname{Im}\hat\gamma=\hat\sigma\operatorname{Im}v$, this local number is
$\varepsilon$.
\end{proof}

With Proposition~\ref{prop:criterion}: a triple is feasible if and only if no pocket has $\sigma x=1$ and the signs of the on
pockets add up to $-k$. So, for $\sigma$ with $\sigma x\neq1$ on $Z$, feasibility depends on $\sigma$ only through the set of pockets that $\sigma$ switches on.

\begin{corollary}\label{cor:constant}
Let $w_0=0$. For every $c>0$ such that $1/c$ is not a depth, $\operatorname{wind}(1+cv)\ge0$. Consequently, in any frame, for
every $T>0$ that is not a base-$0$ depth,
\[
  \sum_{w\in Z,\ x_0(w)>T}\varepsilon(w)\ \ge\ 0 .
\]
In particular the signs of the pockets of largest base-$0$ depth add up to a non-negative number, and a unique deepest pocket has
$\varepsilon\ge0$ (a local maximum of $|\zeta-z_0|$, or a point where $\operatorname{Im}v$ does not change sign).
\end{corollary}

\begin{proof}
$1+cv=(wW'+c(W-z_0))/(wW')$. The numerator is holomorphic near the closed disk, has no zero on the circle and vanishes at
$w=0$; the denominator has exactly one zero in the closed disk, at $0$. So $\operatorname{wind}(1+cv)$ is the number of zeros of
the numerator in $\mathbb D$ minus one, which is $\ge0$. Apply Theorem~\ref{thm:pocket} with $\hat\sigma=c=1/T$ in the frame
$(\widetilde W,\widetilde B,0)$ of Lemma~\ref{lem:frames}; for the last claim take $T$ just below the largest base-$0$ depth.
\end{proof}

In a frame with $w_0\neq0$ the numerator $wW'+c(W-z_0)$ takes the value $w_0W'(w_0)\neq0$ at $w_0$, while $wW'$ still
vanishes at $0$, and the argument gives only $\operatorname{wind}\ge-1$; this is why Corollary~\ref{cor:constant} uses base-$0$
depths.

\begin{proposition}[guard]\label{prop:guard}
Let the triple be feasible and let $\mathcal O$ be the set of its on pockets. Then some pocket outside $\mathcal O$ has $\varepsilon=+1$ and base-$0$
depth at least $\min_{\mathcal O}x_0$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:pocket}, $\sum_{\mathcal O}\varepsilon=-k\le-1$, so $\mathcal O\neq\emptyset$. Let $x_s=\min_{\mathcal O}x_0$ and choose $T<x_s$ such that no
base-$0$ depth lies in $[T,x_s)$. Every pocket of $\mathcal O$ has $x_0>T$, so by Corollary~\ref{cor:constant}
\[
  \sum_{x_0>T,\ w\notin {\mathcal O}}\varepsilon=\sum_{x_0>T}\varepsilon-\sum_{\mathcal O}\varepsilon\ \ge\ 0+k\ \ge1,
\]
and a pocket outside $\mathcal O$ with $x_0>T$, hence $x_0\ge x_s$, has $\varepsilon=+1$.
\end{proof}

Proposition~\ref{prop:guard} gives one off pocket of sign $+1$ at least as deep as the shallowest on pocket; it does not give
one for each on pocket of sign $-1$.

\subsection{Independence}\label{sec:independence}

\begin{lemma}[pocket independence]\label{lem:independence}
Let $Z=Z_0\cup Z_1\cup\dots\cup Z_k$ be a partition, and write $P_j=P_{a_j}$. Assume
\begin{enumerate}
\item[(I1)] for each $j\ge1$: $\sum\{\varepsilon(w):w\in Z_j,\ P_j(w)x(w)>1\}=-1$;
\item[(I2)] for each $j\ge1$ and $w\in Z_j$: $P_jx\neq1$, and $P_jx<1$ implies $\sigma x<1$; for $w\in Z_0$: $\sigma x<1$.
\end{enumerate}
Then the triple is feasible, with gain $1/|B(w_0)|=\prod_j1/|B_{a_j}(w_0)|$.
\end{lemma}

\begin{proof}
Since $\sigma\ge P_j$, a pocket of $Z_j$ with $P_jx>1$ is on; by (I2) all other pockets are off. So $\sigma x\neq1$ on $Z$, the on
pockets are those of the sets $\{w\in Z_j:P_jx>1\}$, and by (I1) and Theorem~\ref{thm:pocket} $\operatorname{wind}(\gamma)=-k$.
Proposition~\ref{prop:criterion} gives feasibility.
\end{proof}

By Lemma~\ref{lem:frames} the hypotheses do not depend on the frame. (I2) holds if, for each $j\ge1$,
$P_jx\neq1$ on $Z_j$ and $\sum_{l\neq j}P_{a_l}(w)<1/x(w)-P_j(w)$ at every $w\in Z_j$ with $P_j(w)x(w)<1$, and if $\sigma<1/x$ on $Z_0$;
here $P_{a_l}(w)\le2(1-|a_l|)/|w-a_l|^2$. Lemma~\ref{lem:independence} combines zeros, and their gains multiply, provided that for each $j$
adding the kernels $P_{a_l}$, $l\neq j$, to $P_j$ switches on no pocket of $Z_j$ that is off for $P_j$. Section~\ref{sec:ownership} proves a converse direction: in
every Blaschke model each zero switches on a pocket of its own.

\subsection{The gain identity and the sine bound}\label{sec:gain}

\begin{proposition}[gain identity]\label{prop:gain}
\textup{(a)} If the triple is feasible, then
\[
  \log\frac1{|B(w_0)|}=-\int\log|\gamma|\,d\omega .
\]
\textup{(b)} For every $B$ as in \textup{(M2)} with $B(w_0)\neq0$, feasible or not,
\[
  -\int\log|\gamma|\,d\omega=\log\frac1{|B(w_0)|}-\sum_bg_{\mathbb D}(w_0,b),
\]
where $b$ runs over the zeros of $N$ in $\mathbb D$ with multiplicity and $g_{\mathbb D}$ is the Green function of the disk. So
$-\int\log|1+\sigma v|\,d\omega\le\log(1/|B(w_0)|)$, with equality if and only if $N$ has no zero in $\mathbb D$.
\end{proposition}

\begin{proof}
$N=B+((W-z_0)/W')B'$ is holomorphic near the closed disk, $N(w_0)=B(w_0)$, and $|N|=|B||\gamma|=|\gamma|$ on the circle.
(b) is Jensen's formula for $N$ at $w_0$, written with the harmonic measure $\omega$ of $w_0$ (zeros of $N$ on the circle make
$\log|\gamma|$ integrable and contribute nothing). (a) is the case without zeros in the closed disk.
\end{proof}

\begin{theorem}[sine bound]\label{thm:sin}
Let
\[
  \mathcal I(\Omega,z_0):=\int_{\{\alpha>\pi/2\}}\log\frac1{\sin\alpha}\,d\omega,
\]
the harmonic measure of the back-facing part of $\partial\Omega$, seen from $z_0$, weighted by $\log(1/\sin\alpha)$. Then
$\mathcal I(\Omega,z_0)<\infty$, and every feasible triple on $(W,w_0)$, of any degree, satisfies $\log(1/|B(w_0)|)\le {\mathcal I}(\Omega,z_0)$.
\end{theorem}

\begin{proof}
Since $\sigma>0$: where $\operatorname{Re}v\ge0$ we have $|1+\sigma v|\ge\operatorname{Re}(1+\sigma v)\ge1$, and where
$\operatorname{Re}v<0$, $|1+\sigma v|$ is at least the distance from $0$ to the line $1+\mathbb Rv$, which is
$|\operatorname{Im}v|/|v|=\sin\alpha$. Insert this into Proposition~\ref{prop:gain}(a). Finiteness: $\log(1/\sin\alpha)=
\log|v|-\log|\operatorname{Im}v|$, $|v|$ is bounded above and below on the circle, and $\log|\operatorname{Im}v|$ is integrable
because $\operatorname{Im}v$ is real-analytic with finitely many zeros (Lemma~\ref{lem:Zfinite}; if $\Omega$ is a disk about
$z_0$ the back-facing set is empty).
\end{proof}

\begin{remark}\label{rem:sin}
(1) If $\Omega$ is star-shaped with respect to $z_0$, then $\operatorname{Re}v\ge0$ everywhere, $\mathcal I(\Omega,z_0)=0$, and no feasible
triple on $(W,w_0)$ has $1/|B(w_0)|>1$; in particular none has $k\ge1$. (2) If $\alpha<\pi$ on the whole of $\partial\Omega$, there is no pocket; then
$\operatorname{wind}(\gamma)=0$ for every $\sigma$, and no feasible triple with $k\ge1$ exists on $(W,w_0)$, however large
$\mathcal I(\Omega,z_0)$ is. So $e^{\mathcal I}$ can be far from the largest gain on $(W,w_0)$.
\end{remark}

%% file: sections/sec6_structure.tex
\section{Near-extremal structure}\label{sec:structure}

In this section we work in the base-$0$ frame: $(W,B)$ satisfies (M1) and (M2) with $k=\deg B\ge1$ and zero set $A$, normalised by
$B(0)>0$, the gain
is $K_0:=1/|B(0)|$, $\Omega=W(\mathbb D)$ and $r_{\rm in}:=\operatorname{dist}(0,\partial\Omega)\ge1/4$ (Koebe). A statement for
Blaschke models\label{term:model} assumes (M3) as well; several statements need $(W B)'\neq0$ only on the open disk, and we say so. Put\label{term:F4}
\[
  \Phi(z):=z\,B(W^{-1}(z)),
\]
holomorphic near $\overline\Omega$, with $\Phi(0)=0$, $\Phi'(0)=B(0)$, $\Phi'(W(w))W'(w)=(W B)'(w)$ and $|\Phi(z)|=|z|$ on $\partial\Omega$.
Lemma~\ref{lem:branch}, Theorem~\ref{thm:C}, Proposition~\ref{prop:green}, Corollary~\ref{cor:offtip} and the first statement of
Proposition~\ref{prop:Ninf} hold for all admissible pairs: there $W\in\mathcal S$ need not extend past the circle, and $\Phi$ is
defined on $\Omega$ only.
On the circle, $v=W/(wW')$, $\sigma=wB'/B=|B'|>0$ and $\gamma=1+\sigma v$ (Section~\ref{sec:criterion} with $w_0=0$); ``mean''
is the integral against $d\theta/2\pi$. Since $v$ is holomorphic and zero-free near the closed disk with $v(0)=1$, the mean of
$\log|v|$ is $0$. The Koebe function is $\kappa(w)=w/(1-w)^2$; it maps $\mathbb D$ onto $\mathbb C\setminus(-\infty,-1/4]$, and the tip
$-1/4=\kappa(-1)$ corresponds to $\theta=\pi$.

\subsection{The inverse branch and the limit}

\begin{lemma}[inverse branches]\label{lem:branch}
Let $(W,B)$ be an admissible pair. For every zero $b$ of $\Phi$ in $\Omega$, i.e.\ $b\in\{0\}\cup W(A)$, let $E_b$ be the
component of $\{z\in\Omega:|\Phi(z)|<r_{\rm in}\}$ that contains $b$. Then $\Phi$ maps $E_b$ bijectively onto $D(0,r_{\rm in})$. In
particular $E_b$ contains no other zero of $\Phi$, and the components $E_b$ are pairwise disjoint.
\end{lemma}

\begin{proof}
$\Phi'\neq0$ in $\Omega$. Let $z_n\in E_b$ leave every compact subset of $E_b$. We show that $|\Phi(z_n)|\to r_{\rm in}$
along a subsequence; applied to every subsequence, this gives $|\Phi(z_n)|\to r_{\rm in}$. Pass to a subsequence that
converges on the Riemann sphere, to $z$. If $z\in\Omega$, then $z\notin E_b$ and $|\Phi(z)|=r_{\rm in}$, since
$|\Phi(z)|<r_{\rm in}$ would put a disk about $z$ into the component $E_b$. Otherwise the points $w_n=W^{-1}(z_n)$ tend to
the circle (a limit point $w\in\mathbb D$ would give $z=W(w)\in\Omega$), so $|B(w_n)|\to1$, and
$|\Phi(z_n)|=|z_n|\,|B(w_n)|$ tends to $|z|\ge r_{\rm in}$ if $z\in\partial\Omega$ and to $\infty$ if $z=\infty$. As
$|\Phi|<r_{\rm in}$ on $E_b$, the case $z=\infty$ does not occur, and in the other cases $|\Phi(z_n)|\to r_{\rm in}$. So
$\Phi:E_b\to D(0,r_{\rm in})$ is proper, and it is a
local homeomorphism, hence a covering of the simply connected disk by the connected set $E_b$, i.e.\ a bijection. Since $\Phi$ is
injective on $E_b$ and vanishes at $b$, $E_b$ contains no other zero of $\Phi$; two components containing different zeros are
therefore different, hence disjoint.
\end{proof}

For $b=0$ this is the argument in the proof of~\cite[Thm.~7.1]{JatarNg2026b}.

\begin{theorem}\label{thm:C}
Let $(W_n,B_n)$ be admissible pairs with gains $K_{0,n}=1/B_n(0)\to4$. Then, after rotations
$W_n\mapsto e^{i\theta_n}W_n(e^{-i\theta_n}w)$, $B_n\mapsto B_n(e^{-i\theta_n}w)$,
\[
  W_n\to\kappa\quad\text{and}\quad B_n\to(1-w)^2/4\qquad\text{locally uniformly in }\mathbb D,
\]
$\Phi_n/B_n(0)\to\kappa^{-1}$ locally uniformly on $\kappa(\mathbb D)$, the zeros of $B_n$ leave every compact subset of $\mathbb D$, and
$\deg B_n\to\infty$.
\end{theorem}

\begin{proof}
We first pass to a subsequence; the last step removes it. Write $r_n:=r_{\rm in}(\Omega_n)$ and let $g_n:D(0,r_n)\to E_0$ be the inverse of Lemma~\ref{lem:branch} at $b=0$.

\emph{Schwarz step.} $h_n(u):=W_n^{-1}(g_n(r_nu))$ is univalent from $\mathbb D$ into $\mathbb D$, with $h_n(0)=0$ and
$h_n'(0)=r_n/B_n(0)=r_nK_{0,n}>0$. By Schwarz's lemma $r_nK_{0,n}\le1$, so $r_n\le1/K_{0,n}\to1/4$, while $r_n\ge1/4$; hence
$r_n\to1/4$ and $h_n'(0)\to1$. By compactness of $\mathcal S$, $W_n\to W\in\mathcal S$ along a subsequence. Points
$\zeta_n\in\partial\Omega_n$ with $|\zeta_n|=r_n$ have a limit point $\zeta$ with $|\zeta|=1/4$, and $\zeta\notin W(\mathbb D)$: otherwise,
by Hurwitz's theorem, $W_n$ would take the value $\zeta_n$ in $\mathbb D$ for large $n$, although $\zeta_n\notin\Omega_n$. So
$\operatorname{dist}(0,\partial W(\mathbb D))\le1/4$, which is the case of equality in Koebe's one-quarter theorem: $W$ is a
rotation of $\kappa$, and suitable rotations $\theta_n$ make it $\kappa$.

\emph{Limit.} The self-maps $h_n$ fix $0$ and $h_n'(0)\to1$, so by normality and Schwarz's lemma $h_n\to\mathrm{id}$. From
$\Phi_n(g_n(r_nu))=r_nu$ and $h_n(u)\neq0$ for $u\neq0$,
\[
  B_n(h_n(u))=\frac{r_nu}{W_n(h_n(u))}\ \longrightarrow\ \frac{u}{4\kappa(u)}=\frac{(1-u)^2}4\qquad(u\neq0),
\]
and also at $u=0$ by Vitali's theorem, both sides being bounded and holomorphic. The family $(B_n)$ is equicontinuous on compact
sets, so $B_n\to(1-w)^2/4$. The limit has no zero in $\mathbb D$, so by Hurwitz the zeros of $B_n$ leave every compact set. If
$\deg B_n=d$ along a subsequence, then for every $R<1$ all zeros eventually satisfy $|a|>R$, so $B_n(0)=\prod|a_j|\ge R^d$, which
contradicts $B_n(0)\to1/4$ when $R^d>1/4$; hence $\deg B_n\to\infty$. Finally, by Carath\'eodory's kernel theorem
$W_n^{-1}\to\kappa^{-1}$ locally uniformly on $\kappa(\mathbb D)$, so $\Phi_n(z)=zB_n(W_n^{-1}(z))\to z(1-u)^2/4=u/4$ with
$u=\kappa^{-1}(z)$, and $B_n(0)\to1/4$.

\emph{The whole sequence.} The limits do not depend on the subsequence, so it can be dropped: choose $\theta_n$ to minimise
$\max_{|w|\le1/2}|e^{i\theta}W_n(e^{-i\theta}w)-\kappa(w)|$. Every subsequence has a further subsequence along which
the two steps above apply with some rotations $\theta_n'$; along it the minimum tends to $0$, and since no rotation other than the
identity fixes $\kappa$, $\theta_n-\theta_n'\to0$ modulo $2\pi$, so the conclusions hold with $\theta_n$. Hence they hold for the whole
sequence.
\end{proof}

The Schwarz step alone gives $K_0\le1/r_{\rm in}\le4$ for each $(W,B)$ with $(W B)'\neq0$ on $\mathbb D$ (compare~\cite[Thm.~7.1]{JatarNg2026b}:
$B(0)\ge r_{\rm in}\ge1/4$), with equality only if $r_{\rm in}=1/4$, i.e.\ if $W$ is
a rotation of $\kappa$, which is excluded by (M1). So every single Blaschke model has gain strictly below $4$; Section~\ref{sec:permodel}
gives quantitative forms.

\begin{remark}\label{rem:Cadmissible}
The statements of Theorem~\ref{thm:C} on $W_n$, on the zeros of $B_n$ and on $\deg B_n$
are in~\cite[Rem.~7.3]{JatarNg2026b}.
\end{remark}

\begin{proposition}[Green density]\label{prop:green}
Under Theorem~\ref{thm:C}, the measures $\Theta_n:=\sum_j\log(1/|a_j|)\,\delta_{a_j/|a_j|}$ on the circle (zeros of $B_n$, with
multiplicity) have mass $\log K_{0,n}\to\log4$ and converge weak-$*$ to $\Theta(s)\,ds$ with
\[
  \Theta(s)=-\frac1\pi\log\Bigl|\sin\frac s2\Bigr| .
\]
\end{proposition}

\begin{proof}
As $|a|\to1$, $g_{\mathbb D}(w,a)=(1+o(1))\log(1/|a|)\,(1-|w|^2)/\bigl|a/|a|-w\bigr|^2$ uniformly for $w$ in a compact subset of $\mathbb D$. So the Poisson integral of $\Theta_n$ tends to $\lim_n\log(1/|B_n(w)|)=\log(4/|1-w|^2)$ for every
$w\in\mathbb D$. Every weak-$*$ limit of $(\Theta_n)$ has mass $\log4$ and this Poisson integral, and a measure is determined by its
Poisson integral. The positive harmonic function $\log(4/|1-w|^2)$ is the Poisson integral of $-2\log|\sin(s/2)|\,ds/2\pi$.
\end{proof}

\subsection{\texorpdfstring{$\sigma$}{sigma} away from the tip}

\begin{lemma}\label{lem:H}
Let $0\le\rho<1$ and $t\in\mathbb R$. If every zero $a$ of $B$ satisfies
$X(a):=(1-|a|^2)(1-\rho^2)/|1-\bar a\rho e^{it}|^2\le1/2$, then
\[
  \log\frac1{|B(\rho e^{it})|}\le4(1-\rho^2)\,\sigma(e^{it}).
\]
\end{lemma}

\begin{proof}
With $w=\rho e^{it}$ we have $1-|B_a(w)|^2=X(a)$, so $g_{\mathbb D}(w,a)=-\frac12\log(1-X(a))\le X(a)$ for $X(a)\le1/2$. Put
$b=\bar ae^{it}$. Then $|1-b|\le|1-\rho b|+(1-\rho)\le2|1-\rho b|$, since $|1-\rho b|\ge1-\rho$; so
$X(a)\le4(1-\rho^2)(1-|a|^2)/|1-b|^2=4(1-\rho^2)P_a(e^{it})$. Sum over the zeros.
\end{proof}

\begin{corollary}\label{cor:offtip}
Under Theorem~\ref{thm:C}, $\sigma_n\to\infty$ uniformly on every closed arc $I$ of the circle that avoids $\theta=\pi$.
\end{corollary}

\begin{proof}
Let $\delta=\min(\operatorname{dist}(I,\pi),\pi/2)$ and $c=\cos(\delta/2)<1$. On $I$, $|1-\rho e^{it}|\le2|\sin(t/2)|+(1-\rho)\le2c+(1-\rho)$,
and for $1-\rho\le2(\sqrt c-c)$ this gives $\log4-2\log|1-\rho e^{it}|\ge-\log c>0$. Since $X(a)\le(1-|a|^2)(1+\rho)/(1-\rho)$ and the
zeros leave compact sets, Lemma~\ref{lem:H} applies for each such $\rho$ once $n$ is large, and
$\log(1/|B_n(\rho e^{it})|)\to\log4-2\log|1-\rho e^{it}|$ uniformly in $t$. Hence
$\liminf_n\min_I\sigma_n\ge-\log c/(4(1-\rho^2))$ for every $\rho\in[1-2(\sqrt c-c),1)$; let $\rho\to1$.
\end{proof}

\input{sections/sec6_NI_ninf}

\begin{lemma}\label{lem:tanh}
For every finite Blaschke product $B$ with $B(0)\neq0$, $\sigma\ge(K_0-1)/(K_0+1)$ on the whole circle. Consequently every pocket of
depth greater than $(K_0+1)/(K_0-1)$ is on; for a Blaschke model this threshold exceeds $5/3$.
\end{lemma}

\begin{proof}
$P_a\ge(1-|a|)/(1+|a|)=\tanh(\ell_a/2)$ with $\ell_a=\log(1/|a|)$, and $\ell\mapsto\tanh(\ell/2)$ is concave with value $0$ at $0$, hence
subadditive; so $\sigma\ge\tanh(\sum_j\ell_{a_j}/2)=\tanh(\frac12\log K_0)=(K_0-1)/(K_0+1)$. For a Blaschke model $K_0<4$.
\end{proof}

\subsection{The cost of the gain}

\begin{lemma}[cost]\label{lem:cost}
For every $\sigma>0$, $|1+\sigma v|\ge\max(1,\sigma|v|/2)$ if $\operatorname{Re}v\ge0$, and $|1+\sigma v|\ge\sin\alpha\,\max(1,\sigma|v|/2)$ if
$\operatorname{Re}v<0$. Hence every Blaschke model satisfies
\[
  \log K_0\ \le\ \mathcal I(\Omega,0)-\operatorname{mean}\log^+\frac{\sigma|v|}2\ \le\ \mathcal I(\Omega,0)+\log2-\operatorname{mean}\log\sigma .
\]
\end{lemma}

\begin{proof}
If $\operatorname{Re}v\ge0$, then $|1+\sigma v|\ge\max(1,\sigma|v|)$. If $\operatorname{Re}v<0$, then $|1+\sigma v|\ge\sin\alpha$ (proof of
Theorem~\ref{thm:sin}), and $|1+\sigma v|\ge\sigma|v|-1\ge\sigma|v|/2$ when $\sigma|v|\ge2$. Take logarithms and use
Proposition~\ref{prop:gain}(a); then $\log^+\ge\log$ and $\operatorname{mean}\log|v|=0$.
\end{proof}

\begin{corollary}\label{cor:cost}
Let $(W_n,B_n)$ be Blaschke models with $K_{0,n}\to4$. Then $\operatorname{mean}\log\sigma_n\to\infty$, hence $\mathcal I(\Omega_n,0)\to\infty$.
Moreover, with $\ell_n=-\log|\gamma_n|$, the mean of $\ell_n^-=\log^+|\gamma_n|$ is at least
$\operatorname{mean}\log\sigma_n-\log2\to\infty$, and the mean of the positive part $\ell_n^+$ is at least
$\log K_{0,n}+\operatorname{mean}\log\sigma_n-\log2$.
\end{corollary}

\begin{proof}
These quantities do not change under rotations or unimodular factors, so
Theorem~\ref{thm:C} and Corollary~\ref{cor:offtip} apply. Thus $\sigma_n\to\infty$ uniformly on a fixed closed
arc $I$ avoiding $\pi$, and $\sigma_n\ge(K_{0,n}-1)/(K_{0,n}+1)\to3/5$ off $I$ (Lemma~\ref{lem:tanh}); so
$\operatorname{mean}\log\sigma_n\to\infty$, and Lemma~\ref{lem:cost} gives $\mathcal I(\Omega_n,0)\to\infty$. Pointwise
$\log^+|\gamma|\ge\log(\sigma|v|/2)$ (if $\sigma|v|\ge2$, then $|\gamma|\ge\sigma|v|-1\ge\sigma|v|/2\ge1$; otherwise the right side is
negative). Take means, use $\operatorname{mean}\log|v|=0$ and $\operatorname{mean}\ell_n=\log K_{0,n}$ (Proposition~\ref{prop:gain}).
\end{proof}

\begin{proposition}[where $|\gamma|<1$]\label{prop:gainwhere}
For every Blaschke model, $|\gamma(w)|<1$ implies $\operatorname{Re}v(w)<0$ and $|W'(w)|>\sigma(w)/8$. In particular, for Blaschke models as in
Theorem~\ref{thm:C}, the positive part of $-\log|\gamma_n|$ on a closed arc $I$ avoiding $\pi$ is carried by a part of $\partial\Omega_n$
where the harmonic density $d\omega/ds=1/(2\pi|W_n'|)$ tends to $0$ uniformly.
\end{proposition}

\begin{proof}
$|1+\sigma v|<1$ means $\sigma|v|^2<-2\operatorname{Re}v$, i.e.\ $\operatorname{Re}v<0$ and $\sigma|v|<-2\cos\alpha\le2$. As
$|W|\ge r_{\rm in}\ge1/4$ on the circle, $|W'|=|W|/|v|>\sigma/8$. Then apply Corollary~\ref{cor:offtip}.
\end{proof}

\begin{remark}\label{rem:relaxed}
For $v=v_W$, by Propositions~\ref{prop:criterion} and~\ref{prop:gain}, the supremum of $\log K_0$ over the Blaschke models on $W$ with
$\deg B\ge1$ is the supremum of $-\operatorname{mean}\log|1+\sigma v|$ over $\sigma=\sum_{j\le k}P_{a_j}$ with $k\ge1$, $1+\sigma v\neq0$ on the
circle and $\operatorname{wind}(1+\sigma v)=-k$.
\end{remark}

\subsection{Exit points and an identity at the first exit}\label{sec:exit}

For a Blaschke model, every zero $b\in\{0\}\cup W(A)$ of $\Phi$ in $\Omega$ is simple ($\Phi'\neq0$ on $\overline\Omega$), so $\Phi$ has a holomorphic
inverse $g_b$ near $0$ with $g_b(0)=b$. Let $R_b$ be the supremum of the $r>0$ such that $g_b$ extends holomorphically to
$D(0,r)$ with values in $\Omega$. Since $\Phi(g_b(w))=w$ there, $g_b$ is injective on $D(0,R_b)$.

\begin{lemma}[exit points]\label{lem:exit}
Let $(W,B)$ be a Blaschke model and $b\in\{0\}\cup W(A)$. Then $r_{\rm in}\le R_b<\infty$. Call $z^*\in\partial\Omega$ an
\emph{exit point} of $b$ if $z^*=\lim g_b(w_n)$ for some $w_n\in D(0,R_b)$ with $|w_n|\to R_b$. Exit points exist, and every exit
point $z^*$ satisfies $|z^*|=|\Phi(z^*)|=R_b$ and the following properties, where $q^*:=\Phi(z^*)$, $u^*:=q^*/R_b$,
$w^*:=W^{-1}(z^*)$ and $h_b(u):=W^{-1}(g_b(R_bu))$.
\begin{enumerate}\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $g_b$ extends holomorphically to a neighbourhood of $q^*$ with $g_b(q^*)=z^*$; so $h_b$ is a holomorphic map of $\mathbb D$ into
$\mathbb D$, holomorphic at $u^*$, with $h_b(u^*)=w^*$ and $h_b(0)=W^{-1}(b)$.
\item $|z|\ge|z^*|$ for all $z\in\partial\Omega$ near $z^*$: the point $z^*$ is a local minimum of $|z|$ along $\partial\Omega$.
\item $u^*h_b'(u^*)/h_b(u^*)=|h_b'(u^*)|>0$, $v(w^*)$ is real, and
\[
  \sigma(w^*)+\frac1{v(w^*)}=\frac1{|h_b'(u^*)|}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
The translated pair $(\Omega-b,\,\Phi(b+\cdot)/\Phi'(b))$ is a domain pair, and its inverse germ at $0$ is $w\mapsto g_b(\Phi'(b)w)-b$.
Proposition~\ref{prop:smale} and its Steps~1--2 give $R_b<\infty$ and an exit point; for any exit point $z^*$, a subsequence of the
$w_n$ tends to some $q^*$, and $z^*$ is a limit of $g_b(w_n)$ with $w_n\to q^*$, $|q^*|=R_b$ and $\Phi(z^*)=q^*$; then $|z^*|=|\Phi(z^*)|=R_b$, and $R_b\ge r_{\rm in}$ as $z^*\in\partial\Omega$.

(i) As $\Phi'(z^*)\neq0$, $\Phi$ is injective on a neighbourhood $V_0$ of $z^*$ and $(\Phi|_{V_0})^{-1}$ is defined on a disk $D(q^*,s)$. For
large $n$, $g_b(w_n)\in V_0$, so the open set $\{w\in D(0,R_b)\cap D(q^*,s):g_b(w)\in V_0\}$ is non-empty, and there
$g_b=(\Phi|_{V_0})^{-1}$; by the identity theorem this holds on the convex set $D(0,R_b)\cap D(q^*,s)$. This is the identity-theorem
part of Step~1 of Proposition~\ref{prop:smale}, used at a boundary point ($V_0$ need not lie in $\Omega$). The rest of (i) follows,
as $W^{-1}$ is holomorphic near $\overline\Omega$.

(ii) Let $z\in\partial\Omega$ be so close to $z^*$ that $z\in V_0$ and $\Phi(z)\in D(q^*,s)$. If $|\Phi(z)|<R_b$, then
$z=(\Phi|_{V_0})^{-1}(\Phi(z))=g_b(\Phi(z))\in\Omega$, which is impossible. So $|z|=|\Phi(z)|\ge R_b$.

(iii) $\Phi(g_b(R_bu))=R_bu$ reads $W(h_b(u))\,B(h_b(u))=R_bu$. Taking $u\,\frac d{du}\log$ at $u^*$ and using $wW'/W=1/v$ and
$wB'/B=\sigma$ on the circle,
\[
  \frac{u^*h_b'(u^*)}{h_b(u^*)}\Bigl(\frac1{v(w^*)}+\sigma(w^*)\Bigr)=1;
\]
in particular $h_b'(u^*)\neq0$. Write $u=e^{s+it}$ and $X=\log|h_b(e^{s+it})|$ near $(0,\theta^*)$, $u^*=e^{i\theta^*}$. Then $X\le0$
for $s\le0$ and $X(0,\theta^*)=0$, so $X_t=0$ and $X_s\ge0$ there, and by the Cauchy--Riemann equations for $\log h_b$,
$uh_b'/h_b=X_s-iX_t$ is real and $\ge0$ at $u^*$; it is non-zero by the display. Since $|u^*|=|h_b(u^*)|=1$, it equals $|h_b'(u^*)|$.
\end{proof}

\begin{theorem}[the first exit]\label{thm:T1}
Let $(W,B)$ be a Blaschke model, $b=0$, and let $z^*$, $w^*$, $u^*=e^{i\theta^*}$, $h=h_0$ be as in Lemma~\ref{lem:exit}. Then:
\begin{enumerate}\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $R_0K_0\le\min_{a\in A}{\hat c}(|a|)<1$, with $\hat c(r)=2r\log(1/r)/(1-r^2)$.
\item Let $\nu$ be the Herglotz measure of the positive harmonic function $\log|u/h(u)|$; its mass is $\log(1/(R_0K_0))$. Then
\[
  \sigma(w^*)+\frac1{v(w^*)}=\frac1{1+\mathcal U},\qquad {\mathcal U}:=\int\frac{d\nu(\varphi)}{2\sin^2((\varphi-\theta^*)/2)}\ \ge\ \frac12\log\frac1{R_0K_0}>0,
\]
and hence $\sigma(w^*)+1/v(w^*)\le2/(2+\log(1/(R_0K_0)))\le(1+R_0K_0)/2<1$.
\item Either $v(w^*)>0$ \textup{(}front case\textup{)}, and then $\sigma(w^*)<1-1/v(w^*)<1$; or $v(w^*)<0$ \textup{(}back case\textup{)},
and then $w^*$ is an on pocket with $\varepsilon(w^*)=-1$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) $h$ maps $\mathbb D$ into $\mathbb D$ with $h(0)=0$ and $h'(0)=R_0/B(0)=R_0K_0>0$, and $h$ omits every $a\in A$: if
$g_0(w)=W(a)$, then $w=\Phi(W(a))=W(a)B(a)=0$, but $g_0(0)=0\neq W(a)$. With hyperbolic densities of curvature $-4$, $\lambda_{\mathbb D}(z)=1/(1-|z|^2)$
and, on the punctured disk $\mathbb D^*=\mathbb D\setminus\{0\}$, $\lambda_{\mathbb D^*}(z)=1/(2|z|\log(1/|z|))$ (cover $\mathbb D^*$ by the upper half-plane
through $\tau\mapsto e^{i\tau}$); the automorphism $B_a$ maps $\mathbb D\setminus\{a\}$ onto $\mathbb D^*$
with $|B_a(0)|=|a|$ and $|B_a'(0)|=1-|a|^2$, so the density of $\mathbb D\setminus\{a\}$ at $0$ is
$(1-|a|^2)/(2|a|\log(1/|a|))=1/\hat c(|a|)$. Schwarz--Pick gives $h'(0)\le {\hat c}(|a|)$, and $\hat c(r)=\ell/\sinh \ell<1$ with $\ell=\log(1/r)$.

(ii) $h$ is univalent with no zero besides $0$, so $\log(u/h(u))$ is holomorphic in $\mathbb D$, with real part $\ge0$ (Schwarz)
and value $\log(1/(R_0K_0))$ at $0$; hence $\log(u/h(u))=\int\frac{e^{i\varphi}+u}{e^{i\varphi}-u}\,d\nu(\varphi)$. Apply
$u\,\frac d{du}$ at $u=ru^*$, $0<r<1$:
\[
  1-\frac{ru^*h'(ru^*)}{h(ru^*)}=\int\frac{2ru^*e^{i\varphi}}{(e^{i\varphi}-ru^*)^2}\,d\nu(\varphi).
\]
As $r\to1$, the left side tends to $1-u^*h'(u^*)/h(u^*)$, the kernel tends to $-1/(2\sin^2((\varphi-\theta^*)/2))$, and
its modulus is $2r/((1-r)^2+4r\sin^2((\varphi-\theta^*)/2))\le1/(2\sin^2((\varphi-\theta^*)/2))$. This bound is $\nu$-integrable: on an
arc $I$ about $\theta^*$ on which $h$ is holomorphic and zero-free, $\nu=H\,d\varphi/2\pi$ with $H(\varphi)=\log(1/|h(e^{i\varphi})|)$
($\nu$ is the weak-$*$ limit of $\log|u/h|(re^{i\varphi})\,d\varphi/2\pi$, which converges uniformly on compact subarcs of $I$);
$H\ge0$ is real-analytic with $H(\theta^*)=0$, so it has a zero of even order $\ge2$ there, and $H/\sin^2((\varphi-\theta^*)/2)$ is
bounded near $\theta^*$; off $I$ the kernel is bounded. ($H$ does not vanish identically near $\theta^*$: otherwise $|z|=R_0$ on an
arc of $\partial\Omega$, so $|W(e^{it})|=R_0$ on an arc and hence, by real-analyticity, on the whole circle; then $\Omega=D(0,R_0)$,
$W=\mathrm{id}$, and $(wB)'$, the derivative of a Blaschke product of degree $k+1\ge2$, has $k$ zeros in $\mathbb D$, against
(M3).) By dominated convergence $u^*h'(u^*)/h(u^*)=1+\mathcal U$, so $|h_0'(u^*)|=1+\mathcal U$ in Lemma~\ref{lem:exit}(iii), and $\mathcal U\ge\nu(\partial\mathbb
D)/2$ as $\sin^2\le1$. Finally $2/(2+m)\le(1+e^{-m})/2$ for $m\ge0$, since $f(m)=(2+m)(1+e^{-m})-4$ has $f(0)=0$ and
$f'(m)=1-(1+m)e^{-m}\ge0$; and $m=\log(1/(R_0K_0))>0$ by (i).

(iii) By (ii), $\sigma(w^*)+1/v(w^*)<1$, which gives the front case. In the back case $\gamma(w^*)=v(w^*)/|h_0'(u^*)|<0$, so the pocket
$w^*$ is on. $\operatorname{Im}v$ is not identically zero (else $W=\mathrm{id}$ and $v=1$), so its zeros are isolated
(Lemma~\ref{lem:Zfinite}), and by Lemma~\ref{lem:exit}(ii) and $\frac d{d\theta}|W(e^{i\theta})|^2=2|W'|^2\operatorname{Im}v$,
$\operatorname{Im}v$ passes from negative to positive at $w^*$: $\varepsilon(w^*)=-1$.
\end{proof}

\subsection{The tip}

\begin{theorem}\label{thm:T2}
\textup{(a)} For the limit density of Proposition~\ref{prop:green},
\[
  \int_0^{2\pi}\frac{\Theta(s)\,ds}{2\cos^2(s/2)}=1.
\]

\textup{(b)} Along every sequence of Blaschke models with $K_{0,n}\to4$, $\liminf_n\min_{\partial\mathbb D}\sigma_n\ge1$.
\end{theorem}

\begin{proof}
(a) With $x=s/2$ the integral is $\frac1\pi\int_0^\pi(-\log\sin x)\,\frac{dx}{\cos^2x}=\frac1\pi\bigl([-\log(\sin x)\tan x]+
\int_0^\pi1\,dx\bigr)=1$, integrating by parts on $(0,\pi/2)$ and $(\pi/2,\pi)$; the bracket vanishes at $0$, $\pi/2$ and $\pi$.

(b) $\min\sigma_n$ does not change under rotations or unimodular factors, so it suffices to treat a subsequence normalised as in
Theorem~\ref{thm:C}. Let $t_n\to\pi$ and $\eta>0$, and let $\psi$ be continuous on the circle, $0\le\psi\le1$, $\psi=0$ on
$|s-\pi|\le\eta$ and $\psi=1$ on $|s-\pi|\ge2\eta$. For a zero $a=\rho e^{is}$ with $|s-\pi|\ge\eta$ and for $|t_n-\pi|<\eta/2$,
\[
  P_a(e^{it_n})=\frac{1-\rho^2}{1-2\rho\cos(t_n-s)+\rho^2}=(1+o(1))\log\frac1\rho\cdot\frac1{2\sin^2((t_n-s)/2)}
\]
uniformly in such $a$, since all zeros tend to the circle. So $\sigma_n(e^{it_n})\ge(1+o(1))\int\psi(s)\,(2\sin^2((t_n-s)/2))^{-1}\,
d\Theta_n(s)$; the kernel converges uniformly on the support of $\psi$ to $1/(2\cos^2(s/2))$, and $\Theta_n\to\Theta(s)\,ds$ weak-$*$ with
bounded masses (Proposition~\ref{prop:green}). Hence
\[
  \liminf_n\sigma_n(e^{it_n})\ \ge\ \int\psi(s)\,\frac{\Theta(s)\,ds}{2\cos^2(s/2)},
\]
and letting $\eta\to0$ gives $\ge1$ by (a). A sequence of minimum points of $\sigma_n$ has a convergent subsequence; if its limit is
not $\pi$, Corollary~\ref{cor:offtip} gives $\sigma_n\to\infty$ there, and otherwise the argument above applies.
\end{proof}

Part (a) is a statement about the limit object; its value $1$ is $|B_\infty'(-1)|$ for $B_\infty(w)=(1-w)^2/4$, which is
unimodular at the tip $w=-1$, as $B_\infty'(w)=-(1-w)/2$. Part (a) does not say that $\sigma_n(-1)\to1$: a zero $a_n$ close to $-1$ adds
$P_{a_n}(-1)=(1-|a_n|^2)/|1+a_n|^2$, which part (b) does not bound from above. For comparison, Lemma~\ref{lem:tanh} gives only
$\sigma\ge(K_0-1)/(K_0+1)$, which tends to $3/5$.

\begin{corollary}\label{cor:tip}
Let $(W_n,B_n)$ be Blaschke models with $K_{0,n}\to4$ and $k_n=\deg B_n$.
\begin{enumerate}\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item For every $\eta>0$ and all large $n$, $(W_n,B_n)$ has at least $k_n$ on pockets with $\varepsilon=-1$ and depth less than
$1+\eta$; and $k_n\to\infty$.
\item Along every subsequence of front cases \textup{(}Theorem~\ref{thm:T1}(iii)\textup{)}, $\min\sigma_n\to1$ and
$\sigma_n(w_n^*)\to1$; hence $\mathcal U_n\to0$ and $v_n(w_n^*)\to+\infty$, i.e.\ $|W_n'(w_n^*)|\to0$. After the rotations of
Theorem~\ref{thm:C}, $w_n^*\to-1$, the tip.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) Each Blaschke model has finitely many pockets, so the depths of all the Blaschke models form a countable set; choose $\eta'\in(0,\eta)$ such that
$T=1+\eta'$ is a depth of no Blaschke model of the sequence. By Theorem~\ref{thm:T2}(b), every pocket of depth greater than $T$ is on for
large $n$. By Corollary~\ref{cor:constant} the pockets of depth greater than $T$ have signs adding up to $\ge0$, and by
Theorem~\ref{thm:pocket} the on pockets have signs adding up to $-k_n$. So the on pockets of depth less than $T$ have signs adding
up to at most $-k_n$, and at least $k_n$ of them have $\varepsilon=-1$. $k_n\to\infty$ by Theorem~\ref{thm:C}.

(ii) In the front case $\min\sigma_n\le\sigma_n(w_n^*)\le1/(1+\mathcal U_n)-1/v_n(w_n^*)<1$, and Theorem~\ref{thm:T2}(b) gives the limits; then
$1/(1+\mathcal U_n)\to1$ and $1/v_n(w_n^*)\to0$, and $|W_n'(w_n^*)|=|W_n(w_n^*)|/v_n(w_n^*)$ with $|W_n(w_n^*)|=R_0\le1$. Since
$\sigma_n(w_n^*)<1$, Corollary~\ref{cor:offtip} forces $w_n^*\to-1$ after the rotations.
\end{proof}

In the back case Theorem~\ref{thm:T1} gives only $|\gamma(w^*)|\le|v(w^*)|$, and Theorem~\ref{thm:T2}(b) gives only $\liminf\min\sigma_n\ge1$.

%% file: sections/sec6_NI_ninf.tex
\begin{proposition}[the limit of the criterion function]\label{prop:Ninf}
Under Theorem~\ref{thm:C}, after its rotations, let $N_n=B_n+(W_n/W_n')B_n'$ be the function $N$
of Section~\ref{sec:criterion} for $(W_n,B_n)$ and $w_0=0$. Then
\[
  N_n\ \longrightarrow\ N_\infty:=\frac{(1-w)^3}{4(1+w)}\qquad\text{locally uniformly in }\mathbb D .
\]
If moreover every $(W_n,B_n)$ is a Blaschke model, then, locally uniformly in $w\in\mathbb D$,
\[
  \int_0^{2\pi}\frac{1-|w|^2}{|e^{i\theta}-w|^2}\,\log|\gamma_n(e^{i\theta})|\,\frac{d\theta}{2\pi}\ \longrightarrow\ \log|N_\infty(w)|
  =3\log|1-w|-\log|1+w|-\log4 .
\]
\end{proposition}

\begin{proof}
$W_nB_n\to\kappa\,(1-w)^2/4=w/4$ locally uniformly, so $(W_nB_n)'\to1/4$ and $W_n'\to\kappa'$ locally uniformly. Since
$\kappa'(w)=(1+w)/(1-w)^3$ has no zero in $\mathbb D$, $W_n'$ is bounded away from $0$ on each compact set for large $n$, and
$N_n=(W_nB_n)'/W_n'\to1/(4\kappa')=N_\infty$. For a Blaschke model, $(W_nB_n)'=W_n'N_n$ has no zero on the closed disk, so $N_n$ is
zero-free on a neighbourhood of it and $\log|N_n|$ is harmonic there. The Poisson formula, with $|N_n|=|B_n||\gamma_n|=|\gamma_n|$ on
the circle, shows that the left-hand side equals $\log|N_n(w)|$; and $\log|N_n|\to\log|N_\infty|$ locally uniformly, as $N_\infty$
has no zero in $\mathbb D$.
\end{proof}

\begin{remark}\label{rem:Ninf}
At $w=0$ the second statement is the gain identity (Proposition~\ref{prop:gain}), since $N_n(0)=B_n(0)\to1/4$. The limit has a pole
at the tip $w=-1$, where $\kappa'$ vanishes, while for Blaschke models every $N_n$ is bounded on the closed disk; so for them the convergence is not uniform on
$\mathbb D\cap U$ for any neighbourhood $U$ of $-1$. The function $(1-w)^3/(1+w)$ is outer, so $\log|N_\infty|$ is the Poisson integral of $-G$, where
\[
  G(s):=-\log|N_\infty(e^{is})|=\log\frac{|\cos(s/2)|}{|\sin(s/2)|^3}=\log4+\log|\kappa'(e^{is})| ,
\]
and the mean of $G$ is $\log4$. Thus the Poisson averages of $\log|\gamma_n|$ converge to those of $-G$; here $G$ is positive
for $|s|<1.944\ldots$ and tends to $-\infty$ at the tip. The measures $\log|\gamma_n(e^{i\theta})|\,d\theta$ themselves have no
weak-$*$ convergent subsequence: by Corollary~\ref{cor:cost} the means of the positive and negative parts $\ell_n^{\pm}$ of $\ell_n=-\log|\gamma_n|$ both tend
to infinity, so the
total variation tends to infinity, while a weak-$*$ convergent sequence of measures is bounded.
\end{remark}

%% file: sections/sec8_1_ownership.tex
\label{sec:ownership}

Let $(W,B)$ be a Blaschke model in the base-$0$ frame, with zeros $a_1,\dots,a_k$. They are simple, since
$(W B)'(a_j)=W(a_j)B'(a_j)$ and $(W B)'\neq0$ on the closed disk by (M3); hence they are distinct. Put $\zeta_j=W(a_j)$ and $P_j=P_{a_j}$. The base points $0,\zeta_1,\dots,\zeta_k$ are distinct zeros of $\Phi$, and each has exit
points (Lemma~\ref{lem:exit}). We say that a point $w^*$ of the circle is \emph{owned}\label{term:owned} by $a_j$ if $W(w^*)$ is an exit point of
$\zeta_j$.

\begin{theorem}[ownership]\label{thm:own}
Let $w^*$ be owned by $a_j$, and $z^*=W(w^*)$. Then:
\begin{enumerate}\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $v(w^*)<0$: $w^*$ is a pocket, of depth $x=-v(w^*)$, and $\varepsilon(w^*)=-1$;
\item $\sigma(w^*)\,x>1$ and $(\sigma(w^*)-P_j(w^*))\,x\le1$, i.e.\ $\sum_{l\neq j}P_l(w^*)\le1/x<\sigma(w^*)$: the pocket is on, and it
would not be on without the kernel of $a_j$;
\item $r_{\rm in}\le R_{\zeta_j}=|z^*|\le|W(a_j)|\prod_{l\neq j}|B_{a_l}(a_j)|\le|W(a_j)|$;
\item exit points of different base points are different; in particular a point is owned by at most one zero.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $h=h_{\zeta_j}$ be as in Lemma~\ref{lem:exit} and $\beta=|h'(u^*)|$, so $h(0)=a_j$, $h(u^*)=w^*$ and
$\sigma(w^*)+1/v(w^*)=1/\beta$, where $\beta$ is the angular derivative of $h$ at $u^*$. Julia's lemma~\cite{Pommerenke1992,
Shapiro1993} at the point $0$ gives
\[
  \beta\ \ge\ \frac{|w^*-h(0)|^2}{1-|h(0)|^2}=\frac{|w^*-a_j|^2}{1-|a_j|^2}=\frac1{P_j(w^*)} .
\]
So $0<1/\beta=\sigma(w^*)+1/v(w^*)\le P_j(w^*)$, i.e.\ $1/v(w^*)\le-\sum_{l\neq j}P_l(w^*)\le0$. Since $0<|v|<\infty$ on the circle,
$v(w^*)<0$; then $1/x=\sigma-1/\beta<\sigma$ and $1/x\ge\sigma-P_j$. This is (ii) and the first part of (i). The sign: by
Lemma~\ref{lem:exit}(ii), $|W(e^{i\theta})|^2$ has a local minimum at $w^*$; $\operatorname{Im}v$ is not identically zero (that
would give $W=\mathrm{id}$ and $v=1>0$), so its zeros are isolated, and as
$\frac d{d\theta}|W(e^{i\theta})|^2=2|W'|^2\operatorname{Im}v$, $\operatorname{Im}v$ passes from negative to positive at $w^*$.
(A zero of $\operatorname{Im}v$ without a sign change is a point where $|W(e^{i\theta})|^2$ is strictly monotone.)
(iii) The first inequality is Lemma~\ref{lem:exit}. Schwarz--Pick for $f=W^{-1}\circ g_{\zeta_j}$ on $D(0,R_{\zeta_j})$, with $f(0)=a_j$,
gives $R_{\zeta_j}|f'(0)|\le1-|a_j|^2$, and $f'(0)=1/(W(a_j)B'(a_j))$, $(1-|a_j|^2)|B'(a_j)|=\prod_{l\neq j}|B_{a_l}(a_j)|$.
(iv) If base points $b$ and $c$ have a common exit point $z^*$, then $R_b=R_c=|z^*|=:R$, and $g_b$, $g_c$ both equal
$(\Phi|_{V_0})^{-1}$ on $D(0,R)\cap D(\Phi(z^*),s)$ (proof of Lemma~\ref{lem:exit}(i)); by the identity theorem $g_b=g_c$ on $D(0,R)$, so
$b=g_b(0)=g_c(0)=c$.
\end{proof}

Property (ii) alone does not identify the owner: one pocket can satisfy it for two zeros (for instance $P_1=P_2=p$, $\sigma=2p$
and $1/2<px\le1$). Uniqueness (iv) is a property of exit points.

\begin{corollary}[the count]\label{cor:own}
Let $(W,B)$ be a Blaschke model and choose one owned point for each zero. These are $k$ distinct on pockets with $\varepsilon=-1$, so the
remaining on pockets have signs adding up to $0$. If $\zeta_j$ has $m_j$ exit points ($m_j\ge1$, finite), there are at least
$\sum_j(m_j-1)$ on pockets with $\varepsilon=+1$, and at least $\sum_j(m_j-1)+1$ if some exit point $z^*$ of the base point $0$ is a
back case of Theorem~\ref{thm:T1}.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:own}(i),(ii),(iv), the owned points are distinct on pockets with $\varepsilon=-1$; by
Proposition~\ref{prop:criterion} and Theorem~\ref{thm:pocket} the signs of all on pockets add up to $-k$. Each $m_j$ is finite since
the exit points are pockets (Lemma~\ref{lem:Zfinite}). In the back case $W^{-1}(z^*)$ is a further on pocket with $\varepsilon=-1$
(Theorem~\ref{thm:T1}(iii)), distinct from the owned points by Theorem~\ref{thm:own}(iv). So the on pockets with $\varepsilon=-1$
number at least $\sum_jm_j$ (plus one in the back case), and those with $\varepsilon=+1$ at least that number minus $k$.
\end{proof}

\input{sections/sec8_1_NI_shallow}

Theorem~\ref{thm:own} gives a necessary condition for feasibility, in the converse direction of Lemma~\ref{lem:independence}. That
lemma gives a sufficient condition: in a group of pockets with signs adding up to $-1$, the kernel $P_j$ alone switches the pockets
on. Ownership gives less: each zero $a_j$ owns a pocket $w$ at a local minimum of $|W|$ with
$\sigma(w)x(w)>1\ge(\sigma-P_j)(w)x(w)$. For $k\ge2$
it does not give $P_jx>1$.

%% file: sections/sec8_1_NI_shallow.tex
\begin{corollary}[shallow pockets off the tip]\label{cor:shallow}
Let $(W_n,B_n)$ be Blaschke models as in Theorem~\ref{thm:C}, after its rotations, and let $I$ be a closed arc
of the circle that avoids $\theta=\pi$ \textup{(}possibly a single point\textup{)}. Then
\[
  m_n:=\min_j\,\min_{e^{it}\in I}\bigl(\sigma_n-P_{a_j}\bigr)(e^{it})\ \longrightarrow\ \infty ,
\]
the first minimum being over all zeros $a_j$ of $B_n$. Consequently every off pocket of $(W_n,B_n)$ in $I$ has depth
$x<1/\min_I\sigma_n\le1/m_n$, every owned pocket in $I$ has depth $x\le1/m_n$, and at all these pockets
$|W_n'|\ge r_{\rm in}m_n\ge m_n/4$.
\end{corollary}

\begin{proof}
Let $\delta=\min(\operatorname{dist}(I,\pi),\pi/2)$, $c=\cos(\delta/2)$ and $\rho\in[1-2(\sqrt c-c),1)$. As in the proof of
Corollary~\ref{cor:offtip}, $\log4-2\log|1-\rho e^{it}|\ge-\log c>0$ for $e^{it}\in I$. With $X$ as in Lemma~\ref{lem:H}, the maximum of
$X(a)$ over the zeros of $B_n$ tends to $0$ uniformly in $t$, since the zeros leave every compact set. Fix $j$ and apply
Lemma~\ref{lem:H} to $B_n/B_{a_j}$, whose zeros are those of $B_n$ other than $a_j$; with $w=\rho e^{it}$,
\[
  \log\frac1{|B_n(w)|}-g_{\mathbb D}(w,a_j)=\log\frac1{|(B_n/B_{a_j})(w)|}\le4(1-\rho^2)\,(\sigma_n-P_{a_j})(e^{it}),
\]
and $g_{\mathbb D}(w,a_j)\le X(a_j)$ (proof of Lemma~\ref{lem:H}). Since $\log(1/|B_n(\rho e^{it})|)\to\log4-2\log|1-\rho e^{it}|$
uniformly in $t$, and neither error term depends on $j$ or on $t$, we get $\liminf_nm_n\ge-\log c/(4(1-\rho^2))$; let $\rho\to1$.
An off pocket has $\sigma_nx<1$, and an owned pocket has $(\sigma_n-P_{a_j})x\le1$ by Theorem~\ref{thm:own}(ii). At a pocket
$|v_n|=x$, so $|W_n'|=|W_n|/x$, and $|W_n|\ge r_{\rm in}\ge1/4$ on the circle.
\end{proof}

So on each fixed closed arc avoiding the tip, the owned pockets become shallow and sit where the harmonic density
$d\omega/ds=1/(2\pi|W_n'|)$ tends to $0$. If the owned pockets accumulate at the tip, the corollary says nothing about them.

%% file: sections/sec_rt_symmetric.tex
Fix an integer $n\ge1$, the order of the symmetry. In this section a \emph{pair} $(W,B)$ satisfies (M1) and (M2) of
Definition~\ref{def:model}. We use the
criterion of Proposition~\ref{prop:criterion} with base point $w_0=0$, so that $v_W=W/(wW')$ and $\sigma_B=wB'/B$ on the
circle. A pair is \emph{$n$-fold symmetric}\label{term:symmetric} if $W(e^{2\pi i/n} w)=e^{2\pi i/n}W(w)$ and the zero set of $B$, counted with multiplicities,
is invariant under $w\mapsto e^{2\pi i/n} w$. By the uniqueness of the normalised Riemann map, $W(e^{2\pi i/n} w)=e^{2\pi i/n}W(w)$ holds if and
only if $W(\mathbb D)$ is invariant under the rotation by $2\pi/n$.

\subsection{The root transform}
Let $\Psi\in\mathcal S$ be holomorphic and univalent on $\{|u|<R\}$, $R>1$. Then $\Psi(u)/u$ is holomorphic there, equal to $1$ at
$0$, and zero-free, because $\Psi$ is injective and $\Psi(0)=0$; so $\hat\Psi=(\Psi(u)/u)^{1/n}$, the branch with $\hat\Psi(0)=1$, exists and has
no zero. Put
\[
  \Psi_n(w)=w\,\hat\Psi(w^n)\qquad(|w|<R^{1/n}),\qquad\text{and}\qquad B(w)=\widetilde B(w^n)
\]
for a finite Blaschke product $\widetilde B$. This is the $n$-th root transform of~\cite[Rem.~8.6]{JatarNg2026b}, where its
admissibility condition is given in the open-disk setting. We record the closed-disk form in the notation of
Proposition~\ref{prop:criterion}.

\begin{lemma}[{\cite[Rem.~8.6]{JatarNg2026b}}]\label{lem:rt}
\textup{(a)} $\Psi_n$ satisfies \textup{(M1)} with radius $R^{1/n}>1$, and $\Psi_n(e^{2\pi i/n} w)=e^{2\pi i/n}\Psi_n(w)$.
\textup{(b)} $B$ is a finite Blaschke product of degree $n\deg\widetilde B$, and $B(0)=\widetilde B(0)$.
\textup{(c)} $(\Psi_n,B)$ is a Blaschke model if and only if $\widetilde\gamma:=1+n\,\sigma_{\widetilde B}\,v_\Psi$ has no zero on the circle
and $\operatorname{wind}(\widetilde\gamma)=-\deg\widetilde B$.
\end{lemma}

\begin{proof}
(a) $\Psi_n(e^{2\pi i/n} w)=e^{2\pi i/n}\Psi_n(w)$ and $\Psi_n^n=\Psi(w^n)$. If $\Psi_n(w_1)=\Psi_n(w_2)$, then $\Psi(w_1^n)=\Psi(w_2^n)$, so
$w_1^n=w_2^n$ and $w_2=e^{2\pi ij/n}w_1$; then $\Psi_n(w_1)=e^{2\pi ij/n}\Psi_n(w_1)$, so $e^{2\pi ij/n}=1$ or $\Psi_n(w_1)=0$, that is $w_1=0=w_2$.
Also $\Psi_n'(0)=\hat\Psi(0)=1$.
(b) For a zero $b\neq0$ of $\widetilde B$ and $\beta^n=b$: $\prod_{j<n}(w-e^{2\pi ij/n}\beta)=w^n-b$ and
$\prod_{j<n}(1-\overline{e^{2\pi ij/n}\beta}\,w)=1-\bar b\,w^n$; for $b=0$ the factor becomes $w^n$.
(c) The logarithmic derivative of $\Psi_n^n=\Psi(w^n)$ gives $v_{\Psi_n}(w)=v_\Psi(w^n)$, and
$\sigma_B(w)=n\,\sigma_{\widetilde B}(w^n)$. Hence $\gamma=1+\sigma_Bv_{\Psi_n}=\widetilde\gamma(w^n)$, which vanishes on the circle
if and only if $\widetilde\gamma$ does, and $\operatorname{wind}(\gamma)=n\operatorname{wind}(\widetilde\gamma)$. By
Proposition~\ref{prop:criterion}, (M3) means $\operatorname{wind}(\gamma)=-\deg B=-n\deg\widetilde B$.
\end{proof}

In the open-disk form of~\cite[Rem.~8.6]{JatarNg2026b} the zeros of $\widetilde B$ must also be simple. In (c) no such condition is
needed: a multiple zero of $\widetilde B$ is a zero of $(\Psi_nB)'$ in $\mathbb D$, and the winding count of
Proposition~\ref{prop:criterion} includes it.

\subsection{Every symmetric pair is a root transform}

Jatar and Ng note this correspondence for polynomials of the form $w\,p(w^n)$~\cite[Rem.~8.6]{JatarNg2026b}. We need it at the level
of pairs, where the hypothesis $B(0)\neq0$ enters.

\begin{theorem}\label{thm:rtconverse}
Let $(W,B)$ be an $n$-fold symmetric pair with $B(0)\neq0$. Then $W=\Psi_n$ and $B=\widetilde B(w^n)$ for some $\Psi$ as above
(with radius $R^n$) and some finite Blaschke product $\widetilde B$.
\end{theorem}

\begin{proof}
Let $W$ be univalent on $\{|w|<R\}$. By the identity theorem $W(e^{2\pi i/n} w)=e^{2\pi i/n}W(w)$ there, so $W^n$ is invariant under
$w\mapsto e^{2\pi i/n} w$ and its Taylor series contains only the powers $w^{nm}$: $W^n=\Psi(w^n)$ with $\Psi$ holomorphic on
$\{|u|<R^n\}$ and $\Psi(u)=u+\cdots$. $\Psi$ is injective: if $\Psi(u_1)=\Psi(u_2)$, choose $w_i^n=u_i$; then
$W(w_1)^n=W(w_2)^n$, so $W(w_1)=e^{2\pi ij/n}W(w_2)=W(e^{2\pi ij/n}w_2)$, hence $w_1=e^{2\pi ij/n}w_2$ and $u_1=u_2$. Now
$\Psi_n^n=W^n$, and $\Psi_n$, $W$ have a simple zero at $0$ with derivative $1$ and no other zero, so $\Psi_n/W$ is
holomorphic and zero-free, with $n$-th power $1$ and value $1$ at $0$; it is the constant $1$.

Since $B(0)\neq0$, every orbit $\{e^{2\pi ij/n}\beta\}$ of a zero of $B$ has exactly $n$ points, all of the same multiplicity. Let
$\widetilde B$ have one zero $\beta^n$ per orbit, with that multiplicity. By (b) of Lemma~\ref{lem:rt}, $B$ and $\widetilde B(w^n)$ have
the same zeros with multiplicities, so their quotient is a unimodular constant, which we absorb into $\widetilde B$.
\end{proof}

The hypothesis $B(0)\neq0$ is needed: for $n=2$ the zero set $\{0\}$ of $B(w)=w$ is invariant, but $B$ is not of the form
$\widetilde B(w^2)$. It holds for every Blaschke model, since $(W B)'(0)=B(0)$.

\begin{corollary}\label{cor:rt}
For $\Psi$ as above and $t>0$ call a finite Blaschke product $\widetilde B$ \emph{$t$-allowed} for $\Psi$ if
$1+t\,\sigma_{\widetilde B}\,v_\Psi$ has no zero on the circle and winds $-\deg\widetilde B$ times, and let $\operatorname{gain}_t(\Psi)$ be the supremum
of $1/|\widetilde B(0)|$ over the $t$-allowed $\widetilde B$ $(\deg\widetilde B=0$ gives $\operatorname{gain}_t(\Psi)\ge1)$. Then for every integer
$n\ge1$:
\textup{(i)} $\operatorname{gain}_n(\Psi)\le K^*$;
\textup{(ii)} the supremum of the gains of $n$-fold symmetric Blaschke models equals $\sup_\Psi\operatorname{gain}_n(\Psi)$.
\end{corollary}

\begin{proof}
(i) By Lemma~\ref{lem:rt}(c) each $n$-allowed $\widetilde B$ gives the Blaschke model $(\Psi_n,\widetilde B(w^n))$ with the same gain;
apply Theorem~\ref{thm:BF}. (ii) A symmetric Blaschke model has $B(0)\neq0$, so by Theorem~\ref{thm:rtconverse} it is
$(\Psi_n,\widetilde B(w^n))$, and by Lemma~\ref{lem:rt}(c) its $\widetilde B$ is $n$-allowed for $\Psi$, with the same gain.
Conversely, for an $n$-allowed $\widetilde B$ the pair $(\Psi_n,\widetilde B(w^n))$ is a symmetric Blaschke model, since
$B(e^{2\pi i/n} w)=B(w)$.
\end{proof}

\begin{remark}\label{rem:rtpockets}
In the language of Section~\ref{sec:pockets}, the pockets of $\Psi_n$ are the $n$ preimages under $w\mapsto w^n$ of those of $\Psi$,
with the same depth and the same sign ($\theta\mapsto n\theta$ is increasing), and the condition of Lemma~\ref{lem:rt}(c) is
Theorem~\ref{thm:pocket} for $\Psi$ with $\hat\sigma=n\,\sigma_{\widetilde B}$. So a pocket of depth $x$ is on if and only if
$n\,x\,\sigma_{\widetilde B}>1$ there: for the quotient $\widetilde B$, symmetry by $2\pi/n$ acts as if every depth were multiplied by $n$. When Proposition~\ref{prop:guard} or
Lemma~\ref{lem:independence} is applied to the quotient, $\deg\widetilde B$ and $n$ times the Poisson kernels of the zeros of
$\widetilde B$ take the places of $\deg B$ and of the kernels.
\end{remark}

%% file: sections/sec7_permodel.tex
\section{Bounds for each Blaschke model, and extremal pairs}\label{sec:permodel}

We keep the notation of Section~\ref{sec:structure}: $(W,B)$ satisfies (M1) and (M2), $k\ge1$, $A$ is the zero \emph{set} of $B$,
the gain $K_0=1/|B(0)|$ and $r_{\rm in}=\operatorname{dist}(0,\partial\Omega)\ge1/4$. In this section we assume $(W B)'\neq0$ only on the
open disk; then $B(0)=(W B)'(0)\neq0$, so $0\notin A$. Hyperbolic densities $\lambda$ (of curvature $-4$), the punctured disk $\mathbb D^*$ and the function
$\hat c(r)=\ell/\sinh \ell$, $\ell=\log(1/r)$, are as in Theorem~\ref{thm:T1}(i) and its proof.

\subsection{The punctured Schwarz bound}

The following lemma carries out the suggestion of~\cite[Rem.~7.3]{JatarNg2026b} to use the hyperbolic metric of
$\mathbb D\setminus A$; compare~\cite{BeardonMindaNg2002}.

\begin{lemma}\label{lem:P}
$r_{\rm in}K_0\le\lambda_{\mathbb D}(0)/\lambda_{\mathbb D\setminus A}(0)\le\min_{a\in A}\hat c(|a|)<1$. Hence
\[
  K_0\ \le\ 4\,\frac{\lambda_{\mathbb D}(0)}{\lambda_{\mathbb D\setminus A}(0)}\ \le\ 4\min_{a\in A}\hat c(|a|)\ <\ 4 .
\]
\end{lemma}

\begin{proof}
Let $g:D(0,r_{\rm in})\to E_0$ be the inverse of Lemma~\ref{lem:branch} at $b=0$. $\Phi$ vanishes at every $W(a)$, $a\in A$, and
$W(a)\neq0$; as $\Phi$ is injective on $E_0$ and $\Phi(0)=0$, $E_0$ contains no $W(a)$. So $h(u):=W^{-1}(g(r_{\rm in}u))$ maps
$\mathbb D$ into $\mathbb D\setminus A$, with $h(0)=0$ and $|h'(0)|=r_{\rm in}/|B(0)|=r_{\rm in}K_0$. Schwarz--Pick for the
hyperbolic metrics gives $\lambda_{\mathbb D\setminus A}(0)\,|h'(0)|\le\lambda_{\mathbb D}(0)=1$. Since
$\mathbb D\setminus A\subset\mathbb D\setminus\{a\}$, $\lambda_{\mathbb D\setminus A}\ge\lambda_{\mathbb D\setminus\{a\}}$; by the proof of
Theorem~\ref{thm:T1}(i), $\lambda_{\mathbb D\setminus\{a\}}(0)=1/\hat c(|a|)$, and $\hat c(|a|)=\ell/\sinh \ell<1$ with $\ell=\log(1/|a|)$. Finally
$r_{\rm in}\ge1/4$.
\end{proof}

\begin{corollary}\label{cor:P}
\textup{(a)} $\hat c$ increases on $(0,1)$, and $r\,\hat c(r)$ increases from $0$ to $1$; let $\rho_*=0.31088522\ldots$ be the root of
$8r^2\log(1/r)=1-r^2$, i.e.\ of $r\,\hat c(r)=1/4$.

\textup{(b)} \emph{Every zero:} $\min_{a\in A}|a|\ge\rho_*$.

\textup{(c)} \emph{Near $4$:} if $K_0\ge4-\delta$, then every zero satisfies $1-|a|\le\sqrt{3\delta/2}$.
\end{corollary}

\begin{proof}
(a) $\frac d{d\ell}\frac \ell{\sinh \ell}=(\sinh \ell-\ell\cosh \ell)/\sinh^2\ell<0$ and $\ell=\log(1/r)$ decreases in $r$, so $\hat c$ increases. Also
$r\,\hat c(r)=u(r^2)$ with $u(q)=q\log(1/q)/(1-q)$, and $u'(q)=(q-1-\log q)/(1-q)^2>0$, $u(0+)=0$, $u(1-)=1$.
(b) $K_0\ge1/|a|$ for every zero (each factor $1/|a_j|\ge1$) and $K_0\le4\hat c(|a|)$ give $|a|\,\hat c(|a|)\ge1/4$, i.e.\
$|a|\ge\rho_*$.
(c) Put $|a|=1-\epsilon$. Then $1-r^2-2r\log(1/r)=\sum_{n\ge3}2\epsilon^n/(n(n-1))\ge\epsilon^3/3$ and $1-r^2\le2\epsilon$, so
$1-\hat c(1-\epsilon)\ge\epsilon^2/6$. From $4-\delta\le K_0\le4\hat c(|a|)$ we get $1-\hat c(|a|)\le\delta/4$, so $\epsilon^2\le3\delta/2$.
\end{proof}

Lemma~\ref{lem:P} bounds each Blaschke model below $4$; it does not exclude $K^*=4$, since the
zeros may approach the circle along a sequence, and (c) gives a rate at which they must. Indeed $K^*=4$~\cite{GoelK4}.

\begin{remark}
The bounds of~\cite[Thm.~7.1]{JatarNg2026b} are stronger than (b) and (c): there $B(0)\ge(1+|a|)^2/(16|a|)$ for every
zero $a$, so every zero has $|a|\ge1/3$, and $K_0\ge4-\delta$ forces $(1-|a|)^2\le4|a|\delta/(4-\delta)$. Corollary~\ref{cor:FH} and
Theorem~\ref{thm:DEG} need only (b) and (c); the constants of Theorem~\ref{thm:DEG} are computed from (c).
\end{remark}

\begin{lemma}[Smale at every zero]\label{lem:Z}
Every zero $a$ of $B$ is simple, and
\[
  |W(a)|\prod_{b\in A\setminus\{a\}}|B_b(a)|\ \ge\ r_{\rm in}\,(1-|a|^2)\,\lambda_X(a)\ \ge\ r_{\rm in},\qquad
  X:=\mathbb D\setminus(\{0\}\cup(A\setminus\{a\}));
\]
equivalently $\sum_{b\neq a}g_{\mathbb D}(a,b)\le\log(|W(a)|/r_{\rm in})$. Moreover $|W(a)|\ge r_{\rm in}/\hat c(|a|)>r_{\rm in}$.
\end{lemma}

\begin{proof}
$(W B)'(a)=W(a)B'(a)\neq0$, as $(W B)'\neq0$ on $\mathbb D$, so $B'(a)\neq0$ and $W(a)\neq0$. Let $g_a:D(0,r_{\rm in})\to E_{W(a)}$ be the inverse of
Lemma~\ref{lem:branch} at $b=W(a)$, and $f:=W^{-1}\circ g_a$. Then $f(0)=a$ and
$f'(0)=1/(W'(a)\Phi'(W(a)))=1/(W(a)B'(a))$. $E_{W(a)}$ contains no other zero of $\Phi$, so $f$ maps $D(0,r_{\rm in})$ into $X$,
and Schwarz--Pick gives $r_{\rm in}\lambda_X(a)\le1/|f'(0)|=|W(a)||B'(a)|$. Now $(1-|a|^2)|B'(a)|=\prod_{b\neq a}|B_b(a)|$, and
$(1-|a|^2)\lambda_X(a)\ge1$ as $X\subset\mathbb D$. For the last claim use $X\subset\mathbb D^*$: $\lambda_X(a)\ge\lambda_{\mathbb
D^*}(a)=1/(2|a|\log(1/|a|))$, together with $|B'(a)|\le1/(1-|a|^2)$ (Schwarz--Pick for $B$, $B(a)=0$).
\end{proof}

\subsection{Any domain pair}

\begin{proposition}\label{prop:anypair}
Let $(\Omega,\Phi)$ be a domain pair with $\mu=\mu(\Omega,\Phi)>0$, $r_{\rm in}=\operatorname{dist}(0,\partial\Omega)$, and let $Z_\Phi$ be the
\textup{(}finite\textup{)} set of zeros of $\Phi$ in $\Omega$ other than $0$. Then $\mu\,r_{\rm in}\le1/\lambda_{\Omega\setminus {Z_\Phi}}(0)$.
\end{proposition}

\begin{proof}
$Z_\Phi$ is finite, since $\Phi\not\equiv0$ has isolated zeros in the compact set $\overline\Omega$. On $\partial\Omega$,
$|\Phi(z)|\ge\mu|z|\ge\rho:=\mu r_{\rm in}$. The proof of Lemma~\ref{lem:branch}, with $r_{\rm in}$ replaced by $\rho$ and its boundary case replaced by the continuity of
$\Phi$ on $\overline\Omega$ (a limit point $z\in\partial\Omega$ of points of $E$ has $|\Phi(z)|\ge\mu|z|\ge\rho$), gives a component $E$
of $\{z\in\Omega:|\Phi(z)|<\rho\}$ containing $0$ and an inverse $g:D(0,\rho)\to E$ with $g(0)=0$, $g'(0)=1/\Phi'(0)=1$; $E$ misses $Z_\Phi$
because $\Phi$ is injective on $E$. Schwarz--Pick: $\lambda_{\Omega\setminus {Z_\Phi}}(0)\le\lambda_{D(0,\rho)}(0)=1/\rho$.
\end{proof}

\begin{corollary}\label{cor:simplyconnected}
$\mu(\Omega,\Phi)<4$ for every domain pair with $\Omega$ simply connected.
\end{corollary}

\begin{proof}
Let $W:\mathbb D\to\Omega$ be the Riemann map with $W(0)=0$ and $W'(0)=r(\Omega,0)>0$. By conformal invariance
$\lambda_{\Omega\setminus {Z_\Phi}}(0)=\lambda_{\mathbb D\setminus W^{-1}(Z_\Phi)}(0)/r(\Omega,0)$, so Proposition~\ref{prop:anypair} gives
\[
  \mu\ \le\ \frac{r(\Omega,0)}{r_{\rm in}}\cdot\frac{\lambda_{\mathbb D}(0)}{\lambda_{\mathbb D\setminus W^{-1}(Z_\Phi)}(0)},
\]
and $r(\Omega,0)\le4r_{\rm in}$ by Koebe's theorem. If $\mu\le1$ there is nothing to prove. If $\mu>1$, then $Z_\Phi\neq\emptyset$ by
Remark~\ref{rem:zeros}, and $\lambda_{\mathbb D\setminus W^{-1}(Z_\Phi)}(0)\ge1/\hat c(|a|)>1$ for any $a\in W^{-1}(Z_\Phi)$ (proof of
Lemma~\ref{lem:P}); so $\mu<4$.
\end{proof}

For Blaschke models ($r(\Omega,0)=1$, $Z_\Phi=W(A)$, and $\mu=K_0$ after $\Phi\mapsto \Phi/B(0)$) Proposition~\ref{prop:anypair} is
Lemma~\ref{lem:P}.

%% file: sections/sec7_FH_insert.tex
\subsection{Removing a disk around each zero}\label{sec:FH}

Lemma~\ref{lem:P} uses only that the image of the inverse branch of Lemma~\ref{lem:branch} at $0$, pulled back to the disk by $W^{-1}$, misses
the points of $A$. In fact it misses the whole pulled-back image of the branch at each zero, and that image contains a disk of explicit radius.

\begin{lemma}\label{lem:FH}
For every zero $a$ of $B$, with $r=|a|$ and
\[
  s(r):=r_{\rm in}\,\frac{(1-r^2)(1-r)^2}{4r},
\]
one has $s(r)<r$ and
\[
  r_{\rm in}K_0\ \le\ \frac1{\lambda_{\mathbb D_a}(0)},\qquad \mathbb D_a:=\mathbb D\setminus\overline{D(a,s(r))}.
\]
\end{lemma}

\begin{proof}
For $b\in\{0,W(a)\}$ let $g_b:D(0,r_{\rm in})\to E_b$ be the inverse of Lemma~\ref{lem:branch}, and put
$h_b(u)=W^{-1}(g_b(r_{\rm in}u))$. The maps $h_0$ and $h_{W(a)}$ are univalent on $\mathbb D$, and their images are disjoint open
subsets of $\mathbb D$, since $E_0\cap E_{W(a)}=\emptyset$. As in the proof of Lemma~\ref{lem:Z}, $h_{W(a)}(0)=a$ and
$|h_{W(a)}'(0)|=r_{\rm in}/|W(a)B'(a)|$. Since $B(a)=0$, the Schwarz--Pick lemma gives $|B'(a)|\le1/(1-r^2)$, and the growth
theorem for $W\in\mathcal S$ gives $|W(a)|\le r/(1-r)^2$. Hence $|h_{W(a)}'(0)|\ge4s(r)$, and by Koebe's one-quarter theorem
$h_{W(a)}(\mathbb D)$ contains the open disk $D(a,s(r))$. The open set $h_0(\mathbb D)$ misses $h_{W(a)}(\mathbb D)$, so it misses
$D(a,s(r))$ and therefore also its closure. So $h_0$ maps $\mathbb D$ into $\mathbb D_a$; in particular $0=h_0(0)$ is not in the closed disk,
that is $s(r)<r$. Finally $h_0(0)=0$ and $|h_0'(0)|=r_{\rm in}/|B(0)|=r_{\rm in}K_0$ (proof of Lemma~\ref{lem:P}), and the
Schwarz--Pick lemma for the hyperbolic metrics gives $\lambda_{\mathbb D_a}(0)\,r_{\rm in}K_0\le\lambda_{\mathbb D}(0)=1$.
\end{proof}

The density $\lambda_{\mathbb D_a}(0)$ is explicit. Rotate so that $a=r>0$, put $x_1=r-s$, $x_2=r+s$ with $s=s(r)$, and
\[
  p=\frac{1+x_1x_2-\sqrt{(1+x_1x_2)^2-(x_1+x_2)^2}}{x_1+x_2},\qquad q=\frac{x_2-p}{1-px_2}.
\]
The M\"obius map $w\mapsto(w-p)/(1-pw)$ sends $\partial\mathbb D$ to itself and the circle $|w-r|=s$ to $|z|=q$, so
$\lambda_{\mathbb D_a}(0)=(1-p^2)\,\lambda_{A_q}(p)$, where $A_q=\{q<|z|<1\}$ has the density
\[
  \lambda_{A_q}(t)=\frac{\pi}{2t\log(1/q)\sin\bigl(\pi\log(1/t)/\log(1/q)\bigr)} .
\]
Since $s(r)$ is proportional to $r_{\rm in}$ and a larger disk removed gives a larger density, the bound $1/(r_{\rm in}\lambda_{\mathbb D_a}(0))$ of
Lemma~\ref{lem:FH} is largest at $r_{\rm in}=1/4$; we write $\operatorname{bd}(r)$ for its value there. Every Blaschke model satisfies
$K_0\le\operatorname{bd}(|a|)$ for each of its zeros $a$.

\begin{corollary}\label{cor:FH}
Every zero $a$ of $B$ satisfies $|a|>1/2.7051=0.369672\ldots$.
\end{corollary}

\begin{proof}
$K_0\ge1/|a|$, since every factor $1/|a_j|$ of $K_0$ is at least $1$, and $|a|\ge\rho_*=0.31088\ldots$ by Corollary~\ref{cor:P}(b). On the
interval $0.3108\le r\le1/2.7051$ the function $\operatorname{bd}$ is at most $2.7050891<2.7051\le1/r$, so no zero has its modulus
there. The bound on $\operatorname{bd}$ is a ball-arithmetic computation~\cite{Johansson2017} at $200$ bits: the interval is cut into
$11$ pieces, and on a piece $[r_-,r_+]$ the closed disk about the midpoint of radius $s(r_+)-(r_+-r_-)/2$ lies inside
$\overline{D(r,s(r))}$ for every $r$ in the piece, since $s$ is decreasing ($(1-r^2)(1-r)^2$ decreases and $4r$ increases); a smaller
disk removed gives a smaller density, so the
value of $1/(r_{\rm in}\lambda)$ at that one disk bounds $\operatorname{bd}$ on the piece.
\end{proof}

Corollary~\ref{cor:FH} improves the bound $|a|\ge1/3$ that~\cite[Thm.~7.1]{JatarNg2026b} gives for every zero. For $\deg B=1$,
Theorem~\ref{thm:B1upper} gives $|a|>0.84904$.

%% file: sections/sec7_ES_insert.tex
\subsection{Pairs that are univalent past the circle are not extremal}\label{sec:ES}

From here on we write $F$ for $WB$; so $F=\Phi\circ W$, with $\Phi(z)=zB(W^{-1}(z))$ on $W(\mathbb D)$ as in
Section~\ref{sec:structure}. Recall that, for $d\ge0$, $\mathcal B_d$ is the supremum of $1/B(0)$ over the pairs $(W,B)$ with $W\in\mathcal S$, $B$ a finite Blaschke product of
degree at most $d$ with $B(0)>0$, and $(WB)'\neq0$ on $\mathbb D$; by~\cite[Thm.~8.9]{JatarNg2026b} each $\mathcal B_d$ is attained. The
zeros of such a $B$ are simple and non-zero, since a multiple zero, or a zero at $0$, would be a zero of $(WB)'$ in $\mathbb D$.

\begin{lemma}\label{lem:ES}
Let $(W,B)$ be as above with $\deg B=k\ge1$, and assume that $W$ extends to a univalent function on a neighbourhood of the closed
disk. Then for every small $\delta>0$ there is a pair $(W_\delta,B_\delta)$ of the same kind, with $\deg B_\delta=k$,
$B_\delta(0)=(1-\delta)B(0)$ and $W_\delta$ again univalent on a neighbourhood of the closed disk. In particular $1/B(0)<\mathcal B_k$.
\end{lemma}

\begin{proof}
Let $W$ be univalent on an open set $U\supset\overline{\mathbb D}$, put $F=WB$, and let $B_\delta$ be $B$ with one zero $a_1$ replaced by
$(1-\delta)a_1$; the normalising constant depends on $\arg a_1$ only, so $B_\delta(0)=(1-\delta)B(0)$. Since $F'(0)=B(0)\neq0$, $F'$ has
finitely many zeros $w_1,\dots,w_p$ on the circle, of orders $m_1,\dots,m_p$, and none in $\mathbb D$. Fix a compact neighbourhood $U_1\subset U$
of the closed disk, free of the poles of $B$ and $B_\delta$, on which the $w_i$ are the only zeros of $F'$. Let $\upsilon_\delta$ be the
polynomial of degree at most $1+\sum_i(m_i+1)$ with $\upsilon_\delta(0)=\upsilon_\delta'(0)=0$, $\upsilon_\delta(w_i)=0$ and
\[
  (\upsilon_\delta B_\delta)^{(j)}(w_i)=-\bigl(W(B_\delta-B)/\delta\bigr)^{(j)}(w_i)\qquad(1\le j\le m_i,\ 1\le i\le p).
\]
By Leibniz's rule these conditions form a triangular system for the jet of $\upsilon_\delta$ at $w_i$ with diagonal $B_\delta(w_i)$, of
modulus $1$; so $\upsilon_\delta$ exists, depends linearly on the data, and, as $(B_\delta-B)/\delta$ is bounded with its derivatives on
$U_1$ uniformly in $\delta$, it is bounded with its derivatives on $U_1$ uniformly in $\delta$. Put $W_\delta=W+\delta\upsilon_\delta$ and
$F_\delta=W_\delta B_\delta$. Then $F_\delta'-F'=\delta {\mathcal E}_\delta$, where $\mathcal E_\delta$ is the derivative of $W(B_\delta-B)/\delta+\upsilon_\delta
B_\delta$; it vanishes to order at least $m_i$ at each $w_i$ and is bounded on $U_1$ uniformly in $\delta$. Hence $\mathcal E_\delta/F'$ is
holomorphic near the closed disk and, by the maximum principle on small fixed circles about the $w_i$ together with a positive lower
bound for $|F'|$ elsewhere on $\overline{\mathbb D}$, bounded there by some $C_1$ independent of $\delta$. So
$F_\delta'=F'(1+\delta {\mathcal E}_\delta/F')$ has no zero in $\mathbb D$ once $\delta {C_1}<1$. Finally $W_\delta(0)=0$, $W_\delta'(0)=1$, and
$W_\delta$ is injective on a closed disk $E$ of radius $R>1$ inside $U_1$ for small $\delta$. Indeed, let $|W'|\ge c_W>0$ on $E$, let $C_2$
and $C_3$ bound $|\upsilon_\delta'|$ and $|\upsilon_\delta|$ on $E$ uniformly in $\delta$, and choose $\eta>0$ with $|W'(\zeta)-W'(\zeta')|<c_W/2$
whenever $\zeta,\zeta'\in E$ and $|\zeta-\zeta'|<\eta$. Let $w\neq w'$ in $E$. If $|w-w'|<\eta$, integration along the segment from $w'$
to $w$ gives $|W(w)-W(w')|\ge(c_W/2)|w-w'|>\delta {C_2}|w-w'|\ge\delta|\upsilon_\delta(w)-\upsilon_\delta(w')|$ once $\delta {C_2}<c_W/2$. If
$|w-w'|\ge\eta$, then $|W(w)-W(w')|\ge c(\eta)$ for some $c(\eta)>0$, since $W$ is injective on the compact set $E$, while
$\delta|\upsilon_\delta(w)-\upsilon_\delta(w')|\le2\delta {C_3}<c(\eta)$ for small $\delta$. In both cases $W_\delta(w)\neq W_\delta(w')$.
\end{proof}

If $F'\neq0$ on the closed disk, no repair is needed ($\upsilon_\delta=0$); the content of Lemma~\ref{lem:ES} is the repair at the
zeros of $F'$ on the circle.

\begin{corollary}\label{cor:ES}
Let $d\ge1$. If $(W,B)$ attains $\mathcal B_d$, then $W$ does not extend to a univalent function on any neighbourhood of the closed
disk. In particular no pair attaining $\mathcal B_d$ is a Blaschke model.
\end{corollary}

\begin{proof}
$\mathcal B_d\ge\mathcal B_1>1$~\cite[Thm.~6.1]{JatarNg2026b}, so $k=\deg B\ge1$, and $\mathcal B_k\le\mathcal B_d$. Lemma~\ref{lem:ES} would give
$\mathcal B_d=1/B(0)<\mathcal B_k\le\mathcal B_d$.
\end{proof}

Lemma~\ref{lem:ES} gives no explicit lower bound for $\mathcal B_k-1/B(0)$. Corollary~\ref{cor:ES} settles the point left open in~\cite[Rem.~8.11]{JatarNg2026b} (no extremal pair is regular), and shows that for $d\ge1$ the hypothesis of the last
sentence of~\cite[Prop.~8.8]{JatarNg2026b} (a regular pair attaining $\mathcal B_d$) is never met.

\begin{lemma}[{Schur--Cohn~\cite{Marden}; compare~\cite[Lemma~6.4]{JatarNg2026b}}]\label{lem:SC}
Let $p(w)=e_0+\dots+e_nw^n$ with $n\ge1$ ($e_n$ may vanish), $p^*(w)=w^n\overline{p(1/\bar w)}$ and $\mathcal Rp=\bar e_0\,p-e_n\,p^*$, a
polynomial of formal degree $n-1$ with constant term $|e_0|^2-|e_n|^2$. If $|e_0|>|e_n|$, then $p$ and $\mathcal Rp$ have the same zeros on the
circle, and if $p$ has none there, the same number of zeros in $\mathbb D$. Consequently, if $p_0=p$, $p_j=\mathcal Rp_{j-1}$ and the constant
terms $\delta_j$ of $p_j$ ($1\le j\le n$) are all positive, then $p$ has no zero in the closed disk.
\end{lemma}

\begin{proof}
On the circle $|p^*|=|p|$. If $p(w)=0$ there, then $\mathcal Rp(w)=0$; if $\mathcal Rp(w)=0$, then $|e_0||p(w)|=|e_n||p(w)|$, so $p(w)=0$. If $p$ has no
zero on the circle, then $|e_np^*|<|\bar e_0p|$ there, and Rouch\'e's theorem applies. For the last claim go back from the non-zero
constant $p_n=\delta_n$.
\end{proof}

Corollary~\ref{cor:ES2}, in Section~\ref{sec:onezero}, applies Lemma~\ref{lem:SC} to the two degree-one pairs
of~\cite[Thm.~6.1, Rem.~6.7]{JatarNg2026b}: their maps $W$ are univalent on a neighbourhood of the closed disk, so these
pairs are not extremal.

%% file: sections/sec7_THMS_insert.tex
\subsection{Pairs that are holomorphic past the circle are not extremal}\label{sec:THMS}

Lemma~\ref{lem:ES} needs $W$ univalent past the circle. Here $W$ need only be holomorphic past the circle: it may touch itself on the
circle or have critical points there. Let $\mathbb T=\partial\mathbb D$. For $W\in\mathcal S$ holomorphic on an open set
$U\supset\overline{\mathbb D}$ put
\[
  \mathrm{Crit}=\{\zeta\in\mathbb T:W'(\zeta)=0\},\qquad
  \mathrm{Cont}=\{\zeta\in\mathbb T:W(\zeta)=W(\zeta')\text{ for some }\zeta'\in\mathbb T\setminus\{\zeta\}\}.
\]
We call $\zeta'$ a \emph{partner} of $\zeta$, and $\{\zeta,\zeta'\}$ a \emph{contact pair}\label{term:crit}.
$W$ is univalent on a neighbourhood of the closed disk if and only if $\mathrm{Crit}\cup\mathrm{Cont}$ is empty (by compactness and
part~(a) of the next lemma); that is the case of Lemma~\ref{lem:ES}.

\begin{lemma}\label{lem:D}
Let $W\in\mathcal S$ be holomorphic on an open set $U\supset\overline{\mathbb D}$.
\begin{enumerate}
\item[(a)] $W(\mathbb T)\cap W(\mathbb D)=\emptyset$.
\item[(b)] Every $\zeta\in\mathrm{Crit}$ is a simple zero of $W'$, and $W(\zeta')\ne W(\zeta)$ for $\zeta'\in\mathbb T\setminus\{\zeta\}$.
\item[(c)] Every $\zeta\in\mathrm{Cont}$ has exactly one partner $\zeta'$, and $W'(\zeta)\ne0\ne W'(\zeta')$.
\item[(d)] $\mathrm{Crit}$ and $\mathrm{Cont}$ are finite.
\item[(e)] Each $c\in\mathrm{Crit}$ has a \emph{partner map} $\beta$: a holomorphic involution of a neighbourhood of $c$ with
$\beta(c)=c$ such that, for $w\ne w'$ near $c$, $W(w)=W(w')$ if and only if $w'=\beta(w)$. Each contact pair
$\{\zeta_1,\zeta_2\}$ has a partner map $\tau$: a conformal map of a neighbourhood of $\zeta_1$ onto one of $\zeta_2$ with
$\tau(\zeta_1)=\zeta_2$ and $W\circ\tau=W$. The \emph{gap functions} $\operatorname{gap}(s)=\log|\beta(ce^{is})|$ and
$\operatorname{gap}(s)=\log|\tau(\zeta_1e^{is})|$ are real-analytic near $0$, with $\operatorname{gap}(0)=0$ and
$\operatorname{gap}(s)\ge c_{\mathrm{gap}}s^{2j}$ near $0$ for some $c_{\mathrm{gap}}>0$ and an integer $j\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $W(\zeta)=W(w_0)$ with $\zeta\in\mathbb T$, $w_0\in\mathbb D$, take a disk $\Delta_0$ about $w_0$ with closure in $\mathbb D$, not
containing $\zeta$ in its closure. $W(\Delta_0)$ is a neighbourhood of $W(w_0)$, so points $w\in\mathbb D\setminus\overline{\Delta_0}$ near
$\zeta$ have $W(w)=W(\tilde w)$ with $\tilde w\in\Delta_0$, $\tilde w\ne w$, against injectivity on $\mathbb D$.

(b), (c) Near $\zeta\in\mathbb T$ with $W'(\zeta)\neq0$, $W(\mathbb D\cap\Delta)$ contains a sector at $W(\zeta)$ of opening
$\pi-\varepsilon$ for small disks $\Delta$ about $\zeta$. If $W-W(\zeta)$ has a zero of order $q+1$ at $\zeta$, write $W-W(\zeta)=\hat x^{q+1}$ with $\hat x$ conformal at $\zeta$,
$\hat x(\zeta)=0$; $\hat x(\mathbb D\cap\Delta)$ contains a sector at $0$ of opening $\pi-\varepsilon$, and $u\mapsto u^{q+1}$ is not
injective on a sector of opening larger than $2\pi/(q+1)$; so $q\le1$. For $q=1$, $W(\mathbb D\cap\Delta)$ contains a sector of opening
$2\pi-2\varepsilon$. The sets $W(\mathbb D\cap\Delta)$ for disjoint small disks $\Delta$ about the preimages of one value are disjoint.
Two sectors of opening $\pi-\varepsilon$ fit at one vertex, three do not, and none fits beside one of opening $2\pi-2\varepsilon$.

(d), (e) \emph{Local maps.} At $c\in\mathrm{Crit}$ write $W=W(c)+\hat x^2$ with $\hat x$ conformal near $c$, $\hat x(c)=0$; then
$\beta=\hat x^{-1}(-\hat x)$ is a holomorphic involution near $c$ with $\beta(c)=c$, $\beta'(c)=-1$, and for $w\ne w'$ near $c$,
$W(w)=W(w')$ if and only if $w'=\beta(w)$. At a pair $\{\zeta_1,\zeta_2\}$ of $\mathrm{Cont}$ let
$\tau=(W|_{\Delta_2})^{-1}\circ W$ near $\zeta_1$, where $W$ is conformal on disjoint disks $\Delta_1,\Delta_2$ about $\zeta_1,\zeta_2$;
$\tau(\zeta_1)=\zeta_2$. Since $W$ is injective on $\mathbb D$, $|\beta|\ge1$ (resp. $|\tau|\ge1$) on $\overline{\mathbb D}$ near $c$
(resp. $\zeta_1$), so $\operatorname{gap}(s)=\log|\beta(ce^{is})|$ (resp. $\log|\tau(\zeta_1e^{is})|$) is real-analytic near $0$, $\operatorname{gap}\ge0$, $\operatorname{gap}(0)=0$.

\emph{Reduction to arcs.} $\mathrm{Crit}$ is finite, as $W'\not\equiv0$. If some gap function vanishes identically near $0$, then $\beta$ or $\tau$ maps an arc
of $\mathbb T$ into $\mathbb T$, and $\mathrm{Cont}$ contains an arc. If $\mathrm{Cont}$ is infinite, contact pairs
$(\zeta_n,\zeta_n')$ accumulate at some $(\zeta^*,\zeta'^*)$ with $W(\zeta^*)=W(\zeta'^*)$. If $\zeta^*\ne\zeta'^*$ this is a contact pair
and $\zeta_n'=\tau(\zeta_n)$ eventually; if $\zeta^*=\zeta'^*$, then $\zeta^*\in\mathrm{Crit}$ (else $W$ is injective near $\zeta^*$) and
$\zeta_n'=\beta(\zeta_n)$. Either way the gap function has zeros $s_n\to0$, $s_n\ne0$, so it vanishes identically. It remains to show that $\mathrm{Cont}$ contains
no arc; then (d) holds, and (e) as well: a real-analytic function $\operatorname{gap}\ge0$ with
$\operatorname{gap}(0)=0$ that is not identically $0$ starts with a term of even order $2j$ and positive coefficient.

\emph{No arc.} Suppose the interior $O$ of $\mathrm{Cont}$ in $\mathbb T$ is not empty. (i) Every boundary point $\zeta_0$ of $O$ in
$\mathbb T$ is in $\mathrm{Crit}$ and is isolated in $\mathbb T\setminus O$: take $\zeta_n\in O$, $\zeta_n\to\zeta_0$, with partners
$\zeta_n'\to\zeta_0'$. If $\zeta_0'\neq\zeta_0$, then $\zeta_n'=\tau(\zeta_n)$, so $\operatorname{gap}\equiv0$ at $\zeta_0$ and an arc about $\zeta_0$ lies in
$\mathrm{Cont}$, against $\zeta_0\notin O$. So $\zeta_0'=\zeta_0$, and $\zeta_0\in\mathrm{Crit}$ (else $W$ is injective near $\zeta_0$), $\zeta_n'=\beta(\zeta_n)$, $\operatorname{gap}\equiv0$ at $\zeta_0$, and a
punctured arc about $\zeta_0$ lies in $\mathrm{Cont}$, hence in $O$. Call such points tips; they lie in the finite set $\mathrm{Crit}$. (ii) $\mathbb T\setminus O$ consists of tips: otherwise a component arc of the non-empty open set
$\mathbb T\setminus\overline O\ne\mathbb T$ has an endpoint; it is a boundary point of $O$, hence a tip with a punctured neighbourhood
in $O$, while it is a limit of points of that arc, which are not in $O$.
(iii) Let $X=\mathbb C\setminus\overline{W(\mathbb D)}$, a non-empty open set since $W(\mathbb D)$ is bounded. Its boundary lies in
$\overline{W(\mathbb D)}\setminus W(\mathbb D)\subset W(\mathbb T)$. Let $\zeta_1\in O$ with partner $\zeta_2$. The partners of points
of $O$ near $\zeta_1$ tend to $\zeta_2$ (their limits are partners of $\zeta_1$, by (c)), so they are $\tau$ of them, so $|\tau|=1$ on an arc of $\mathbb T$ about $\zeta_1$. Replace $\Delta_1$ by a smaller
neighbourhood of $\zeta_1$, invariant under $w\mapsto1/\bar w$, such that $|\tau|=1$ on the arc $\mathbb T\cap\Delta_1$. By the reflection
principle, $\tau(1/\bar w)=1/\overline{\tau(w)}$ on $\Delta_1$ (both sides are holomorphic there and agree on that arc). For
$w\in\mathbb D\cap\Delta_1$ we have $W(\tau(w))=W(w)$ and $\tau(w)\neq w$, so $\tau(w)\notin\mathbb D$ by injectivity and
$\tau(w)\notin\mathbb T$ by (a): $|\tau(w)|>1$. Hence $|\tau|<1$ on $\Delta_1\setminus\overline{\mathbb D}$, so $\tau$ maps
$\Delta_1\setminus\overline{\mathbb D}$ into $\mathbb D$, and, as $W\circ\tau=W$, $W(\Delta_1)\subset W(\mathbb D)\cup W(\mathbb T\cap\Delta_1)$. As $W(\mathbb T\cap\Delta_1)$ is an analytic arc, $W(\Delta_1)$ does not meet $X$, so $W(\zeta_1)$ is not on the boundary
of $X$. Hence the boundary of $X$ lies in the finite set $W(\mathbb T\setminus O)$. As $\mathbb C$ minus a finite set is connected and
$X\neq\emptyset$, $X$ is the complement of a finite set, which contradicts $W(\mathbb D)\cap X=\emptyset$.
\end{proof}

\begin{theorem}\label{thm:S}
Let $(W,B)$ be an admissible pair with $\deg B=k\ge1$, and assume that $W$ extends holomorphically to a neighbourhood of
the closed disk. Then for every small $\delta>0$ there is a pair $(W_\delta,B_\delta)$ of the same kind with $\deg B_\delta=k$,
$B_\delta(0)=(1-\delta)B(0)$, and $W_\delta$ univalent on a neighbourhood of the closed disk. In particular $1/B(0)<\mathcal B_k$.
\end{theorem}

\begin{corollary}\label{cor:S}
Let $d\ge1$. If $(W,B)$ attains $\mathcal B_d$, then $W$ does not extend holomorphically to any neighbourhood of the closed disk.
\end{corollary}

\begin{corollary}\label{cor:S2}
If $W$ is rational without poles on the closed disk, then $(W,B)$ attains $\mathcal B_d$ for no $d\ge1$. This applies to every pair
of~\cite[Lemma~6.2]{JatarNg2026b} and of its extension, Lemma~\ref{lem:kzero}: there $W=H(\varphi)/N_b$, with $H$ a polynomial and $b$, $\varphi$ and $N_b$ as recalled at the
start of Section~\ref{sec:onezero}, is a polynomial if $b=0$ and otherwise has the only
pole $-1/\bar b$. So it applies to all pairs of Section~\ref{sec:onezero} and to the pairs of Proposition~\ref{prop:KLC}.
\end{corollary}

The corollaries follow from Theorem~\ref{thm:S} as Corollary~\ref{cor:ES} follows from Lemma~\ref{lem:ES}.

\begin{proof}[Proof of Theorem~\ref{thm:S}]
Let $F=WB$, let $w_1,\dots,w_p$ be the zeros of $F'$ on $\mathbb T$, of orders $m_i$, and let $U_1$, $B_\delta$ be as in the proof of
Lemma~\ref{lem:ES}. By Lemma~\ref{lem:D} let $\mathrm{Crit}=\{c_1,\dots,c_q\}$ and let $\{\zeta_l,\zeta_l'\}$ ($1\le l\le r$) be the contact
pairs. At $c\in\mathrm{Crit}$, $F'(c)=W(c)B'(c)\ne0$, since $W(c)\ne0$ by Lemma~\ref{lem:D}(a) and $cB'(c)/B(c)>0$; so $0$, the $w_i$
and the $c_j$ are distinct, and the contact points are distinct from $0$, from the $c_j$ and from each other. A contact point may equal
some $w_i$; let $e$ be the number of such points. Fix pairwise disjoint small disks about the $c_j$ and the contact points.

The plan. We add to $W$ a small multiple $\delta\upsilon_\delta$ of a polynomial, chosen by Hermite interpolation so that, as in
Lemma~\ref{lem:ES}, $(W_\delta B_\delta)'$ has no zero in $\mathbb D$, and so that every defect moves outward: the zero of $W_\delta'$
near a point $c$ of $\mathrm{Crit}$ is $(1+\delta)c+O(\delta^2)$, and for a contact pair $(\zeta_1,\zeta_2)$ the point near $\zeta_2$
with the value $W_\delta(\zeta_1)$ is $(1+\delta)\zeta_2+O(\delta^2)$; both lie outside the closed disk. The step `Local injectivity'
then shows that $W_\delta$ is injective on the closed disk near each defect, and `Global injectivity' that it is univalent near the
closed disk.

\emph{The polynomial $\upsilon_\delta$.} Impose: $\upsilon(0)=\upsilon'(0)=0$; at each $w_i$ the conditions of Lemma~\ref{lem:ES} for the
derivatives of orders $1,\dots,m_i$ of $\upsilon B_\delta$, with $\upsilon(w_i)=0$ unless $w_i$ is a contact point; at each $c_j$,
$\upsilon(c_j)=0$ and $\upsilon'(c_j)=-c_jW''(c_j)$; at each pair, $\upsilon(\zeta_l')=0$ and $\upsilon(\zeta_l)=\zeta_l'W'(\zeta_l')$. The
conditions at $w_i$ only make $\mathcal E_\delta$ vanish to order $m_i$ at $w_i$, whatever $\upsilon(w_i)$ is, and given $\upsilon(w_i)$ they form a
triangular system for $\upsilon^{(1)}(w_i),\dots,\upsilon^{(m_i)}(w_i)$ with diagonal $B_\delta(w_i)$. So all conditions are Hermite
conditions at distinct nodes, $n_H$ in number, where $n_H=2+\sum_i(m_i+1)+2q+2r-e$, and we let $\upsilon_\delta$ be the unique interpolant of
degree at most $n_H-1$. Its data are bounded uniformly in $\delta$, so $\upsilon_\delta$ is bounded in every $C^m(U_1)$ uniformly in $\delta$.
Put $W_\delta=W+\delta\upsilon_\delta$, $F_\delta=W_\delta B_\delta$. As in Lemma~\ref{lem:ES}, $F_\delta'\neq0$ in $\mathbb D$ for small
$\delta$, $W_\delta(0)=0$ and $W_\delta'(0)=1$; it remains to show that $W_\delta$ is univalent near the closed disk. Below, $C$ is a
constant independent of $\delta$.

\emph{The defects (the points of $\mathrm{Crit}$ and the contact pairs) move apart.} At $c=c_j$, $W_\delta'$ has one zero $c_\delta=c-\delta\upsilon_\delta'(c)/W''(c)+O(\delta^2)
=(1+\delta)c+O(\delta^2)$ near $c$. Write $W_\delta=W_\delta(c_\delta)+\hat x_\delta^2$. As $W_\delta-W=\delta\upsilon_\delta$ with $\upsilon_\delta$ bounded in $C^m$, and
$c_\delta-c=O(\delta)$, the square-root coordinate $\hat x_\delta$ and its inverse move by $O(\delta)$ in $C^1$: $|\hat x_\delta-\hat x|_{C^1}\le C\delta$ on a fixed disk,
and $\beta_\delta=\hat x_\delta^{-1}(-\hat x_\delta)$ has $|\beta_\delta-\beta|_{C^1}\le C\delta$ and $|\beta_\delta''|\le C$ on a fixed smaller
disk; as $\beta_\delta(c_\delta)=c_\delta$ and $\beta_\delta'(c_\delta)=-1$, $\log|\beta_\delta(c)|=2\delta+O(\delta^2)$. At a pair
$(\zeta_1,\zeta_2)=(\zeta_l,\zeta_l')$, $\tau_\delta=(W_\delta|_{\Delta_2})^{-1}\circ W_\delta$ has $|\tau_\delta-\tau|_{C^1}\le C\delta$ (likewise: the local
inverse of $W_\delta$ near $\zeta_2$, where $W'\neq0$, moves by $O(\delta)$ in $C^1$) and
$\tau_\delta(\zeta_1)-\zeta_2=\delta(\upsilon_\delta(\zeta_1)-\upsilon_\delta(\zeta_2))/W'(\zeta_2)+O(\delta^2)=\delta\zeta_2+O(\delta^2)$, so
$\log|\tau_\delta(\zeta_1)|=\delta+O(\delta^2)$.

\emph{Local injectivity.} Near a point $c$ of $\mathrm{Crit}$, the only point $w'\ne w$ near $c$ with $W_\delta(w')=W_\delta(w)$ is
$\beta_\delta(w)$; near a contact pair $(\zeta_1,\zeta_2)$, the point near $\zeta_2$ with the value $W_\delta(w)$ of a point $w$
near $\zeta_1$ is $\tau_\delta(w)$. So it suffices to show that $|\beta_\delta|>1$ on the closed disk near $c$ and $|\tau_\delta|>1$
on the closed disk near $\zeta_1$: then these points lie outside the closed disk. Let $\phi=\beta$ at $\zeta_0=\zeta_0^*=c$, or $\phi=\tau$ at $\zeta_0=\zeta_1$, $\zeta_0^*=\zeta_2$, and
$G_\delta(\rho,s)=\log|\phi_\delta(\rho\zeta_0e^{is})|$ on the box $1-r_b\le\rho\le1$, $|s|\le r_b$, with $r_b$ fixed. At $\delta=0$,
$G(1,s)=\operatorname{gap}(s)\ge c_{\mathrm{gap}} s^{2j}$ by Lemma~\ref{lem:D}(e), and $\partial_\rho G(1,0)=\mathrm{Re}(\bar\zeta_0^*\phi'(\zeta_0)\zeta_0)=-\alpha_0<0$: for $\beta$, $\alpha_0=1$;
for $\tau$, the number $\bar\zeta_2\tau'(\zeta_1)\zeta_1$ is real since $\operatorname{gap}'(0)=0$, it is not positive since $|\tau|\ge1$ inside the disk and
$|\tau(\zeta_1)|=1$, and it is not $0$, since $\tau'(\zeta_1)=W'(\zeta_1)/W'(\zeta_2)\neq0$, so $\alpha_0=|\tau'(\zeta_1)|$. Hence $G(\rho,s)\ge c_{\mathrm{gap}} s^{2j}+(\alpha_0/2)(1-\rho)$ on the box for small
$r_b$. Since $|\nabla(G_\delta-G)|\le C\delta$, $G(1,0)=0$ and $G_\delta(1,0)\ge\varpi\delta-C\delta^2$, where $\varpi=2$ at a point of $\mathrm{Crit}$ and $\varpi=1$ at a contact pair (the separations computed above), we have
$G_\delta(\rho,s)\ge G_\delta(1,0)+G(\rho,s)-C\delta(|s|+1-\rho)$, so
\[
  G_\delta(\rho,s)\ \ge\ \bigl(c_{\mathrm{gap}} s^{2j}-C\delta|s|\bigr)+(\alpha_0/2-C\delta)(1-\rho)+\varpi\delta-C\delta^2
  \ \ge\ \varpi\delta-C'\delta^{2j/(2j-1)}-C\delta^2\ >\ 0
\]
for small $\delta$: the first bracket is at least its minimum over $s$, which is $-C'\delta^{2j/(2j-1)}$ with
$C'=(1-\frac1{2j})\,C\,(C/(2jc_{\mathrm{gap}}))^{1/(2j-1)}$, attained at $|s|^{2j-1}=C\delta/(2jc_{\mathrm{gap}})$; the second term is non-negative once
$C\delta\le\alpha_0/2$; and $2j/(2j-1)>1$. So $|\beta_\delta|>1$ (resp. $|\tau_\delta|>1$) on the closed disk near $c$ (resp. $\zeta_1$), including the points of
$\mathbb T$. If $w\ne w'$ in the closed disk near $c$ have $W_\delta(w)=W_\delta(w')$, then $w'=\beta_\delta(w)$ lies outside the closed
disk; likewise near a pair, with $\tau_\delta$. So $W_\delta$ is injective on the closed disk near each defect, and $W_\delta'\ne0$ there,
its only zero near $c$ being $c_\delta\notin\overline{\mathbb D}$. Near any other point of the closed disk $W'\ne0$, and $W_\delta$ is
injective on a fixed disk about it by the segment argument of Lemma~\ref{lem:ES}.

\emph{Global injectivity.} If $\delta_n\to0$ and $w_n\ne w_n'$ in the closed disk had $W_{\delta_n}(w_n)=W_{\delta_n}(w_n')$, a subsequence
converges to $(w^*,w'^*)$ with $W(w^*)=W(w'^*)$. If $w^*=w'^*$ the local injectivity is contradicted; otherwise both points lie on
$\mathbb T$ by Lemma~\ref{lem:D}(a), so they form a contact pair, and the local injectivity at that pair is contradicted. So for small
$\delta$, $W_\delta$ is injective on the closed disk with $W_\delta'\ne0$ there, hence univalent on a neighbourhood of it.
\end{proof}

If $W$ is rational, as in Corollary~\ref{cor:S2}, then $W(\mathbb D)$ is a bounded quadrature domain~\cite{AharonovShapiro1976}, and
Lemma~\ref{lem:D} also follows from the known structure of the boundaries of such domains (finitely many analytic arcs with finitely many
cusps and double points); compare Sakai~\cite{Sakai1991} and Gustafsson~\cite{Gustafsson1983}. Schiffer's
boundary variation \cite[Ch.~10]{Duren1983} shows that extremals of differentiable functionals on $\mathcal S$ map onto the plane minus
analytic arcs; it does not give Theorem~\ref{thm:S}, since the pairs here are not closed under Schiffer's variations, and the Hermite
repair of Lemma~\ref{lem:ES} is what keeps $(WB)'\neq0$ in $\mathbb D$.

\medskip\noindent\emph{Poles on the circle.} We now allow poles on the circle; then $W(\mathbb D)$ is unbounded, as for the Koebe
function. Let $W\in\mathcal S$ be meromorphic on an open set $U\supset\overline{\mathbb D}$; shrinking $U$, its poles in $U$ lie on
$\mathbb T$ and form a finite set $P$. Define $\mathrm{Crit}$ and $\mathrm{Cont}$ as above with $\mathbb T\setminus P$ in place of
$\mathbb T$. A \emph{slit plane}\label{term:slit} is a domain $\mathbb C\setminus\Gamma$ with $\Gamma$ a non-empty finite union of analytic arcs, closed in
$\mathbb C$.

\begin{lemma}\label{lem:poles}
The orders of the poles of $W$ add up to at most $2$, and $W(\mathbb T\setminus P)\cap W(\mathbb D)=\emptyset$.
\end{lemma}

\begin{proof}
Near a pole $p$ of order $m$, $V=1/W=\hat x^m$ with $\hat x$ conformal at $p$, $\hat x(p)=0$, and $V$ is injective on $\mathbb D\cap\Delta$. As in
Lemma~\ref{lem:D}(b), $\hat x(\mathbb D\cap\Delta)$ contains a sector at $0$ of opening $\pi-\varepsilon$, and $u\mapsto u^m$ is injective on it;
so $m(\pi-\varepsilon)\le2\pi$ and $m\le2$. Then $V(\mathbb D\cap\Delta_p)$ contains a sector of opening $m(\pi-\varepsilon)$. These sets are
disjoint for different poles, so $\sum_pm_p(\pi-\varepsilon)\le2\pi$ for every
$\varepsilon>0$. The second statement is proved as Lemma~\ref{lem:D}(a).
\end{proof}

At a double pole $p$ write $1/W=\hat x^2$ with $\hat x$ conformal, and put $\beta_\infty=\hat x^{-1}(-\hat x)$. At two simple poles $p_1,p_2$ put
$\tau_\infty=(V|_{\Delta_2})^{-1}\circ V$ near $p_1$, so $\tau_\infty(p_1)=p_2$. A lone simple pole has no partner, as $V$ is injective
near it. As in the proof of Lemma~\ref{lem:D}, $\operatorname{gap}_\infty(s)=\log|\beta_\infty(pe^{is})|$, resp. $\log|\tau_\infty(p_1e^{is})|$, is
real-analytic near $0$, $\operatorname{gap}_\infty\ge0$ and $\operatorname{gap}_\infty(0)=0$.

\begin{lemma}\label{lem:Dplus}
Either $\mathrm{Cont}$ is finite, and every gap function of Lemma~\ref{lem:D}\textup{(e)} (defined in the same way on $\mathbb T\setminus P$)
and every $\operatorname{gap}_\infty$ is at least $c_{\mathrm{gap}} s^{2j}$ near $0$, for some $c_{\mathrm{gap}}>0$ and $j\ge1$; or $W(\mathbb D)=\mathbb C\setminus\Gamma$ is a slit plane with
$\Gamma=W(\mathbb T\setminus P)$, all but finitely many points of $\Gamma$ have exactly two preimages in $\mathbb T\setminus P$, every
component of $\Gamma$ is unbounded, and $P$ consists of one double pole or of two simple poles.
\end{lemma}

\begin{proof}
The proof has two parts. First, if $\mathrm{Cont}$ is infinite, or some $\operatorname{gap}$ or $\operatorname{gap}_\infty$ vanishes identically, then
$\mathrm{Cont}$ contains an arc. Second, if $\mathrm{Cont}$ contains an arc, let $O$ be its interior: we show in turn that $\mathbb
T\setminus O$ is a finite set of tips, that $\Gamma=\mathbb C\setminus W(\mathbb D)$ equals $W(\mathbb T\setminus P)$, and that the
partner map pairs the arcs of $O$, so that all but finitely many points of $\Gamma$ have exactly two preimages and every component of
$\Gamma$ is unbounded.

Parts (b), (c) of Lemma~\ref{lem:D} and the local maps $\beta,\tau$ are local at finite values, so they hold on $\mathbb T\setminus P$.
$\mathrm{Crit}$ is finite, as $|W'|\to\infty$ at the poles, so the zeros of $W'$ on $\mathbb T\setminus P$ do not accumulate.
If $\mathrm{Cont}$ is infinite, or some $\operatorname{gap}$ or $\operatorname{gap}_\infty$ vanishes identically, then $\mathrm{Cont}$ contains an arc. For contact pairs
$(\zeta_n,\zeta_n')$ with bounded values this is the reduction in the proof of Lemma~\ref{lem:D}. If the values tend to $\infty$, both
points tend to poles: to one double pole, with $\zeta_n'=\beta_\infty(\zeta_n)$, or to the two simple poles, with
$\zeta_n'=\tau_\infty(\zeta_n)$ up to order (a lone simple pole is excluded, as $V$ is injective near it); then $\operatorname{gap}_\infty\equiv0$, and
$\beta_\infty$ or $\tau_\infty$ maps an arc of $\mathbb T$ into $\mathbb T$.

Let $O\ne\emptyset$ be the interior of $\mathrm{Cont}$ in $\mathbb T$. Every boundary point of $O$ is a tip, that is, isolated in
$\mathbb T\setminus O$: for a point not in $P$ as in Lemma~\ref{lem:D} (the limit partner has a finite value, so it is not a pole); at a
double pole, or at one of two simple poles, the partners of nearby points of $O$ tend to a pole, so $\operatorname{gap}_\infty\equiv0$ and a punctured arc
about the pole lies in $O$. A lone simple pole is not a boundary point of $O$, since a neighbourhood of it in $\mathbb T$ misses
$\mathrm{Cont}$. As in Lemma~\ref{lem:D}, $\mathbb T\setminus O$ consists of finitely many tips; in particular there is no lone simple pole.
With $X=\mathbb C\setminus\overline{W(\mathbb D)}$, the proof of Lemma~\ref{lem:D} shows that the boundary of $X$ lies in the finite set
$W(\text{tips}\setminus P)$ (the step (iii) is local at a finite value), so $X=\emptyset$: a non-empty open set with finite boundary is
the complement of a finite set, and it would meet $W(\mathbb D)$; here $\overline{W(\mathbb D)}\setminus W(\mathbb D)\subset W(\mathbb T\setminus P)$, since a finite limit
of values $W(w_n)$ comes from points $w_n$ that tend to a point of the closed disk other than a pole. Hence $\Gamma:=\mathbb C\setminus W(\mathbb D)=\overline{W(\mathbb D)}\setminus W(\mathbb D)
=W(\mathbb T\setminus P)$, by Lemma~\ref{lem:poles}, and $\Gamma=W(O)\cup W(\text{tips}\setminus P)$. As $W(\mathbb D)$ is dense, it is unbounded, so $P\neq\emptyset$;
since poles are not in $\mathrm{Cont}$, $O$ lies in $\mathbb T\setminus P\neq\mathbb T$, and every component of $O$ is an open arc. The partner of a point of $O$
lies in $\mathrm{Cont}$ and is not a tip (a tip in $\mathrm{Crit}$ has no partner, and a pole is not in $\mathbb T\setminus P$), so it lies in
$O$, and the partner map is a continuous involution of $O$ without fixed points, as $\mathrm{Crit}\cap\mathrm{Cont}=\emptyset$; since an open interval has no such involution (a continuous involution of an
interval is monotone; an increasing one is the identity, and a decreasing one has a fixed point), it
maps each component arc $A$ of $O$ onto another one, $A'$. So $W$ is injective on $A$, and $W(A)=W(A')$ is an analytic arc whose points
have exactly two preimages. $\Gamma$ is not empty, since $W(\mathbb D)$ misses $W(\mathbb T\setminus P)$. By Lemma~\ref{lem:poles}, $P$ is one double pole or two simple poles. Finally $\Gamma\cup\{\infty\}$,
the complement of the simply connected domain $W(\mathbb D)$ in the sphere, is connected, and $\Gamma$ has finitely many components; a
bounded one would be compact and would split $\Gamma\cup\{\infty\}$.
\end{proof}

\begin{theorem}\label{thm:Splus}
Let $(W,B)$ be an admissible pair with $\deg B=k\ge1$, let $W$ be meromorphic on a neighbourhood of the closed disk, and let
$\mathrm{Cont}$ be finite. Then for every small $\delta>0$ there is a pair $(W_\delta,B_\delta)$ of the same kind with $\deg B_\delta=k$
and $B_\delta(0)=(1-\delta)B(0)$. In particular $1/B(0)<\mathcal B_k$.
\end{theorem}

\begin{corollary}\label{cor:Splus}
Let $d\ge1$. If $(W,B)$ attains $\mathcal B_d$ and $W$ extends meromorphically to a neighbourhood of the closed disk, then $W(\mathbb D)$
is the plane minus a non-empty finite union $\Gamma$ of analytic arcs, each traced twice by $W$ on the circle, every component of $\Gamma$
is unbounded, and $W$ has a double pole or two simple poles on the circle.
\end{corollary}

For the corollary, Theorem~\ref{thm:Splus} shows that $\mathrm{Cont}$ is infinite (as in the proof of Corollary~\ref{cor:ES}),
and Lemma~\ref{lem:Dplus} gives the rest.

\begin{proof}[Proof of Theorem~\ref{thm:Splus}]
We follow the proof of Theorem~\ref{thm:S}; near the points of $\mathbb T\setminus P$ nothing changes. To the conditions on $\upsilon_\delta$
we add, at each pole $p_\infty$, $\upsilon^{(l)}(p_\infty)=0$ for $0\le l<2j$, where $j$ is the exponent of $\operatorname{gap}_\infty$ in Lemma~\ref{lem:Dplus}
($\operatorname{gap}_\infty(s)\ge c_{\mathrm{gap}} s^{2j}$) at a double pole, resp.\ at $p_1$ for two simple poles, and $j=0$ for a lone simple pole. The poles are
distinct from the other nodes, and $W_\delta=W+\delta\upsilon_\delta$ has the same poles with the same orders.

\emph{$F_\delta'\neq0$ in $\mathbb D$.} Near a pole $p_\infty$ of order $m$, with $R_\delta=(B_\delta-B)/\delta$,
\[
  \frac{\mathcal E_\delta}{F'}=\frac{R_\delta+(W/W')R_\delta'+(\upsilon_\delta B_\delta)'/W'}{B+(W/W')B'},
\]
where $W/W'=O(|w-p_\infty|)$ and $1/W'=O(|w-p_\infty|^{m+1})$. As $B(p_\infty)\ne0$, $\mathcal E_\delta/F'$ is bounded on a fixed disk about $p_\infty$ uniformly in $\delta$;
on the rest of the closed disk the proof of Lemma~\ref{lem:ES} applies. So $F_\delta'\neq0$ in $\mathbb D$ for small $\delta$.

\emph{Injectivity near the poles.} Put $V_\delta=1/W_\delta=Vu_\delta$ with $u_\delta=1/(1+\delta\upsilon_\delta V)$. On $|w-p_\infty|\le r$,
$|u_\delta-1|\le C\delta r^{2j+m}$ and $|u_\delta'|\le C\delta r^{2j+m-1}$. At a simple pole, $V'(p_\infty)\neq0$; fix a disk of radius at most $r$ about $p_\infty$ on which
$|V'-V'(p_\infty)|<|V'(p_\infty)|/4$. For small $\delta$, $|V_\delta'-V'(p_\infty)|<|V'(p_\infty)|/2$ there, and integration along the
segment from $w'$ to $w$ gives $|V_\delta(w)-V_\delta(w')|\ge|V'(p_\infty)|\,|w-w'|/2>0$ for $w\neq w'$ in it, as in the proof of
Lemma~\ref{lem:ES}; so $V_\delta$ is injective there. At a double pole, $\hat x_\delta=\hat x u_\delta^{1/2}$ is conformal with
$|\hat x_\delta-\hat x|_{C^1}\le C\delta r^{2j+1}$, and $\beta_{\infty,\delta}=\hat x_\delta^{-1}(-\hat x_\delta)$ fixes $p_\infty$. At two simple poles
$\tau_{\infty,\delta}(p_1)=p_2$, and $V(\tau_{\infty,\delta})u_\delta(\tau_{\infty,\delta})=Vu_\delta$ gives
$|\tau_{\infty,\delta}-\tau_\infty|_{C^1}\le C\delta r^{2j}$, since by the bounds on $u_\delta$ near $p_1$ and near $p_2$ the map $V_\delta$ and its
local inverse near $p_2$ differ from $V$ and its inverse by $O(\delta r^{2j})$ in $C^1$ (this uses the condition at both poles). With
$G_\delta(\rho,s)=\log|\phi_\delta(\rho\zeta_0e^{is})|$ for $\phi=\beta_\infty$ or $\tau_\infty$, as in the proof of Theorem~\ref{thm:S}, we get
$G_\delta(1,0)=G(1,0)=0$. The maps $\beta_{\infty,\delta}$ and $\beta_\infty$ fix $p_\infty$, and the bound on $\hat x_\delta$ gives
$|\beta_{\infty,\delta}-\beta_\infty|_{C^1}\le C\delta r^{2j+1}$ on $|w-p_\infty|\le r$; integrating from $p_\infty$ along a segment gives
$|\beta_{\infty,\delta}(w)-\beta_\infty(w)|\le C\delta|w-p_\infty|^{2j+2}$. Likewise $\tau_{\infty,\delta}(p_1)=\tau_\infty(p_1)=p_2$ gives
$|\tau_{\infty,\delta}(w)-\tau_\infty(w)|\le C\delta|w-p_1|^{2j+1}$. As $|w-\zeta_0|\le C(|s|+1-\rho)$ at $w=\rho\zeta_0e^{is}$, and $\log|\cdot|$ is
Lipschitz near the circle, $|G_\delta-G|\le C\delta(|s|+1-\rho)^{2j+1}$: the exponent is $2j+2$ or $2j+1$, and $|s|+1-\rho\le2$, since $|s|\le1$ and $0\le1-\rho\le1$ on the box. So
$(|s|+1-\rho)^{2j+1}\le2^{2j+1}\bigl(|s|^{2j+1}+(1-\rho)^{2j+1}\bigr)\le2^{2j+1}\bigl(s^{2j}+(1-\rho)\bigr)$. Since
$G(\rho,s)\ge c_{\mathrm{gap}} s^{2j}+(\alpha_0/2)(1-\rho)$ on a small box,
\[
  G_\delta(\rho,s)\ \ge\ (c_{\mathrm{gap}}-C'\delta)s^{2j}+(\alpha_0/2-C'\delta)(1-\rho)\ >\ 0\qquad\text{for }(\rho,s)\ne(1,0)
\]
and small $\delta$. So $W_\delta$ is injective on the closed disk minus $P$ near each pole.

\emph{Global injectivity.} If $W_{\delta_n}(w_n)=W_{\delta_n}(w_n')\to\infty$ with $w_n\ne w_n'$ in $\mathbb D$, then $w_n,w_n'$ tend to
poles, against the previous step; bounded values are treated as in the proof of Theorem~\ref{thm:S}. So $W_\delta\in\mathcal S$.
\end{proof}

Theorem~\ref{thm:Splus} does not say that $W_\delta$ is univalent past the circle; near a double pole it cannot be.
Whether an extremal $W$ is meromorphic past the circle is open. For
unbounded quadrature domains compare Shapiro~\cite{Shapiro1987} and Sakai~\cite{Sakai1991}.

%% file: sections/sec7_RATEXT_insert.tex
\subsection{Rational extremals}\label{sec:ratext}

Corollary~\ref{cor:S2} excludes a rational $W$ without poles on the closed disk, and Corollary~\ref{cor:Splus} says that if a
rational $W$ with poles on the circle belongs to a pair that attains $\mathcal B_d$ with $d\ge1$, then $W(\mathbb D)$ is a slit plane. We show
that a rational map onto a slit plane has straight slits (Proposition~\ref{thm:ratslit}), that such a map carries no pair with
non-constant $B$ (Corollary~\ref{cor:straight}, from the sign rule of Theorem~\ref{thm:signrule}), and so that no extremal pair has a rational $W$
(Corollary~\ref{cor:ratext}). Let $\mathcal J(w)=w+1/w$, the Joukowski map; it maps $\mathbb D$ conformally onto the sphere minus
$[-2,2]$. Proposition~\ref{thm:ratslit} below follows from the classical fact that a rational (resp.\ entire) Schwarz function forces
a circle or a line (resp.\ a line); see~\cite{DavisPollak1958} and~\cite[pp.~104--106]{Davis1974}. The part proved here is that
the Schwarz function of a rational univalent $W$ with dense image is a M\"obius map, which gives the form~(iii) of $W$.

\begin{proposition}\label{thm:ratslit}
Let $W$ be a rational function that is univalent in $\mathbb D$, with no pole in $\mathbb D$, such that $W(\mathbb D)$ is dense in
$\mathbb C$. Let $P$ be the set of poles of $W$ on $\mathbb T$, and $\Gamma=\mathbb C\setminus W(\mathbb D)$.
\begin{enumerate}
\item[(i)] $\Gamma=W(\mathbb T\setminus P)$; it is non-empty and closed, with empty interior and of locally finite length.
\item[(ii)] $\Gamma$ lies on a line: it is one closed ray, or two disjoint closed rays on one line that point away from each other.
\item[(iii)] $W=\Sigma\circ\mathcal J\circ\psi$, where $\psi$ is an automorphism of $\mathbb D$ and $\Sigma$ is a M\"obius map whose pole lies
  in $[-2,2]$; in particular $\deg W=2$.
\end{enumerate}
Conversely, every such $\Sigma\circ\mathcal J\circ\psi$ is univalent in $\mathbb D$, and its image is $\mathbb C$ minus one or two closed
rays on a line.
\end{proposition}

The image of a rational $W$ in Corollary~\ref{cor:Splus} is a slit plane, and a slit plane is dense in $\mathbb C$: a finite union of
analytic arcs that is closed in $\mathbb C$ has empty interior. So Proposition~\ref{thm:ratslit} applies to it.

\begin{proof}
Replacing $W$ by $(W-W(0))/W'(0)$, an affine change that keeps the hypotheses and the conclusions, we may assume $W\in\mathcal S$.
As $W(\mathbb D)$ is dense, it is unbounded, so $P\neq\emptyset$. Put $\Omega=W(\mathbb D)$.

(i) Let $z_0\in\Gamma$ and $W(w_n)\to z_0$ with $w_n\in\mathbb D$. A limit point $\zeta$ of $(w_n)$ is not in $\mathbb D$, since
$z_0\notin\Omega$, and not in $P$, since $W\to\infty$ there; so $\zeta\in\mathbb T\setminus P$ and $W(\zeta)=z_0$. Conversely
$W(\mathbb T\setminus P)\cap\Omega=\emptyset$ by Lemma~\ref{lem:poles}. So $\Gamma=W(\mathbb T\setminus P)$. It is closed, as $\Omega$
is open; it is non-empty, since the inverse of a conformal map of $\mathbb D$ onto $\mathbb C$ would be a bounded non-constant entire
function; and it has empty interior, as $\Omega$ is dense. For a compact set $X\subset\mathbb C$, the points $\zeta\in\mathbb
T\setminus P$ with $W(\zeta)\in X$ stay away from $P$ and form a compact subset of $\mathbb T\setminus P$, on which $W$ is analytic;
so $\Gamma\cap X$ has finite length.

\emph{The Schwarz function.} The function $W^*(w)=\overline{W(1/\bar w)}$ is rational, so $S_\Omega=W^*\circ W^{-1}$ is meromorphic on
$\Omega$, with finitely many poles; they lie in the open set $\Omega$, at positive distance from $\Gamma$. Let $z_0\in\Gamma$ and
$z_n\to z_0$ with $z_n\in\Omega$, and put $w_n=W^{-1}(z_n)$. As in (i), every limit point $\zeta$ of $(w_n)$ lies in
$\mathbb T\setminus P$ with $W(\zeta)=z_0$; $W^*$ is continuous at $\zeta$, and $W^*(\zeta)=\overline{W(\zeta)}$ since
$1/\bar\zeta=\zeta$. So $S_\Omega(z_n)\to\overline{z_0}$, whichever preimage the $w_n$ approach, and $S_\Omega$ extends continuously to $\mathbb C$
minus its poles, with $S_\Omega(z)=\bar z$ for $z\in\Gamma$.

\emph{$S_\Omega$ is meromorphic on $\mathbb C$.} $S_\Omega$ is continuous on $\mathbb C$ minus finitely many poles and holomorphic off the closed
set $\Gamma$, which has $\sigma$-finite length by (i). By a theorem of Besicovitch~\cite{Besicovitch1931}, a function that is
continuous on an open set and holomorphic off a closed subset of $\sigma$-finite length is holomorphic there. So $S_\Omega$ is meromorphic
on $\mathbb C$.

\emph{$S_\Omega$ is a M\"obius map.} $S_\Omega$ is not constant, as $S_\Omega(z)=\bar z$ on $\Gamma$, which contains an arc. Put
$S_\Omega^*(\xi)=\overline{S_\Omega(\bar\xi)}$, meromorphic on $\mathbb C$. For $z\in\Gamma$, $\overline{S_\Omega(z)}=z$, so $S_\Omega^*(S_\Omega(z))=\overline{S_\Omega(z)}=z$;
as $\Gamma$ has non-isolated points, $S_\Omega^*\circ {S_\Omega}$ is the identity. So $S_\Omega$ is injective on $\mathbb C$ minus its poles. It has at most
one pole, since near two poles the values near $\infty$ would be taken twice (open mapping theorem). It has no essential
singularity at $\infty$: if $R$ exceeds the moduli of all poles, then by the Casorati--Weierstrass theorem $S_\Omega(\{|z|>R\})$ is dense in
$\mathbb C$, so it meets the non-empty open set $S_\Omega(\{|z|<R\}\setminus\{\text{poles}\})$, against injectivity. So $S_\Omega$ is rational and
injective, that is, a M\"obius map.

(ii) $A(z)=\overline{S_\Omega(z)}$ is an antiholomorphic map of the sphere with $A\circ A=S_\Omega^*\circ {S_\Omega}=\mathrm{id}$ and $A(z)=z$ on $\Gamma$. An
antiholomorphic involution of the sphere is conjugate by a M\"obius map to $z\mapsto\bar z$, whose fixed set is a circle, or to
$z\mapsto-1/\bar z$, which has no fixed point. So $\Gamma$ lies on a circle $C_0$. As $\Omega$ is simply connected, the complement
$\Gamma\cup\{\infty\}$ of $\Omega$ in the sphere is connected; so the non-empty closed set $\Gamma$ is unbounded, and $\infty$ lies in
the closed set $C_0$: $C_0$ is a line together with $\infty$. Now $\Gamma\cup\{\infty\}$ is a connected closed proper subset of $C_0$
(the plane minus a line is not connected) with more than one point, that is, a closed arc of $C_0$ through $\infty$. If $\infty$ is an
end of the arc, $\Gamma$ is one closed ray; otherwise $\Gamma$ is the line minus a bounded open interval, that is, two closed rays.

(iii) A M\"obius map $\Sigma$ maps $[-2,2]$ onto the arc $\Gamma\cup\{\infty\}$ (ends to ends and one inner point to one inner point), so
$\Omega=\Sigma(\text{sphere}\setminus[-2,2])$, and the pole of $\Sigma$ lies in $[-2,2]$. Then $\Sigma\circ\mathcal J$ and $W$ are conformal maps of
$\mathbb D$ onto $\Omega$, so $W=\Sigma\circ\mathcal J\circ\psi$ with $\psi$ an automorphism of $\mathbb D$, and $\deg W=\deg\mathcal J=2$.
The converse is the same computation read backwards.
\end{proof}

\begin{remark}\label{rem:ratslit}
(a) If a rational $W$, univalent in $\mathbb D$ and possibly with a pole there, has $W(\mathbb D)$ dense in the sphere, then the
sphere minus $W(\mathbb D)$ is a closed circular arc and $W=\Sigma\circ\mathcal J\circ\psi$ with $\psi$ an automorphism of $\mathbb D$ and $\Sigma$ a M\"obius map whose pole need not lie in $[-2,2]$: apply
Proposition~\ref{thm:ratslit} to the composition of $W$ with a M\"obius map that sends a point outside $W(\mathbb D)$ to $\infty$.
(b) For one ray (the pole of $\Sigma$ at $\pm2$) $W$ has one double pole on $\mathbb T$, since $\mathcal J(w)-2=(w-1)^2/w$; for two rays (the
pole of $\Sigma$ in $(-2,2)$) it has two simple poles on $\mathbb T$, since $\mathcal J(w)=x$ has two roots on $\mathbb T$ for $-2<x<2$. This
is the alternative of Corollary~\ref{cor:Splus}.
(c) Examples: the Koebe function, $1/(\mathcal J(w)-2)$, equal to $1/(2\cos t-2)$ at $w=e^{it}$, omits the ray $(-\infty,-1/4]$;
$w/(1+w^2)=1/\mathcal J(w)$, equal to $1/(2\cos t)$ on $\mathbb T$, omits $(-\infty,-1/2]\cup[1/2,\infty)$; $w/(1-w^2)$, equal to
$i/(2\sin t)$ on $\mathbb T$, omits two rays on the imaginary axis.
(d) So no rational map of $\mathbb D$ onto a slit plane has a curved slit.
\end{remark}

When all poles of $W$ lie on the circle, the Schwarz function $S_\Omega$ of the proof of Proposition~\ref{thm:ratslit} has no pole; compare Sakai's null quadrature
domains~\cite{Sakai1981}, and Shapiro~\cite{Shapiro1987} for unbounded quadrature domains.

\medskip\noindent\emph{A sign rule.} Let $W\in\mathcal S$ be meromorphic on an open set $U\supset\overline{\mathbb D}$, with its poles
in $U$ forming a finite set $P\subset\mathbb T$, as before Lemma~\ref{lem:poles}. By that lemma $W(\mathbb T\setminus P)$ misses
$W(\mathbb D)\ni0$, so $W\neq0$ on $\mathbb T\setminus P$. Put $g=wW'/W$; it is holomorphic near the closed disk minus $P$ and
zero-free in $\mathbb D$, with $g(0)=1$. On $\mathbb T\setminus P$ write $W(e^{it})=e^{u(t)+i\vartheta(t)}$ locally, so that
\[
  g(e^{it})=\vartheta'(t)-iu'(t),\qquad u=\log|W| .
\]
$u$ is real-analytic on $\mathbb T\setminus P$ and tends to $+\infty$ at $P$, so it is constant on no arc of $\mathbb T\setminus P$,
unless $P=\emptyset$ and $|W|$ is constant on $\mathbb T$; then $W(\mathbb D)$ is a disk about $0$ and $W(w)=w$. Near a pole $p$ of
order $m$, $g=-mp/(w-p)+O(1)$, so along the circle
\[
  g(pe^{it})=\frac{im}{2}\cot\frac t2+O(1)\qquad(t\to0).
\]
Hence the set
\label{term:Zminus}\[
  Z_-=\{\zeta\in\mathbb T\setminus P:\ g(\zeta)\in(-\infty,0)\}
\]
stays away from $P$; it consists of zeros of $u'$, as $\operatorname{Im}g=-u'$, so it is finite. At $\zeta=e^{it}\in Z_-$ the map
$t\mapsto\arg W(e^{it})$ turns clockwise and $|W|$ is stationary. For a pair $(W,B)$ put $F=WB$, $\sigma=wB'/B$, which is holomorphic near
$\mathbb T$ and positive there (the function $\sigma$ of Section~\ref{sec:criterion}), and
\[
  \chi=g+\sigma=\frac{wF'}{F}.
\]

\begin{theorem}\label{thm:signrule}
Let $W$ be as above, and suppose that $u''(t)>0$ at every $e^{it}\in Z_-$; that is, every stationary point of $|W|$ on the circle at
which $\arg W$ turns clockwise is a nondegenerate minimum of $|W|$. Then there is no admissible pair $(W,B)$ with $B$ non-constant.
\end{theorem}

If $W$ is starlike, then $\operatorname{Re}g>0$ in $\mathbb D$, so $Z_-=\emptyset$; for such $W$, meromorphic past the circle,
Theorem~\ref{thm:signrule} recovers the observation of~\cite[Sect.~9]{JatarNg2026b} that a starlike $W$ admits no non-constant
factor $B$.

\begin{proof}
Let $(W,B)$ be admissible with $\deg B=k\ge1$; the zeros $a_1,\dots,a_k$ of $B$ are simple and non-zero (Section~\ref{sec:ES}). On
$\mathbb T\setminus P$, $F\neq0$, so the zeros of $\chi$ there are the zeros of $F'$. At such a point $\zeta=e^{it}$,
$\operatorname{Im}\chi=-u'(t)=0$ and $\operatorname{Re}\chi=\vartheta'(t)+\sigma(\zeta)=0$, so $g(\zeta)=-\sigma(\zeta)<0$ and
$\zeta\in Z_-$; there $\frac{d}{dt}\chi(e^{it})$ has imaginary part $-u''(t)\neq0$, so the zero is simple. At a zero $c$ of $W'$ on
$\mathbb T\setminus P$, $\chi(c)=\sigma(c)>0$.

Let $\mathbb T_\rho$ be the circle with inward semicircular indents of radius $\rho$ at the points of $P$ and at the zeros of $\chi$ on
$\mathbb T\setminus P$, where $2\rho$ is less than the distance between any two points of $P\cup Z_-$, and no zero of $B$ lies within
$2\rho$ of $\mathbb T$. Inside $\mathbb T_\rho$, $\chi$ has no zero, as $F'\neq0$ in $\mathbb D$ and $\chi(0)=1$, and it has exactly $k$
poles, all simple, at the $a_j$, as $W\neq0$ in $\mathbb D\setminus\{0\}$. By the argument principle
$\operatorname{wind}(\chi\circ\mathbb T_\rho)=-k<0$. For small $\rho$ the curve $\chi\circ\mathbb T_\rho$ misses $0$ and meets $(-\infty,0)$ at finitely
many points (see below), and its winding number is the sum of the local crossing numbers there: $+1$ for a passage from
$\operatorname{Im}\chi>0$ to $\operatorname{Im}\chi<0$, $-1$ for the opposite passage, and $0$ if the sign does not change.

(a) On the arcs of $\mathbb T$ outside the indents, $\operatorname{Im}\chi=-u'$, as $\sigma$ is real. So $\chi$ meets $(-\infty,0)$ only
at zeros of $u'$ where $\vartheta'+\sigma<0$; there $g=\vartheta'<-\sigma<0$, so the point lies in $Z_-$ and is a nondegenerate minimum
of $u$. So $u'$ passes from negative to positive, and $\operatorname{Im}\chi$ from positive to negative: the crossing number is $+1$.

(b) At an indent about a zero $\zeta$ of $\chi$, put $A_\zeta=i\zeta\chi'(\zeta)$, so that $\chi(\zeta e^{it})=A_\zeta t+O(t^2)$ and
$\operatorname{Im}{A_\zeta}=-u''<0$. On the inward semicircle $w-\zeta$ runs from $-i\zeta\rho$ through $-\zeta\rho$ to $i\zeta\rho$, clockwise
about $\zeta$, so $\chi=\chi'(\zeta)(w-\zeta)+O(\rho^2)$ runs from $-A_\zeta\rho$ through $iA_\zeta\rho$ to $A_\zeta\rho$: it starts in the upper
half-plane, passes through the right half-plane ($\operatorname{Re}(iA_\zeta)=-\operatorname{Im}{A_\zeta}>0$) and ends in the lower half-plane. It
meets the positive axis, not $(-\infty,0)$: the indent contributes $0$.

(c) At an indent about a pole $p$ of order $m$, write $w-p=\rho pe^{i\phi}$ with $\phi\in[\pi/2,3\pi/2]$. As $\sigma$ is bounded near
$p$, $\chi=-(m/\rho)e^{-i\phi}+O(1)$, so $\arg\chi=\pi-\phi+O(\rho)$ lies in $[-\pi/2,\pi/2]$ up to $O(\rho)$, and where
$\operatorname{Im}\chi$ is small, $\phi$ is near $\pi$ and $\operatorname{Re}\chi$ is near $m/\rho>0$. The indent does not meet
$(-\infty,0]$: it contributes $0$.

So $\operatorname{wind}(\chi\circ\mathbb T_\rho)$ is the number of crossings in (a), which is at least $0$, against $-k<0$.
\end{proof}

\begin{remark}\label{rem:signrule}
For Blaschke models, Theorem~\ref{thm:signrule} is contained in the pocket formula: with base point $0$, $v=1/g$, so the pockets
are the points of $Z_-$, a minimum of $u$ is a pocket of sign $-1$ and a maximum one of sign $+1$; and by
Proposition~\ref{prop:guard} a feasible triple has a pocket of sign $+1$. The method, the argument principle for $wF'/F$ along the
circle, is that of~\cite[Sect.~8]{JatarNg2026b} and of Proposition~\ref{prop:criterion}. What Theorem~\ref{thm:signrule} adds is the
treatment of the boundary: indents at poles of $W$ on the circle and at zeros of $(WB)'$ there; at critical points of $W$ on the
circle (for instance the ends of slits) $\chi=\sigma>0$, so no indent is needed. This does
not contradict~\cite[Lemma~8.1, Thm.~8.7(b)]{JatarNg2026b}, which build admissible pairs with non-constant $B$ from nondegenerate minima in $Z_-$:
if $W$ has no pole or critical point on the circle, for instance if it is univalent past the circle, then $g$ is holomorphic and zero-free near the closed disk, $\operatorname{wind}(g)=0$, and
under the hypothesis of Theorem~\ref{thm:signrule} each point of $Z_-$ adds $+1$ to this winding number, so $Z_-=\emptyset$. So
the theorem has content only when $W$ has poles or critical points on the circle.
\end{remark}

\begin{corollary}\label{cor:straight}
Let $W=\Sigma\circ\mathcal J\circ\psi\in\mathcal S$ be as in Proposition~\ref{thm:ratslit}\textup{(iii)}, so that $W(\mathbb D)$ is $\mathbb C$
minus one closed ray, or minus two disjoint closed rays on one line. Then there is no admissible pair $(W,B)$ with $B$ non-constant.
\end{corollary}

\begin{proof}
$W$ is rational, so the setting above applies, and $\Gamma=W(\mathbb T\setminus P)$ by Proposition~\ref{thm:ratslit}(i). At a zero of
$W'$ on $\mathbb T\setminus P$ (an end of a ray) $g=0$, so it is not in $Z_-$. At the other points of $\mathbb T\setminus P$, the map
$t\mapsto W(e^{it})$ is a local diffeomorphism onto a ray $\{z_e+se^{i\theta}:s\ge0\}$, so locally $W(e^{it})=z_e+s(t)e^{i\theta}$
with $s'(t)\neq0$. The function $s\mapsto|z_e+se^{i\theta}|^2$ is a strictly convex quadratic, positive as $0\notin\Gamma$, so
$\ell(s)=\log|z_e+se^{i\theta}|$ has at most one stationary point, and there $\ell''=1/|z_e+se^{i\theta}|^2>0$. As $u=\ell\circ s$, a zero of $u'$ is
a stationary point of $\ell$, and there $u''=\ell''\,(s')^2>0$. So every point of $Z_-$ is a nondegenerate minimum of $u$, and
Theorem~\ref{thm:signrule} applies.
\end{proof}

Corollary~\ref{cor:straight} needs straight slits: Jatar and Ng~\cite[Sect.~9]{JatarNg2026b} mention a pair with $\deg B=1$ and gain $\sqrt{61/58}$, built from a bent
radial slit.

\begin{corollary}\label{cor:ratext}
Let $d\ge1$. No pair that attains $\mathcal B_d$ has a rational $W$.
\end{corollary}

\begin{proof}
Let $(W,B)$ attain $\mathcal B_d$ with $W$ rational. $B$ is not constant, as $1/B(0)=\mathcal B_d\ge\mathcal B_1>1$
by~\cite[Thm.~6.1]{JatarNg2026b}. $W\in\mathcal S$ is rational, so it is meromorphic on $\mathbb C$, and by
Corollary~\ref{cor:Splus}, $W(\mathbb D)$ is a slit plane, which is dense in $\mathbb C$. By Proposition~\ref{thm:ratslit},
$W=\Sigma\circ\mathcal J\circ\psi$ with the pole of $\Sigma$ in $[-2,2]$, and Corollary~\ref{cor:straight} gives a contradiction.
\end{proof}

So an extremal $W$, which exists for each $d\ge1$ by~\cite[Thm.~8.9]{JatarNg2026b}, is not rational. By Corollaries~\ref{cor:S}
and~\ref{cor:Splus} it does not extend holomorphically past the circle, and if it extends meromorphically, then it is a
non-rational map onto a slit plane; by Theorem~\ref{thm:signrule}, $Z_-$ then has a point at which $u$ is not a nondegenerate
minimum.

%% file: sections/sec7_THMM_insert.tex
\subsection{Counting the zeros of \texorpdfstring{$(WB)'$}{(WB)'} from the circle}\label{sec:count}

Theorem~\ref{thm:signrule} has a quantitative form: an exact count of the zeros of $(WB)'$ in $\mathbb D$, read off the boundary, for
every finite Blaschke product $B$. Let $W(w)\not\equiv w$, $P$, $u$, $\vartheta$, $g$ and $Z_-$ be as in Section~\ref{sec:ratext}. Let $B$ be a
finite Blaschke product of degree $k\ge1$, with zeros anywhere in $\mathbb D$ (repetitions allowed). Put $F=WB$, $\sigma=wB'/B$ and
$\chi=g+\sigma=wF'/F$, and let $N_{\mathbb D}(F')$ be the number of zeros of $F'$ in $\mathbb D$, counted with multiplicity. For a Blaschke model with
base point $0$, the pockets of Section~\ref{sec:pockets} are the points of $Z_-$, and a pocket is on if and only if $\chi>0$ there
(see the text after Theorem~\ref{thm:count}). On
$\mathbb T\setminus P$ we have $\operatorname{Im}\chi=-u'$, as $\sigma$ is real there. For $\zeta\in\mathbb T\setminus P$ write
\[
  \chi(\zeta e^{it})=c_\zeta t^{m_\zeta}+O(t^{m_\zeta+1})\qquad(t\in\mathbb R,\ t\to0,\ c_\zeta\neq0).
\]
As $F(\zeta)\neq0,\infty$, $m_\zeta\ge0$ is the order of the zero of $F'$ at $\zeta$. If $u'$ vanishes at $\zeta$, let $k_\zeta\ge1$ be
the order of this zero; it is finite, since $u$ is constant on no arc of $\mathbb T\setminus P$. Let $\varepsilon_\zeta=+1$, $-1$ or $0$
according as $u$ has a strict local maximum, a strict local minimum, or neither at $\zeta$. In the last case $u'$ has one sign $s_\zeta$
on both sides of $\zeta$. So $k_\zeta$ is odd if and only if $\varepsilon_\zeta\neq0$. Since $\operatorname{Im}\chi=-u'$, we have
$k_\zeta\ge m_\zeta$, and $c_\zeta$ is real if $k_\zeta>m_\zeta$. The set
\[
  Z_\chi=\{\zeta\in\mathbb T\setminus P:\ \chi(\zeta)\in(-\infty,0]\}
\]
lies in $Z_-$, since there $u'=0$ and $\vartheta'=\chi-\sigma<0$. It contains the zeros of $F'$ on $\mathbb T\setminus P$, and no zero
of $W'$ (there $\chi=\sigma>0$). The index defined next is the contribution of $\zeta$ to minus the winding number of
$\chi$ along the circle indented into the disk at the points of $Z_\chi$ and $P$; the indices add up to $k-N_{\mathbb D}(F')$
(Theorem~\ref{thm:count}(i)). For $\zeta\in Z_\chi$ define the \emph{index}\label{term:index}
\[
  \iota_\zeta=\begin{cases}
    m_\zeta/2+\varepsilon_\zeta & \text{if $m_\zeta$ is even and $c_\zeta<0$},\\
    m_\zeta/2 & \text{if $m_\zeta$ is even and $c_\zeta\notin(-\infty,0)$},\\
    (m_\zeta+\varepsilon_\zeta)/2 & \text{if $m_\zeta$ is odd and $\varepsilon_\zeta\neq0$},\\
    (m_\zeta+s_\zeta\operatorname{sgn}c_\zeta)/2 & \text{if $m_\zeta$ is odd and $\varepsilon_\zeta=0$ (then $c_\zeta$ is real)}.
  \end{cases}
\]
If $m_\zeta=0$, that is $\chi(\zeta)<0$, then $\iota_\zeta=\varepsilon_\zeta$: $-1$ at a minimum of $u$ and $+1$ at a maximum. Finally put
\[
  \operatorname{wt}(W)=\sum_{\zeta\in Z_-}\frac{k_\zeta+\varepsilon_\zeta}2 .
\]
Every term is a non-negative integer, and $\operatorname{wt}(W)$ depends on $W$ only.\label{term:wt}

\begin{theorem}\label{thm:count}
Let $W$ and $B$ be as above.
\begin{enumerate}
\item[(i)] $N_{\mathbb D}(F')=k-\sum_{\zeta\in Z_\chi}\iota_\zeta$. In particular $F'\neq0$ in $\mathbb D$ if and only if the indices
  add up to $k$.
\item[(ii)] $\iota_\zeta\le(k_\zeta+\varepsilon_\zeta)/2$ for every $\zeta\in Z_\chi$. Hence every admissible pair $(W,B)$ satisfies
  $\deg B\le\operatorname{wt}(W)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Let $\mathbb T_\rho$ be the circle with inward semicircular indents of radius $\rho$ at the points of $P$ and at the zeros of $\chi$ on
$\mathbb T\setminus P$. $F'$ is meromorphic near the closed disk with poles only at $P$, and $|F'|\to\infty$ at $P$, so it has finitely many zeros in
$\mathbb D$.
For small $\rho$ the region inside $\mathbb T_\rho$ contains all of them, all zeros of $B$, and no pole of $W$. Since $wF'$ and $F$ are
holomorphic there,
\[
  \operatorname{wind}(\chi\circ\mathbb T_\rho)=\operatorname{wind}(wF'\circ\mathbb T_\rho)-\operatorname{wind}(F\circ\mathbb T_\rho)=(1+N_{\mathbb D}(F'))-(1+k).
\]
Around each point $x$ of $Z_\chi\cup P$ let $\mathcal A_x$ be the part of $\mathbb T_\rho$ formed by the arc of $\mathbb T$ from $xe^{-i\eta}$ to the
indent at $x$ (if any), the indent, and the arc to $xe^{i\eta}$. On the rest of $\mathbb T_\rho$, $\chi$ avoids $(-\infty,0]$, so the
principal argument $\operatorname{Arg}\chi$ is continuous there. Put
\[
  \delta_x=\frac1{2\pi}\bigl(\operatorname{Arg}\chi(xe^{i\eta})-\operatorname{Arg}\chi(xe^{-i\eta})-\Delta_{\mathcal A_x}\arg\chi\bigr),
\]
an integer. The terms $\operatorname{Arg}$ telescope around $\mathbb T_\rho$, so $\operatorname{wind}(\chi\circ\mathbb T_\rho)=-\sum_x\delta_x$. Each
$\delta_x$ is constant in $\rho$ and $\eta$, and we evaluate it as $\rho,\eta\to0$.

At a pole $p$ of order $m_p$, $\mathcal A_p$ avoids $(-\infty,0]$: on the circle $|\operatorname{Im}\chi|\to\infty$ at $p$, since
$g(pe^{it})=\frac{im_p}2\cot\frac t2+O(1)$, and on the indent see part~(c) of the proof of Theorem~\ref{thm:signrule}. So
$\delta_p=0$.

Let $\zeta\in Z_\chi$, $m=m_\zeta$, $c=c_\zeta$. On the indent $w-\zeta=\rho\zeta e^{i\theta}$, with $\theta$ decreasing from $-\pi/2$
to $-3\pi/2$, we have $\chi=c\rho^me^{im(\theta-\pi/2)}(1+O(\rho))$, so $\arg\chi$ decreases by $m\pi+O(\rho)$. On the two arcs of the
circle a continuous branch of $\arg\chi$ changes by $O(\eta)$. At the ends, $\chi(\zeta e^{\pm i\eta})=c_\pm\eta^m(1+O(\eta))$ with
$c_\pm=c(\pm1)^m$. If $c_\pm\notin(-\infty,0)$, then $\operatorname{Arg}\chi(\zeta e^{\pm i\eta})\to\operatorname{Arg}c_\pm$. If
$c_\pm<0$, then $c$ is real, so $k_\zeta>m$. Then $\operatorname{Im}\chi(\zeta e^{\pm i\eta})=-u'$ is of order $\eta^{k_\zeta}$, with
the sign opposite to the sign $s_\pm$ of $u'$ on that side, and $\operatorname{Arg}\chi(\zeta e^{\pm i\eta})\to-s_\pm\pi$. So
$\delta_\zeta=(m\pi+A_+-A_-)/2\pi$, with $A_\pm$ these limits. At an extremum $\varepsilon_\zeta=s_-=-s_+$; otherwise $s_-=s_+=s_\zeta$.
\begin{itemize}
\item If $m$ is even, then $c_+=c_-=c$. If $c\notin(-\infty,0)$, then $A_+=A_-$ and $\delta_\zeta=m/2$. If $c<0$, then
  $\delta_\zeta=m/2+(s_--s_+)/2=m/2+\varepsilon_\zeta$.
\item If $m$ is odd and $c\notin\mathbb R$, then $A_+-A_-=\operatorname{Arg}c-\operatorname{Arg}(-c)=\pi\operatorname{sgn}\operatorname{Im}c$.
  Also $u'=-\operatorname{Im}(c)t^m+\dots$ changes sign, so $\varepsilon_\zeta=\operatorname{sgn}\operatorname{Im}c$ and
  $\delta_\zeta=(m+\varepsilon_\zeta)/2$.
\item If $m$ is odd and $c>0$, then $\delta_\zeta=(m+s_-)/2$. If $m$ is odd and $c<0$, then $\delta_\zeta=(m-s_+)/2$. At an
  extremum both equal $(m+\varepsilon_\zeta)/2$; otherwise they equal $(m+s_\zeta\operatorname{sgn}c)/2$.
\end{itemize}
So $\delta_\zeta=\iota_\zeta$, and (i) follows.

(ii) Write $m=m_\zeta$, $\varepsilon=\varepsilon_\zeta$; recall that $m\le k_\zeta$ and that $k_\zeta$ is odd if and only if
$\varepsilon\neq0$. If $m$ is even and $\varepsilon=\pm1$, then $m\le k_\zeta-1$, so $\iota_\zeta\le m/2+\max(\varepsilon,0)\le(k_\zeta+\varepsilon)/2$.
If $m$ is even and $\varepsilon=0$, then $\iota_\zeta=m/2\le k_\zeta/2$. If $m$ is odd and $\varepsilon\neq0$, the claim is $m\le k_\zeta$. If $m$
is odd and $\varepsilon=0$, then $k_\zeta$ is even, so $m\le k_\zeta-1$ and $\iota_\zeta\le(m+1)/2\le k_\zeta/2$. For an admissible pair
$N_{\mathbb D}(F')=0$; all terms $(k_\zeta+\varepsilon_\zeta)/2$ are non-negative, and $Z_\chi\subset Z_-$, so
$k=\sum_{Z_\chi}\iota_\zeta\le\sum_{Z_\chi}(k_\zeta+\varepsilon_\zeta)/2\le\operatorname{wt}(W)$.
\end{proof}

The term $(k_\zeta+\varepsilon_\zeta)/2$ vanishes exactly at nondegenerate minima ($k_\zeta=1$, $\varepsilon_\zeta=-1$), so
Theorem~\ref{thm:signrule} is the case $\operatorname{wt}(W)=0$ of Theorem~\ref{thm:count}(ii). For Blaschke models ($W$ univalent past
the circle and $F'\neq0$ on the closed disk), Theorem~\ref{thm:count}(i) is the pocket formula, Theorem~\ref{thm:pocket}, in another
form. With base point $0$, the pockets are the points of $Z_-$; a pocket is on if and only if $\chi>0$ there, and off if and only if
$\chi<0$; and the signs of all pockets add up to $0$ (Remark~\ref{rem:countwind}). So $k=\sum_{\text{off}}\varepsilon$, and (ii) is
immediate there. Theorem~\ref{thm:count} adds the zeros of $F'$ on the circle, of any order, together with poles and critical points of $W$ on the circle, and
the bound by $\operatorname{wt}(W)$.

\begin{remark}\label{rem:countwind}
If $W$ is univalent past the circle, then $P=\emptyset$, and $g$ is holomorphic and zero-free near the closed disk, so
$\operatorname{wind}(g|_{\mathbb T})=0$. The proof of Theorem~\ref{thm:count}(i), applied to $g$ in place of $\chi$ (the case $B=1$; the
proof does not use $k\ge1$, and here the special points are exactly the points of $Z_-$ and all have $m_\zeta=0$), gives
$\operatorname{wind}(g|_{\mathbb T})=-\sum_{Z_-}\varepsilon_\zeta$. Hence $\sum_{Z_-}\varepsilon_\zeta=0$ and
$\operatorname{wt}(W)=\frac12\sum_{Z_-}k_\zeta$.
\end{remark}

\begin{corollary}\label{cor:countsharp}
Let $W\in\mathcal S$ be univalent on a neighbourhood of the closed disk, and suppose that $u''\neq0$ at every point of $Z_-$. Then
$\operatorname{wt}(W)$ is the number of points of $Z_-$ at which $u$ has a minimum, and also the number at which it has a maximum. It
is the largest degree of a finite Blaschke product $B$ with $(W,B)$ admissible.
\end{corollary}

\begin{proof}
By Remark~\ref{rem:countwind} with $k_\zeta=1$, $Z_-$ has $n=\operatorname{wt}(W)$ minima and $n$ maxima of $u$. The minima satisfy the
conditions (26) of~\cite[Lemma~8.1]{JatarNg2026b}, so for $n\ge1$ that lemma gives a regular admissible pair of degree $n$; for $n=0$
only $B=1$ is possible. No larger degree is possible, by Theorem~\ref{thm:count}(ii).
\end{proof}

The lower bound in Corollary~\ref{cor:countsharp} is~\cite[Lemma~8.1, Thm.~8.7(b)]{JatarNg2026b}; the upper bound is Theorem~\ref{thm:count}(ii).

\begin{corollary}\label{cor:countpoly}
Let $W\in\mathcal S$, $W(w)\not\equiv w$, be holomorphic on a neighbourhood of the closed disk, and let $N_{u'}$ be the number of zeros of $u'$ on
$\mathbb T$, counted with multiplicity. Then $\deg B\le N_{u'}/2-1$ for every admissible pair $(W,B)$. If $W$ is a polynomial of degree
$n\ge2$, then $N_{u'}\le2n-2$, so $\deg B\le n-2$.
\end{corollary}

\begin{proof}
Let $\zeta^*$ be a point where $u$ is maximal on $\mathbb T$. By the maximum principle $|W|\le|W(\zeta^*)|$ on the closed disk, so
the radial derivative $\operatorname{Re}g=\vartheta'$ is $\ge0$ at $\zeta^*$, and $\zeta^*\notin Z_-$. As $u$ is not constant,
$\zeta^*$ is a strict local maximum, with $(k_{\zeta^*}+1)/2\ge1$. Strict local maxima and minima of $u$ alternate on the circle, so the sum of
$(k_\zeta+\varepsilon_\zeta)/2$ over all zeros of $u'$ is $N_{u'}/2$. Hence $\operatorname{wt}(W)\le N_{u'}/2-1$, and Theorem~\ref{thm:count}(ii)
applies. For a polynomial $W$ of degree $n$, $u'=-\operatorname{Im}(wW'\,\overline W)/|W|^2$ on the circle, and there $wW'\,\overline W$
is a combination of the terms $w^j\bar w^l=e^{i(j-l)t}$ with $1\le j,l\le n$; so $\operatorname{Im}(wW'\,\overline W)$ is a real
trigonometric polynomial of degree at most $n-1$, not identically $0$. So $N_{u'}\le2n-2$.
\end{proof}

For $n=2$ the bound says that a univalent quadratic polynomial carries no non-constant $B$; indeed $w+aw^2$ with $|a|\le1/2$ is
starlike. For the maps
$W=(H\circ\varphi)/N_b$ of~\cite[Lemma~6.2]{JatarNg2026b} where $H$ is a polynomial of degree $n$ with $H(b)=0$, $b\in\mathbb D\setminus\{0\}$,
$\varphi(w)=(w+b)/(1+\bar bw)$ and $N_b=(1-|b|^2)H'(b)$ (Section~\ref{sec:onezero} recalls them), the zeros of $u'$ on the circle
are those of $\operatorname{Im}(zH'\,\overline H)$, in the variable $z=\varphi(w)$ of $H$, moved by $\varphi$ (as $N_b$ is a constant); this trigonometric polynomial has
degree at most $n$, and the same argument gives $\deg B\le n-1$.

\begin{remark}\label{rem:countrecords}
Pairs~\ref{pair:O12F} and~\ref{pair:OT} of Table~\ref{tab:onezero} (Section~\ref{sec:onezero}) are admissible with $F'$ vanishing on the circle, a case that
Theorem~\ref{thm:pocket} does not cover. As in Section~\ref{sec:onezero}, let $z=\varphi(w)$ be the variable of $Q$; then
$\chi=wF'/F=|\varphi'|\,zQ'(z)/Q(z)$ on the circle, where $w\varphi'/\varphi=|\varphi'|>0$, and $\varphi$ preserves the orientation of the circle;
so the indices can be computed in the variable $z$. At $z=1$, the zero of $Q'$ of order $5$ is a maximum of $u$ with $k_\zeta=5$, and $c$ is not real, so the index is $(5+1)/2=3$. The other
points of $Z_\chi$ are two minima of $u$ with $\chi<0$, each of index $-1$; for pair~\ref{pair:OT}, also
the point $\zeta_2\neq1$ of the circle (Table~\ref{tab:onezero}), a simple zero of $Q'$ at a minimum of $u$, of index $0$. So $3-1-1=1=\deg B$. So these two pairs place a zero of order $5$ of $(WB)'$ at a flat maximum of $|W|$ (Section~\ref{sec:flatmax}), where $\arg W$ turns clockwise.
That this zero is a strict maximum of $u$ with $k_\zeta=5$ is proved in Section~\ref{sec:flatmax}.
\end{remark}

\begin{remark}\label{rem:countslits}
Let $W$ be meromorphic past the circle with $W(\mathbb D)=\mathbb C\setminus\Gamma$, as for every extremal $W$ of
Corollary~\ref{cor:Splus}. By the sector count of Lemmas~\ref{lem:D} and~\ref{lem:Dplus}, a finite point of $\Gamma$ is either an end
(one preimage, a zero of $W'$, not in $Z_-$) or lies on an analytic arc of $\Gamma$ (two preimages, on the two edges). At such a point,
$u'=0$ exactly when $\Gamma$ is tangent to the circle about $0$ through it. Then $\vartheta'$ has opposite signs on the two edges, so
exactly one preimage $\zeta$ lies in $Z_-$, with $k_\zeta$ and $\varepsilon_\zeta$ those of the distance to $0$ along $\Gamma$. So $\deg B$ is at most the sum, over these
tangency points, of $(k_\zeta+\varepsilon_\zeta)/2$. A nondegenerate local minimum of the distance to $0$ along $\Gamma$ counts $0$, and a local maximum counts at
least $1$. An extremal pair with $\deg B=k\ge1$ whose $W$ is meromorphic past the circle therefore needs a slit that bends back toward $0$, or touches a circle about $0$ to
higher order, with total weight at least $k$. For straight slits the sum is $0$ (Corollary~\ref{cor:straight}). A slit with a corner is
not covered: $W$ is not meromorphic past the circle at the preimages of a corner.
\end{remark}

%% file: sections/sec7_FLATMAX_insert.tex
\subsection{Flat maxima and a Schwarzian on the circle}\label{sec:flatmax}

Corollary~\ref{cor:countsharp} assumes that $u''\neq0$ at every point of $Z_-$. Here we look at a \emph{flat maximum}\label{term:flatmax}: a point
$\zeta\in Z_-$ at which $u$ has a strict local maximum with $k_\zeta\ge3$. Its term in $\operatorname{wt}(W)$ is $(k_\zeta+1)/2\ge2$.
By the definition of the index, at such a point $\iota_\zeta\ge2$ holds only if $m_\zeta\ge3$, or $m_\zeta=2$ and $c_\zeta<0$; and
$\iota_\zeta=(k_\zeta+1)/2$ holds only if $m_\zeta=k_\zeta$, or $m_\zeta=k_\zeta-1$ and $c_\zeta<0$. We show that one number,
computed from $W$ alone, rules this out when it is negative: then $\iota_\zeta\le1$ for every $B$.

For a positive $C^2$ function $f$ on an arc of $\mathbb T$, with derivatives taken in the angle
($f'(\zeta)=\frac d{dt}f(\zeta e^{it})|_{t=0}$), put
\[
  \Upsilon(f)=\frac{f''}f-\frac32\Bigl(\frac{f'}f\Bigr)^2-\frac{1-f^2}2 .
\]
If $Y$ is a real function of the angle with $Y'=f$, then $\Upsilon(f)=\operatorname{Sch}Y+(Y'^2-1)/2$, where $\operatorname{Sch}Y=Y'''/Y'-\frac32(Y''/Y')^2$ is the
Schwarzian derivative. Let $P_a(e^{it})=(1-|a|^2)/|e^{it}-a|^2$ be the Poisson kernel of $a\in\mathbb D$; on the circle,
$\sigma=wB'/B=\sum_jP_{a_j}$, where the $a_j$ are the zeros of $B$.

\begin{lemma}\label{lem:circschw}
\begin{enumerate}
\item[(a)] \textup{(}Classical; see~\cite{OvsienkoTabachnikov2005}.\textup{)} $\Upsilon(P_a)=0$ on $\mathbb T$ for every $a\in\mathbb D$.
\item[(b)] Let $B$ be a finite Blaschke product of degree $k\ge1$, and $\sigma=wB'/B$ on $\mathbb T$. If $k=1$, then $\Upsilon(\sigma)=0$;
  if $k\ge2$, then $\Upsilon(\sigma)>0$ at every point of $\mathbb T$.
\item[(c)] Let $\varphi$ be an automorphism of $\mathbb D$, and let $\psi$ be a real function with $\varphi(e^{i\theta})=e^{i\psi(\theta)}$.
  If $f>0$ and $\tilde f=(f\circ\psi)\,\psi'$, then $\Upsilon(\tilde f)=\psi'^2\,(\Upsilon(f)\circ\psi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) After a rotation, $a=r\in[0,1)$. With $D(t)=1+r^2-2r\cos t$ we have $P_a=(1-r^2)/D$, $P_a'/P_a=-D'/D$ and
$P_a''/P_a=-D''/D+2D'^2/D^2$, so
\[
  D^2\,\Upsilon(P_a)=-DD''+\tfrac12D'^2-\tfrac12\bigl(D^2-(1-r^2)^2\bigr).
\]
Here $D'=2r\sin t$, $D''=2r\cos t$ and $D^2-(1-r^2)^2=4r(r-\cos t)(1-r\cos t)$, and the right side expands to $0$.

(b) On the circle $\sigma=\sum_{j=1}^kf_j$ with $f_j=P_{a_j}>0$. By (a), $f_j''=\frac32f_j'^2/f_j+\frac12f_j(1-f_j^2)$. Hence
\begin{align*}
  \sigma\,\Upsilon(\sigma)&=\sum_jf_j''-\frac32\frac{(\sum_jf_j')^2}\sigma-\frac{\sigma(1-\sigma^2)}2\\
  &=\frac32\Bigl(\sum_j\frac{f_j'^2}{f_j}-\frac{(\sum_jf_j')^2}{\sum_jf_j}\Bigr)+\frac12\Bigl(\bigl(\sum_jf_j\bigr)^3-\sum_jf_j^3\Bigr).
\end{align*}
The first bracket is non-negative by the Cauchy--Schwarz inequality. The second is $0$ if $k=1$ and positive if $k\ge2$.

(c) Let $Y'=f$; then $\tilde f=(Y\circ\psi)'$. The chain rule $\operatorname{Sch}(Y\circ\psi)=\psi'^2\,(\operatorname{Sch}Y\circ\psi)+\operatorname{Sch}\psi$ gives
\[
  \Upsilon(\tilde f)=\psi'^2\,(\operatorname{Sch}Y\circ\psi)+\operatorname{Sch}\psi+\tfrac12\bigl(\psi'^2(Y'\circ\psi)^2-1\bigr)=\psi'^2\,(\Upsilon(f)\circ\psi)+\Upsilon(\psi').
\]
On the circle $\psi'=|\varphi'|$ is the Poisson kernel $P_{\varphi^{-1}(0)}$, so $\Upsilon(\psi')=0$ by (a).
\end{proof}

\begin{remark}\label{rem:flatframe}
Let $H$ be a polynomial with no zero on $\mathbb T$, let $\varphi$ be an automorphism of $\mathbb D$, and let $W=C\,(H\circ\varphi)$ with
a constant $C\neq0$. With $\psi$ as in Lemma~\ref{lem:circschw}(c), $\log|W|=\log|H|\circ\psi+\log|C|$ on the circle, and
$wW'/W=\psi'\,(zH'/H)\circ\varphi$ on the circle, with $\psi'=w\varphi'/\varphi>0$ ($H$ has variable $z=\varphi(w)$,
as in Section~\ref{sec:onezero}). So the zeros of $u'$ for $W$ and for $H$
correspond under $\psi$, with the same orders and types, $\vartheta'$ keeps its sign, and by Lemma~\ref{lem:circschw}(c) the number
$\Upsilon(-\vartheta')$ at corresponding points of $Z_-$ has the same sign. We use this for $W=(H\circ\varphi)/N_b$.
\end{remark}

\begin{corollary}\label{cor:flatindex}
Let $W$, $B$ and $\chi$ be as in Section~\ref{sec:count}, let $\zeta\in Z_\chi$ with $m_\zeta\ge2$, and let $f=-\vartheta'$ near $\zeta$
(so $f>0$ there).
\begin{enumerate}
\item[(i)] If $m_\zeta\ge3$, then $\Upsilon(f)(\zeta)=\Upsilon(\sigma)(\zeta)\ge0$, with equality if and only if $k=1$.
\item[(ii)] If $m_\zeta=2$ and $c_\zeta<0$, then $\Upsilon(f)(\zeta)>0$.
\end{enumerate}
\end{corollary}

\begin{proof}
On $\mathbb T\setminus P$ we have $\operatorname{Re}\chi=\operatorname{Re}g+\sigma=\sigma-f$. As $\chi(\zeta e^{it})=c_\zeta t^{m_\zeta}+
O(t^{m_\zeta+1})$, the function $\sigma-f$ vanishes to order at least $m_\zeta$ at $t=0$. If $m_\zeta\ge3$, then $f$, $f'$, $f''$
agree with $\sigma$, $\sigma'$, $\sigma''$ at $\zeta$, so $\Upsilon(f)(\zeta)=\Upsilon(\sigma)(\zeta)$, and Lemma~\ref{lem:circschw}(b) gives
the rest. If $m_\zeta=2$ and $c_\zeta<0$, then $f=\sigma$, $f'=\sigma'$ and $f''=\sigma''-2c_\zeta$ at $\zeta$, so
$\Upsilon(f)(\zeta)=\Upsilon(\sigma)(\zeta)-2c_\zeta/\sigma(\zeta)>0$.
\end{proof}

In particular, if $\deg B=1$, every zero of $F'$ on the circle of order at least $3$ imposes the equation $\Upsilon(-\vartheta')(\zeta)=0$
on $W$ alone, whatever the type of $\zeta$. Every one-zero pair of Table~\ref{tab:onezero}
(Theorem~\ref{thm:tablepairs}, in Section~\ref{sec:onezero}) whose $Q'$ has a zero of order $5$ on the circle has a zero of $F'$ of
order $5$ there, and so satisfies it. For pairs~\ref{pair:O12F}, \ref{pair:OT} and~\ref{pair:O14}, in the variable $z$ of Remark~\ref{rem:countrecords},
$zQ'/Q=c\,t^5+O(t^6)$ at $z=e^{it}$ with $c=iR(1)/Q(1)$, where $Q'=(z-1)^5R$; and $c_\zeta$ is a positive multiple of $c$. In
exact rational arithmetic over $\mathbb Q(i)$, $\operatorname{Re}(R(1)/Q(1))>0$ for all three pairs, so $\operatorname{Im}c_\zeta>0$:
the zero is at a strict local maximum of $u$ with $k_\zeta=5$.

\begin{proposition}\label{prop:flatmax}
Let $W$ be as in Section~\ref{sec:count}, let $\zeta\in Z_-$ be a point at which $u$ has a strict local maximum with $k_\zeta\ge3$,
and put $f=-\vartheta'$ near $\zeta$.
\begin{enumerate}
\item[(i)] If $\Upsilon(f)(\zeta)<0$, then $\iota_\zeta\le1$ for every finite Blaschke product $B$ with $\zeta\in Z_\chi$, and every
  admissible pair $(W,B)$ satisfies $\deg B\le\operatorname{wt}(W)-(k_\zeta-1)/2<\operatorname{wt}(W)$.
\item[(ii)] If $\Upsilon(f)(\zeta)\le0$, then still $\deg B\le\operatorname{wt}(W)-(k_\zeta-1)/2$ for every admissible pair $(W,B)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) At a maximum $\varepsilon_\zeta=1$, and by the definition of the index, $\iota_\zeta\ge2$ forces $m_\zeta\ge3$, or $m_\zeta=2$ and
$c_\zeta<0$. In both cases Corollary~\ref{cor:flatindex} gives $\Upsilon(f)(\zeta)\ge0$. So $\iota_\zeta\le1$. For an admissible pair
$N_{\mathbb D}(F')=0$, and Theorem~\ref{thm:count} gives
\[
  k=\sum_{\xi\in Z_\chi}\iota_\xi\le1+\sum_{\xi\in Z_-\setminus\{\zeta\}}\frac{k_\xi+\varepsilon_\xi}2=\operatorname{wt}(W)-\frac{k_\zeta+1}2+1 ;
\]
if $\zeta\notin Z_\chi$, the same bound holds without the term $1$.

(ii) If $\Upsilon(f)(\zeta)=0$ and $k\ge2$, Corollary~\ref{cor:flatindex} excludes $\iota_\zeta\ge2$ (for $k\ge2$ both of its cases
give $\Upsilon(f)(\zeta)>0$), and the proof of (i) applies. If $k=1$, the bound reads $1\le\operatorname{wt}(W)-(k_\zeta-1)/2$, which holds because $\zeta$ alone
contributes $(k_\zeta+1)/2$ to $\operatorname{wt}(W)$.
\end{proof}

\begin{proposition}\label{prop:flatnotsharp}
The hypothesis $u''\neq0$ on $Z_-$ in Corollary~\ref{cor:countsharp} cannot be dropped. More precisely, there is $W\in\mathcal S$,
univalent on a neighbourhood of the closed disk, of the form $W=(H\circ\varphi)/N_b$, where $H$ is a polynomial of degree $14$, $b\in\mathbb D$, $H(b)=0$,
$\varphi(w)=(w+b)/(1+\bar bw)$ and $N_b=(1-|b|^2)H'(b)$, and a point $\zeta\in Z_-$ at which $u$ has a strict local maximum with $k_\zeta=5$ and $\Upsilon(-\vartheta')(\zeta)<0$. For every
such $W$, every admissible pair $(W,B)$ has $\deg B\le\operatorname{wt}(W)-2$.
\end{proposition}

The proof uses pair~\ref{pair:O14} of Theorem~\ref{thm:tablepairs} and Lemmas~\ref{lem:recipek},~\ref{lem:certify} and~\ref{lem:openuniv}; it is given in Section~\ref{sec:fixeddeg}, after Lemma~\ref{lem:openuniv}.

So at a flat maximum the bound of Theorem~\ref{thm:count}(ii) can lose $(k_\zeta-1)/2$, and if
$\Upsilon(-\vartheta')(\zeta)<0$, this loss occurs for every $B$.

%% file: sections/sec7_DEG_insert.tex
\subsection{A bound for each degree}\label{sec:DEG}

In the proof of~\cite[Thm.~7.1]{JatarNg2026b} the inverse branch of $F$ fixing $0$ omits every zero of $B$, and Pick's estimate at one
zero gives $\mathcal B_d<4-\frac{529}{576}\frac{(\log2)^2}{d^2}$~\cite[Thm.~1.3, Cor.~8.10]{JatarNg2026b}; \cite[Rem.~7.3]{JatarNg2026b}
suggests that the hyperbolic geometry of $\mathbb D$ minus all the zeros does better. We confirm this for large $d$.
Here we use Lemma~\ref{lem:P}: the map $h$ of its proof is univalent and omits all of $A$. By~\cite[Lemma~2.1]{JatarNg2026b},
$\mathcal B_d$ is also the supremum of $K_0$ over the Blaschke models with $\deg B\le d$: regular admissible pairs are Blaschke models, the regularisation
keeps $\deg B$, and $B\equiv1$ gives $1/B(0)=1$.

We use the following constants. Fix
\[
  \delta_0=10^{-3},\quad \epsilon_{\max}=\sqrt{3\delta_0/2},\quad \ell_{\max}=\log\frac1{1-\epsilon_{\max}},\quad
  c_2=\frac{(2-\epsilon_{\max})^2(1-\ell_{\max}/2)^2}{1+4\pi^2},
\]
\[
  c_3=\frac4{\log(1+c_2)},\quad c_0=1+c_3\log\frac1{1-\ell_{\max}/2},\quad c_1=2\log\cosh\frac12,\quad
  {\hat M}_0=\log(4-\delta_0),
\]
\[
  q_d=c_3\log\frac{4d}{\hat M_0}+c_0,\qquad Y_d=\frac{c_1\hat M_0^2}{4d\,q_d}.
\]
Here $c_2>0.091311$, $c_3<45.778$, $c_0<1.9132$, $c_1>0.240229$ and $\hat M_0>1.386044$. The constants enter as follows:
$\delta_0$ is the threshold $K_0\ge4-\delta_0$ above which Lemma~\ref{lem:select} is used; $\epsilon_{\max}$ and $\ell_{\max}$ bound
$1-|a|$ and $\log(1/|a|)$ for the zeros $a$ of such a Blaschke model (Corollary~\ref{cor:P}(c)); $c_2$, $c_3$ and $c_0$ enter the bound
$\operatorname{mass}(a)\le\ell_a\,q(\ell_a)$ for the mass of a group of zeros in the proof of Lemma~\ref{lem:select}, with
$\ell_a=\log(1/|a|)$ and $q(\ell)=c_3\log(2/\ell)+c_0$, and $q_d=q(\hat M_0/(2d))$;
$c_1=2\log\cosh\frac12$ comes from Lemma~\ref{lem:sector} with $y=\frac12$; and $\hat M_0\le\log K_0=\sum_{a\in A}\log(1/|a|)$.

\begin{theorem}\label{thm:DEG}
For every $d\ge2$, $\mathcal B_d\le4-5.97\cdot10^{-3}/(d\log d)$, and
$\liminf_{d\to\infty}(4-\mathcal B_d)\,d\log d\ge1.005\cdot10^{-2}$. More precisely, $\mathcal B_d\le4-3.99\,Y_d$ for every $d\ge1$.
\end{theorem}

The bound $4-5.97\cdot10^{-3}/(d\log d)$ is stronger than~\cite[Thm.~1.3]{JatarNg2026b} for every
$d\ge452$, and the bound $4-3.99\,Y_d$ for every $d\ge299$.

Proposition~\ref{prop:sep} and Lemma~\ref{lem:sector} below follow Dubinin's proof of~\cite[Thm.~2.1]{Dubinin1990}: his separating
transformation, with the maps $\Xi\circ p_j$, $\Xi(z)=z/(1+z^2)$ as in the proof of Lemma~\ref{lem:sector} (the map $p_j$ of
Proposition~\ref{prop:sep} sends the bisector of $\mathcal C_j$ to the positive axis), and then a Koebe step. Since we need sectors of different
openings, we include the proofs. The bounds
$K(n)\le4^{(n-2)/(n-1)}$~\cite{BeardonMindaNg2002}, $K(n)\le4(n-1)/(n+1)$~\cite{ConteFujikawaLakic2007} and
$K(n)<4-2.263/\sqrt n$ for $n\ge8$~\cite{Crane2007} of Section~\ref{sec:intro} concern polynomials of degree $n$; they do not bound $\mathcal B_d$, since
the pairs with $\deg B\le d$ are not limited to pairs that come from polynomials of bounded degree.

For a domain $U\ni0$ in the Riemann sphere with a classical Green function $g_U$ let $r(U,0)$ be its inner radius at $0$:
$g_U(z,0)=\log(1/|z|)+\log r(U,0)+o(1)$ as $z\to0$. For simply connected $U$ this is the conformal radius, also when $\infty\in U$.
We have $r(U,0)\le r(U',0)$ if $U\subset U'$, and $r$ does not change under a conformal map that fixes $0$ with derivative $1$ there.

\begin{proposition}[after Dubinin~{\cite[Lemma~1.2]{Dubinin1990}}]\label{prop:sep}
Let $U$ be a domain with $0\in U\subset\mathbb D$ and a classical Green function. Let $n\ge2$, $\theta_1<\dots<\theta_n<\theta_1+2\pi$, let
$\mathcal C_j=\{\theta_j<\arg w<\theta_{j+1}\}$ \textup{(}$\theta_{n+1}=\theta_1+2\pi$\textup{)} have opening $\pi\alpha_j$, so that $0<\alpha_j<2$ and
$\sum_j\alpha_j=2$, and let $p_j(w)=-i(e^{-i\theta_j}w)^{1/\alpha_j}$, which maps $\mathcal C_j\cap\mathbb D$ conformally onto the right half-disk
and extends continuously and injectively to the sides. Let $\Omega_j$ be the component containing $0$ of the
open set
\[
  O_j=p_j(U\cap {\mathcal C}_j)\cup\bigl\{-\bar\zeta:\zeta\in p_j(U\cap {\mathcal C}_j)\bigr\}\cup\{p_j(w):w\in U\cap\partial {\mathcal C}_j,\ w\neq0\}\cup\{0\}.
\]
Then $\log(1/r(U,0))\ge\frac12\sum_j\alpha_j^2\log(1/r(\Omega_j,0))$.
\end{proposition}

\begin{proof}
For a domain $V\ni0$ with a classical Green function and small $\rho>0$, let $\operatorname{cap}(\rho,V)$ be the infimum of the Dirichlet
integrals $\int|\nabla v|^2$ over the Lipschitz functions $v$ with compact support in $V$ and $v=1$ on $\{|z|\le\rho\}$. Then
\[
  \operatorname{cap}(\rho,V)=\frac{2\pi}{\log(1/\rho)+\log r(V,0)+o(1)}\qquad(\rho\to0).
\]
Indeed, for $t>0$ the function $\min(g_V(\cdot,0)/t,1)$ has Dirichlet integral $2\pi/t$, the least one for the level set
$\{g_V\ge t\}$ in place of the disk; the capacity increases with the set; and for small $\rho$ the disk $\{|z|\le\rho\}$ lies between the
level sets with $t=\log(1/\rho)+\log r(V,0)\pm o(1)$.

Let $\epsilon>0$ be small, $\hat L=\log(1/\epsilon)$ and $\eta>0$, and let $u$ be a Lipschitz function with compact support in $U$, $u=1$ on
$\{|w|\le\epsilon\}$, and $\int|\nabla u|^2\le\operatorname{cap}(\epsilon,U)+\eta$. The sides of the sectors have measure zero, so
$\int|\nabla u|^2=\sum_j\int_{U\cap {\mathcal C}_j}|\nabla u|^2$. Fix $j$, and define $u_j$ on $O_j$ by $u_j=u\circ p_j^{-1}$ on
$p_j(U\cap {\mathcal C}_j)$ and on the image of $U\cap\partial {\mathcal C}_j\setminus\{0\}$, by $u_j(-\bar\zeta)=u_j(\zeta)$, and by $u_j(0)=1$. Away from $0$ the map
$p_j$ extends conformally across each side of $\mathcal C_j$ and maps it into the imaginary axis, which the reflection $\zeta\mapsto-\bar\zeta$ fixes; so $O_j$ is open and $u_j$
is Lipschitz. As $u=1$ near $0$ and $|p_j(w)|=|w|^{1/\alpha_j}$, $u_j$ has compact support in $O_j$ and $u_j=1$ on
$\{|\zeta|\le\epsilon^{1/\alpha_j}\}$. The Dirichlet integral is invariant under the conformal map $p_j$ and under $\zeta\mapsto-\bar\zeta$, so
\[
  \int_{O_j}|\nabla u_j|^2=2\int_{U\cap {\mathcal C}_j}|\nabla u|^2 .
\]
Since $\Omega_j$ is open and closed in $O_j$, the restriction of $u_j$ to $\Omega_j$, extended by $0$, competes in
$\operatorname{cap}(\epsilon^{1/\alpha_j},\Omega_j)$, and $\Omega_j\subset\mathbb D$ has a classical Green function. Hence
\[
  \operatorname{cap}(\epsilon,U)+\eta\ \ge\ \frac12\sum_j\operatorname{cap}(\epsilon^{1/\alpha_j},\Omega_j).
\]
Let $\eta\to0$ and use the asymptotics above, with $\log(1/\epsilon^{1/\alpha_j})=\hat L/\alpha_j$:
\[
  \frac{2\pi}{\hat L+\log r(U,0)+o(1)}\ \ge\ \sum_j\frac{\pi\alpha_j}{\hat L+\alpha_j\log r(\Omega_j,0)+o(1)}\qquad(\hat L\to\infty).
\]
Since $1/(\hat L+b+o(1))=1/\hat L-b/\hat L^2+o(1/\hat L^2)$ for fixed $b$, and $\sum_j\alpha_j=2$, both sides equal $2\pi/\hat L$ plus terms of order $1/\hat L^2$:
\[
  \frac{2\pi}{\hat L}-\frac{2\pi\log r(U,0)}{\hat L^2}+o\Bigl(\frac1{\hat L^2}\Bigr)\ \ge\ \frac{2\pi}{\hat L}-\frac{\pi\sum_j\alpha_j^2\log r(\Omega_j,0)}{\hat L^2}
  +o\Bigl(\frac1{\hat L^2}\Bigr).
\]
Multiplying by $\hat L^2/(2\pi)$ and letting $\hat L\to\infty$ gives $\log(1/r(U,0))\ge\frac12\sum_j\alpha_j^2\log(1/r(\Omega_j,0))$.
Dubinin~\cite{Dubinin1990} proves the inequality with level sets of $g_U$; the transformation was introduced in~\cite{Dubinin1986}
(see~\cite[p.~54]{Dubinin1990}).
\end{proof}

\begin{lemma}[one sector]\label{lem:sector}
Let $U$ be a simply connected domain with $0\in U\subset\mathbb D$, let $a\in\mathbb D\setminus U$, $a\neq0$, and $0<\alpha<2$. Apply
Proposition~\ref{prop:sep} to $U$ and a sector $\mathcal C$ of opening $\pi\alpha$ whose bisector passes through $a$, and let $\Omega$ be the
corresponding domain. Then $\log(1/r(\Omega,0))\ge\log\cosh y$, where $y=\log(1/|a|)/\alpha$, with equality when $U$ is $\mathbb D$
minus the radial slit from $a$ to the circle.
\end{lemma}

\begin{proof}
This is the Koebe step of Dubinin's proof of~\cite[Thm.~2.1]{Dubinin1990}, in our normalization. Here $p(w)=(w|a|/a)^{1/\alpha}$ and
$p(a)=x=e^{-y}$. The set $X=\widehat{\mathbb C}\setminus U$ is a continuum, and $E=X\cap {\mathcal C}\cap\mathbb D$ is a proper open subset of $X$
containing $a$. By the boundary bumping theorem~\cite[Thm.~5.6]{Nadler1992}, applied to $X\setminus E$, the closure of the component of
$E$ containing $a$ meets a side of $\mathcal C$ or the circle; let $K'$ be its image under $p$. This is a continuum in the closed right half-disk,
it contains $x$ and a point of the circle or of the imaginary axis, and $K'\cap\mathbb D$ and $\{-\bar z:z\in K'\}\cap\mathbb D$ miss $\Omega$.

The map $\Xi(z)=z/(1+z^2)=1/\mathcal J(z)$ sends $\mathbb D$ conformally onto $\mathbb C\setminus\Sigma$, $\Sigma=(-\infty,-\frac12]\cup[\frac12,\infty)$,
with $\Xi(0)=0$, $\Xi'(0)=1$ and $\Xi(-\bar z)=-\overline{\Xi(z)}$; it extends continuously to a map of the closed disk into $\widehat{\mathbb C}$ that sends
the circle onto $\Sigma\cup\{\infty\}$ and the imaginary axis into itself. So $r(\Xi(\Omega),0)=r(\Omega,0)$, and the continua $\Xi(K')$ and
$\{-\bar z:z\in\Xi(K')\}$ miss $\Xi(\Omega)$ and contain $\zeta=\Xi(x)=1/(2\cosh y)$ and $-\zeta$. Either both meet the connected set $\Sigma\cup\{\infty\}$,
or they share a point of the imaginary axis. Hence $\pm\zeta$ lie in one component $E'$ of $\widehat{\mathbb C}\setminus \Xi(\Omega)$. The
component $V$ of $\widehat{\mathbb C}\setminus E'$ containing $0$ is simply connected, contains $\Xi(\Omega)$ and omits $\pm\zeta$. Let $f$
map $\mathbb D$ conformally onto $V$ with $f(0)=0$, $f'(0)>0$. Then $f_1=\zeta f/(\zeta-f)$ is holomorphic and univalent, $f_1(0)=0$,
$f_1'(0)=f'(0)$, and $f_1$ omits $-\zeta/2$; by Koebe's one-quarter theorem $f'(0)\le2\zeta$. So $r(\Omega,0)\le r(V,0)\le2\zeta=1/\cosh y$.
For the slit domain, $\Omega$ is $\mathbb D$ minus two symmetric slits and $r(\Omega,0)=2x/(1+x^2)=1/\cosh y$.
\end{proof}

\begin{lemma}[selection]\label{lem:select}
Let $(W,B)$ be a Blaschke model with $k=\deg B$, and let $K_0\ge4-\delta_0$. For $a\in A$ put $\ell_a=\log(1/|a|)$. Then there is
$A_0\subset A$ such that the arcs $\{e^{it}:|t-\arg a|<\pi\ell_a\}$, $a\in {A_0}$, are pairwise disjoint and $\sum_{a\in {A_0}}\ell_a^2\ge
{\hat M}_0^2/(4kq_k)$.
\end{lemma}

\begin{proof}
By Corollary~\ref{cor:P}(c), $\epsilon_a=1-|a|\le\epsilon_{\max}$ and $\ell_a\le\ell_{\max}<1/2$ for every $a\in A$, and
$\sum_{a\in A}\ell_a=\log K_0\ge {\hat M}_0$. Order $A$ by decreasing $\ell_a$. Take $a$ into $A_0$ if its arc misses the arcs already taken. Assign
each remaining $b$ to an earlier $a\in {A_0}$ whose arc meets that of $b$. Then $|b|\ge|a|$, and the angle $t$ between $a$ and $b$ is
less than $2\pi\ell_a$, so $|a-b|^2\le\epsilon_a^2+t^2\le\ell_a^2(1+4\pi^2)$. As $\epsilon\ge\ell-\ell^2/2$, we have
$1-|a|^2=\epsilon_a(2-\epsilon_a)\ge(2-\epsilon_{\max})(1-\ell_{\max}/2)\,\ell_a$, and the same for $b$; so
\[
  \frac{|1-\bar ab|^2}{|a-b|^2}=1+\frac{(1-|a|^2)(1-|b|^2)}{|a-b|^2}\ \ge\ 1+c_2\,\frac{\ell_b}{\ell_a}.
\]
Hence $g_{\mathbb D}(a,b)=\log(|1-\bar ab|/|a-b|)\ge\frac12\log(1+c_2\ell_b/\ell_a)\ge\frac{\ell_b}{2\ell_a}\log(1+c_2)$, the last step by
concavity, as $\ell_b\le\ell_a$. By Lemma~\ref{lem:Z} and Koebe's growth bound, $\sum_{b\neq a}g_{\mathbb D}(a,b)\le\log(4/\epsilon_a^2)$.
So the group of $a$ ($n_a$ points, $a$ included; $\operatorname{mass}(a)$ is the sum of their $\ell_b$) satisfies, as $\epsilon_a\ge(1-\ell_{\max}/2)\,\ell_a$,
\[
  \operatorname{mass}(a)-\ell_a\ \le\ \frac{2\ell_a}{\log(1+c_2)}\log\frac4{\epsilon_a^2}=c_3\ell_a\log\frac2{\epsilon_a}
  \ \le\ c_3\ell_a\Bigl(\log\frac2{\ell_a}+\log\frac1{1-\ell_{\max}/2}\Bigr);
\]
that is, $\operatorname{mass}(a)\le\ell_a\,q(\ell_a)$ with $q(\ell)=c_3\log(2/\ell)+c_0$. Also $\operatorname{mass}(a)\le n_a\ell_a$. Let $\eta=\hat M_0/(2k)$, so that $q(\eta)=q_k$.
The groups with $\ell_a<\eta$ carry less than $k\eta=\hat M_0/2$; for the others, $\operatorname{mass}(a)^2\le n_a\ell_a^2q_k$. By the Cauchy--Schwarz
inequality and $\sum n_a\le k$, $(\hat M_0/2)^2\le k\,q_k\sum_{a\in {A_0}}\ell_a^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:DEG}]
For $d=1$, $\mathcal B_1<\sqrt{7/5}<4-3.99Y_1$ by~\cite[Cor.~8.10]{JatarNg2026b}. For $d=2,3,4$, \cite[Thm.~1.3]{JatarNg2026b} gives
$\mathcal B_d<4-\frac{529}{576}(\log2)^2/d^2\le4-3.99Y_d$ (at $d=4$: $\frac{529}{576}(\log2)^2/16>0.0275$ and $3.99Y_4<0.0011$). Let $d\ge5$ and let $(W,B)$ be a Blaschke model with
$k=\deg B\le d$. If $K_0<4-\delta_0$, then $K_0<4-3.99Y_d$, since $3.99Y_5\le\delta_0$ and $Y_d\le Y_5$. Otherwise take $A_0$ from
Lemma~\ref{lem:select}. By the proof of Lemma~\ref{lem:P}, $U=h(\mathbb D)$ is a simply connected domain with $0\in U\subset
\mathbb D\setminus A$ and $r(U,0)=r_{\rm in}K_0\ge K_0/4$. Give each $a\in {A_0}$ the sector with bisector through $a$ and opening $2\pi\ell_a$,
that is $\alpha_a=2\ell_a<1$. These sectors are disjoint, so their total opening is at most $2\pi$. If it equals $2\pi$, they are all
the sectors, and $n=|A_0|\ge2$. Otherwise the rest of the circle is a finite union of closed arcs (possibly single points), and we add one
sector over the interior of each non-degenerate one; again $n\ge2$ and every $\alpha<2$. Proposition~\ref{prop:sep} and Lemma~\ref{lem:sector} with $y=1/2$
give
\[
  \log\frac4{K_0}\ge\log\frac1{r(U,0)}\ge\frac12\sum_{a\in {A_0}}4\ell_a^2\log\cosh\frac12
  =c_1\sum_{a\in {A_0}}\ell_a^2\ge\frac{c_1\hat M_0^2}{4kq_k}=Y_k\ge Y_d.
\]
As $Y_d\le Y_5<0.0002$, $K_0\le4e^{-Y_d}\le4-3.99Y_d$. For the consequences, $Y_d\,d\log d$ increases in $d$ and tends to $c_1\hat M_0^2/(4c_3)$,
and $Y_dd^2$ increases for $d\ge2$. A direct evaluation gives $3.99\,Y_5\cdot5\log5=5.97005\ldots\cdot10^{-3}>5.970\cdot10^{-3}$, while for $d=2,3,4$ the bound
of~\cite[Thm.~1.3]{JatarNg2026b} times $d\log d$ exceeds $0.15$; further $3.99\,c_1\hat M_0^2/(4c_3)>1.0056\cdot10^{-2}$ and
$3.99\,Y_{299}>4.9446\cdot10^{-6}>4.9357\cdot10^{-6}>\frac{529}{576}(\log2)^2/299^2$; also
$5.97\cdot10^{-3}/(452\log452)>2.1603\cdot10^{-6}>2.1598\cdot10^{-6}>\frac{529}{576}(\log2)^2/452^2$, and $d/\log d$ increases for $d\ge3$.
\end{proof}

\begin{remark}
For a single radial slit from $a$ to the circle equality holds in Lemma~\ref{lem:sector}, and Proposition~\ref{prop:sep} gives $0.2402\,\ell_a^2$
for one slit, against the exact $2\log\cosh(\ell_a/2)\sim\ell_a^2/4$. For $d$ points equally spaced on $|z|=r$ with $r^d=1/4$ (these points cannot be the
zeros of $B$ in a Blaschke model, since then $K_0=4$; the example tests only Lemma~\ref{lem:select}), Dubinin's theorem~\cite[Thm.~3.2]{Dubinin1990} gives
$\log(1/r(U,0))\ge\frac2d\log\frac54$ for every simply connected $U\ni0$ in $\mathbb D$ that misses these points, with equality for the
symmetric slit domain; the selection of Lemma~\ref{lem:select}, taking the zeros in their order on the circle, keeps every second zero, and the
bound $c_1\sum_{a\in A_0}\ell_a^2$ of the proof of Theorem~\ref{thm:DEG} is then about $0.230/d$. The remaining
$\log d$ comes from Lemma~\ref{lem:Z}, which allows groups of about $\log(1/\ell_a)$ zeros at mutual distance $\approx\ell_a$. Whether
$4-\mathcal B_d\ge c/d$ holds is open.
\end{remark}

%% file: sections/sec_onezero_D4b.tex
\section{The constants in degrees one and two}\label{sec:onezero}
\newcounter{onezeropair}\renewcommand{\theonezeropair}{\Roman{onezeropair}}

Jatar and Ng~\cite[Lemma~6.2]{JatarNg2026b} build pairs with one zero from a polynomial. Let $Q$ be a polynomial with two distinct
zeros $a,b\in\mathbb D$ and with $Q'\neq0$ in $\mathbb D$, and suppose that the polynomial
\[
  H(z)=\frac{(1-\bar a z)\,Q(z)}{z-a}
\]
is univalent in $\mathbb D$. Put $\varphi(w)=(w+b)/(1+\bar bw)$, $N_b=(1-|b|^2)H'(b)$, $W=(H\circ\varphi)/N_b$ and let $B$
be the multiple of $B_a\circ\varphi$ by the constant of modulus $1$ that makes $B(0)>0$. Then $(W,B)$ is admissible, and, as $1/|B(0)|=|1-\bar ab|/|a-b|$ and
$|1-\bar ab|^2-|a-b|^2=(1-|a|^2)(1-|b|^2)$,
\[
  \frac1{|B(0)|^2}=J(a,b):=1+\frac{(1-|a|^2)(1-|b|^2)}{|a-b|^2}.
\]
With $\deg Q=4$ they obtain $\mathcal B_1\ge\sqrt{8081/6656}=1.1018\ldots$~\cite[Thm.~6.1]{JatarNg2026b}. We use the same
construction, extended to two zeros (Lemma~\ref{lem:kzero}), and Lemma~\ref{lem:certify} gives a
test in exact arithmetic; the pairs of Table~\ref{tab:onezero} have $6\le\deg Q\le18$. With one zero and $\deg Q=18$ we obtain an admissible pair with gain larger than $1.1363375$
(Theorem~\ref{thm:onezeroN18}), and with two zeros and $\deg Q=18$ one with gain larger than $1.1559837$
(Theorem~\ref{thm:twozeroK2N18}). Both gains are attained exactly by Blaschke models as well (Corollaries~\ref{cor:recordBM}
and~\ref{cor:K2N18BM}). Theorem~\ref{thm:tablepairs} and Table~\ref{tab:onezero} give the other exact pairs.

For the univalence of a polynomial $H$ of degree at most $n$, with coefficient $[z^j]H$ of $z^j$, we use the Dieudonn\'e polynomials of $H-H(0)$,
\[
  \mathcal D_c(w)=\sum_{j=1}^n [z^j]H\,U_{j-1}(c)\,w^{j-1}\qquad(c\in[-1,1]),
\]
where $U_{j-1}$ is the Chebyshev polynomial of the second kind. For $c=\cos\theta$ they satisfy
$H(ze^{i\theta})-H(ze^{-i\theta})=2i\sin\theta\;z\mathcal D_c(z)$, and $\mathcal D_1(w)=H'(w)$, $\mathcal D_{-1}(w)=H'(-w)$.

\begin{lemma}[{Dieudonn\'e's criterion~\cite{Dieudonne1931}; see also~\cite[Lemma~6.3]{JatarNg2026b}}]\label{lem:dcrit}
$H$ is univalent in $\mathbb D$ if no $\mathcal D_c$ with $c\in[-1,1]$ has a zero in $\mathbb D$.
\end{lemma}

\begin{lemma}\label{lem:dieudonne}
Suppose that no $\mathcal D_c$ with $c\in[-1,1]$ has a zero on the circle, and that $H'$ has no zero on the closed disk. Then $H$ is
univalent on a disk $\{|z|<r\}$ with $r>1$.
\end{lemma}

\begin{proof}
$\mathcal D_c(0)=H'(0)\neq0$, so no $\mathcal D_c$ vanishes identically. As no $\mathcal D_c$ has a zero on the circle, the number
$\frac1{2\pi i}\oint_{|w|=1}\mathcal D_c'/\mathcal D_c\,dw$ of zeros of $\mathcal D_c$ in $\mathbb D$ is a continuous integer-valued function of $c\in[-1,1]$, hence
constant; it is $0$ at $c=1$, where $\mathcal D_1=H'$. So no $\mathcal D_c$ has a zero on the closed disk. The set of pairs $(c,w)$ with $c\in[-1,1]$,
$|w|\le2$ and $\mathcal D_c(w)=0$ is compact, so there is $r\in(1,2)$ such that no $\mathcal D_c$ vanishes on $\{|w|\le r\}$. The Dieudonn\'e polynomials
of $H(rz)/r$ are $\mathcal D_c(rw)$, so $H(rz)/r$ is univalent in $\mathbb D$ by Lemma~\ref{lem:dcrit}.
\end{proof}

\begin{corollary}\label{cor:ES2}
The maps $W$ of the degree-one pairs of~\cite[Thm.~6.1]{JatarNg2026b} and~\cite[Rem.~6.7]{JatarNg2026b} are univalent on a
neighbourhood of the closed disk, so these pairs are not extremal. The pair of~\cite[Rem.~6.7]{JatarNg2026b} is admissible, with
gain $\sqrt{1768591361/1453520000}=1.10307\ldots$; this proves the bound $\mathcal B_1>1.1030$ stated in~\cite[Rem.~6.7]{JatarNg2026b}.
\end{corollary}

\begin{proof}
For both pairs $Q=(z-1)^4-u^4$ with $u=-x-iy$ \cite[proof of Thm.~6.1]{JatarNg2026b}, where $(x,y)=(9/16,3/8)$ for~\cite[Thm.~6.1]{JatarNg2026b}
and $(x,y)=(14/25,3/8)$ for~\cite[Rem.~6.7]{JatarNg2026b}; so $Q'=4(z-1)^3$ has no zero in $\mathbb D$.
For each pair let $H$ be the quartic of~\cite[Sect.~6]{JatarNg2026b}, with $b$, $\varphi$ and $N_b$ as at the start of this section, and $\mathcal D_c$ the Dieudonn\'e polynomial of $H-H(0)$, of formal degree
$3$ with coefficients depending on $c\in[-1,1]$. Its three quantities $\delta_1,\delta_2,\delta_3$ of Lemma~\ref{lem:SC} are real
polynomials in $c$ of degrees $6$, $12$ and $24$; an exact computation with Sturm sequences shows that they have no zero in $[-1,1]$ and
are positive at $c=0$. By Lemma~\ref{lem:SC} no $\mathcal D_c$ has a zero in the closed disk, so by compactness there is $r\in(1,1/|b|)$ such
that no $\mathcal D_c$ vanishes on $\{|w|\le r\}$. The Dieudonn\'e polynomials of $H(rz)/r$ are $\mathcal D_c(rw)$, so $H$ is univalent on $\{|z|<r\}$,
and $W=H(\varphi)/N_b$ \cite[Lemma~6.2]{JatarNg2026b} is univalent on a neighbourhood of the closed disk. As $Q'\neq0$ in $\mathbb D$,
both pairs are admissible by~\cite[Lemma~6.2]{JatarNg2026b}; for the pair of~\cite[Rem.~6.7]{JatarNg2026b},
$1/B(0)^2=1768591361/1453520000$ exactly, by~\cite[(15)]{JatarNg2026b} with $(x,y)=(14/25,3/8)$. Lemma~\ref{lem:ES} applies with $k=1$.
\end{proof}

The construction of~\cite[Lemma~6.2]{JatarNg2026b} extends to several zeros.

\begin{lemma}\label{lem:kzero}
Let $k\ge1$ and let $Q$ be a polynomial with $Q'\neq0$ in $\mathbb D$ and with $k+1$ distinct zeros $b,a_1,\dots,a_k\in\mathbb D$,
and suppose that the polynomial
\[
  H(z)=Q(z)\prod_{j=1}^k\frac{1-\bar a_jz}{z-a_j}
\]
is univalent in $\mathbb D$. With $\varphi$ and $N_b=(1-|b|^2)H'(b)$ as above, put $\eta=\prod_jB_{a_j}(b)$, $W=(H\circ\varphi)/N_b$ and
$B=(|\eta|/\eta)\prod_jB_{a_j}\circ\varphi$. Then $(W,B)$ is admissible, $\deg B=k$, and
\[
  \frac1{B(0)^2}=\prod_{j=1}^kJ(a_j,b).
\]
\end{lemma}

\begin{proof}
$H$ is a polynomial since the $a_j$ are distinct zeros of $Q$, and $H(b)=0$ since $Q(b)=0$ and $b$ is no $a_j$. As $H$ is univalent,
$H'(b)\neq0$; as $\varphi$ is an automorphism of $\mathbb D$, $W$ is univalent in $\mathbb D$, with $W(0)=H(b)/N_b=0$ and
$W'(0)=H'(b)\varphi'(0)/N_b=1$. Each $B_{a_j}\circ\varphi$ is a Blaschke factor, so $B$ is a Blaschke product of degree $k$, and
$B(0)=|\eta|>0$. Since $H\prod_jB_{a_j}=Q$, we have $(WB)'=(|\eta|/(\eta N_b))\,Q'(\varphi)\,\varphi'$, which has no zero in $\mathbb D$.
Finally $1/|B_{a_j}(b)|^2=J(a_j,b)$, by the identity at the start of this section.
\end{proof}

\begin{lemma}\label{lem:recipek}
Let $Q$, $b,a_1,\dots,a_k$, $H$, $W$ and $B$ be as in Lemma~\ref{lem:kzero}. Suppose that $Q'$ has no zero on the closed disk
and that $H$ is univalent on a disk $\{|z|<r\}$ with $r>1$. Then $(W,B)$ is a Blaschke model with $k$ zeros and gain
$\prod_{j=1}^kJ(a_j,b)^{1/2}$.
\end{lemma}

\begin{proof}
$\varphi$ is holomorphic and injective on $\{|w|<1/|b|\}$ and maps the closed disk onto itself, so by continuity it maps a disk
$\{|w|<\varrho\}$ with $1<\varrho<1/|b|$ into $\{|z|<r\}$, and $W$ is univalent there. With $W(0)=0$ and $W'(0)=1$ from the proof of
Lemma~\ref{lem:kzero}, this is (M1). (M2) is clear. By the proof of Lemma~\ref{lem:kzero}, $(WB)'=(|\eta|/(\eta N_b))\,Q'(\varphi)\,\varphi'$;
it has no zero on the closed disk, since $Q'$ has none there and $\varphi$ maps the closed disk onto itself. This is (M3). The gain is
$1/B(0)=\prod_jJ(a_j,b)^{1/2}$ by Lemma~\ref{lem:kzero}.
\end{proof}

Lemma~\ref{lem:certify} reduces admissibility to four conditions that exact arithmetic can verify.

\begin{lemma}\label{lem:certify}
Let $k\ge1$, let $Q$ be a polynomial of degree $n$, let $b,a_1,\dots,a_k\in\mathbb C$, put
$H(z)=Q(z)\prod_{j=1}^k(1-\bar a_jz)/(z-a_j)$, and let $\mathcal D_c$ be the Dieudonn\'e polynomials of $H-H(0)$. Suppose that the following
hold.
\begin{enumerate}
\item[(D)] $|b|,|a_1|,\dots,|a_k|<1$, the $k+1$ points are pairwise distinct, and $Q(b)=Q(a_1)=\dots=Q(a_k)=0$.
\item[(C)] $Q'=\Pi R$, where $R$ has no zero on the closed disk, and $\Pi$ is either a non-zero constant or a constant times
  $(z-\zeta_1)^{m_1}\cdots(z-\zeta_p)^{m_p}$ with $p\ge1$, distinct $\zeta_i$, $|\zeta_i|=1$ and $m_i\ge1$.
\item[(R)] Let $\mathcal D_c^*(w)=w^{n-1}\overline{\mathcal D_c(1/\bar w)}$, at formal degree $n-1$. The resultant $\operatorname{Res}_w(\mathcal D_c,\mathcal D_c^*)$, taken
  at formal degrees, is a polynomial in $c$ of degree at most $2(n-1)^2$, and it has no zero in $[-1,1]$.
\item[(S)] $H'$ has no zero on the closed disk.
\end{enumerate}
Then $H$ is univalent on a disk $\{|z|<r\}$ with $r>1$; the pair $(W,B)$ of Lemma~\ref{lem:kzero} is admissible, with $\deg B=k$
and $1/B(0)^2=\hat J:=\prod_{j=1}^kJ(a_j,b)$; $W$ is univalent on a disk $\{|w|<\varrho\}$ with $\varrho>1$; and if $\Pi$ is constant, $(W,B)$ is a
Blaschke model. Hence $\mathcal B_k\ge\sqrt{\hat J}$ and $K^*\ge\sqrt{\hat J}$.
\end{lemma}

\begin{proof}
By (D), $H$ is a polynomial of degree at most $n$, so each $\mathcal D_c$ has formal degree $n-1$. The Sylvester matrix of
$\mathcal D_c$ and $\mathcal D_c^*$ has size $2(n-1)$, and each entry is $0$, $[z^j]H\,U_{j-1}(c)$ or $\overline{[z^j]H}\,U_{j-1}(c)$ for
some $j\le n$, of degree at most $n-1$ in $c$; so the resultant is a polynomial in $c$ of degree at most $2(n-1)^2$. Let $c\in[-1,1]$ and suppose that
$\mathcal D_c(w_0)=0$ for some $w_0$ with $|w_0|=1$. Since $1/\bar w_0=w_0$, we get $\mathcal D_c^*(w_0)=w_0^{n-1}\overline{\mathcal D_c(w_0)}=0$, so $w_0$ is a
common zero of $\mathcal D_c$ and $\mathcal D_c^*$, and the resultant vanishes at $c$ (a common zero makes the Sylvester matrix singular, at any
formal degrees). This contradicts (R). So no $\mathcal D_c$ with $c\in[-1,1]$ has a zero on the circle, and by (S) and Lemma~\ref{lem:dieudonne} $H$ is univalent on a disk $\{|z|<r\}$ with $r>1$. By (C),
$Q'\neq0$ in $\mathbb D$, so Lemma~\ref{lem:kzero} applies: $(W,B)$ is admissible, with $\deg B=k$ and $1/B(0)^2=\hat J$. As in the proof
of Lemma~\ref{lem:recipek}, $W$ is univalent on a disk $\{|w|<\varrho\}$ with $\varrho>1$. If $\Pi$ is constant, $Q'$ has no zero on the closed
disk, and $(W,B)$ is a Blaschke model by Lemma~\ref{lem:recipek}. So $\mathcal B_k\ge\sqrt{\hat J}$, and $K^*\ge\sqrt{\hat J}$
by~\cite[Prop.~4.2]{JatarNg2026b}, which holds for every admissible pair.
\end{proof}

For $k=1$, Lemma~\ref{lem:kzero} is~\cite[Lemma~6.2]{JatarNg2026b}, with $B=(|\eta|/\eta)\,B_a\circ\varphi$. In the theorems below, (C)
and (S) are checked by Lemma~\ref{lem:SC}, and (R) as follows. The resultant is computed exactly (from residues modulo primes, with a
Hadamard bound) at the $2(n-1)^2+3$ integer points $c=0,1,\dots,2(n-1)^2+2$; its coefficients are obtained by exact
interpolation through the first $2(n-1)^2+1$ values and checked at the other two. Its imaginary part
vanishes at all of these points, and its degree is at most $2(n-1)^2$, so it has real
coefficients; Descartes' rule of signs with bisection then shows that it has no zero in $[-1,1]$. With one zero and $\deg Q=18$ we obtain the following pair.

\begin{theorem}\label{thm:onezeroN18}
Let $a$, $b$ and $Q$ be the data of pair~\ref{pair:N18} in Appendix~\ref{app:pairN18}, and let $(W,B)$ be the pair of
Lemma~\ref{lem:kzero} with $k=1$ and $a_1=a$. Then $(W,B)$ is an admissible pair with one
zero and $1/B(0)=\sqrt{J_{\rm VI}}$, where
\[
  J_{\rm VI}=J(a,b)=\frac{2842976349398406707505693241}{2201702138784778082456698880},\qquad \sqrt{J_{\rm VI}}=1.13633750601\ldots
\]
Hence $\mathcal B_1\ge\sqrt{J_{\rm VI}}$ and $K^*\ge\sqrt{J_{\rm VI}}>1.1363375$.
\end{theorem}

\begin{proof}
The facts (D), (C) with $\Pi=(z-1)^5$ and $R(1)\neq0$, (R) and (S) of Lemma~\ref{lem:certify}, with $k=1$ and $n=18$ (so in (R)
formal degree $17$ and degree at most $578$ in $c$), are checked in exact rational arithmetic over $\mathbb Q(i)$.
Lemma~\ref{lem:certify} gives the rest.
\end{proof}

Here $(WB)'$ has one zero on the circle, of order $5$, at $\varphi^{-1}(1)$, so pair~\ref{pair:N18} is not regular. Since $W$ is
univalent on a neighbourhood of the closed disk, Lemma~\ref{lem:ES} (or Corollary~\ref{cor:S2}) shows that pair~\ref{pair:N18} is not
extremal, so $\mathcal B_1>\sqrt{J_{\rm VI}}$. By Corollary~\ref{cor:recordBM}, Blaschke models attain this gain.

A larger gain comes from a pair with two zeros, with $\deg Q=18$ and $Q'$ of the same shape.

\begin{theorem}\label{thm:twozeroK2N18}
Let $b$, $a_1$, $a_2$ and $Q$ be the data of pair~\ref{pair:K2N18} in Appendix~\ref{app:pairK2N18}, and let $(W,B)$ be the pair of
Lemma~\ref{lem:kzero} with $k=2$. Then $(W,B)$ is an admissible pair with two zeros and $1/B(0)=\sqrt{J_{\rm I}}$, where $J_{\rm I}=J(a_1,b)\,J(a_2,b)$,
\[
  J_{\rm I}=\frac{2679525219362263370274816001747955444675871769085742015997}{2005184811347697816912979513414954793585480256604979855360},
\]
and $\sqrt{J_{\rm I}}=1.15598372919\ldots$; hence $\mathcal B_2\ge\sqrt{J_{\rm I}}$ and $K^*\ge\sqrt{J_{\rm I}}>1.1559837$.
\end{theorem}

\begin{proof}
The facts (D), (C) with $\Pi=(z-1)^5$ and $R(1)\neq0$, (R) and (S) of Lemma~\ref{lem:certify}, with $k=2$ and $n=18$ (so in (R)
formal degree $17$ and degree at most $578$ in $c$), are checked in exact rational arithmetic over $\mathbb Q(i)$: (R) as described after
Lemma~\ref{lem:certify}, with $581$ integer points (as in~\cite[Sect.~5]{GoelShort}). By Lemma~\ref{lem:certify}, $(W,B)$ is
admissible, with $\deg B=2$ and $1/B(0)^2=J_{\rm I}$. Hence $\mathcal B_2\ge\sqrt{J_{\rm I}}$, and $K^*\ge\sqrt{J_{\rm I}}$ by~\cite[Prop.~4.2]{JatarNg2026b}.
\end{proof}

Here $(WB)'$ has one zero on the circle, of order $5$, at $\varphi^{-1}(1)$, so pair~\ref{pair:K2N18} is not
regular; since $W$ is univalent on a neighbourhood of the closed disk, Lemma~\ref{lem:ES} shows that pair~\ref{pair:K2N18} does not
attain $\mathcal B_2$, so $\mathcal B_2>\sqrt{J_{\rm I}}$. By
Corollary~\ref{cor:K2N18BM}, Blaschke models with two zeros attain this gain.

Theorems~\ref{thm:onezeroN18} and~\ref{thm:twozeroK2N18} use~\cite[Prop.~4.2]{JatarNg2026b}, which gives $K^*\ge1/B(0)$ for every
admissible pair $(W,B)$; its proof first replaces $(W,B)$ by the regular pairs of~\cite[Lemma~2.1]{JatarNg2026b}. Since
Corollaries~\ref{cor:recordBM} and~\ref{cor:K2N18BM} give Blaschke models with the same gains, the two bounds also follow
from~\cite[Prop.~4.3]{JatarNg2026b}, whose proof is direct: it gives $K^*\ge\mu(\Omega,\Phi)$ for every domain pair $(\Omega,\Phi)$ in
which $\Omega$ is an analytic Jordan domain, and for a Blaschke model $(W,B)$ the domain $W(\mathbb D)$ and the function
$z\mapsto zB(W^{-1}(z))/B(0)$ form such a pair, with ratio $1/|B(0)|$ since $|B|=1$ on the circle.

Lemma~\ref{lem:certify} applies in the same way to the other pairs of Table~\ref{tab:onezero}. For a pair of the table, $\Pi$ is as in the caption:
$\Pi$ is constant for the Blaschke models, pairs~\ref{pair:F12c}, \ref{pair:F8s}, \ref{pair:F8p} and~\ref{pair:F8}; $\Pi=(z-1)^m$ for the
boundary pairs other than pair~\ref{pair:OT}, with $m=5$ or $m=3$ as in the caption; and $\Pi=(z-1)^5(z-\zeta_2)$, with $\zeta_2\neq1$ on the
circle, for pair~\ref{pair:OT}.

\begin{theorem}\label{thm:tablepairs}
Let one of the pairs~\ref{pair:K2N17}--\ref{pair:K2} and~\ref{pair:N17}--\ref{pair:F8} of Table~\ref{tab:onezero} be given. Let $Q$,
$b$ and $a_1$, and also $a_2$ for pairs~\ref{pair:K2N17}--\ref{pair:K2}, be its exact data (in the supporting archive), let $k$ be the number of
the $a_j$, let $n=\deg Q$, and let $\Pi$ be as above. Then (D), (C), (R) and (S) of Lemma~\ref{lem:certify} hold. So the pair
$(W,B)$ of Lemma~\ref{lem:kzero} is admissible, with $\deg B=k$ and $1/B(0)=\sqrt{\hat J}$, where $\sqrt{\hat J}$ is at least the value in the
table ($\sqrt{\hat J}$ truncated to seven decimals); and $(W,B)$ is a Blaschke model if Table~\ref{tab:onezero} lists the pair as one.
\end{theorem}

\begin{proof}
For each of these pairs the facts are checked in exact rational arithmetic over $\mathbb Q(i)$, (C) and (S) by
Lemma~\ref{lem:SC}, and (R) as described after Lemma~\ref{lem:certify}. That lemma gives the rest.
\end{proof}

For the
boundary pairs, $(WB)'$ has zeros on the circle, at the points $\varphi^{-1}(\zeta)$ with $\Pi(\zeta)=0$, so they are admissible pairs in
the sense of~\cite{JatarNg2026b}, but not Blaschke models. For pairs~\ref{pair:N17}, \ref{pair:N16}, \ref{pair:O14},
\ref{pair:O12F}, \ref{pair:O12}, \ref{pair:T6p} and~\ref{pair:T6}, Corollary~\ref{cor:recordBM} gives Blaschke models with exactly their gains. For the other boundary pairs,
$K^*\ge\sqrt{\hat J}$ comes from~\cite[Prop.~4.2]{JatarNg2026b}, as in Lemma~\ref{lem:certify}.

The next remark relates the number of zeros of $B$ to the zeros of $(WB)'$ on the circle.

\begin{remark}[A phase count]\label{rem:phasecount}
Let $(W,B)$ be admissible with $\deg B=k$, let $F=WB$ be holomorphic near the closed disk, and let $F'$ have the zeros
$\zeta_1,\dots,\zeta_p$ on the circle, of orders $m_1,\dots,m_p$ and total order $M=m_1+\dots+m_p$. With $\chi=wF'/F$ as in
Section~\ref{sec:count}, put $\operatorname{turn}_F:=\operatorname{Re}(1+wF''/F')$ on $\mathbb T\setminus\{\zeta_1,\dots,\zeta_p\}$. In $\mathbb D$, $F$ has
the $k+1$ zeros of $W$ and $B$, all simple, and $F'$ has none; $F\neq0$ on the circle, since $|F|=|W|$ there and $W$, univalent in
$\mathbb D$ with $W(0)=0$, takes no value on the circle that it takes in $\mathbb D$. Along each arc $I$ of
$\mathbb T\setminus\{\zeta_1,\dots,\zeta_p\}$ (if $p=0$, cut the circle at any point) take a continuous branch of $\arg\chi(e^{i\theta})$. By
the argument principle the changes of these branches add up to $(M-2k)\pi$: the factor $w$ gives $2\pi$, the factor $1/F$ gives
$-2(k+1)\pi$, and each factor $(w-\zeta_i)^{m_i}$ of $F'$ gives $m_i\pi$, since $\arg(e^{i\theta}-\zeta_i)$ gains $\pi$ along
$\mathbb T\setminus\{\zeta_i\}$. Moreover
\[
  \frac{d}{d\theta}\arg\chi(e^{i\theta})=\operatorname{Re}\Bigl(1+\frac{wF''}{F'}-\frac{wF'}{F}\Bigr)=\operatorname{turn}_F-\operatorname{Re}\chi,
\]
so at a point where $\arg\chi$ takes one of the values $\pi/2+j\pi$ ($j\in\mathbb Z$), which we call \emph{levels}, its
derivative is $\operatorname{turn}_F$.

Write the limits of $\arg\chi$ at the start and at the end of $I$ as $l_I+\alpha_I\pi$ and $l'_I+\alpha'_I\pi$, with levels $l_I,l'_I$
and $\alpha_I,\alpha'_I\in[0,1)$. Near $\zeta_i$, $\chi$ is a non-zero constant times $(w-\zeta_i)^{m_i}(1+O(w-\zeta_i))$, so the two
one-sided limits of $\arg\chi$ at $\zeta_i$ differ by a multiple of $\pi$, and $\alpha$ of each arc equals $\alpha'$ of the arc before it
(for $p=0$, $\alpha=\alpha'$ since the change is $-2k\pi$).
So the total change is $\sum_I(l'_I-l_I)+\pi\sum_I(\alpha'_I-\alpha_I)=\sum_I(l'_I-l_I)=(M-2k)\pi$.
\end{remark}

\begin{proposition}\label{prop:phasecount}
In the setting of Remark~\ref{rem:phasecount}, suppose that $\operatorname{turn}_F>0$ on $\mathbb T\setminus\{\zeta_1,\dots,\zeta_p\}$.
Then $k\le M/2$.
\end{proposition}

\begin{proof}
By Remark~\ref{rem:phasecount}, $\sum_I(l'_I-l_I)=(M-2k)\pi$. On an arc $I$, once $\arg\chi$ has
reached a level $l$ it stays $\ge l$, since it can meet $l$ only with positive derivative. It cannot leave a level downwards at the
start of $I$ either: if it tends to the level $l$ there, then $u=l-\arg\chi$ satisfies $u'=-\operatorname{turn}_F+|\chi|\cos\arg\chi\le|\chi|\,|u|$, as
$\operatorname{turn}_F>0$ and $|\cos\arg\chi|=|\sin u|\le|u|$, and $|\chi|$ is bounded near the start of $I$; since $u\to0$ there, Gronwall's inequality gives $u\le0$ on
$I$. So $l'_I\ge l_I$ for every arc, and $M-2k=\sum_I(l'_I-l_I)/\pi\ge0$.
\end{proof}

For the pairs of Lemma~\ref{lem:kzero}, $Q$ has variable $z=\varphi(w)$. Then $F$ is a constant times $Q\circ\varphi$, so $M$ is the total order of the zeros of $Q'$ on the
circle, and, as $w\varphi'/\varphi=|\varphi'|$ on the circle, $\operatorname{turn}_F=|\varphi'|\,\operatorname{Re}\bigl(1+zQ''(z)/Q'(z)\bigr)$
at $z=\varphi(w)$. If $Q'(z)$ is a constant times $(z-1)^mR(z)$, with $R\neq0$ on the closed disk, and $\deg Q=n$, then
for $|z|=1$
\[
  \operatorname{Re}\Bigl(1+\frac{zQ''(z)}{Q'(z)}\Bigr)=\frac{n+1}2-\frac12\sum_{R(\xi)=0}\frac{|\xi|^2-1}{|z-\xi|^2},
\]
with the zeros $\xi$ of $R$ counted with multiplicity. So pairs~\ref{pair:K2N18}, \ref{pair:K2N17}, \ref{pair:K2N16}, \ref{pair:K2N15} and~\ref{pair:K2} of
Table~\ref{tab:onezero} have $M-2k=1$, and with one zero of $Q'$ of order $5$ on the circle a pair with $k=3$ zeros needs, by Proposition~\ref{prop:phasecount}, a point $z$ of the circle where
$\sum_{R(\xi)=0}(|\xi|^2-1)/|z-\xi|^2\ge n+1$.

\begin{table}[!ht]
\centering
\begin{tabular}{ccll}
pair & $\deg Q$ & type & $\sqrt{\hat J}\ge$\\ \hline
\refstepcounter{onezeropair}\theonezeropair\label{pair:K2N18} & 18 & boundary, two zeros & 1.1559837\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:K2N17} & 17 & boundary, two zeros & 1.1518591\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:K2N16} & 16 & boundary, two zeros & 1.1509994\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:K2N15} & 15 & boundary, two zeros & 1.1466539\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:K2}   & 14 & boundary, two zeros & 1.1392755\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:N18}  & 18 & boundary       & 1.1363375\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:N17}  & 17 & boundary       & 1.1361064\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:N16}  & 16 & boundary       & 1.1358030\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:O14}  & 14 & boundary       & 1.1346063\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:OT}   & 13 & boundary       & 1.1332281\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:O12F} & 12 & boundary       & 1.1315433\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:O12}  & 12 & boundary       & 1.1306600\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:F12c} & 12 & Blaschke model & 1.1272406\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:F8s}  & 8  & Blaschke model & 1.1196072\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:F8p}  & 8  & Blaschke model & 1.1158108\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:T6p}  & 6  & boundary       & 1.1144943\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:T6}   & 6  & boundary       & 1.1143766\\
\refstepcounter{onezeropair}\theonezeropair\label{pair:F8}   & 8  & Blaschke model & 1.1138795
\end{tabular}
\caption{Exact pairs with one zero, and pairs~\ref{pair:K2N18}, \ref{pair:K2N17}, \ref{pair:K2N16}, \ref{pair:K2N15} and~\ref{pair:K2}
with two zeros (Theorems~\ref{thm:onezeroN18}--\ref{thm:tablepairs}); $\sqrt{\hat J}$ is truncated to
seven decimals.
``Blaschke model'': $Q'$ has no zero on the closed disk.
``Boundary'': $Q'=(z-1)^mR$ exactly, with $m=5$ for pairs~\ref{pair:K2N18}, \ref{pair:K2N17}, \ref{pair:K2N16}, \ref{pair:K2N15}, \ref{pair:K2}, \ref{pair:N18}, \ref{pair:N17}, \ref{pair:N16}, \ref{pair:O14}, \ref{pair:O12F} and~\ref{pair:O12} and $m=3$ for pairs~\ref{pair:T6p} and~\ref{pair:T6},
and $Q'=(z-1)^5(z-\zeta_2)R$ with $\zeta_2\neq1$ on the circle for pair~\ref{pair:OT}; $R$ has no zero on the closed disk, so $Q'\neq0$ in $\mathbb D$.
The gains of the boundary pairs~\ref{pair:N18}, \ref{pair:N17}, \ref{pair:N16}, \ref{pair:O14}, \ref{pair:O12F}, \ref{pair:O12},
\ref{pair:T6p} and~\ref{pair:T6} are also attained by Blaschke models (Corollary~\ref{cor:recordBM}),
and that of pair~\ref{pair:K2N18} by Blaschke models with two zeros (Corollary~\ref{cor:K2N18BM}).
The exact data of all eighteen pairs are in the supporting archive.}\label{tab:onezero}
\end{table}

\begin{corollary}\label{cor:Kd}
$K(n)>1.1559837$ for all sufficiently large $n$.
\end{corollary}

\begin{proof}
Take $A=1.1559837$, which is below $K^*$ by Theorem~\ref{thm:twozeroK2N18}. Since $K^*=\sup_nK(n)$
(Definition~\ref{def:K}), some $n_0$ has $K(n_0)>A$. Since $K(n)$ is nondecreasing in $n$ (\cite{Crane2006}; see also~\cite[proof of
Cor.~4.6]{JatarNg2026b}), $K(n)>A$ for all $n\ge n_0$.
\end{proof}

The proof gives no explicit degree.

\begin{remark}[Dubinin's conjecture]\label{rem:Dubinin}
Dubinin's conjecture~\cite[(1.5)]{Dubinin2024} is the following. Let $n\ge2$ and $0<t<1$. Every Blaschke product $B$ of degree $n$ with $B(0)=0$
and $|B'(0)|=t$ has a critical point $\zeta$ with $|B(\zeta)/(\zeta B'(0))|\le f_n(t)$, where $f_n(t)<1$ is the same ratio for
$z(z^{n-1}-t)/(1-tz^{n-1})$ at its critical points in $\mathbb D$~\cite[(1.5), Lemma~1]{Dubinin2024}. He remarks that this would
imply $K(n)=(n-1)/n$. Since $K(N)>1$ for some $N$~\cite{LeanMVP2026} (see also Corollary~\ref{cor:Kd}) and $K(n)$ is nondecreasing~\cite{Crane2006}, the conjecture
fails in every degree $n\ge N$; this is the contrapositive of his remark. Take $p\in\mathcal P_n$ with
$m(p)>(n-1)/n$, write $p(z)=\alpha z\prod_i(z-a_i)$, put $B^{(R)}(z)=z\prod_i(z-a_i/R)/(1-\bar a_iz/R)$, and let $R\to\infty$. Then
$R^nB^{(R)}(z/R)\to p(z)/\alpha$ locally uniformly, so by Hurwitz's theorem the $n-1$ critical points of $B^{(R)}$ in $\mathbb D$ have
ratios tending to those of $p$, while $|(B^{(R)})'(0)|\to0$ and $f_n(t)\to(n-1)/n$ as $t\to0$~\cite[Lemma~1]{Dubinin2024}. At the
critical points outside the closed disk the ratio is at least $1/|(B^{(R)})'(0)|>1$, by Schwarz's lemma. In the same way the
inequality~\cite[(1.2)]{Dubinin2024}, which by a result of Sheil-Small~\cite{SheilSmall2002} quoted there would imply $K^*\le1$,
fails for some Blaschke product in every degree $n\ge N$. For large $n$ the ratios of $B^{(R)}$ at all its critical points can be made larger than
$1.1559837$ (Corollary~\ref{cor:Kd}).
\end{remark}

%% file: sections/sec_U1_upper.tex
\subsection{An upper bound in degree one}\label{sec:B1upper}

For $0<s<1$ let $B_s$ be the factor $B_a$ of Section~\ref{sec:blaschke} with $a=s$, and put
\[
  B_s(w)=\frac{w-s}{1-sw},\qquad \sigma_s(w)=\frac{wB_s'(w)}{B_s(w)}=\frac{(1-s^2)w}{(w-s)(1-sw)},\qquad L(r)=\log\frac{1+r}{1-r},
\]
and for $\xi\neq0$
write $|\operatorname{Log}\xi|=(\log^2|\xi|+\operatorname{Arg}^2\xi)^{1/2}$, with the principal logarithm $\operatorname{Log}$; it is the
least modulus of a logarithm of $\xi$. For $W\in\mathcal S$ let $\ell$ be the holomorphic logarithm of $wW'(w)/W(w)$ with $\ell(0)=0$. By
Grunsky's theorem~\cite{Grunsky1932} (see also~\cite[Ch.~3]{Duren1983} and~\cite[(18)]{JatarNg2026b}),
\begin{equation}\label{eq:grunsky}
  |\ell(w)|\le L(|w|)\qquad(w\in\mathbb D).
\end{equation}
Jatar and Ng~\cite[Thm.~7.4]{JatarNg2026b} prove $|a|>\sqrt{5/7}$ for the zero $a$ of every admissible pair of degree one, by a
homotopy on the circle $|w|=|a|$. The same homotopy works on other circles.

\begin{lemma}\label{lem:circlehomotopy}
Let $0<s<1$, $r_0=(1-\sqrt{1-s^2})/s$, and let $r_0<\rho<1$ with $\rho\neq s$. If $|\operatorname{Log}(-\sigma_s(w))|>L(\rho)$ for every $w$ with
$|w|=\rho$, then for every $W\in\mathcal S$ the derivative $(WB_s)'$ has a zero in $\{|w|<\rho\}$.
\end{lemma}

\begin{proof}
For $0\le t\le1$ put $\widehat P_t(w)=(w-s)(1-sw)e^{t\ell(w)}+(1-s^2)w$. Since $wW'/W=e^{\ell}$, one has
$(WB_s)'(w)=W(w)\widehat P_1(w)/(w(1-sw)^2)$, as in the proof of~\cite[Thm.~7.4]{JatarNg2026b}, and $W(w)/w$ has no zero in $\mathbb D$; so it
suffices to find a zero of $\widehat P_1$ in $\{|w|<\rho\}$. Let $|w|=\rho$. Then $(w-s)(1-sw)\neq0$, so $\widehat P_t(w)=0$ would mean
$e^{t\ell(w)}=-\sigma_s(w)$; then $t\ell(w)$ is a logarithm of $-\sigma_s(w)$, and $|\operatorname{Log}(-\sigma_s(w))|\le t|\ell(w)|\le L(\rho)$ by
\eqref{eq:grunsky}, a contradiction. Hence no $\widehat P_t$ vanishes on the circle $|w|=\rho$, and by the argument principle the number of
zeros of $\widehat P_t$ in $\{|w|<\rho\}$ does not depend on $t$. The polynomial $\widehat P_0(w)=-sw^2+2w-s$ has the zeros $r_0$ and $1/r_0$, and
$r_0<\rho<1<1/r_0$; so $\widehat P_1$ has exactly one zero in $\{|w|<\rho\}$.
\end{proof}

The case $\rho=s$ is the one used in~\cite{JatarNg2026b}; there $\sigma_s$ has a pole on the circle, and the point $w=s$ is handled by
$\widehat P_t(s)=s(1-s^2)\neq0$.

\begin{theorem}\label{thm:B1upper}
Let $W\in\mathcal S$ and let $B$ be a Blaschke product of degree one with $B(0)>0$ such that $(WB)'$ has no zero in $\mathbb D$. Then the
zero $a$ of $B$ satisfies $|a|>0.84904$. Consequently
\[
  \mathcal B_1<\frac1{0.84904}=1.1778008\ldots<1.177801 .
\]
\end{theorem}

\begin{proof}
Write $a=se^{i\theta_a}$ with $0<s<1$. The function $\widetilde W(w)=e^{-i\theta_a}W(e^{i\theta_a}w)$ lies in $\mathcal S$, and $B(e^{i\theta_a}w)$
is a unimodular multiple of $B_s(w)$; so $(\widetilde WB_s)'$ has no zero in $\mathbb D$. For $s\le\sqrt{5/7}=0.845154\ldots$ this is
impossible by~\cite[Thm.~7.4]{JatarNg2026b}. For $s\in[0.845,0.849]$ we apply Lemma~\ref{lem:circlehomotopy} with $\rho=0.827$, and for
$s\in[0.849,0.84904]$ with $\rho=0.8271$. In both cases $r_0<\rho<s$, because $r_0$ is increasing in $s$ and $r_0(0.84904)<0.5556$; and
the hypothesis $|\operatorname{Log}(-\sigma_s(w))|>L(\rho)$ on $|w|=\rho$ holds for every $s$ in the range by the computation of
Appendix~\ref{app:computations}. Lemma
\ref{lem:circlehomotopy} then gives a zero of $(\widetilde WB_s)'$ in $\mathbb D$, a contradiction. Hence $|a|>0.84904$, and
$1/B(0)=1/|a|<1/0.84904$. A pair of degree zero has gain $1$. Since $\mathcal B_1$ is attained~\cite[Thm.~8.9]{JatarNg2026b},
$\mathcal B_1<1/0.84904$.
\end{proof}

\begin{remark}\label{rem:valueset}
Lemma~\ref{lem:circlehomotopy} uses only~\eqref{eq:grunsky} at each point of the circle,
and not the relations between the values of $\ell$ at different points. Rotations of the Koebe function have $\ell(w)=2\operatorname{artanh}(e^{it}w)$ with $t$ real, so they attain
equality in~\eqref{eq:grunsky} only where $\ell(w)=\pm L(|w|)$. Compare Popov's joint value region of $\log(W(w)/w)$ and $\log W'(w)$ on $\mathcal S$~\cite{Popov1965} (see the survey~\cite{Prokhorov2019})
and Grunsky's value region of $\log(W(w)/w)$~\cite{Grunsky1932}.
\end{remark}

\begin{remark}\label{rem:circlelimit}
The proof of Lemma~\ref{lem:circlehomotopy} works on any Jordan curve in $\mathbb D$ that surrounds $r_0$ and avoids $s$, with the
hypothesis $|\operatorname{Log}(-\sigma_s(w))|>L(|w|)$ on the curve. Numerically, the largest $s$ for which a circle satisfies this hypothesis is about
$0.849043$ (near $\rho=0.8271$); on the circle $\rho=s$ the corresponding value is about $0.845899$.
So Theorem~\ref{thm:B1upper} is close to the limit of this argument. An admissible pair of degree two with gain greater than $1.177801$
would show $\mathcal B_2>\mathcal B_1$, one of the questions of~\cite[Sect.~9]{JatarNg2026b}.
\end{remark}

%% file: sections/sec_U2_B2.tex
\subsection{An upper bound in degree two}\label{sec:B2upper}

We use the notation of Section~\ref{sec:B1upper}, with $|\operatorname{Log}\xi|$ the least modulus of a logarithm of
$\xi\neq0$, and we put $|\operatorname{Log}0|=+\infty$. Let $B(w)=\lambda\prod_{j=1}^{d}(w-a_j)/(1-\bar a_jw)$ be a Blaschke product of degree $d\ge1$ with
simple nonzero zeros, and put
\[
  \sigma=\frac{wB'}{B}=\sum_{j=1}^{d}\frac{(1-|a_j|^2)w}{(w-a_j)(1-\bar a_jw)}=\frac{\check N}{\check R},\qquad {\check R}=\prod_{j=1}^{d}(w-a_j)(1-\bar a_jw),
\]
\[
  \check N=\sum_{j=1}^{d}(1-|a_j|^2)\,w\prod_{l\neq j}(w-a_l)(1-\bar a_lw),\qquad \widehat P_t=\check Re^{t\ell}+\check N\quad(0\le t\le1).
\]
The proof of~\cite[Thm.~7.4]{JatarNg2026b} gives the following statement for any number of zeros and any circle in the disk.

\begin{lemma}\label{lem:homotopyd}
Let $\Delta=\{|w-w_C|\le\rho\}$ be a closed disk contained in $\mathbb D$ whose boundary circle $C$ contains no $a_j$, and assume
$|\operatorname{Log}(-\sigma(w))|>L(|w|)$ for every $w\in C$. If $wB$ has a critical point in the interior of $\Delta$, then for every $W\in\mathcal S$
the derivative $(WB)'$ has a zero in the interior of $\Delta$.
\end{lemma}

\begin{proof}
Zeros are counted with multiplicity. Since $wW'/W=e^{\ell}$ and $B/\check R=\lambda/\prod_j(1-\bar a_jw)^2$,
\[
  (WB)'=\frac Ww\,B\,(e^{\ell}+\sigma)=\frac{\lambda W}{w}\,\frac{\widehat P_1}{\prod_j(1-\bar a_jw)^2};
\]
here $W(w)/w$ extends holomorphically to $\mathbb D$ with value $1$ at $0$ and has no zero in $\mathbb D$, so the zeros of $(WB)'$ in
$\mathbb D$ are those of $\widehat P_1$. Next, $\widehat P_0=\check R(1+\sigma)$ and $(wB)'=B(1+\sigma)$, so $\widehat P_0=(wB)'\prod_j(1-\bar a_jw)^2/\lambda$, and the zeros
of $\widehat P_0$ in $\mathbb D$ are the critical points of $wB$. Let $w\in C$. Then $\check R(w)\neq0$, since $w\neq a_j$ and
$|1-\bar a_jw|\ge1-|w|>0$. If $\sigma(w)=0$, then $\widehat P_t(w)=\check R(w)e^{t\ell(w)}\neq0$. Otherwise $\widehat P_t(w)=0$ would mean $e^{t\ell(w)}=-\sigma(w)$,
so $t\ell(w)$ would be a logarithm of $-\sigma(w)$ and $|\operatorname{Log}(-\sigma(w))|\le t|\ell(w)|\le L(|w|)$ by~\eqref{eq:grunsky}, a
contradiction. Hence no $\widehat P_t$ vanishes on $C$. Since $\widehat P_t$ is jointly continuous in $(t,w)\in[0,1]\times\mathbb D$ and holomorphic in
$w$, and $\Delta\subset\mathbb D$, the number of zeros of $\widehat P_t$ inside $C$ does not depend on $t$, and it is positive at $t=0$.
\end{proof}

The disk must lie in $\mathbb D$: $\ell$ and~\eqref{eq:grunsky} are defined there only, and only the zeros of $\widehat P_0$ in $\mathbb D$ are
critical points of $wB$. A zero $a_j$ inside $C$ does no harm, since $\widehat P_0(a_j)=\check N(a_j)\neq0$, and a circle through $0$ is allowed,
since $\sigma(0)=0$.
For $w_C=0$ and $d=1$ the lemma is Lemma~\ref{lem:circlehomotopy}; unlike the circle
$|w|=s$ of~\cite[Thm.~7.4]{JatarNg2026b}, the circles used below keep away from every $a_j$.

\begin{theorem}\label{thm:B2upper}
Let $W\in\mathcal S$ and let $B$ be a Blaschke product of degree two with $B(0)>0$ such that $(WB)'$ has no zero in $\mathbb D$. Then
the zeros $a_1,a_2$ of $B$ satisfy $|a_1a_2|>61/100$. Consequently
\[
  \mathcal B_2<\frac{100}{61}=1.63934\ldots<1.639345 .
\]
\end{theorem}

\begin{proof}
The zeros of $B$ are simple and nonzero: $B(0)\neq0$, and at a multiple zero $a$ one has $(WB)'(a)=W'(a)B(a)+W(a)B'(a)=0$. A rotation
$W(w)\mapsto e^{-i\theta}W(e^{i\theta}w)$, $B(w)\mapsto B(e^{i\theta}w)$ (as in the proof of Theorem~\ref{thm:B1upper}) and the
conjugation $W(w)\mapsto\overline{W(\bar w)}$, $B(w)\mapsto\overline{B(\bar w)}$ keep the hypotheses and $|a_1a_2|=B(0)$. Rotating the
zero of larger modulus to the positive axis, we may assume $a_1=r_1\in(0,1)$, $a_2=x_2+iy_2$ with $y_2\ge0$, $0<|a_2|\le r_1$ and
$a_2\neq a_1$. Suppose $r_1|a_2|\le61/100$. The compact set
\[
  X_{61}=\{(r_1,x_2,y_2):0\le r_1\le1,\ x_2^2+y_2^2\le r_1^2,\ y_2\ge0,\ r_1\sqrt{x_2^2+y_2^2}\le61/100\}
\]
is covered by finitely many boxes, products of three closed intervals with rational ends, and each box comes with a rational point
$w_C$ and a rational $\rho>0$ such that, for every parameter in the box: (i) $|w_C|+\rho\le199/200$, $|a_2|<1$, and the circle
$C=\{|w-w_C|=\rho\}$ has distance more than $1/200$ from $a_1$ and from $a_2$; (ii) $|\operatorname{Log}(-\sigma(w))|>L(|w|)$ for every $w\in C$; and
(iii) at one rational point of the box, $\widehat P_0$ has $m\ge1$ zeros inside $C$. By (i), $\check R\neq0$ on $C$, since
$|w-a_j|>1/200$ and $|1-\bar a_jw|\ge1-|w|\ge1/200$, and by (ii), $1+\sigma\neq0$ on $C$, since $|\operatorname{Log}(-\sigma)|>L(|w|)\ge0=|\operatorname{Log}1|$; so $\widehat P_0=\check R(1+\sigma)$ has
no zero on $C$ for any parameter in the box. The coefficients of $\widehat P_0$ are polynomials in $(r_1,x_2,y_2)$, so by the argument principle
the number of zeros of $\widehat P_0$ inside $C$ is $m\ge1$ on the whole box; by (i) these zeros lie in $\mathbb D$, so they are critical points
of $wB$. Lemma~\ref{lem:homotopyd} with the circle of the box containing $(r_1,x_2,y_2)$ gives a zero of $(WB)'$ in $\mathbb D$, a
contradiction. Hence $|a_1a_2|>61/100$. The points of $X_{61}$ with $r_1=1$, $a_2=0$ or $a_2=a_1$ are not of this form; they only make $X_{61}$
compact, and all functions used are continuous there by (i). Finally, $1/B(0)=1/|a_1a_2|<100/61$, a pair of degree at most one has
gain less than $\sqrt{7/5}=1.18321\ldots<100/61$ by~\cite[Thm.~7.4, Cor.~8.10]{JatarNg2026b}, and $\mathcal B_2$ is attained~\cite[Thm.~8.9]{JatarNg2026b};
so $\mathcal B_2<100/61$.
\end{proof}

The computation that gives the boxes and checks (i)--(iii) is described in Appendix~\ref{app:computations}.

%% file: sections/sec_fixeddeg.tex
\section{Fixed-degree optima}\label{sec:fixeddeg}

The pairs of Section~\ref{sec:onezero} with $B$ of degree one come from the construction of~\cite[Lemma~6.2]{JatarNg2026b} with a polynomial of some
degree $n$. Theorem~\ref{thm:S} improves such a pair, but its perturbation is a polynomial whose degree grows with the number of its
Hermite conditions. We show that the improvement can be made without raising the degree as long as the pair has few boundary
defects. So a pair that is best among those of degree $n$ must have many defects (Theorem~\ref{thm:fixeddeg}), in the way a best
approximation from an $(n+1)$-dimensional space attains its error at $n+2$ points (Chebyshev's alternation theorem).

We use the notation of Section~\ref{sec:onezero}, with $z$ the variable of $Q$ and $H$ and $w$ that of $W$. Let $\mathcal L_n$\label{term:Ln} be the
set of pairs $(W,B)$ given there by a polynomial $Q$ of degree at most $n$: $a\neq b$ in $\mathbb D$, $Q(a)=Q(b)=0$, $Q'\neq0$ in
$\mathbb D$, $H=(1-\bar az)Q/(z-a)$ univalent in $\mathbb D$, $W=(H\circ\varphi)/N_b$, and $B$ the multiple of $B_a\circ\varphi$ by the
constant of modulus $1$ with $B(0)>0$. Let $\mathcal G_n$ be the set of pairs given in the same way, $W=(H\circ\varphi)/N_b$ and $B$ the multiple of
$B_a\circ\varphi$ by the constant of modulus $1$ with $B(0)>0$, where $H$
is a polynomial of degree at most $n$, $a,b\in\mathbb D$, $H(b)=0$, $H$ is univalent in $\mathbb D$ and $(HB_a)'\neq0$ in $\mathbb
D$; here $HB_a$ need not be a polynomial. This is the first of the two approaches described in~\cite[Sect.~6]{JatarNg2026b}. In
$\mathcal G_n$, $a\neq b$, since otherwise $HB_a$ has a double zero at $b$; and $\mathcal L_n\subset\mathcal G_n$. Both kinds of
pairs are admissible, with gain $\sqrt{J(a,b)}$, and $F=WB$ is a constant multiple of $(HB_a)\circ\varphi$, so the zeros of $F'$ on
$\mathbb T$ are the points $\varphi^{-1}(\xi)$ for the zeros $\xi$ of $(HB_a)'$ on $\mathbb T$, with the same orders. $W$ is rational,
with the only pole $-1/\bar b$ if $b\neq0$, and a polynomial if $b=0$; so $W$ is holomorphic past the circle, and
Lemma~\ref{lem:D} applies to it.

For such a pair let $z_1,\dots,z_p$ be the zeros of $F'$ on $\mathbb T$, of orders $m_1,\dots,m_p$; let
$\mathrm{Crit}=\{c_1,\dots,c_q\}$, and let $\{\zeta_l,\zeta_l'\}$ $(1\le l\le r)$ be the contact pairs of $W$; and let $e$ be the
number of contact points that are also some $w_i$. Put
\[
  n_H=2+\sum_{i=1}^p(m_i+1)+2q+2r-e,
\]
the number of Hermite conditions in the proof of Theorem~\ref{thm:S}. We call $n_H-2$ the weighted number of boundary defects\label{term:defects} of the pair. Here ``local'', as in ``local maximiser'',
refers to the topology of the coefficients of the triples $(H,a,b)$ for $\mathcal G_n$, resp.\ $(Q,a,b)$ for $\mathcal L_n$.

\begin{theorem}\label{thm:fixeddeg}
Let $(W,B)$ be a pair in $\mathcal G_n$, resp.\ in $\mathcal L_n$, with data $(H,a,b)$, resp.\ $(Q,a,b)$.
\begin{enumerate}
\item[(G)] If $n_H\le n+2$, then for every small $\delta>0$ there is a pair in $\mathcal G_n$ with data $(H_\delta,a_\delta,b)$
  and gain $(1-\delta)^{-1}/B(0)$, where $H_\delta\to H$ coefficientwise and $a_\delta\to a$ as $\delta\to0$.
\item[(L)] If $n_H\le n+1$, then for every small $\delta>0$ there is a pair in $\mathcal L_n$ with data $(Q_\delta,a_\delta,b)$
  and gain $(1-\delta)^{-1}/B(0)$, where $Q_\delta\to Q$ coefficientwise and $a_\delta\to a$ as $\delta\to0$.
\end{enumerate}
In particular a local maximiser of the gain over $\mathcal G_n$ has $n_H\ge n+3$, and a local maximiser over $\mathcal L_n$ has
$n_H\ge n+2$; a local maximiser over $\mathcal L_n$ such that $F'$ has no zero on $\mathbb T$ has $q+r\ge n/2$.
\end{theorem}

\begin{corollary}\label{cor:defectgrowth}
Suppose that for each $n$ the gain has a local maximiser $(W_n,B_n)$ over $\mathcal L_n$, and that $\sum_i(m_i+1)\le {\mathcal X}$ for all $n$.
Then $q_n+r_n\ge(n-\mathcal X)/2$: the number of boundary critical points plus the number of contact pairs grows at least linearly in $n$.
\end{corollary}

By Lemma~\ref{lem:D} each single pair has finitely many defects; the growth is what Theorem~\ref{thm:fixeddeg} forces. The
corollary follows from $n_H\ge n+2$ with $e\ge0$, and the last statement of the theorem is the case $p=e=0$. When $\deg Q=n$,
Theorem~\ref{thm:degup} below gives $n_H\ge n+3$.

\begin{proof}[Proof of Theorem~\ref{thm:fixeddeg}]
Let $\alpha=\varphi^{-1}(a)$, the zero of $B$; $\alpha\neq0$ as $a\neq b$.

\emph{Step 1: the conditions.} Let $U_1$ and the conditions be as in the proof of Theorem~\ref{thm:S}, with $U_1$ also free of
$-1/\bar b$. Here $B_\delta$ is $B$ with its zero $\alpha$ replaced by $(1-\delta)\alpha$, so $B_\delta(0)=(1-\delta)B(0)$, and
$B_\delta$ is a unimodular multiple of $B_{a_\delta}\circ\varphi$ with $a_\delta=\varphi((1-\delta)\alpha)$, a smooth function of
$\delta$ with $a_0=a$. We impose the Hermite conditions of that proof at the distinct nodes $0$, $w_i$, $c_j$, $\zeta_l$, $\zeta_l'$
except $\upsilon'(0)=0$: there are $n_H-1$ of them, with data bounded uniformly in $\delta$.

\emph{Step 2: $\upsilon=\mathfrak p\circ\varphi$.} For a polynomial $\mathfrak p$, the derivatives of orders $0,\dots,s$ of $\mathfrak p\circ\varphi$ at a node $w_0$
are an invertible triangular transform (with diagonal $\varphi'(w_0)^k\neq0$) of those of $\mathfrak p$ at $\varphi(w_0)$. So the conditions on
$\upsilon$ are $n_H-1$ Hermite conditions on $\mathfrak p$ at the distinct fixed nodes $\varphi(0)=b$ (of order $0$ only),
$\varphi(w_i)$, $\varphi(c_j)$, $\varphi(\zeta_l)$, $\varphi(\zeta_l')$, with data bounded uniformly in $\delta$.

In case (G), $n_H-1\le n+1$; let $\mathfrak p_\delta$ be the interpolant of degree at most $n_H-2\le n$. As the nodes are fixed
and the data bounded, its coefficients are bounded uniformly in $\delta$.

In case (L), $\check Q=Q/(z-a)$ is a polynomial of degree at most $n-1$ with $\check Q(b)=0$, and $H=(1-\bar az)\check Q$. Seek
\[
  \mathfrak p_\delta=g_\delta+(1-\bar a_\delta z)\,r_\delta,\qquad g_\delta=\frac{\bar a-\bar a_\delta}{\delta}\,\frac{z\check Q}{N_b},\qquad
  \deg r_\delta\le n-1 .
\]
The coefficients of $g_\delta$ are bounded uniformly in $\delta$. On the closed disk $1-\bar a_\delta z\neq0$, so at each node the
multiplication by $1-\bar a_\delta z$ is an invertible triangular map on jets, with inverse bounded uniformly in $\delta$. Subtracting
the jets of $g_\delta$ and dividing, the conditions on $\mathfrak p$ become $n_H-1\le n$ Hermite conditions on $r_\delta$ at the same
nodes, with bounded data (at $b$: $r_\delta(b)=0$, as $g_\delta(b)=0$). Let $r_\delta$ be the interpolant of degree at most
$n_H-2\le n-1$; its coefficients, and those of $\mathfrak p_\delta$, are bounded uniformly in $\delta$, and $\deg {\mathfrak p}_\delta\le n$.

In both cases $\upsilon_\delta=\mathfrak p_\delta\circ\varphi$ satisfies the conditions and is bounded in every $C^m(U_1)$ uniformly in $\delta$.

\emph{Step 3: the scale.} The rest of the proof of Theorem~\ref{thm:S} uses only these conditions and these bounds; the condition
$\upsilon'(0)=0$ served there only to get $W_\delta'(0)=1$. Here $W_\delta=W+\delta\upsilon_\delta$ has $W_\delta(0)=0$ and
$W_\delta'(0)=1+\delta\upsilon_\delta'(0)\neq0$ for small $\delta$. So $\widetilde W_\delta=W_\delta/(1+\delta\upsilon_\delta'(0))$ is
univalent on a neighbourhood of the closed disk, $\widetilde W_\delta\in\mathcal S$, and $(\widetilde W_\delta B_\delta)'$ has the zeros
of $(W_\delta B_\delta)'$, so none in $\mathbb D$, for all small $\delta>0$.

\emph{Step 4: the pair stays in the family.} Put $H_\delta=H+\delta N_b\mathfrak p_\delta$, a polynomial of degree at most $n$, and
$N_\delta=(1-|b|^2)H_\delta'(b)=N_b(1+\delta\upsilon_\delta'(0))$. As $\mathfrak p_\delta(b)=\upsilon_\delta(0)=0$, $H_\delta(b)=0$ and
$(H_\delta\circ\varphi)/N_\delta=\widetilde W_\delta$. So $H_\delta$ is univalent in $\mathbb D$, and $(H_\delta B_{a_\delta})\circ\varphi$
is a non-zero constant multiple of $\widetilde W_\delta B_\delta$, so $(H_\delta B_{a_\delta})'\neq0$ in $\mathbb D$. Hence
$(H_\delta,a_\delta,b)$ defines a pair in $\mathcal G_n$, namely $(\widetilde W_\delta,B_\delta)$, with gain
$1/B_\delta(0)=(1-\delta)^{-1}/B(0)$. In case (L), $\delta N_bg_\delta=(\bar a-\bar a_\delta)z\check Q$, so
\[
  H_\delta=(1-\bar az)\check Q+(\bar a-\bar a_\delta)z\check Q+\delta N_b(1-\bar a_\delta z)r_\delta=(1-\bar a_\delta z)(\check Q+\delta N_br_\delta),
\]
and $Q_\delta:=H_\delta B_{a_\delta}=(z-a_\delta)(\check Q+\delta N_br_\delta)$ is a polynomial of degree at most $n$ with
$Q_\delta(a_\delta)=Q_\delta(b)=0$, $Q_\delta'\neq0$ in $\mathbb D$ and $H_\delta=(1-\bar a_\delta z)Q_\delta/(z-a_\delta)$; with
$a_\delta\neq b$ for small $\delta$, this is a pair in $\mathcal L_n$. No node outside the disk and no condition on $a$ is needed.

\emph{Step 5: nearness.} $H_\delta-H=\delta N_b\mathfrak p_\delta=O(\delta)$ coefficientwise, $a_\delta\to a$, and $b$ is fixed; in case (L),
$Q_\delta-Q=(a-a_\delta)\check Q+\delta N_b(z-a_\delta)r_\delta=O(\delta)$.
\end{proof}

\begin{remark}\label{rem:OTimprove}
For pair~\ref{pair:OT}, read as a pair in $\mathcal L_{13}$, Theorem~\ref{thm:tablepairs} and Lemma~\ref{lem:certify} show that $H$ is
univalent past the circle, so $q=r=e=0$, and, by (C), that $F'$ has on $\mathbb T$ exactly the two zeros of orders $5$ and $1$. So $n_H=2+6+2=10\le n+1=14$,
and Theorem~\ref{thm:fixeddeg}(L) gives pairs in $\mathcal L_{13}$ near pair~\ref{pair:OT} with larger gains, with no explicit
constant. Raising the degree of $Q$ by one gains nothing to first order:
by Lemma~\ref{lem:gauge}, an automorphism of the disk removes the new top coefficient to first order and keeps the gain.
\end{remark}

\begin{remark}\label{rem:Gn}
A pair in $\mathcal G_n$ such that $F'$ has no zero on $\mathbb T$ can be improved within $\mathcal G_n$ by moving $a$ alone: keep $H$
and replace $a$ by $a_\delta$. Then $F'\neq0$ on the closed disk, and $B_\delta\to B$ in $C^1$ on the closed disk, so
$(WB_\delta)'\neq0$ there for small $\delta$. So every local maximiser over $\mathcal G_n$ has $p\ge1$, in addition to $n_H\ge n+3$; in
particular the Blaschke models~\ref{pair:F12c}, \ref{pair:F8s}, \ref{pair:F8p} and~\ref{pair:F8} of Table~\ref{tab:onezero} can be improved in this way. In $\mathcal L_n$
this argument fails, since $H$ must keep the factor $1-\bar az$.
\end{remark}

\medskip\noindent\emph{Raising the degree of $Q$ by one.} Theorem~\ref{thm:fixeddeg}(L) keeps $b$ fixed. Letting $b$ move as well, we show that a
local maximiser with $\deg Q=n$ has a defect count $n_H$ one larger: to first order, raising the degree by one is a change of variables by an
automorphism of the disk. For $y\in\mathbb D$ put $\varphi_y(w)=(w+y)/(1+\bar yw)$, so that $\varphi=\varphi_b$, and write $[z^j]P$ for the
coefficient of $z^j$ in a polynomial $P$.

\begin{lemma}\label{lem:gauge}
Let $Q$ be holomorphic near the closed disk, let $a\neq b$ in $\mathbb D$ with $Q(a)=Q(b)=0$, suppose that $H=(1-\bar az)Q/(z-a)$
has $H'(b)\neq0$, and let $(W,B)$ be given by the formulas of Section~\ref{sec:onezero}, with $B(0)>0$. Let $\psi$ be an
automorphism of $\mathbb D$. Then the data $(Q\circ\psi,\psi^{-1}(a),\psi^{-1}(b))$ give the pair
$w\mapsto\bigl(e^{-it}W(e^{it}w),\,B(e^{it}w)\bigr)$ for some $t\in\mathbb R$, and their function $H$ is a unimodular multiple of
$H\circ\psi$. In particular the two pairs have the same gain, they are admissible together, and their boundary defects correspond
under $w\mapsto e^{-it}w$, with the same orders.
\end{lemma}

\begin{proof}
Since $HB_a=Q$, $F=WB$ is a constant multiple of $Q\circ\varphi_b$, and $B$ is the
Blaschke factor with $B(0)>0$ whose zero is $\varphi_b^{-1}(a)$; with $W'(0)=1$, the pair is determined by $Q\circ\varphi_b$ and
$\varphi_b^{-1}(a)$. The automorphisms $\psi\circ\varphi_{\psi^{-1}(b)}$ and $\varphi_b$ both take $0$ to $b$, so
$\psi\circ\varphi_{\psi^{-1}(b)}=\varphi_b\circ\rho$ with $\rho(w)=e^{it}w$. So the data $(Q\circ\psi,\psi^{-1}(a),\psi^{-1}(b))$
give $(Q\circ\varphi_b)\circ\rho$ and $\rho^{-1}(\varphi_b^{-1}(a))$, that is, a constant multiple of $F\circ\rho$ and the factor $B\circ\rho$, and $W'(0)=1$ fixes the
constant. Finally $B_a\circ\psi$ is a unimodular multiple of $B_{\psi^{-1}(a)}$, which gives the statement on $H$.
\end{proof}

\begin{lemma}\label{lem:firstorder}
Let $(W,B)$ be as in Theorem~\ref{thm:S}, with the points $c_j$ and the contact pairs $\{\zeta_l,\zeta_l'\}$ of Lemma~\ref{lem:D},
and let $U_1$ be a compact neighbourhood of the closed disk on which $W$ is holomorphic. Let $\upsilon_\delta$ $(0<\delta<\delta_0)$ be
holomorphic on $U_1$, bounded in every $C^m(U_1)$ uniformly in $\delta$, with $\upsilon_\delta(0)=0$, and suppose that
\[
  \varpi_j(\upsilon_\delta):=2\operatorname{Re}\Bigl(\bar c_j\,\frac{-\upsilon_\delta'(c_j)}{W''(c_j)}\Bigr)\ge\varpi_0,\qquad
  \varpi_l(\upsilon_\delta):=\operatorname{Re}\Bigl(\bar\zeta_l'\,\frac{\upsilon_\delta(\zeta_l)-\upsilon_\delta(\zeta_l')}{W'(\zeta_l')}\Bigr)\ge\varpi_0
\]
for all $j$, $l$ and $\delta$, with $\varpi_0>0$ fixed. Then $W+\delta\upsilon_\delta$ is univalent on a neighbourhood of the closed disk for all small
$\delta$.
\end{lemma}

\begin{proof}
We use the notation of the proof of Theorem~\ref{thm:S}. There the paragraphs on the defects, on local injectivity and on global
injectivity use $\upsilon_\delta$ only through these bounds and through $c_\delta=c-\delta\upsilon_\delta'(c)/W''(c)+O(\delta^2)$ and
$\tau_\delta(\zeta_1)-\zeta_2=\delta(\upsilon_\delta(\zeta_1)-\upsilon_\delta(\zeta_2))/W'(\zeta_2)+O(\delta^2)$. In general these give
$\log|c_\delta|=\varpi_j\delta/2+O(\delta^2)$; $\log|\beta_\delta(c)|=\varpi_j\delta+O(\delta^2)$, since
$\beta_\delta(c)=2c_\delta-c+O(\delta^2)$; and $\log|\tau_\delta(\zeta_1)|=\varpi_l\delta+O(\delta^2)$. So $|c_\delta|>1$ and
$G_\delta(1,0)\ge\varpi_0\delta-C\delta^2$, and the inequality of the local injectivity holds with $\varpi_0$ in place of $\varpi$;
the rest of those paragraphs is unchanged. They do not use the conditions at the $w_i$, which serve only to keep $F_\delta'\neq0$ in
$\mathbb D$: near a $w_i$ that is not a contact point, $W'\neq0$, since $F'(c)\neq0$ at every $c\in\mathrm{Crit}$, and the segment
argument applies there.
\end{proof}

\begin{theorem}\label{thm:degup}
Let $(W,B)$ be a pair in $\mathcal L_n$ with data $(Q,a,b)$, where $\deg Q=n$, and suppose that $n_H\le n+2$. Then for every
small $\delta>0$ there is a pair in $\mathcal L_n$ with data $(Q^\sharp,a^\sharp,b^\sharp)$ and gain at least
$(1-\delta)^{-1}/B(0)-C\delta^2$, with $C$ independent of $\delta$, where $Q^\sharp\to Q$ coefficientwise, $a^\sharp\to a$ and
$b^\sharp\to b$ as $\delta\to0$. In particular, a local maximiser of the gain over $\mathcal L_n$ with $\deg Q=n$ has
$n_H\ge n+3$; if moreover $F'$ has no zero on $\mathbb T$, then $q+r\ge(n+1)/2$.
\end{theorem}

\begin{proof}
The plan. The proof of Theorem~\ref{thm:fixeddeg}(L) gives the gain factor $(1-\delta)^{-1}$, but in degree $n+1$ (Step~1). A disk
automorphism $\psi_\delta$ removes the new top coefficient up to $O(\delta^2)$ (Step~2, with Lemma~\ref{lem:gauge}); the result is not a
polynomial, so Step~3 replaces it by a polynomial $Q^\sharp$ of degree at most $n$ whose derivative has the same zeros on $\mathbb T$.
Step~4 shows that the new map is still univalent, and Step~5 compares the gains.

Below, $C$ is independent of $\delta$. Put $\xi_i=\varphi(w_i)$; then $Q'$ has on the closed disk exactly the zeros $\xi_i\in\mathbb
T$, of orders $m_i$, and $\sum_im_i\le n-1$ as $\deg Q'=n-1$.

\emph{Step 1: one degree up.} The pair lies in $\mathcal L_{n+1}$, and there $n_H\le(n+1)+1$. So the proof of
Theorem~\ref{thm:fixeddeg}(L) in $\mathcal L_{n+1}$ gives, for small $\delta$, the pair $(\widetilde W_\delta,B_\delta)$ in
$\mathcal L_{n+1}$ with data $(Q_\delta,a_\delta,b)$, where $a_\delta=\varphi((1-\delta)\alpha)$,
$Q_\delta=(z-a_\delta)(\check Q+\delta N_br_\delta)$ with $\deg {\check Q}=n-1$, $\deg r_\delta\le {n_H}-2\le n$ and $r_\delta$ bounded, and
$\widetilde W_\delta=(W+\delta\upsilon_\delta)/(1+\delta\upsilon_\delta'(0))$ with $\upsilon_\delta$ bounded in every $C^m(U_1)$,
$\upsilon_\delta(0)=0$, $\varpi_j(\upsilon_\delta)=2$ and $\varpi_l(\upsilon_\delta)=1$. So $Q_\delta-Q=O(\delta)$, and the
coefficient of degree $n+1$ is $[z^{n+1}]Q_\delta=\delta N_b[z^n]r_\delta$. The conditions at the $w_i$ make
$(\widetilde W_\delta B_\delta)'$ vanish to order at least $m_i$ at $w_i$, and its derivative of order $m_i$ there tends to that of
$F'$, which is not $0$. As $F'\neq0$ elsewhere on the closed disk, for small $\delta$ the zeros of $Q_\delta'$ on the closed disk are
the $\xi_i$, with the orders $m_i$.

\emph{Step 2: the gauge.} Define $s_\delta$ by $\bar s_\delta\,n\,[z^n]Q=[z^{n+1}]Q_\delta$, so that $s_\delta=O(\delta)$, and put
$\psi_\delta=\varphi_{s_\delta}$. On $D_1=\{|z|\le1+\eta\}$, with $\eta\in(0,1)$ fixed below, $\psi_\delta(z)=z+s_\delta-\bar
s_\delta z^2+O(\delta^2)$, so $Q_\delta\circ\psi_\delta=\widetilde Q_\delta+O(\delta^2)$ in $C^k(D_1)$ for every $k$, where
$\widetilde Q_\delta=Q_\delta+(s_\delta-\bar s_\delta z^2)Q'$ (by Taylor's formula $Q_\delta\circ\psi_\delta=Q_\delta+(\psi_\delta-z)Q_\delta'+O(\delta^2)$,
as $Q_\delta-Q=O(\delta)$; Cauchy's estimates on a slightly larger disk give the derivatives). As $[z^{n+1}](z^2Q')=n\,[z^n]Q$, $\deg\widetilde Q_\delta\le n$. By
Lemma~\ref{lem:gauge}, the data $(Q_\delta\circ\psi_\delta,\hat a,\hat b)$ with $\hat a=\psi_\delta^{-1}(a_\delta)$ and
$\hat b=\psi_\delta^{-1}(b)$ give the pair $(\widetilde W_\delta,B_\delta)$ turned by $w\mapsto e^{it_\delta}w$, but
$Q_\delta\circ\psi_\delta$ is not a polynomial.

\emph{Step 3: the same boundary zeros in degree $n$.} As $Q_\delta\circ\psi_\delta$ is not a polynomial, we replace it by a
polynomial $Q^\sharp$ of degree at most $n$ whose derivative has the same zeros on $\mathbb T$, at a cost $O(\delta^2)$. Put $\hat z_i=\psi_\delta^{-1}(\xi_i)\in\mathbb T$ and
$\Pi=\prod_i(z-\hat z_i)^{m_i}$. By Step~1, $(Q_\delta\circ\psi_\delta)'=\Pi Y_\delta$ with $Y_\delta$ holomorphic on $D_1$, and
$Y_\delta\to Y_0=Q'/\prod_i(z-\xi_i)^{m_i}$ uniformly on $D_1$, by the maximum principle on circles of a fixed radius about the
$\xi_i$. $Y_0$ has no zero on the closed disk; we fix $\eta$ so that it has none on $D_1$, and then $Y_\delta$ has none for small
$\delta$. Divide: $\widetilde Q_\delta'=\Pi A_\delta+V_\delta$ with $\deg V_\delta<\sum_im_i$. By Step~2, the derivatives of
$\widetilde Q_\delta'-(Q_\delta\circ\psi_\delta)'$ are $O(\delta^2)$ on $D_1$; at $\hat z_i$, those of orders below $m_i$ are the
derivatives of $V_\delta$, and the nodes $\hat z_i$ stay apart, so $V_\delta=O(\delta^2)$. Then $\Pi(A_\delta-Y_\delta)=O(\delta^2)$
on $D_1$, so $A_\delta-Y_\delta=O(\delta^2)$ on $D_2=\{|z|\le1+\eta/2\}$ by the maximum principle again, and $A_\delta$ has no zero on
$D_2$. Put
\[
  Q^\sharp(z)=\int_{\hat b}^z\Pi A_\delta,\qquad b^\sharp=\hat b .
\]
Then $\deg Q^\sharp\le n$, $Q^\sharp(b^\sharp)=0$, and $Q^\sharp-Q_\delta\circ\psi_\delta=O(\delta^2)$ in $C^k(D_2)$, as both vanish
at $\hat b$ and $D_2$ is convex. $Q_\delta\circ\psi_\delta$ has a simple zero at $\hat a$, with derivative bounded away from $0$ as
$Q'(a)\neq0$, so by Rouch\'e's theorem $Q^\sharp$ has a simple zero $a^\sharp=\hat a+O(\delta^2)$, and $a^\sharp\neq b^\sharp$. The
derivative $\Pi A_\delta$ of $Q^\sharp$ has no zero in $\mathbb D$, and on $\mathbb T$ exactly the zeros $\hat z_i$, of orders $m_i$.

\emph{Step 4: univalence.} If $f(z_0)=0$, then $f(z)/(z-z_0)=\int_0^1f'(z_0+x(z-z_0))\,dx$ on the convex set $D_2$. So
$H^\sharp=(1-\bar a^\sharp z)Q^\sharp/(z-a^\sharp)$ differs by $O(\delta^2)$ in $C^{k-1}(D_2)$ from the function
$(1-\bar{\hat a}z)(Q_\delta\circ\psi_\delta)/(z-\hat a)$, and $N^\sharp=(1-|b^\sharp|^2)H^{\sharp\prime}(b^\sharp)$ differs by $O(\delta^2)$ from the
corresponding constant, which is not $0$. Let $U_2\subset U_1$ be a closed disk about $0$ whose interior contains the closed disk,
with $\varphi_{\hat b}(U_2)\subset D_2$ for small $\delta$. Then $W^\sharp=(H^\sharp\circ\varphi_{b^\sharp})/N^\sharp$ differs by
$O(\delta^2)$ in $C^m(U_2)$ (take $k$ large) from the map given by the data $(Q_\delta\circ\psi_\delta,\hat a,\hat b)$, which is
$e^{-it_\delta}\widetilde W_\delta(e^{it_\delta}w)$ by Lemma~\ref{lem:gauge}; so $e^{it_\delta}W^\sharp(e^{-it_\delta}w)=\widetilde
W_\delta+O(\delta^2)$ in $C^m(U_2)$.
So $(1+\delta\upsilon_\delta'(0))\,e^{it_\delta}W^\sharp(e^{-it_\delta}w)=W+\delta\upsilon^\sharp_\delta$ with
$\upsilon^\sharp_\delta=\upsilon_\delta+O(\delta)$ in $C^m(U_2)$: $\upsilon^\sharp_\delta$ is bounded, $\upsilon^\sharp_\delta(0)=0$,
$\varpi_j(\upsilon^\sharp_\delta)=2+O(\delta)$ and $\varpi_l(\upsilon^\sharp_\delta)=1+O(\delta)$. By Lemma~\ref{lem:firstorder} on
$U_2$, $W+\delta\upsilon^\sharp_\delta$ is univalent near the closed disk for small $\delta$, and so are $W^\sharp$ and $H^\sharp$. With
Step~3, $(Q^\sharp,a^\sharp,b^\sharp)$ gives a pair in $\mathcal L_n$.

\emph{Step 5: gain and nearness.} By Lemma~\ref{lem:gauge}, the zero $\varphi_{\hat b}^{-1}(\hat a)$ of $B_\delta(e^{it_\delta}w)$ is
$e^{-it_\delta}(1-\delta)\alpha$. As $a^\sharp=\hat a+O(\delta^2)$ and $b^\sharp=\hat b$, the zero of the factor $B^\sharp$ of the pair
of $(Q^\sharp,a^\sharp,b^\sharp)$ has modulus $(1-\delta)|\alpha|+O(\delta^2)$, and $B(0)=|\alpha|$; so $1/B^\sharp(0)$ is at
least $(1-\delta)^{-1}/B(0)-C\delta^2$, which exceeds $1/B(0)$ for small $\delta$. As $s_\delta\to0$, $Q^\sharp\to Q$, $a^\sharp\to a$ and $b^\sharp\to b$. The last statement of the
theorem follows as in Theorem~\ref{thm:fixeddeg}: if $F'$ has no zero on $\mathbb T$, then $p=e=0$ and $n_H=2+2(q+r)$.
\end{proof}

So a pair in $\mathcal L_n$ with $\deg Q=n$, no zero of $F'$ on $\mathbb T$ and $q+r=n/2$ has $n_H=n+2$, and
Theorem~\ref{thm:degup} improves it directly. For odd $n$ the bound $q+r\ge(n+1)/2$ is that of Theorem~\ref{thm:fixeddeg}; for even
$n$ it is larger by one. If the maximisers of Corollary~\ref{cor:defectgrowth} have $\deg Q_n=n$, then $q_n+r_n\ge(n+1-\mathcal X)/2$. In
$\mathcal G_n$, Lemma~\ref{lem:gauge} and Step~2 apply to $H$, but Step~3 would have to keep the boundary zeros of $(HB_a)'$, which is
not a polynomial; whether Theorem~\ref{thm:degup} has a form for $\mathcal G_n$ is open. By Lemma~\ref{lem:gauge} the construction
of~\cite[Lemma~6.2]{JatarNg2026b} is invariant under the automorphisms of the disk, while the condition $\deg Q\le n$ is not. The
mechanism of Lemma~\ref{lem:gauge} is that of the proof of~\cite[Lemma~6.2]{JatarNg2026b}, where $WB$ is a constant multiple of
$Q\circ\varphi$.

\begin{remark}\label{rem:offTzeros}
Let $(W,B)$ be a local maximiser of the gain over $\mathcal L_n$ with data $(Q,a,b)$ and $\deg Q=n$. By Theorem~\ref{thm:degup},
$n_H\ge n+3$, that is, $\sum_{i=1}^pm_i\ge n+1-p-(2q+2r-e)$. The zeros of $F'$ on $\mathbb T$ correspond to those of $Q'$ on
$\mathbb T$, with the same orders, and $\deg Q'=n-1$. So $Q'$ has at most
\[
  n-1-\sum_{i=1}^pm_i\ \le\ p-2+2q+2r-e
\]
zeros off the circle, counted with multiplicity. In particular, if $q=r=0$ (so $e=0$), then $p\ge2$, and all zeros of $Q'$ but at
most $p-2$ lie on the circle. Pairs~\ref{pair:O14} and~\ref{pair:O12F} have $p=1$ and $q=r=0$, so they are not local maximisers over
$\mathcal L_n$ with $\deg Q=n$, as Theorem~\ref{thm:fixeddeg} also shows.
\end{remark}

\medskip\noindent\emph{Releasing boundary zeros.} In $\mathcal L_n$ the gain $\sqrt{J(a,b)}$ depends on $a$ and $b$ only. Keeping them
fixed, the zeros of $Q'$ on $\mathbb T$ can be moved off the circle without changing the gain; we use the following openness lemma.

\begin{lemma}\label{lem:openuniv}
Let $H$ be injective on $\{|z|<r_0\}$ with $r_0>1$, let $1<r<r_0$ and $\overline D_r=\{|z|\le r\}$. If $G_k\to H$ in $C^1(\overline D_r)$, then $G_k$ is
injective on $\overline D_r$ for all large $k$.
\end{lemma}

\begin{proof}
$H'\neq0$ on $\overline D_r$, as $H$ is injective. If the claim fails, then along a subsequence, $G_k(z_k)=G_k(z_k')$ with $z_k\neq z_k'$ in $\overline D_r$, and we may
assume $z_k\to z$ and $z_k'\to z'$ in $\overline D_r$. If $z\neq z'$, then $H(z)=H(z')$, against injectivity. If $z=z'$, then
\[
  0=\frac{G_k(z_k)-G_k(z_k')}{z_k-z_k'}=\int_0^1G_k'\bigl(z_k'+s(z_k-z_k')\bigr)\,ds\ \longrightarrow\ H'(z)\neq0,
\]
since the segment lies in the convex set $\overline D_r$, $G_k'\to H'$ uniformly there and $H'$ is uniformly continuous on $\overline D_r$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:flatnotsharp}]
The last sentence is Proposition~\ref{prop:flatmax}(i) with $k_\zeta=5$. We work in the variable $z=\varphi(w)$ of $H$, as in Section~\ref{sec:onezero}; by
Remark~\ref{rem:flatframe} it suffices to find $H$ with the stated properties at $z=1$.

\emph{The start.} Let $a$, $b$ and $Q$ be the exact data of pair~\ref{pair:O14} (Theorem~\ref{thm:tablepairs}), and
$H_0=(1-\bar az)Q/(z-a)$. By Theorem~\ref{thm:tablepairs} and Lemma~\ref{lem:certify}, $H_0$ is univalent on a disk $\{|z|<r\}$
with $r>1$, and by (C) of Lemma~\ref{lem:certify} (checked in Theorem~\ref{thm:tablepairs}), $Q'=(z-1)^5R$ with $R(1)\neq0$. Put $G_0(t)=g_0(e^{it})$
with $g_0=zH_0'/H_0$. On the circle $zB_a'/B_a=P_a$, so $g_0+P_a=zQ'/Q$, and as $(e^{it}-1)^5=(it)^5(1+O(t))$,
\[
  G_0(t)+P_a(e^{it})=c\,t^5+O(t^6),\qquad c=\frac{iR(1)}{Q(1)} .
\]
In exact rational arithmetic over $\mathbb Q(i)$, $\operatorname{Re}(R(1)/Q(1))>0$, so $\operatorname{Im}c>0$ (numerically
$c\approx54.084+12.880\,i$). As $P_a$ is real on the circle, $u_0'=-\operatorname{Im}G_0=-\operatorname{Im}(c)\,t^5+O(t^6)$: the
function $u_0=\log|H_0|$ has a strict local maximum at $z=1$ with $k_\zeta=5$. Also $\operatorname{Re}G_0(0)=-P_a(1)<0$, so
$f_0=-\operatorname{Re}G_0$ is positive near $0$; and $f_0-P_a(e^{it})=O(t^5)$, so $\Upsilon(f_0)(0)=\Upsilon(P_a)(1)=0$ by
Lemma~\ref{lem:circschw}(a).

\emph{The family.} For $y=(y_0,\dots,y_5)\in\mathbb C^6$ put $H_y=H_0+(z-b)\sum_{l=0}^5y_l(z-1)^l$. Then $H_y(b)=0$, $\deg H_y=14$, and
$H_y'(b)\neq0$ for small $y$. Let $G_y(t)=e^{it}H_y'(e^{it})/H_y(e^{it})$,
\[
  \operatorname{jet}(y)=\bigl(\operatorname{Im}G_y^{(j)}(0)\bigr)_{0\le j\le4}\in\mathbb R^5,\qquad \Upsilon_y=\Upsilon(-\operatorname{Re}G_y)(0).
\]
Both are real-analytic near $y=0$, $\operatorname{jet}(0)=0$ since $u_0'=O(t^5)$, and $\Upsilon_0=0$.

\emph{The derivative is onto.} The first-order change of $g=zH'/H$ is $\delta g=z\,(\delta H/H_0)'$, with $\delta H=(z-b)\sum_l\delta
y_l(z-1)^l$. As $b\neq1$, the derivatives of orders $0,\dots,5$ of $\delta H$ at $z=1$ are arbitrary; as $H_0(1)\neq0$, so are those
of $\delta H/H_0$ (a triangular change); hence the derivatives of orders $0,\dots,4$ of $\delta g$ at $z=1$ are arbitrary (again a
triangular change), and so are the $t$-derivatives of orders $0,\dots,4$ of $\delta G$ at $0$, since $d/dt=iz\,d/dz$ at
$z=e^{it}$. So $d\operatorname{jet}(0)$ maps onto $\mathbb R^5$, and there is a first-order change $\delta y$ with $\delta G^{(j)}(0)=0$ for
$j\neq2$ and $\delta G''(0)=\rho$ real and nonzero. It lies in the kernel of $d\operatorname{jet}(0)$, and along it only $f''(0)$ changes, so
$\delta\Upsilon=-\rho/f_0(0)$, of either sign.

\emph{The point.} By the implicit function theorem, $\operatorname{jet}^{-1}(0)$ is, near $y=0$, a real-analytic submanifold of $\mathbb C^6=\mathbb
R^{12}$ through $0$ with tangent space $\ker d\operatorname{jet}(0)$. Since $\Upsilon_0=0$ and the derivative of $y\mapsto\Upsilon_y$ along this
submanifold is nonzero at $0$, there are $y\in\operatorname{jet}^{-1}(0)$ arbitrarily close to $0$ with $\Upsilon_y<0$. Fix such a $y$, close
enough to $0$. By Lemma~\ref{lem:openuniv}, $H_y$ is injective on $\{|z|\le r'\}$ for a fixed $r'\in(1,r)$. As $\operatorname{jet}(y)=0$,
$u_y'=-\operatorname{Im}G_y=O(t^5)$, and $\operatorname{Im}G_y^{(5)}(0)$ has the sign of $\operatorname{Im}G_0^{(5)}(0)=5!\operatorname{Im}c>0$;
so $u_y=\log|H_y|$ has a strict local maximum at $z=1$ with $k_\zeta=5$. Also $\operatorname{Re}G_y(0)<0$ and
$\Upsilon(-\operatorname{Re}G_y)(0)=\Upsilon_y<0$. Finally $W=(H_y\circ\varphi)/N_b$ with $N_b=(1-|b|^2)H_y'(b)$ is in $\mathcal S$ and
univalent on a neighbourhood of the closed disk, as in the proof of Lemma~\ref{lem:recipek}, and by Remark~\ref{rem:flatframe} the
point $\zeta=\varphi^{-1}(1)$ has the stated properties.
\end{proof}

\begin{proposition}\label{prop:split}
Let $(W,B)$ be a pair in $\mathcal L_n$ with data $(Q,a,b)$ such that $H$ is univalent on a disk $\{|z|<r\}$ with $r>1$. Let
$\xi_1,\dots,\xi_p$ be the zeros of $Q'$ on $\mathbb T$, of orders $m_1,\dots,m_p$, put $M=\sum_im_i$ and $\Pi=(z-\xi_1)^{m_1}\cdots(z-\xi_p)^{m_p}$, and
write $Q'=\Pi R$, so that $R$ has no zero on the closed disk. Suppose that
\[
  \textstyle\int_a^b\Pi\tilde R\,dt\neq0\quad\text{for some polynomial $\tilde R$ of degree at most $n-1-M$.}\tag{R$_{\mathcal L}$}
\]
Let $\hat\xi=(\hat\xi_1,\dots,\hat\xi_M)$ be close to the list $\xi$ in which each $\xi_i$ appears $m_i$ times, with $|\hat\xi_j|\ge1$ for all $j$. Then there
is a polynomial $Q_{\hat\xi}$ of degree at most $n$ with $Q_{\hat\xi}(a)=Q_{\hat\xi}(b)=0$ and $Q_{\hat\xi}'=\prod_j(z-\hat\xi_j)\,R_{\hat\xi}$, where $R_{\hat\xi}$ has no zero on the
closed disk, such that $Q_{\hat\xi}\to Q$ coefficientwise as $\hat\xi\to\xi$, and, for $\hat\xi$ close enough to $\xi$, $(Q_{\hat\xi},a,b)$ gives a pair
$(W_{\hat\xi},B)$ in $\mathcal L_n$, with the same $B$ and so the same gain $\sqrt{J(a,b)}$, whose $H_{\hat\xi}$ is univalent on $\{|z|<r'\}$ for a
given $r'\in(1,r)$. If all $|\hat\xi_j|>1$, then $(W_{\hat\xi},B)$ is a Blaschke model. If $p=1$ and $m_1\le n-2$, then (R$_{\mathcal L}$) holds.
\end{proposition}

\begin{proof}
A polynomial $P$ of degree at most $n-1$ is the derivative of a polynomial of degree at most $n$ that vanishes at $a$ and $b$ if and
only if $\int_a^bP=0$, and that polynomial is then $\int_a^zP$. Put $\Pi_{\hat\xi}=\prod_j(z-\hat\xi_j)$ and, with $\tilde R$ from (R$_{\mathcal L}$),
\[
  \hat y(\hat\xi)=-\frac{\int_a^b\Pi_{\hat\xi}R\,dt}{\int_a^b\Pi_{\hat\xi}\tilde R\,dt},\qquad Q_{\hat\xi}(z)=\int_a^z\Pi_{\hat\xi}\bigl(R+\hat y(\hat\xi)\tilde R\bigr)\,dt .
\]
The denominator is continuous in $\hat\xi$ and not $0$ at $\hat\xi=\xi$, and $\int_a^b\Pi R=\int_a^bQ'=0$; so $\hat y$ is defined and continuous near
$\xi$, with $\hat y(\xi)=0$. Then $\deg Q_{\hat\xi}\le n$, $Q_{\hat\xi}(a)=Q_{\hat\xi}(b)=0$, $Q_{\hat\xi}'=\Pi_{\hat\xi}R_{\hat\xi}$ with $R_{\hat\xi}=R+\hat y(\hat\xi)\tilde R$, and $Q_{\hat\xi}\to Q$
coefficientwise. So $R_{\hat\xi}\to R$ uniformly on the closed disk, where $\min|R|>0$, and $R_{\hat\xi}$ has no zero there for $\hat\xi$ close. The
polynomial $H_{\hat\xi}=(1-\bar az)Q_{\hat\xi}/(z-a)$ has $H_{\hat\xi}(b)=0$ and tends to $H$ coefficientwise, so in $C^1$ on $\{|z|\le r'\}$, and by
Lemma~\ref{lem:openuniv} it is univalent on $\{|z|<r'\}$ for $\hat\xi$ close. As $|\hat\xi_j|\ge1$, $Q_{\hat\xi}'\neq0$ in $\mathbb D$, so $(Q_{\hat\xi},a,b)$
gives a pair in $\mathcal L_n$; its factor $B$, the multiple of $B_a\circ\varphi$ by the constant of modulus $1$ with $B(0)>0$, depends on $a$
and $b$ only. If all $|\hat\xi_j|>1$, $Q_{\hat\xi}'$ has
no zero on the closed disk, and Lemma~\ref{lem:recipek} (with $k=1$) applies. For $p=1$ and $\Pi=(z-\xi)^m$, take $\tilde R=1$ and $\tilde R=z-\xi$,
of degree at most $n-1-m$ when $m\le n-2$. If both integrals vanish, then $(b-\xi)^{m+1}=(a-\xi)^{m+1}$ and
$(b-\xi)^{m+2}=(a-\xi)^{m+2}$; as $a-\xi$ and $b-\xi$ are not $0$, dividing gives $b=a$, which is excluded.
\end{proof}

\begin{corollary}\label{cor:recordBM}
Let $(a,b,Q)$ be the data of one of pairs~\ref{pair:N18}, \ref{pair:N17}, \ref{pair:N16}, \ref{pair:O14}, \ref{pair:O12F},
\ref{pair:O12}, \ref{pair:T6p} and~\ref{pair:T6}, of degree $n=18$, $17$, $16$, $14$, $12$, $12$, $6$ and $6$. Then there are Blaschke models with one zero and gain exactly $\sqrt{J(a,b)}$, given by
polynomials $Q_{\hat\xi}$ of degree $n$ with $Q_{\hat\xi}(a)=Q_{\hat\xi}(b)=0$.
\end{corollary}

\begin{proof}
By Theorems~\ref{thm:onezeroN18} and~\ref{thm:tablepairs}, facts (R), (S) and (C) of Lemma~\ref{lem:certify} hold for these
pairs, with $\Pi=(z-1)^m$, where $m=3$ for pairs~\ref{pair:T6p} and~\ref{pair:T6} and $m=5$ for the others. So $H$ is univalent on a
disk $\{|z|<r\}$ with $r>1$ (Lemma~\ref{lem:certify}), and $Q'=(z-1)^mR$ with $R$ zero-free on the closed disk: $p=1$ and
$m_1=m\le n-2$.
Proposition~\ref{prop:split} with all $|\hat\xi_j|>1$ gives the Blaschke models; their degree is that of $Q$, since $Q_{\hat\xi}\to Q$.
\end{proof}

\begin{remark}\label{rem:split}
(a) \emph{Order of the zero.} Among the pairs in $\mathcal L_n$ with $H$ univalent past the circle and one zero of $Q'$ on $\mathbb T$, of
order $m\le n-2$, every gain reached with order $m$ is reached, at the same $(a,b)$ and degree, with every lower order and by a
Blaschke model. So in this class a zero of order $7$ (which needs $n\ge9$) gives no larger supremum than order $5$. The statement
does not cover pairs with boundary critical points or contact pairs.
(b) \emph{Same gain.} Each pair of Proposition~\ref{prop:split} is a limit of Blaschke models in $\mathcal L_n$ with exactly its gain, whereas
\cite[Lemma~2.1]{JatarNg2026b} gives regular pairs with the smaller gain $t/B(0)$, $t<1$.
(c) \emph{Local maximisers.} If a local maximiser over $\mathcal L_n$ had $H$ univalent past the circle and (R$_{\mathcal L}$), the Blaschke
models of (b), arbitrarily close to it, have $n_H=2\le n+1$, so Theorem~\ref{thm:fixeddeg}(L) would give pairs of larger gain
arbitrarily close to it. So a local maximiser over $\mathcal L_n$ has $q+r\ge1$, or (R$_{\mathcal L}$) fails; for $p=1$ the latter means
$m_1=n-1$. This complements Theorem~\ref{thm:fixeddeg}, which needs neither $q=r=0$ nor (R$_{\mathcal L}$) and, when $q=r=0$, excludes
$M\le n-1-p$.
(d) \emph{Sharpness.} If $M=n-1$, then $R$ is a constant, so every $\tilde R$ of degree $0$ is a multiple of $R$, and
$\int_a^b\Pi R=\int_a^bQ'=0$; so (R$_{\mathcal L}$) needs $M\le n-2$. It fails, for instance, for the pair of~\cite[Thm.~6.1]{JatarNg2026b}, where
$Q'=4(z-1)^3$ and $n=4$.
\end{remark}

The same argument works with several zeros, for the pairs of Lemma~\ref{lem:kzero}; now $k$ corrections are needed.

\begin{proposition}\label{prop:splitk}
Let $k\ge1$, and let $Q$, $b,a_1,\dots,a_k$ and $H$ be as in Lemma~\ref{lem:kzero}, with $\deg Q\le n$ and with $H$
univalent on a disk $\{|z|<r\}$ with $r>1$. Let $\xi_1,\dots,\xi_p$ be the zeros of $Q'$ on $\mathbb T$, of orders $m_1,\dots,m_p$, put
$M=\sum_im_i$ and $\Pi=(z-\xi_1)^{m_1}\cdots(z-\xi_p)^{m_p}$, and write $Q'=\Pi R$, so that $R$ has no zero on the closed disk. Suppose that
\[
  \det\Bigl[\int_b^{a_i}\Pi\tilde R_j\,dt\Bigr]_{i,j=1}^{k}\neq0\quad\text{for some polynomials $\tilde R_1,\dots,\tilde R_k$ of degree at
  most $n-1-M$.}\tag{R$_{\mathcal L}^k$}
\]
Let $\hat\xi=(\hat\xi_1,\dots,\hat\xi_M)$ be close to the list $\xi$ in which each $\xi_i$ appears $m_i$ times, with $|\hat\xi_j|\ge1$ for all $j$. Then there
is a polynomial $Q_{\hat\xi}$ of degree at most $n$ with $Q_{\hat\xi}(b)=Q_{\hat\xi}(a_1)=\dots=Q_{\hat\xi}(a_k)=0$ and $Q_{\hat\xi}'=\prod_j(z-\hat\xi_j)\,R_{\hat\xi}$, where $R_{\hat\xi}$ has no
zero on the closed disk, such that $Q_{\hat\xi}\to Q$ coefficientwise as $\hat\xi\to\xi$, and, for $\hat\xi$ close enough to $\xi$,
Lemma~\ref{lem:kzero} applied to $(Q_{\hat\xi},b,a_1,\dots,a_k)$ gives an admissible pair $(W_{\hat\xi},B)$, with the same $B$ and so the same gain
$\prod_jJ(a_j,b)^{1/2}$, whose $H_{\hat\xi}$ is univalent on $\{|z|<r'\}$ for a given $r'\in(1,r)$. If all $|\hat\xi_j|>1$, then $(W_{\hat\xi},B)$ is a
Blaschke model.
\end{proposition}

\begin{proof}
A polynomial $P$ of degree at most $n-1$ is the derivative of a polynomial of degree at most $n$ that vanishes at $b,a_1,\dots,a_k$ if
and only if $\int_b^{a_i}P=0$ for $i=1,\dots,k$, and that polynomial is then $\int_b^zP$. Put $\Pi_{\hat\xi}=\prod_j(z-\hat\xi_j)$; let $\hat G(\hat\xi)$ be the
$k\times k$ matrix with entries $\hat G_{ij}(\hat\xi)=\int_b^{a_i}\Pi_{\hat\xi}\tilde R_j\,dt$, with $\tilde R_j$ from (R$_{\mathcal L}^k$), and $\hat g(\hat\xi)$ the vector with
entries $\hat g_i(\hat\xi)=\int_b^{a_i}\Pi_{\hat\xi}R\,dt$. Both are continuous in $\hat\xi$, $\det {\hat G}(\xi)\neq0$ by (R$_{\mathcal L}^k$), and
$\hat g_i(\xi)=\int_b^{a_i}Q'=Q(a_i)-Q(b)=0$. So for $\hat\xi$ near $\xi$ the vector $\hat y(\hat\xi)=-\hat G(\hat\xi)^{-1}{\hat g}(\hat\xi)$ is defined and continuous, with
$\hat y(\xi)=0$. Put
\[
  R_{\hat\xi}=R+\sum_{j=1}^k\hat y_j(\hat\xi)\,\tilde R_j,\qquad Q_{\hat\xi}(z)=\int_b^z\Pi_{\hat\xi}R_{\hat\xi}\,dt .
\]
Then $\deg Q_{\hat\xi}\le n$, since $\deg \Pi_{\hat\xi}R=\deg Q'\le n-1$ and $\deg \Pi_{\hat\xi}\tilde R_j\le n-1$; $Q_{\hat\xi}(b)=0$; and
$Q_{\hat\xi}(a_i)=\hat g_i(\hat\xi)+(\hat G(\hat\xi)\hat y(\hat\xi))_i=0$ for each $i$. Also $Q_{\hat\xi}'=\Pi_{\hat\xi}R_{\hat\xi}$ and $Q_{\hat\xi}\to Q$ coefficientwise. So $R_{\hat\xi}\to R$ uniformly on the
closed disk, where $\min|R|>0$, and $R_{\hat\xi}$ has no zero there for $\hat\xi$ close. The polynomial $H_{\hat\xi}=Q_{\hat\xi}\prod_j(1-\bar a_jz)/(z-a_j)$ has
$H_{\hat\xi}(b)=0$; the division of $Q_{\hat\xi}$ by $\prod_j(z-a_j)$ is exact, and its quotient depends continuously on $Q_{\hat\xi}$, so $H_{\hat\xi}\to H$
coefficientwise, hence in $C^1$ on $\{|z|\le r'\}$, and by Lemma~\ref{lem:openuniv} $H_{\hat\xi}$ is univalent on $\{|z|<r'\}$ for $\hat\xi$ close.
As $|\hat\xi_j|\ge1$, $Q_{\hat\xi}'\neq0$ in $\mathbb D$, so Lemma~\ref{lem:kzero} applies to $(Q_{\hat\xi},b,a_1,\dots,a_k)$; its factor $B$ depends on
$b,a_1,\dots,a_k$ only. If all $|\hat\xi_j|>1$, $Q_{\hat\xi}'$ has no zero on the closed disk, and Lemma~\ref{lem:recipek} applies.
\end{proof}

For $k=1$ the condition (R$_{\mathcal L}^k$) is (R$_{\mathcal L}$), up to sign. For $k\ge2$ the determinant is computed directly, as for pair~\ref{pair:K2N18} below.

\begin{corollary}\label{cor:K2N18BM}
Let $b$, $a_1$, $a_2$ and $Q$ be the data of pair~\ref{pair:K2N18}, and let $J_{\rm I}$ be as in Theorem~\ref{thm:twozeroK2N18}. Then
there are Blaschke models with two zeros and gain exactly $\sqrt{J_{\rm I}}$, given by polynomials $Q_{\hat\xi}$ of degree $18$ with
$Q_{\hat\xi}(b)=Q_{\hat\xi}(a_1)=Q_{\hat\xi}(a_2)=0$.
\end{corollary}

\begin{proof}
By the proof of Theorem~\ref{thm:twozeroK2N18}, facts (R), (S) and (C) of Lemma~\ref{lem:certify} hold, with $\Pi=(z-1)^5$. So $H$
is univalent on a disk $\{|z|<r\}$ with $r>1$ (Lemma~\ref{lem:certify}), and $Q'=(z-1)^5R$ with $R$ zero-free on the closed disk:
$p=1$, $\xi_1=1$, $M=m_1=5$ and $n=18$. Take $\tilde R_1=1$ and $\tilde R_2=z-1$, of degree at most $n-1-M=12$. Then
\[
  \int_b^{a_i}(t-1)^5\tilde R_j(t)\,dt=\frac{(a_i-1)^{5+j}-(b-1)^{5+j}}{5+j}\qquad(i,j=1,2),
\]
and the determinant of this $2\times2$ matrix, computed in exact arithmetic over $\mathbb Q(i)$, is
$-0.7186277\ldots+0.6643654\ldots\,i$. It is not $0$, so (R$_{\mathcal L}^k$) holds with $k=2$. Proposition~\ref{prop:splitk} with all $|\hat\xi_j|>1$
gives the Blaschke models; their degree is that of $Q$, since $Q_{\hat\xi}\to Q$.
\end{proof}

It is open whether the supremum of the gain over $\mathcal L_n$ is attained, and how its maximisers behave as $n\to\infty$. By Theorem~\ref{thm:fixeddeg} and
Corollary~\ref{cor:defectgrowth}, if local maximisers exist for all $n$ and $\sum_i(m_i+1)$ stays bounded, their numbers $q_n+r_n$ of
defects grow at least linearly in $n$, while by Lemmas~\ref{lem:D} and~\ref{lem:Dplus} a single $W$ meromorphic
past the circle has finitely many defects unless $W(\mathbb D)$ is a slit plane.

%% file: sections/sec10_addzeros.tex
\section{Adding zeros near the circle}\label{sec:addzeros}

This section is about adding zeros of $B$ near the circle while $W$ is kept. We show that a critical point of $WB$ on the circle
can block this (Proposition~\ref{prop:BC}); for $W(w)\not\equiv w$ meromorphic past the circle we count exactly the zeros of $(WB)'$ in the disk when the new zeros lie on
fixed radii (Propositions~\ref{prop:extend} and~\ref{prop:tips}); and we show that in the polynomial family of~\cite[Lemma~6.2]{JatarNg2026b}
the number of zeros of $B$ is locally constant (Proposition~\ref{prop:KLC}).

We first recall the local effect of one new zero of $B$ near the circle, with $W$ kept. Let $(W,B)$ be a Blaschke model, $F=WB$,
$\xi_0$ a point of the circle and $a=(1-s)\xi_0$. Put $\chi=wF'/F$, and on the circle $u=\log|W|$, with derivatives in $\theta$. As
$|B|=1$ on the circle, $\frac d{d\theta}\log F(e^{i\theta})=i\chi$, so $\chi=\frac d{d\theta}\arg F-iu'$ there; in particular $\chi(\xi_0)$ is
real if $u'(\xi_0)=0$. By~\cite[Lemma~8.1, Rem.~8.3, Prop.~8.8]{JatarNg2026b}, if $u'=0$, $u''>0$ and $\chi<0$ at $\xi_0$, then $(W,BB_a)$ is a
Blaschke model for all small $s>0$, and its gain is larger by the factor $1/(1-s)$. By Proposition~\ref{prop:extend}(i) below, with $M=1$, $\zeta_1=\xi_0$ and $r=1-s$, the derivative
$(WBB_a)'$ has a zero in $\mathbb D$ for all small $s$ if $u'(\xi_0)\neq0$, or if $u'(\xi_0)=0$ and either $\chi(\xi_0)>0$ or $u''(\xi_0)<0$.

A critical point of $F$ on the circle can block this route. For $a\in\mathbb D\setminus\{0\}$ put $\widetilde B_a=-\frac{|a|}{a}B_a$, with $B_a$ as in Section~\ref{sec:prelim}, so that
$\widetilde B_a(0)=|a|$.

\begin{proposition}\label{prop:BC}
Let $(W,B)$ be admissible, and let $\zeta_0$ be a point of the circle such that $F=WB$ extends holomorphically to a neighbourhood of
$\zeta_0$, with $F'(w)=C(w-\zeta_0)^m(1+O(w-\zeta_0))$, $m\ge1$, $C\neq0$. Then $F(\zeta_0)\neq0$; put
$c_{\zeta_0}=(i\zeta_0)^m\zeta_0C/F(\zeta_0)$, so that $\chi(\zeta_0e^{it})=c_{\zeta_0}t^m+O(t^{m+1})$ for $\chi=wF'/F$, as in
Section~\ref{sec:count} (for $m=1$, $\operatorname{Im}c_{\zeta_0}=-u''(\theta_0)$ with $\zeta_0=e^{i\theta_0}$ and
$u=\log|W|$ on the circle).
\begin{enumerate}
\item[(a)] For all small $s>0$ the pair $(W,B\widetilde B_a)$ with $a=(1-s)\zeta_0$ is not admissible.
\item[(b)] Let $\eta_0>0$, and let $m\ge3$, or $m=2$ and $c_{\zeta_0}\notin(-\infty,0)$, or $m=1$ and $\operatorname{Im}c_{\zeta_0}>0$. There is
  $s_0>0$ such that $(W,B\widetilde B_a)$ with $a=(1-s)\xi_0$ is not admissible whenever $|\xi_0|=1$, $|\xi_0-\zeta_0|\ge\eta_0$ and
  $0<s<s_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $B\neq0$ near the circle, $W=F/B$ extends holomorphically near $\zeta_0$. If $W(\zeta_0)=0$, the points $w_n=(1-1/n)\zeta_0$
satisfy $W(w_n)\to0=W(0)$, an interior point of $W(\mathbb D)$, so $w_n\to W^{-1}(0)=0$ by continuity of $W^{-1}$, which is absurd;
hence $F(\zeta_0)\neq0$. On $\mathbb D\setminus\{a\}$ we have $(F\widetilde B_a)'=\widetilde B_a\,G_a$ with $G_a=F'+\Gamma_a$ and
$\Gamma_a(w)=(1-|a|^2)F(w)/((w-a)(1-\bar aw))$, so a zero of $G_a$ in $\mathbb D\setminus\{a\}$ is a zero of $(F\widetilde B_a)'$ in $\mathbb D$.

(b) Let $|\xi_0-\zeta_0|\ge\eta_0$ and $s\le\eta_0/8$. On a closed disk $U'$ about $\zeta_0$ of radius $r_1\le\eta_0/4$ on which $F$ is
holomorphic, $|(w-a)(1-\bar aw)|\ge(\eta_0/2)^2$, so $\Gamma_a(\zeta_0+\hat h)=\lambda F(\zeta_0)/\zeta_0+O(s|\hat h|)$, where
$\lambda=(1-|a|^2)/|\zeta_0-a|^2\in[s/4,\,2s/(\eta_0-s)^2]$, and the
constant depends only on $F$ and $\eta_0$. Put $\rho=\lambda^{1/m}\rho_1$ with $\rho_1^m=-F(\zeta_0)/(\zeta_0C)$. Then
$G_a(\zeta_0+\rho t)=(\lambda F(\zeta_0)/\zeta_0)(1-t^m+E(t))$ with $E(t)=O(|\rho|)$ uniformly on $|t|\le2$. Choose $j$ and $q>0$ such that $\operatorname{Re}(\bar\zeta_0\rho e^{2\pi ij/m})\le-q|\rho|$. This is possible: for $m\ge3$ with
$q=1/2$, because some $m$-th root of unity lies within $\pi/m$ of any direction; for $m=2$ unless $\bar\zeta_0\rho_1$ is purely imaginary,
which happens exactly when $c_{\zeta_0}<0$; for $m=1$ because $\operatorname{Re}(\bar\zeta_0\rho)=-\lambda\operatorname{Im}c_{\zeta_0}/|c_{\zeta_0}|^2$.
The direction of $\rho$ depends neither on $\xi_0$ nor on $s$, so $j$ and $q$ do not either. Fix $r_0>0$ smaller than half the distance
between neighbouring $m$-th roots of unity and than $q/2$. By Rouch\'e's theorem, for $|\rho|$ small there is a zero $t'$ with
$|t'-e^{2\pi ij/m}|<r_0$. Since $|\zeta_0+\rho t'|^2=1+2\operatorname{Re}(\bar\zeta_0\rho t')+|\rho t'|^2$ and $r_0<q/2$, the point $\zeta_0+\rho t'$ lies in $\mathbb D$
when $|\rho|$ is small; it is then far from $a$, which lies near $\xi_0$. All constants depend only on $F$, $\eta_0$ and $m$.

(a) Now $a=(1-s)\zeta_0$. With $w=\zeta_0+\hat h$ one has exactly
$(w-a)(1-\bar aw)=-(1-s)\bar\zeta_0\hat h^2+s^2\hat h+s^2\zeta_0$, so
$N_a:=(w-a)(1-\bar aw)\,G_a=-C\bar\zeta_0\hat h^{m+2}(1+O(\hat h))+2s F(\zeta_0)+O(s|\hat h|+s^2)$. With $\hat h=\rho t$ and
$\rho^{m+2}=2s\zeta_0F(\zeta_0)/C$ this is $2s F(\zeta_0)(1-t^{m+2}+o(1))$ on $|t|\le2$. As in (b), since $m+2\ge3$, some $(m+2)$-th root of unity $\omega$ has
$\operatorname{Re}(\bar\zeta_0\rho\,\omega)\le-|\rho|/2$, and by Rouch\'e's theorem $N_a$ has a zero $\zeta_0+\rho t'$ with $t'$ near
$\omega$; as in (b) it lies in $\mathbb D$, at distance of order $s^{1/(m+2)}$ from $\zeta_0$, hence not at
$a$ or $1/\bar a$.
\end{proof}

The splitting of a multiple zero under a small perturbation is standard; the point of Proposition~\ref{prop:BC} is that the perturbation
has a direction that depends only on $F$ near $\zeta_0$. Case (b) is not covered by~\cite[Lemma~8.1, Prop.~8.8]{JatarNg2026b},
which treat regular pairs. For every boundary pair of Table~\ref{tab:onezero}, $(WB)'$ has a zero of order $5$ (pairs~\ref{pair:K2N18}--\ref{pair:O12}) or $3$
(pairs~\ref{pair:T6p} and~\ref{pair:T6}) on the circle (Section~\ref{sec:onezero}), so a new zero near any fixed boundary point, or
on the radius through that zero, destroys admissibility
when $W$ is kept. The proposition does not cover the case that $\xi_0$ tends to $\zeta_0$ together with $s$, the route
of~\cite[Lemma~2.1]{JatarNg2026b}, which first replaces $W$, or joint variations of $W$ and $B$.

For zeros added on fixed radii, Theorem~\ref{thm:count} gives an exact count. Let $W(w)\not\equiv w$, $P$, $u$ and $B$ (of degree $d$) be as in
Section~\ref{sec:count}, with $F=WB$, $\chi=wF'/F$, the sets $Z_\chi$ and the indices $\iota_\zeta$ there, and let $E$ be the set of
zeros of $u'$ on $\mathbb T\setminus P$, a finite set. A point $x\in E$ is \emph{$\chi$-negative}\label{term:chineg} if $\chi(x)<0$, with \emph{$\chi$-depth}
$\eta(x)=-\chi(x)$, and \emph{$\chi$-positive} if $\chi(x)>0$; the other points of $E$ are the zeros of $F'$ on $\mathbb T\setminus P$, and at each
of them $\iota\ge0$ by the definition of the index. A \emph{$\chi$-negative maximum} is a $\chi$-negative point at which $u$ has a strict local maximum, and
similarly for a \emph{$\chi$-negative minimum}. For distinct points $\zeta_1,\dots,\zeta_M$ of $\mathbb T\setminus P$ and $0<r<1$ put
$C_r=\prod_j\widetilde B_{r\zeta_j}$, so that $C_r(0)=r^M$, $F_r=FC_r$ and $\sigma_r=wC_r'/C_r$. On the circle $\sigma_r$ is real and
positive; since $|x-r\zeta|^2=(1-r)^2+r|x-\zeta|^2$ for $|x|=|\zeta|=1$,
\begin{equation}\label{eq:betar}
  \sigma_r(x)=\sum_{j=1}^M\frac{1-r^2}{(1-r)^2+r|x-\zeta_j|^2}\ \ge\ M\,\frac{1-r}{1+r},\qquad \sigma_r(\zeta_j)\ge\frac{1+r}{1-r},
\end{equation}
and $\sigma_r(x)\to0$ as $r\to1$ if $x$ is none of the $\zeta_j$. So $\chi_r:=wF_r'/F_r=\chi+\sigma_r$ has the imaginary part $-u'$ on
the circle, and $u$ does not depend on $r$.

\begin{proposition}\label{prop:extend}
With this notation:
\begin{enumerate}
\item[(i)] For all $r<1$ close enough to $1$, $F_r'$ has no zero on $\mathbb T\setminus P$, and
\[
  N_{\mathbb D}(F_r')=N_{\mathbb D}(F')+\sum_{j=1}^M\bigl(1+\iota^*_j\bigr)+\sum_\zeta\iota_\zeta ,
\]
where $\iota^*_j=\iota_{\zeta_j}$ if $\zeta_j\in Z_\chi$ and $\iota^*_j=0$ otherwise, and the last sum is over the zeros $\zeta$ of
$F'$ on $\mathbb T\setminus P$ that are none of the $\zeta_j$. Every term is non-negative. Hence $(W,BC_r)$ is admissible for all $r$
close to $1$ if and only if $(W,B)$ is admissible, every $\zeta_j$ is a $\chi$-negative minimum, and every zero of $F'$ on $\mathbb T\setminus P$
has index $0$; its gain is then $r^{-M}/B(0)$.
\item[(ii)] For every $r\in(0,1)$ such that $\chi(x)+\sigma_r(x)\neq0$ for all $x\in E$,
\begin{equation}\label{eq:Nr}
  N_{\mathbb D}(F_r')=d+M-\sum\bigl\{\varepsilon_x:\ x\in E,\ \chi(x)+\sigma_r(x)<0\bigr\}.
\end{equation}
\item[(iii)] Let $M\ge1$, suppose that the conditions of (i) hold, and let $r^*$ be the largest $r\in(0,1)$ at which
$\chi(x)+\sigma_r(x)=0$ for a $\chi$-negative maximum $x$ or for $x=\zeta_j$. Then $r^*$ exists, and $(W,BC_r)$ is admissible for every
$r\in(r^*,1)$. If exactly one point of $E$ has $\chi+\sigma_{r^*}=0$, with a change of sign, then $N_{\mathbb D}(F_r')=1$ for $r<r^*$
close to $r^*$.
\item[(iv)] In the setting of (iii), at least $d+M$ $\chi$-negative maxima are none of the $\zeta_j$, and $1-r^*<2\eta(x)/M$ for each
of them with $2\eta(x)/M<1$. If $M=1$ and $\eta(\zeta_1)\le1$, then $1-r^*$ is the least root in $(0,1)$, over the $\chi$-negative maxima $x$, of
\[
  f_x(Y)=(1+\eta)Y^2-(2+\eta D^2)Y+\eta D^2,\qquad \eta=\eta(x),\ D=|x-\zeta_1| ;
\]
here $f_x(1-r)=\bigl((1-r)^2+rD^2\bigr)\bigl(\eta(x)-\sigma_r(x)\bigr)$, which has the sign of $\eta(x)-\sigma_r(x)$. If $\eta(x)<1$, then $f_x$ has exactly one root in $(0,1)$, and it is $\eta D^2(1+O(\eta))/2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By Theorem~\ref{thm:count}(i), which holds for every finite Blaschke product, $N_{\mathbb D}(F')=d-\sum_{Z_\chi}\iota$ and
$N_{\mathbb D}(F_r')=d+M-\sum_{Z_{\chi_r}}\iota$. As $E$ is finite, by~\eqref{eq:betar} we may take $r$ so close to $1$ that
$\sigma_r(x)<\eta(x)$ at every $\chi$-negative point $x$ that is none of the $\zeta_j$, and $\sigma_r(\zeta_j)>|\chi(\zeta_j)|$ for every $j$. Outside
$E$, $\operatorname{Im}\chi_r=-u'\neq0$. At a point $x\in E$ that is none of the $\zeta_j$: if $\chi(x)\ge0$, then
$\chi_r(x)\ge\sigma_r(x)>0$; if $\chi(x)<0$, then $\chi_r(x)<0$, so $x\in Z_{\chi_r}$ with $m_x=0$ and index $\varepsilon_x$, its index
for $\chi$ as well. At the $\zeta_j$ in $E$, $\chi_r>0$. So $\chi_r$ has no zero on $\mathbb T\setminus P$, nor has $F_r'$, and $Z_{\chi_r}$
is the set of $\chi$-negative points other than the $\zeta_j$, with the same indices. Subtracting, $N_{\mathbb D}(F_r')-N_{\mathbb D}(F')$
is $M$ plus the sum of $\iota$ over the points of $Z_\chi$ outside $Z_{\chi_r}$, that is, over the $\zeta_j$ in $Z_\chi$ and over the
zeros of $F'$ on the circle that are none of the $\zeta_j$: this is the formula. The index is at least $0$ at a zero of $F'$ and is
$\varepsilon\ge-1$ at a $\chi$-negative point, so every term is non-negative, and $N_{\mathbb D}(F_r')=0$ if and only if $N_{\mathbb D}(F')=0$
and every term vanishes. The term $1+\iota^*_j$ vanishes if and only if $\iota^*_j=-1$, that is, $\zeta_j$ is a $\chi$-negative point with
$\varepsilon=-1$; then no $\zeta_j$ is a zero of $F'$, and the last sum vanishes if and only if all zeros of $F'$ on the circle have
index $0$. Finally $W$ is unchanged and $BC_r(0)=r^MB(0)>0$.

(ii) If $\chi+\sigma_r\neq0$ on $E$, then $\chi_r$ has no zero on $\mathbb T\setminus P$, the points of $Z_{\chi_r}$ have $m=0$ and
index $\varepsilon$, and Theorem~\ref{thm:count}(i) gives~\eqref{eq:Nr}.

(iii) Let $O$ be the set of $\chi$-negative points other than the
$\zeta_j$. By (i) and~\eqref{eq:Nr} for $r$ near $1$, $\sum_{x\in O}\varepsilon_x=d+M$; so at least $d+M$ points of $O$ are $\chi$-negative
maxima. The set of $r$ in the definition of $r^*$ is closed in $(0,1)$ and, by~\eqref{eq:betar}, avoids a neighbourhood of $1$.
Let $\tilde r<1$ be its largest element, or $\tilde r=0$ if it is empty. As $r$ decreases from $1$ to $\tilde r$, the points with
$\chi\ge0$ stay $\chi_r$-positive, as $\chi+\sigma_r\ge\sigma_r>0$ there; by the choice of $\tilde r$, the $\zeta_j$ stay $\chi_r$-positive and the $\chi$-negative maxima in $O$
stay $\chi_r$-negative; so only $\chi$-negative minima and points with $\varepsilon=0$ can leave the set of $\chi_r$-negative points. No $\chi$-negative minimum leaves:
otherwise let $r_y\in(\tilde r,1)$ be the largest $r$ at which a $\chi$-negative minimum $y\in O$ has $\chi(y)+\sigma_r(y)=0$. At $r_y$ the $\chi_r$-negative
points are those of $O$ less $y$ and less some points with $\varepsilon\le0$, so their $\varepsilon$ add up to at least
$d+M+1$, and the zeros of $F_{r_y}'$ on the circle have index at least $0$; Theorem~\ref{thm:count}(i) gives
$N_{\mathbb D}(F_{r_y}')\le d+M-(d+M+1)<0$, which is absurd. So on $(\tilde r,1)$ the $\varepsilon$ of the $\chi_r$-negative points add up
to $d+M$: $N_{\mathbb D}(F_r')=0$ where $\chi+\sigma_r\neq0$ on $E$, by~\eqref{eq:Nr}, and at the other $r$ the zeros of $\chi_r$ on $E$
have $\varepsilon=0$, so Theorem~\ref{thm:count}(i) gives $N_{\mathbb D}(F_r')=-\sum\iota\le0$, hence $0$ again. So $(W,BC_r)$ is
admissible on $(\tilde r,1)$. As $r\to0$, $C_r$ tends locally uniformly to a unimodular constant times $w^M$, and $(w^MF)'$ has a zero of
order $M$ at $0$, since $F(0)=0\neq F'(0)$; by Hurwitz's theorem $N_{\mathbb D}(F_r')\ge M\ge1$ for small $r$. So $\tilde r>0$, and
$r^*=\tilde r$ exists. If exactly one point $x$ has $\chi+\sigma_{r^*}=0$ at $r^*$, with a change of sign, then just below $r^*$ the
set of $\chi_r$-negative points loses the $\chi$-negative maximum $x$ or gains the point $x=\zeta_j$, of $\varepsilon=-1$, and~\eqref{eq:Nr} gives $N_{\mathbb D}=1$.

(iv) The proof of (iii) shows that at least $d+M$ points of $O$ are $\chi$-negative maxima. If $x\in O$ is a $\chi$-negative maximum
with $2\eta(x)/M<1$, then at $1-r=2\eta(x)/M$, by~\eqref{eq:betar},
$\sigma_r(x)\ge M(1-r)/(1+r)>M(1-r)/2=\eta(x)$, while $\sigma_r(x)<\eta(x)$ for $r$ near $1$; so $\chi(x)+\sigma_r(x)=0$ for some $r$
with $1-r<2\eta(x)/M$, and $r^*>1-2\eta(x)/M$. For $M=1$ put $Y=1-r$; then $1-r^2=Y(2-Y)$ and $(1-r)^2+rD^2=Y^2+(1-Y)D^2$, so
$f_x(Y)=\bigl(Y^2+(1-Y)D^2\bigr)\bigl(\eta(x)-\sigma_r(x)\bigr)$ has the sign of $\eta(x)-\sigma_r(x)$. As
$\sigma_r(\zeta_1)\ge(1+r)/(1-r)>1\ge\eta(\zeta_1)$, the point $\zeta_1$ gives no $r$ in the definition of $r^*$, and $1-r^*$ is the least
root in $(0,1)$ of the $f_x$. If $\eta<1$, then $f_x(0)=\eta D^2>0>\eta-1=f_x(1)$, and $f_x$ is a quadratic with positive leading
coefficient, so it has exactly one root in $(0,1)$; the expansion of the smaller root is $\eta D^2(1+O(\eta))/2$.
\end{proof}

\emph{An example: one added zero.} Let $(W,B)$ be admissible with $\deg B=d$, let $F'$ have no zero on $\mathbb T\setminus P$, and
add one zero ($M=1$) on the radius of a $\chi$-negative minimum $\zeta_1$ with $\eta(\zeta_1)\le1$. In~(i), $\iota^*_1=\iota_{\zeta_1}=
\varepsilon_{\zeta_1}=-1$ and the last sum is empty, so $N_{\mathbb D}(F_r')=0+(1-1)=0$: for $r$ close to $1$ the pair $(W,BC_r)$ is
admissible, with gain $r^{-1}/B(0)$. (At a $\chi$-negative maximum the term would be $1+1=2$, and $F_r'$ would have two zeros in the
disk.) By the proof of~(iii), the $\varepsilon_x$ of the $\chi$-negative points $x\neq\zeta_1$ add up to $d+1$, so at least $d+1$ of
them are $\chi$-negative maxima. At such a point $\chi(x)+\sigma_r(x)=0$ means $\sigma_r(x)=\eta(x)$, and $\zeta_1$ gives no such $r$,
as $\sigma_r(\zeta_1)>1\ge\eta(\zeta_1)$. So $r^*$ is the largest $r<1$ at which $\sigma_r(x)=\eta(x)$ for one of these maxima, and
by~(iv) $1-r^*$ is the least root in $(0,1)$ of their quadratics $f_x$.

Proposition~\ref{prop:extend}(i) is the exact form of Proposition~\ref{prop:BC} for zeros added on fixed radii: with $W$ kept, a zero
$\zeta_0$ of $F'$ on the circle that is none of the $\zeta_j$ blocks the construction if and only if $\iota_{\zeta_0}>0$, and it adds exactly $\iota_{\zeta_0}$ zeros
of $(WBC_r)'$ in the disk; if $\zeta_0$ is one of the $\zeta_j$, its term in (i) is $1+\iota_{\zeta_0}\ge1$, so it always blocks, as in
Proposition~\ref{prop:BC}(a). Among the cases left open there, $m=1$
with $\operatorname{Im}c_{\zeta_0}<0$ (a minimum of $u$) has index $0$, and $m=2$ with $c_{\zeta_0}<0$ has index $1+\varepsilon_{\zeta_0}$, so it
blocks unless $u$ has a minimum at $\zeta_0$. Proposition~\ref{prop:BC}(b) is uniform in the added point, which (i) does not give.
For the two pairs of Remark~\ref{rem:countrecords}, whose zero of order $5$ has index $3$ ($m=5$ by (C) of Lemma~\ref{lem:certify}; $u$ has a strict maximum with
$k_\zeta=5$ by Section~\ref{sec:flatmax}), every choice
of zeros added on fixed radii near the circle, with $W$ kept, leaves at least $3$ zeros of $(WBC_r)'$ in the disk. For regular pairs the ``if'' of (i) with $M=1$ at a nondegenerate minimum ($u''(\zeta_1)>0$)
is~\cite[Prop.~8.8]{JatarNg2026b}; (i) allows minima of any odd order. The lower bound
in~\eqref{eq:betar} is the mechanism of~\cite[Thm.~8.7(a)]{JatarNg2026b}. By (iv), a pair whose $\chi$-negative maxima are shallow has little
room: for one added zero, $1-r^*$ is about the least of the numbers $\eta(x)D^2/2$.

Let
$\mathcal Q_n$ be the monic polynomials of degree $n$, with the norm $\|Q\|$ given by the largest modulus of a coefficient. For
$Q\in\mathcal Q_n$ and a zero $b\in\mathbb D$ of $Q$ let $A(Q,b)$ be the multiset of zeros of $Q$ in $\mathbb D$ with one copy of $b$
removed, and $H_{Q,b}=Q\prod_{a\in A(Q,b)}(1-\bar az)/(z-a)$, a polynomial with $H_{Q,b}(b)=0$. Let $U_n$ be the set of such $(Q,b)$
with $H_{Q,b}$ univalent in $\mathbb D$. The pairs of~\cite[Lemma~6.2]{JatarNg2026b}, and their analogues with $k$ zeros of $B$, are built
from points of $U_n$ with $|A(Q,b)|=k$. In this family the number of zeros of $B$ cannot change along a continuous path in $U_n$ (degree $n$ fixed).

\begin{proposition}\label{prop:KLC}
\begin{enumerate}
\item[(a)] For $(Q,b)\in U_n$, $\min_{|z|=1}|Q(z)|\ge(1-|b|^2)|H_{Q,b}'(b)|/4$, and this is at least $(1-|b|^2)|Q'(b)|/4$ if $b$ is a
  simple zero of $Q$.
\item[(b)] $|A(Q,b)|$ is locally constant on $U_n$, and $U_n$ and each of the sets $\{|A(Q,b)|=k\}$ are closed in
  $\mathcal Q_n\times\mathbb D$.
\item[(c)] Let $b_0\in\mathbb D$ be a simple zero of $Q_0\in\mathcal Q_n$, $m_0=(1-|b_0|)|Q_0'(b_0)|$ and $\|Q_0\|_1$ the sum of the moduli of
  the coefficients of $Q_0$. If $0<\delta_1\le(1-|b_0|)/2$, $n(n+1)\delta/2+2n(n+1)\|Q_0\|_1\delta_1\le m_0/2$ and
  $(n+1)\delta<(1-|b_0|)m_0/16$, then no $(Q,b)\in U_{n+1}$ has $|b-b_0|<\delta_1$ and $\|Q-Q_0\,(z-\xi)\|<\delta$ for some $|\xi|=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
A univalent $H$ that is continuous on the closed disk takes no value of $H(\mathbb D)$ on the circle (if $H(\xi)=H(z_0)$ with
$|\xi|=1$, then $H((1-1/m)\xi)\to H(z_0)\in H(\mathbb D)$, so $(1-1/m)\xi\to z_0$ by continuity of $H^{-1}$, although
$(1-1/m)\xi\to\xi\neq z_0$). (a) Each factor $(1-\bar az)/(z-a)$ has modulus $1$ on the circle, so $|H_{Q,b}|=|Q|$
there. With $\varphi(w)=(w+b)/(1+\bar bw)$, Koebe's one-quarter theorem~\cite[Ch.~2]{Duren1983} applied to $H_{Q,b}\circ\varphi$ shows
that $H_{Q,b}(\mathbb D)$ contains the disk of radius $(1-|b|^2)|H_{Q,b}'(b)|/4$ about $0$, which the values on the circle avoid. If $b$ is simple,
$H_{Q,b}'(b)=Q'(b)\prod_a(1-\bar ab)/(b-a)$ and $|1-\bar ab|^2-|b-a|^2=(1-|a|^2)(1-|b|^2)>0$. (b) By (a), $Q$ has no zero on the
circle, so Rouch\'e's theorem keeps the number of zeros in $\mathbb D$ fixed on the ball $\|\widetilde Q-Q\|<\min_{|z|=1}|Q|/n$. For closedness, let
$(Q_m,b_m)\in U_n$ converge to $(Q_\infty,b_\infty)\in\mathcal Q_n\times\mathbb D$, pass to a subsequence along which
$A(Q_m,b_m)=\{a_{1,m},\dots,a_{k,m}\}$ (with $k$ fixed) converges to $\{\alpha_1,\dots,\alpha_k\}$, and write
$Q_m=\prod_j(z-a_{j,m})\,P_m$. Monic division is continuous and the remainders vanish, so $P_m\to P_\infty=Q_\infty/\prod_j(z-\alpha_j)$,
a monic polynomial of degree $n-k\ge1$. Then
$H_{Q_m,b_m}=P_m\prod_j(1-\bar a_{j,m}z)\to H_\infty=P_\infty\prod_j(1-\bar\alpha_jz)$ uniformly on the closed disk; $H_\infty$ is not
constant ($P_\infty$ is monic of degree at least $1$ and the product has constant term $1$), so it is univalent by Hurwitz's
theorem (if $H_\infty$ took some value at two points, Rouch\'e's theorem on two small disjoint circles would make $H_{Q_m,b_m}$
take it twice), and $H_\infty(b_\infty)=0$. Hence $H_\infty$ has no zero on the circle. So no $\alpha_j$ lies on the circle, as
$H_\infty(\alpha_j)$ would vanish through the factor $1-|\alpha_j|^2$, and $P_\infty$ has no zero there; $P_\infty$ has exactly one zero in $\mathbb D$, namely $b_\infty$, so
$A(Q_\infty,b_\infty)=\{\alpha_j\}$ and $(Q_\infty,b_\infty)\in U_n$. (c) Put $Q_\xi=Q_0\,(z-\xi)$; then $|Q_\xi'(b_0)|\ge m_0$,
$|Q_\xi''|\le2n(n+1)\|Q_0\|_1$, $|Q-Q_\xi|<(n+1)\delta$ and $|Q'-Q_\xi'|<n(n+1)\delta/2$ on the closed disk. So $|Q'(b)|\ge m_0/2$, $b$ is a simple
zero of $Q$, $1-|b|^2\ge(1-|b_0|)/2$, and (a) gives $\min_{|z|=1}|Q|\ge(1-|b_0|)m_0/16>(n+1)\delta>|Q(\xi)-Q_\xi(\xi)|=|Q(\xi)|$, which is
absurd.
\end{proof}

So a pair of degree $n+1$ with two zeros cannot be reached from a one-zero pair of degree $n$ by adding a zero of $Q$ near the circle
while $b$ stays near its old place, and pairs with $k$ zeros of fixed degree form a union of components of $U_n$. This is in line
with~\cite[Rem.~8.11]{JatarNg2026b}, where a zero of $B$ may escape to the circle in a limit: inside the polynomial family this cannot
happen while $b$ stays in a compact subset of $\mathbb D$. The restriction to $b$ in a compact subset of $\mathbb D$ is needed: $(z^n(z-b),b)\in U_{n+1}$ for every
$b\in\mathbb D$, with $H=z-b$.

For pairs of the type of~\cite[Lemma~8.1]{JatarNg2026b}, with all zeros of $B$
near the circle, there is an exact count of the zeros of $(WB)'$. Let $W$, $P$, $u$, $g$ and $Z_-$ be as in
Section~\ref{sec:ratext}, with $W(w)\not\equiv w$, so that $u$ is constant on no arc; let $\mathrm{Crit}$ be the set of zeros of $W'$ on
$\mathbb T\setminus P$. By Lemma~\ref{lem:D}(b), which holds on $\mathbb T\setminus P$ (proof of Lemma~\ref{lem:Dplus}), these zeros
are simple, so $g$ has a simple zero at each $c\in\mathrm{Crit}$. A zero of $u'$ is a \emph{maximum}, a \emph{minimum} or an
\emph{inflection} of $u$ if $u$ has a strict local maximum there, a strict local minimum, or neither. A point of $Z_-$ that is a
minimum of $u$ is a \emph{downward crossing}, and one that is a maximum is an \emph{upward crossing}. For distinct
$\zeta_1,\dots,\zeta_M\in\mathbb T\setminus(P\cup\mathrm{Crit})$ and $0<r<1$ let $C_r$ be the Blaschke product with zeros $r\zeta_j$
and $C_r(0)=r^M$.

\begin{proposition}\label{prop:tips}
Suppose that no point of $\mathrm{Crit}$ is an inflection of $u$. Then for all $r<1$ close enough to $1$, $(WC_r)'$ has no zero on
$\mathbb T\setminus P$, and the number of its zeros in $\mathbb D$ is
\[
  \#\{c\in\mathrm{Crit}:\ c\text{ is a maximum of }u\}+\sum_{j=1}^M\hat\nu_j,\qquad
  {\hat\nu}_j=\begin{cases}0&\text{if $\zeta_j$ is a downward crossing,}\\ 2&\text{if $\zeta_j$ is an upward crossing,}\\ 1&\text{otherwise.}\end{cases}
\]
In particular $(W,C_r)$ is admissible for all $r$ close to $1$ if and only if no point of $\mathrm{Crit}$ is a maximum of $u$ and every
$\zeta_j$ is a downward crossing.
\end{proposition}

\begin{proof}
Let $F_r=WC_r$, $\sigma_r=wC_r'/C_r$, real and positive on $\mathbb T$, and $\chi_r=g+\sigma_r=wF_r'/F_r$. In the closed disk minus $P$,
$F_r'$ and $\chi_r$ have the same zeros, since $F_r$ vanishes only at $0$ and at the $r\zeta_j$, where $F_r'\neq0$. Put
$s=1-r$. Fix $\rho_0>0$ such that the closed disks $\Delta_x$ of radius $\rho_0$ about the points $x$ of
$P\cup\mathrm{Crit}\cup\{\zeta_j\}$ are disjoint and lie in $U$, $g$ is injective on each $\Delta_c$, $c\in\mathrm{Crit}$, and on
$\mathbb T\cap\Delta_x$ the function $u'$ vanishes at most at $x$ for $x\in\mathrm{Crit}\cup\{\zeta_j\}$; moreover
$\operatorname{Im}g\neq0$ on $\mathbb T\cap\Delta_j$ if $g(\zeta_j)\notin\mathbb R$, and $\operatorname{Re}g>0$ there if $g(\zeta_j)>0$.
On the closed disk outside $\Delta_j$, $|w-r\zeta_j|\ge\rho_0/2$ and $|1-r\bar\zeta_jw|\ge|w-r\zeta_j|$, so $|\sigma_r|\le Cs$ there.

\emph{Away from the disks.} On the closed disk minus the open disks $\Delta_x$, $g$ is continuous and zero-free, so $|g|$ is bounded
below, and $\chi_r\neq0$ for small $s$. \emph{Poles.} On $\Delta_p$ minus $p$, $g=-mp/(w-p)+O(1)$, so $|g|\ge1$ for $\rho_0$
small, and $\chi_r\neq0$.

\emph{Critical points.} Let $c\in\mathrm{Crit}$. On $\partial\Delta_c$, $|\sigma_r|\le Cs<\min|g|$, so by Rouch\'e's theorem
$\chi_r$ has exactly one zero $w_r$ in $\Delta_c$. On the arc $A=\mathbb T\cap\Delta_c$, $\operatorname{Im}\chi_r=-u'$ vanishes only at
$c$, where $\chi_r(c)=\sigma_r(c)>0$; so $w_r\notin\mathbb T$, and $w_r\in\mathbb D$ if and only if $\chi_r$ winds once around $0$ along the
boundary of $\Delta_c\cap\mathbb D$, traversed as $A$ followed by the inner arc. On the inner arc $\chi_r=g+O(s)$, and $g$ is
conformal at $c$ with $g(c)=0$, so there the argument of $\chi_r$ increases by $\pi+O(\rho_0)+o(1)$. If $c$ is a maximum of $u$, then
$u'>0$ before $c$ and $u'<0$ after it, so on $A$ the curve $\chi_r$ runs from the lower half-plane to the upper one through a positive
point; its argument increases by an amount in $(0,2\pi)$ which, as the end points are $\mp g'(c)ic\rho_0+O(\rho_0^2)+o(1)$, is
$\pi+O(\rho_0)+o(1)$. The total is $2\pi$, and $w_r\in\mathbb D$. If $c$ is a minimum, the half-planes are exchanged, the change on $A$
is $-\pi+O(\rho_0)+o(1)$, the total is $0$, and $w_r$ lies outside the closed disk.

\emph{The zeros of $C_r$.} In $\Delta_j\cap\mathbb D$, $\chi_r$ has exactly one pole, at $r\zeta_j$, as $1/(r\bar\zeta_j)$ lies outside.
On $A_j=\mathbb T\cap\Delta_j$, $\chi_r$ has no zero: if $g(\zeta_j)\notin\mathbb R$, then $\operatorname{Im}\chi_r=\operatorname{Im}g\neq0$;
if $g(\zeta_j)>0$, then $\operatorname{Re}\chi_r>\operatorname{Re}g>0$; and if $g(\zeta_j)<0$, then $\operatorname{Im}\chi_r=-u'$ vanishes
only at $\zeta_j$, where $\chi_r=g(\zeta_j)+(1+r)/(1-r)+O(s)>0$. On the inner arc $\chi_r=g+O(s)$, and $g$ has no zero
or pole in $\Delta_j\cap\overline{\mathbb D}$, so the number of zeros of $\chi_r$ in $\Delta_j\cap\mathbb D$ is
\[
  1+\frac1{2\pi}\bigl(\Delta_{A_j}\arg\chi_r-\Delta_{A_j}\arg g\bigr)+o(1),
\]
where both curves have the same end points up to $o(1)$; we show that it is $\hat\nu_j$. If $g(\zeta_j)\notin\mathbb R$ or
$g(\zeta_j)>0$, both curves stay in one open half-plane, and the number is $1$. At a downward crossing $\operatorname{Im}g=\operatorname{Im}\chi_r$ passes from positive to negative; $g$
crosses $\mathbb R$ once, at $g(\zeta_j)<0$, so its argument increases by an amount in $(0,2\pi)$, while $\chi_r$ crosses once at a positive
point, so its argument changes by an amount in $(-2\pi,0)$; the difference is $-2\pi$ and the number is $0$. At an upward crossing the
difference is $2\pi$, and the number is $2$. At an inflection with $g(\zeta_j)<0$, $\operatorname{Im}\chi_r=\operatorname{Im}g$ keeps one
sign on both sides of $\zeta_j$, so both curves stay in one closed half-plane minus $0$, where a continuous argument gives both changes as
the same difference of end values, and the number is $1$. Summing over the disks proves the count, and the last statement follows.
\end{proof}

If $c\in\mathrm{Crit}$ is the end of a slit, that is, a punctured arc of $\mathbb T$ about $c$ lies in $\mathrm{Cont}$, then the partner
map $\beta$ of Lemma~\ref{lem:D}(e) fixes $c$ and reverses the circle near $c$, and $u\circ\beta=u$. So $u-u(c)$ has one sign
on both sides of $c$: $c$ is never an inflection, and it is a maximum of $u$ exactly when the distance to $0$ decreases as one leaves the end along
the slit. The count of the $\hat\nu_j$ is the local form of the proof of~\cite[Lemma~8.1]{JatarNg2026b}, and for Blaschke models it is
Proposition~\ref{prop:extend}(i) with $B\equiv1$; at a point of $\mathrm{Crit}$ with $u''\neq0$, the maximum case is Proposition~\ref{prop:BC}(b) with
$m=1$ and $B$ constant.

\begin{corollary}\label{cor:hook}
Let $W$ be as above, and let it map $\mathbb D$ onto a slit plane. There are $M\ge1$ and points $\zeta_1,\dots,\zeta_M$ for which
$(W,C_r)$ is admissible for all $r<1$ close to $1$ if and only if the distance to $0$ increases as one leaves each end of a slit and
some slit has an interior strict local minimum of this distance.
\end{corollary}

\begin{proof}
Each point of a slit is the image of two points of the circle, one from each edge. At an interior strict local minimum of the distance
to $0$ along the slit, the slit is tangent to a circle about $0$ and $\arg W$ moves in opposite directions on the two edges: one edge
gives a downward crossing, the other a point with $g>0$. An interior strict local maximum gives an upward crossing and a point with
$g>0$. With the paragraph before the corollary, which treats the ends of the slits, the corollary follows from the last statement of
Proposition~\ref{prop:tips}.
\end{proof}

If, for instance, the slit is a single arc with one finite end, then the distance to $0$ must increase from
the end, decrease to an interior minimum and increase again to $\infty$: the slit turns back toward $0$, a \emph{hook}\label{term:hook}. Straight slits
never qualify (Corollary~\ref{cor:straight} shows more), and by Proposition~\ref{thm:ratslit} no rational map onto a slit plane has a hook.
The gains $r^{-M}$ of these pairs tend to $1$ as $r\to1$.

%% file: sections/sec9_open.tex
\section{Open problems}\label{sec:open}

\begin{enumerate}
\item \emph{Do more zeros help?} Jatar and Ng~\cite[Sect.~9]{JatarNg2026b} ask whether $\mathcal B_d$, the supremum of the gains over pairs with
$\deg B\le d$, is strictly increasing, and whether $\mathcal B_1=K^*$. Since $K^*=\sup_d\mathcal B_d$~\cite[Thm.~1.2]{JatarNg2026b},
$K^*=4$~\cite[Thm.~1.1]{GoelK4}, and every $\mathcal B_d$ is less than $4$~\cite[Thm.~1.3]{JatarNg2026b}, we have
$\mathcal B_d<K^*$ for every $d$. So $\mathcal B_1<K^*$, and the sequence $\mathcal B_d$ is not eventually constant; whether it is
strictly increasing remains open. They prove
$1.1018<\mathcal B_1<\sqrt{7/5}$; Theorems~\ref{thm:onezeroN18} and~\ref{thm:B1upper} give $1.1363375<\mathcal B_1<1.177801$, and Theorems~\ref{thm:twozeroK2N18} and~\ref{thm:B2upper} give
$1.1559837<\mathcal B_2<100/61$. By Corollary~\ref{cor:ES} a pair attaining $\mathcal B_d$ with $d\ge1$ is never a Blaschke model. The root
transform of Section~\ref{sec:symmetric} keeps the gain but not (M3): by Lemma~\ref{lem:rt}(c), it gives a Blaschke model
with $n$ zeros exactly when the one-zero pair passes the test of Proposition~\ref{prop:criterion} with $\sigma$ replaced by $n\sigma$.
So symmetric pairs lead to the problems $\operatorname{gain}_n$ of Corollary~\ref{cor:rt}, and whether $\sup_\Psi\operatorname{gain}_2(\Psi)>\mathcal B_1$ is open.
For the pairs of Lemma~\ref{lem:kzero} whose $Q'$ has one zero on the circle, Proposition~\ref{prop:phasecount} gives a necessary
condition for $k=3$ zeros of $B$; whether such pairs with three zeros exist is open.

\item \emph{An explicit polynomial.} The proofs that $K^*>1$ (\cite{LeanMVP2026}, and~\cite[Prop.~4.2--4.3]{JatarNg2026b} through
Runge approximation and Hilbert's lemniscate theorem) give no explicit polynomial and no bound for its degree. Adamczewski and
Colbrook~\cite{AdamczewskiColbrook2026} give one: a polynomial $p$ of degree $29\,984$ with $m(p)>1.0000004$, certified by interval
arithmetic. The larger lower bounds for $K^*$, including the one proved here, also pass from pairs to polynomials through Runge
approximation and give no explicit polynomial. Find an explicit polynomial $p$ with $m(p)>1.1$, of stated degree, with a proof of this inequality.

\item \emph{Degree dependence.} $K(n)$ is nondecreasing in $n$~\cite{Crane2006} and tends to $K^*=4$~\cite{GoelK4}. How fast? The proof in~\cite{GoelK4}
is not effective: for a given $A<4$ it gives no bound on the least $n$ with $K(n)>A$.

\item \emph{Slit maps and hooks.} By Corollaries~\ref{cor:Splus} and~\ref{cor:ratext}, an extremal $W$ that is meromorphic past the
circle is a non-rational map onto a slit plane. By Corollary~\ref{cor:hook}, such a map carries pairs $(W,C_r)$ whose zeros $r\zeta_j$ lie on fixed
radii, with $r$ close to $1$, only if some slit has an interior strict local minimum of the distance to $0$, for instance a hook; and the gains
of these pairs tend to $1$. Whether a map onto the plane minus a hook, meromorphic past the circle,
carries a pair with gain above $1.1559837$ is open; by Theorem~\ref{thm:signrule}, in the notation of Section~\ref{sec:ratext}, $Z_-$ then has a point at which $u$ is not a
nondegenerate minimum.
\end{enumerate}

%% file: sections/app_pairK2N18.tex
\section{The data of pair \texorpdfstring{\ref{pair:K2N18}}{I}}\label{app:pairK2N18}

The zeros are
\[
  b=-\tfrac{3238273}{16777216}+\tfrac{6869081}{8388608}\,i,\qquad a_1=-\tfrac{4425427}{16777216}-\tfrac{256269}{2097152}\,i,\qquad
  a_2=\tfrac{2126359}{8388608}-\tfrac{6838355}{8388608}\,i .
\]
Then
\[
  Q'(z)=18\,(z-1)^5\,\hat s(z)\prod_{j=1}^{10}(z-\rho_j),
\]
with
\begin{align*}
\rho_1 &= \tfrac{524767}{524288}+\tfrac{3303}{1048576}\,i, &
\rho_2 &= \tfrac{262319}{262144}+\tfrac{3785}{1048576}\,i, &
\rho_3 &= \tfrac{510667}{1048576}+\tfrac{596603}{524288}\,i,\\
\rho_4 &= \tfrac{140827}{1048576}+\tfrac{1177373}{1048576}\,i, &
\rho_5 &= -\tfrac{20639}{32768}+\tfrac{439225}{524288}\,i, &
\rho_6 &= -\tfrac{105435}{131072}-\tfrac{652651}{1048576}\,i,\\
\rho_7 &= -\tfrac{291711}{524288}-\tfrac{113639}{131072}\,i, &
\rho_8 &= -\tfrac{96673}{524288}-\tfrac{1084035}{1048576}\,i, &
\rho_9 &= \tfrac{524719}{524288}-\tfrac{3195}{262144}\,i,\\
\rho_{10} &= \tfrac{262337}{262144}-\tfrac{4087}{1048576}\,i .
\end{align*}
Put $Q(z)=\int_b^zQ'(t)\,dt$, so that $Q(b)=0$ and $Q$ is monic of degree $18$. The quadratic $\hat s(z)=z^2+s_1z+s_0$ is fixed by
$Q(a_1)=Q(a_2)=0$: with $\mathcal V(t)=(t-1)^5\prod_j(t-\rho_j)$, $(s_0,s_1)$ is the unique solution of the linear system
\[
  \int_b^{a_i}(t^2+s_1t+s_0)\,\mathcal V(t)\,dt=0\qquad(i=1,2),
\]
and $s_0$, $s_1$ are Gaussian rationals whose real and imaginary parts have denominators of $451$ to $458$ digits; numerically the
zeros of $\hat s$ are $1.00000688\ldots-0.00152261\ldots\,i$ and $-0.41009053\ldots+1.04265219\ldots\,i$. Then
$H(z)=(1-\bar a_1z)(1-\bar a_2z)\,Q(z)/((z-a_1)(z-a_2))$ is a polynomial of degree $18$, and $R(z)=18\,\hat s(z)\prod_j(z-\rho_j)$.

For these data the facts (D), (C), (R) and (S) of the proof of Theorem~\ref{thm:twozeroK2N18} hold; each is verified in exact
arithmetic over $\mathbb Q(i)$; (R) is checked as described after Lemma~\ref{lem:certify}, with the resultant of degree at most $578$ in $c$ computed at
the $581$ integer points $c=0,1,\dots,580$ (as in~\cite[Sect.~5]{GoelShort}). For (C) the division of $Q'$ by $(z-1)^5$ is exact,
$R(1)\neq0$, and Lemma~\ref{lem:SC} is applied to $R$, of degree $12$; for (S) it is applied to $H'$, of degree $17$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.45,baseline=(current bounding box.center),
    zeroQ/.style={circle,fill,inner sep=1.3pt},
    crit/.style={cross out,draw,thick,inner sep=1.6pt}]
  \draw[gray!40,thin] (-1.25,0)--(1.25,0) (0,-1.2)--(0,1.25);
  \draw[thick] (0,0) circle (1);
  \node[zeroQ,label={[label distance=-1pt]below:$b$}] at (-0.1930,0.8189) {};
  \node[zeroQ,label={[label distance=-1pt]below:$a_1$}] at (-0.2638,-0.1222) {};
  \node[zeroQ,label={[label distance=-1pt]above:$a_2$}] at (0.2535,-0.8152) {};
  \foreach \pt in {(0.4870,1.1379),(0.1343,1.1228),(-0.6299,0.8378),(-0.8044,-0.6224),
                   (-0.5564,-0.8670),(-0.1844,-1.0338),(-0.4101,1.0427)}
    \node[crit] at \pt {};
  \node[crit,very thick,inner sep=3.2pt] at (1,0) {};
  \node[below right] at (1.04,-0.02) {$1$};
\end{tikzpicture}
\hspace{0.05\textwidth}
\includegraphics[width=0.32\textwidth,valign=c]{figures/fig_image.pdf}
\caption{Left: the data of Theorem~\ref{thm:twozeroK2N18}. Dots: the zeros $b$, $a_1$, $a_2$ of $Q$ in $\mathbb D$. Crosses: the $17$
critical points of $Q$, counted with multiplicity; none lies in $\mathbb D$. The large cross at $z=1$ stands for the ten of them
within $0.0123$ of $1$: the zero of order $5$, one zero of $\hat s$ and four of the $\rho_j$. The small crosses are the other seven. Right:
the image $H(\mathbb D)=N_b\,W(\mathbb D)$, computed numerically; axes omitted. The dot is $H(b)=0$, next to the tip of a
narrow inlet whose two sides almost touch.}\label{fig:pair}
\end{figure}

\begin{figure}[ht]
\centering
\includegraphics[width=0.86\textwidth]{figures/fig_margin.pdf}
\caption{For pair~\ref{pair:K2N18}: how close the zeros of $\mathcal D_c$ come to the unit circle, computed numerically for $0\le c\le1$, on a
logarithmic scale; since $\mathcal D_{-c}(w)=\mathcal D_c(-w)$, the interval $-1\le c\le0$ gives its mirror image. By (R) of Lemma~\ref{lem:certify} the margin
is positive for every $c$. Its lowest point is near $c=0.9231$. At each dip a zero of $\mathcal D_c$ is close to the circle.}\label{fig:margin}
\end{figure}

The zeros of $R$, $H'$ and the $\mathcal D_c$ lie outside $\overline{\mathbb D}$. We call the distance from the unit circle to the nearest zero
of such a polynomial its \emph{margin}\label{term:margin}. The zero of $R$ nearest to the circle, a zero of $\hat s$, has modulus
$1.00000804\ldots$; four of the $\rho_j$
lie within $0.0123$ of $z=1$ as well. The zero of $H'$ nearest to the circle has modulus $1.00001141\ldots$; since
$\mathcal D_{\pm1}(w)=H'(\pm w)$, this gives the margin at $c=\pm1$. Here the smallest margin over $c\in[-1,1]$ is not at $c=\pm1$: numerically
the zeros of the $\mathcal D_c$ come closest near $c=\pm0.9231$, within about $7.028\cdot10^{-6}$ of the circle. Condition (S) concerns $c=\pm1$ only; the other $c$ are covered by (R)
(Figure~\ref{fig:margin}). A small margin has a geometric meaning. For $-1<c<1$ and $c=\cos\theta$, a zero $w$ of $\mathcal D_c$ gives
$H(we^{i\theta})=H(we^{-i\theta})$ with $|w|>1$; so when $|w|$ is close to $1$, two points of the boundary curve of $H(\mathbb D)$
nearly coincide. Numerically, at the dips of Figure~\ref{fig:margin} this happens along the narrow inlet of Figure~\ref{fig:pair}, whose two sides
almost touch.

%% file: sections/app_pairN18.tex
\section{The data of pair \texorpdfstring{\ref{pair:N18}}{VI}}\label{app:pairN18}

The zeros are
\[
  a=\tfrac{5104807}{16777216}+\tfrac{5629749}{16777216}\,i,\qquad b=\tfrac{7625713}{16777216}-\tfrac{10960539}{16777216}\,i .
\]
Then
\[
  Q'(z)=18\,(z-1)^5\,(z-\rho_0)\prod_{j=1}^{11}(z-\rho_j),
\]
with
\begin{align*}
\rho_1 &= \tfrac{255391}{524288}+\tfrac{1143071}{1048576}\,i, &
\rho_2 &= \tfrac{88671}{1048576}+\tfrac{1246607}{1048576}\,i, &
\rho_3 &= -\tfrac{58043}{262144}+\tfrac{1155163}{1048576}\,i,\\
\rho_4 &= -\tfrac{150829}{262144}+\tfrac{480931}{524288}\,i, &
\rho_5 &= -\tfrac{892479}{1048576}+\tfrac{334139}{524288}\,i, &
\rho_6 &= -\tfrac{751281}{1048576}-\tfrac{841275}{1048576}\,i,\\
\rho_7 &= -\tfrac{477637}{1048576}-\tfrac{1061955}{1048576}\,i, &
\rho_8 &= -\tfrac{90629}{1048576}-\tfrac{1208029}{1048576}\,i, &
\rho_9 &= \tfrac{255145}{1048576}-\tfrac{1211027}{1048576}\,i,\\
\rho_{10} &= \tfrac{18039}{32768}-\tfrac{1032877}{1048576}\,i, &
\rho_{11} &= \tfrac{949373}{1048576}-\tfrac{669111}{1048576}\,i .
\end{align*}
Put $Q(z)=\int_b^zQ'(t)\,dt$, so that $Q(b)=0$ and $Q$ is monic of degree $18$. The root $\rho_0$ is fixed by $Q(a)=0$: with
$\mathcal V(t)=(t-1)^5\prod_j(t-\rho_j)$,
\[
  \rho_0=\frac{\int_b^a t\,\mathcal V(t)\,dt}{\int_b^a \mathcal V(t)\,dt},
\]
a Gaussian rational whose real and imaginary parts have denominators of $234$ digits; numerically
$\rho_0=0.85175723\ldots+0.82891526\ldots\,i$. Then $H(z)=(1-\bar az)\,Q(z)/(z-a)$ is a polynomial of degree $18$, and
$R(z)=18\,(z-\rho_0)\prod_j(z-\rho_j)$.

For these data the facts (D), (C), (R) and (S) of the proof of Theorem~\ref{thm:onezeroN18} hold; each is verified in exact arithmetic over
$\mathbb Q(i)$. For (C) the division of $Q'$ by $(z-1)^5$ is exact, $R(1)\neq0$, and Lemma~\ref{lem:SC} is applied to $R$, of
degree $12$; for (S) it is applied to $H'$, of degree $17$. (R) is checked as described after Lemma~\ref{lem:certify}, with the resultant of degree at most $578$ in $c$ computed at the
$581$ integer points $c=0,1,\dots,580$.
The margins are small. The zero of $R$ nearest to the circle has modulus $1.06329949\ldots$. The zero of $H'$ nearest to the circle
has modulus $1.00001014\ldots$; since $\mathcal D_{\pm1}(w)=H'(\pm w)$, this is the margin at $c=\pm1$. Numerically the zeros of the $\mathcal D_c$
come slightly closer near $c=\pm0.3257$, within about $9.24\cdot10^{-6}$. Condition (S) concerns $c=\pm1$ only; the other $c$ are covered by (R).

%% file: sections/app_computations.tex
\section{The computations for Theorems~\ref{thm:B1upper} and~\ref{thm:B2upper}}\label{app:computations}

All enclosures below are computed in ball arithmetic~\cite{Johansson2017} from exact rational inputs.

\subsection*{Theorem~\ref{thm:B1upper}}
There are two ranges $[s_-,s_+]$ of $s=|a|$: $[0.845,0.849]$ with $\rho=827/1000$, and $[0.849,0.84904]$ with $\rho=8271/10000$. For
each, the rectangle $[s_-,s_+]\times[0,355/113]$ of pairs $(s,\theta)$, where $355/113>\pi$, is covered by boxes, and on each box we certify
\[
  \bigl|\operatorname{Log}\bigl(-\sigma_s(\rho e^{i\theta})\bigr)\bigr|^2-L(\rho)^2>0\qquad\text{for all $(s,\theta)$ in the box},
\]
by a ball enclosure of the left side at $200$ bits. This is the hypothesis of Lemma~\ref{lem:circlehomotopy} for every $s$ in the
range: the range $\theta\in[0,\pi]$ suffices because $\sigma_s(\bar w)=\overline{\sigma_s(w)}$. The enclosure of $|\operatorname{Arg}\xi|$ uses
\[
  |\operatorname{Arg}\xi|=\begin{cases}\arctan(|\operatorname{Im}\xi|/\operatorname{Re}\xi)&\text{if }\operatorname{Re}\xi>0,\\
  \pi-\arctan(|\operatorname{Im}\xi|/|\operatorname{Re}\xi|)&\text{if }\operatorname{Re}\xi<0,\\
  \arccos(\operatorname{Re}\xi/|\xi|)&\text{otherwise},\end{cases}
\]
so that no branch cut is crossed. Adaptive bisection
needs $96282$ boxes for $[0.845,0.849]$ and $476313$ boxes for $[0.849,0.84904]$. The margin is small: at $s=0.849$, $\rho=0.827$ the
minimum of $|\operatorname{Log}(-\sigma_s)|-L(\rho)$ on the circle is about $1.9\cdot10^{-4}$, and at $s=0.84905$, $\rho=0.8271$, $\theta=0.2848$ the
enclosure of $|\operatorname{Log}(-\sigma_s)|^2-L(\rho)^2$ is negative.

\subsection*{Theorem~\ref{thm:B2upper}}
Here all enclosures are computed at $128$ bits.

\emph{The boxes.} The cover of the parameter set $X_{61}$ of the proof has $28853$ boxes, obtained by halving the widest side, starting
from the $8\times16\times8$ grid of $[0,1]\times[-1,1]\times[0,1]$; a box is discarded only if an exact test shows that it misses
$X_{61}$. Each centre is of the form $w_C=(k+li)/40$ and each radius of the form $\rho=k'/1000$; $25454$ boxes use $w_C=0$.

\emph{Condition (i)} is checked in exact rational arithmetic over the whole box: the exact range of $|a-w_C|^2$ over the segment of values
of $a_1$ and over the rectangle of values of $a_2$ is compared with $(\rho\pm1/200)^2$.

\emph{Condition (ii).} Write $p=(r_1,x_2,y_2)$, $p_0$ for the centre of the box, $\hat t_k$ for its half-widths, $t=p-p_0$ (so
$|t_k|\le {\hat t}_k$) and $\partial_k=\partial/\partial p_k$. The interval $\theta\in[0,710/113]\supset[0,2\pi]$ is covered adaptively by
pieces $I$, with midpoint $\theta_I$ and half-width $\eta$. On each piece we certify
\[
  \bigl|\operatorname{Log}\bigl(-\sigma(p,w)\bigr)\bigr|-L(r_I)>0\qquad\text{for every $p$ in the box and every }w=w_C+\rho e^{i\theta},\ \theta\in I,
\]
where $r_I$ is an upper bound of $|w|$ on the piece; since $L$ is increasing, this gives (ii) on the piece. The left side is bounded
below by the first of the following five certified bounds that is positive.
\begin{enumerate}
\item[(a)] The ball enclosure of $|\operatorname{Log}(-\sigma)|^2-L(r_I)^2$ over the box and the piece, computed as for Theorem~\ref{thm:B1upper},
  with $|\operatorname{Log}\xi|\ge|\log|\xi||$ used instead where $|\xi|<e^{-L}$ or $|\xi|>e^{L}$ (this is needed where $\sigma$ has a zero on the circle).
\item[(b)] The same, applied to an enclosure of $\sigma$ from the mean value theorem: for fixed $w$,
  \[
    \sigma(p,w)-\sigma(p_0,w)=\sum_kt_k\int_0^1\partial_k\sigma(p_0+st,w)\,ds\ \in\ \sum_k[-\hat t_k,\hat t_k]\,E_k,
  \]
  where $E_k$ is the enclosure of $\partial_k\sigma$ over the box; each integral lies in $E_k$, since an enclosure is a rectangle and
  hence convex.
\item[(c)] The same with $\theta$ moving as well, from $\theta_I$: this adds $[-\eta,\eta]$ times an enclosure of
  $\partial\sigma/\partial\theta=i(w-w_C)\,\partial\sigma/\partial w$.
\item[(d)] Where $\inf|\sigma|>0$ is certified on the box: let $\phi_0$ be a logarithm of $-\sigma(p_0,w)$ and $\phi$ the continuous
  logarithm of $-\sigma(\cdot,w)$ along the segment from $p_0$ to $p$ with $\phi(p_0)=\phi_0$. Then
  \[
    \phi(p)=\phi_0+\sum_kt_kg_k+\epsilon,\qquad g_k=\frac{\partial_k\sigma}{\sigma}(p_0,w),\qquad
    |\epsilon|\le\frac12\sum_{k,l}{\hat t}_k\hat t_l\sup\bigl|\partial_k\partial_l\phi\bigr|,
  \]
  where $\partial_k\partial_l\phi=\partial_k\partial_l\sigma/\sigma-\partial_k\sigma\,\partial_l\sigma/\sigma^2$. Since
  $|\operatorname{Log}(-\sigma(p,w))|=\min_{n\in\mathbb Z}|\phi(p)-2\pi in|$, it is at least the least of the bounds
  \[
    |\phi(p)-2\pi in|\ \ge\ \operatorname{Re}\bigl(\bar u(\phi_0-2\pi in)\bigr)-\sum_k\hat t_k\bigl|\operatorname{Re}(\bar ug_k)\bigr|-|\epsilon|
  \]
  for the three $n$ nearest to $\operatorname{Im}\phi_0/2\pi$, with a unit $u$ close to the direction of $\phi_0-2\pi in$, and
  \[
    |\phi(p)-2\pi in|\ \ge\ 4\pi-|\operatorname{Im}\phi_0-2\pi n^*|-|\phi(p)-\phi_0|,\qquad
    |\phi(p)-\phi_0|\le\sum_k\hat t_k|g_k|+|\epsilon|,
  \]
  for the other $n$, where $n^*$ is the middle one of the three.
\item[(e)] Where $\inf|\sigma|>0$ is certified on the box:
  \[
    \bigl|\operatorname{Log}\bigl(-\sigma(p,w)\bigr)\bigr|\ \ge\ \bigl|\operatorname{Log}\bigl(-\sigma(p_0,w)\bigr)\bigr|-\sum_k\hat t_k\,\frac{\sup|\partial_k\sigma|}{\inf|\sigma|};
  \]
  along a segment in the box, with $w$ fixed, a continuous logarithm of $-\sigma$ moves by at most this sum, and
  $|\operatorname{Log}\xi|=\min_{n\in\mathbb Z}|\log \xi+2\pi in|$ is $1$-Lipschitz in that logarithm.
\end{enumerate}
The partial derivatives are exact: each term of $\sigma$ is $w/(w-a)+\bar aw/(1-\bar aw)$, with $\partial/\partial a=w/(w-a)^2$,
$\partial/\partial\bar a=w/(1-\bar aw)^2$, $\partial^2/\partial a^2=2w/(w-a)^3$, $\partial^2/\partial\bar a^2=2w^2/(1-\bar aw)^3$ and
$\partial^2/\partial a\,\partial\bar a=0$, and its derivative in $w$ is $-a/(w-a)^2+\bar a/(1-\bar aw)^2$.

\emph{Condition (iii).} The zeros of $\widehat P_0$ at a rational point of the box are isolated by validated root enclosures and compared
with $C$.